\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1.08in]{geometry}
\usepackage{microtype,longtable,booktabs,array}
\usepackage{textcomp,listings}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cases of Denef's holomorphy conjecture},
pdfauthor={Jason Turner},pdfsubject={Character Igusa integrals and monodromy}}
\usepackage{enumitem}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\pp}{\mathfrak p}
\newcommand{\IC}{\operatorname{IC}}
\newcommand{\Gr}{\operatorname{Gr}}

\newcommand{\ac}{\operatorname{ac}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\lcm}{\operatorname{lcm}}

\newcommand{\Sat}{\operatorname{Sat}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\ch}{\chi_{\mathrm{top}}}
\newcommand{\dd}{\,d}
\newcommand{\Zmon}{\mathcal Z}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Sing}{Sing}
\DeclareMathOperator{\im}{im}

\DeclareMathOperator{\Norm}{Norm}
\setlist{topsep=4pt,itemsep=2pt}
\title{\bfseries Cases of Denef's holomorphy conjecture}
\author{Jason Turner}
\date{27 November 2026}
\begin{document}
\maketitle
\begin{abstract}
We prove Denef's holomorphy conjecture for isolated surface singularities
given by two ordinary homogeneous terms, or by two terms homogeneous
for common positive weights with coprime degrees and ordinary
multiplicity at least ten. We also prove residual holomorphy for
$A(z)g(x,y)+B(z)h(x,y)$, holomorphy
on zero-centred parameter balls for Cayley families of reduced surfaces
with sufficiently large exponents,
vanishing for larger Pl\"ucker castlings, and equality of origin
integrals under sufficiently high order perturbations.
\end{abstract}
\section{Introduction}

Let $\Bbbk\subset\C$ be a number field, let $K$ be a finite
completion, and let $\OO_K$ be its valuation ring, with maximal
ideal $\pp$ and residue-field cardinality $q$. For a nonzero polynomial
$f\in\Bbbk[x_1,\ldots,x_n]$ and a continuous finite-order character
$\chi:\OO_K^\times\to\C^\times$, Igusa's local zeta function is
\[
 Z_{f,\Phi}(\chi,s)=\int_{\OO_K^n}
 \Phi(x)\chi(\ac f(x))|f(x)|^s\,dx.
\]
Here $\ac$ is the angular component, Haar measure gives $\OO_K^n$
volume one, and $\Phi$ is supported on $\OO_K^n$ and constant on
residue balls. The trivial-character integral records the numbers
of solutions of congruences $f(x)\equiv0$ modulo powers of the maximal
ideal. Fourier analysis relates the character integrals to exponential
sums. Igusa proved their rationality in $q^{-s}$ by resolution of
singularities \cite{Igusa1974,Igusa1975}; Denef's Bourbaki report
\cite{Denef1991} describes these arithmetic applications and the
conjectural relation between poles and complex monodromy.

\subsection{The conjecture and earlier results}

Denef's holomorphy conjecture \cite[Conjecture 4.4.2]{Denef1991}
asserts that, outside finitely many places, $Z_{f,\Phi}(\chi,s)$ is
entire if the order of $\chi$ divides no order of a monodromy
eigenvalue at any complex point of $f^{-1}(0)$. The monodromy acts
on the cohomology of the local Milnor fibre, including its unreduced
zeroth cohomology. The conjecture applies to every residual test
function $\Phi$. It therefore requires control of complete individual
residue balls, as well as the standard integral over $\OO_K^n$.

To see the role of the character, let $(N_i,\nu_i)$ be the
multiplicity and Jacobian data of an embedded resolution. At good
places a tame character of order $d$ permits a normal factor
\[
 (q-1)\frac{q^{-\nu_i}T^{N_i}}{1-q^{-\nu_i}T^{N_i}},
 \qquad T=q^{-s},
\]
only when $d\mid N_i$. Its coefficient is a finite-field Kummer
trace sum on the corresponding stratum. A'Campo's formula
\cite{ACampo1975} expresses the monodromy determinant through the
same multiplicities and the Euler characteristics of strata.
Holomorphy asks for cancellation of the eligible arithmetic terms
when the indicated eigenvalue orders are absent. The proof must
account for their trace coefficients and their Jacobian powers.

Two results of Denef are particularly useful here. Theorem 3.3 of
\cite{Denef1991} makes the residual integral independent of $s$
for characters nontrivial on the principal units, under tame good
reduction. Thus higher conductors admit a classical reduction.
Theorem 1.2 of \cite{Denef1993} gives a strictly negative rational
degree in $T$ for the origin integral when a tame character's exact
order is absent from the central monodromy. We use this degree
statement after the relevant geometric terms have been computed.

Veys proved holomorphy for plane curves, including residual test
functions \cite[Theorem 3.1 and \S3.3]{Veys1993}. His proof uses
the multiplicity relations on a plane resolution graph and the
cancellation attached to its bivalent components. Denef and Veys
then proved suspension closure for exponent at least three,
obtained the corresponding plane suspensions and diagonal
polynomials, and identified a quadratic case under a restriction
on the base spectrum \cite[Theorem 3.1, Remark 3.3 and
Corollaries 3.4--3.5]{DenefVeys1995}. Rodrigues and Veys established
a projective reduction for homogeneous polynomials and deduced
holomorphy for every homogeneous polynomial in three variables
\cite[Theorems 3.5 and 3.7]{RodriguesVeys2001}. Their three-variable
result permits arbitrary component multiplicities.

Denef and Loeser introduced the topological zeta function in
\cite{DenefLoeser1992}. The twisted topological holomorphy problem
has related resolution-theoretic developments: Veys treated functions
on normal surface germs \cite{Veys1999}; Lemahieu and Veys treated
surfaces general for a toric idealistic cluster
\cite[Theorem 24]{LemahieuVeys2009}; Lemahieu and Van Proeyen proved
the version for ideals in the smooth ambient plane
\cite[Theorem 10]{LemahieuVanProeyen2011}. These results concern
Euler-characteristic zeta functions. For character Igusa integrals,
Castryck, Ibadula and Lemahieu proved the conjecture for Newton
nondegenerate surface singularities
\cite[\S5.3, Theorem 15]{CIL2017}. That arithmetic theorem covers
the Newton nondegenerate members of several families considered below.

Weighted principal parts have also been studied through explicit
resolutions. Z\'u\~niga-Galindo computed local zeta functions for
semiquasihomogeneous polynomials \cite{ZunigaGalindo2001}.
Blanco, Budur and van der Veer proved strong monodromy results for
semiquasihomogeneous hypersurfaces \cite{BlancoBudurVeer2023}.
Nguyen and Yasuda give twisted Igusa formulas using quotient
resolutions; their weighted applications include polynomials whose
lowest weighted homogeneous part has an isolated critical point
\cite[Main Theorem 3 and Theorem 5.3]{NguyenYasuda2026}.
The weighted theorem in this paper allows a nonisolated and
nonreduced lowest weighted homogeneous part.

Artal Bartolo, Gonz\'alez P\'erez, Gonz\'alez Villa and Le\'on
Cardenal give suspension formulas and prove twisted topological
holomorphy for plane quadratic suspensions and L\^e--Yomdin
singularities \cite[Theorems 6.20 and 9.5]{AGGL2026}. The
L\^e--Yomdin condition for $G_m+H_{m+k}$ requires the singular
locus of the projective tangent cone to avoid $H_{m+k}=0$.
Their Lemmas 6.15 and 6.17 contain the quadratic exceptional-spectrum
classification and the associated resolution-graph configurations.
We retain proofs of the geometric statements needed here and
calculate the corresponding Kummer, Jacobi and Gauss coefficients
over the original residue field.

\subsection{Two-term surfaces and plane families}

Theorem~\ref{thm:ordinary} concerns
\[
 F=G_m+H_a\in\Bbbk[x_1,x_2,x_3],\qquad 1\le m<a,
\]
where the two nonzero terms are ordinary homogeneous and the germ at zero is
smooth or has an isolated critical point. The tangent cone may have
arbitrary component multiplicities, and the second term may have
arbitrary contact with its reduced support. Exclusion of the
specified eigenvalue orders at zero alone implies that the entire
origin residue-ball integral is zero. The nonzero critical points
of the zero fibre have explicit transverse-product or suspension
models. These models give the residual holomorphy assertion under
the all-point spectral hypothesis
(Corollary~\ref{cor:ordinary-residual}).

Theorem~\ref{thm:weighted} treats two homogeneous terms for a common
primitive system of positive weights, with coprime weighted degrees
$m<a$, ordinary multiplicity at least ten, and an isolated critical
point at zero. It gives the same central
vanishing and residual conclusion in this range. The proof follows
the characters of the finite quotient charts, identifies the relevant
Milnor cohomology, and writes the integral in the invariant valuation
lattice. The example
\[
 (x^2+y^3+z^6)^5+xy^{14}+z^{31}
\]
has weights $(3,2,1)$, degrees $30,31$, ordinary multiplicity ten,
and an isolated critical point. Its lowest weighted part is a fifth
power, and its displayed Newton face is degenerate. The full
verification is given in Section~\ref{sec:weighted}.
The ordinary theorem permits every pair of distinct degrees and
every positive multiplicity.

Theorem~\ref{thm:plane-twofunction} proves the residual conjecture for
nonzero polynomials
\[
 F=A(z)g(x,y)+B(z)h(x,y),
 \qquad A,B\in\Bbbk[z],\quad g,h\in\Bbbk[x,y].
\]
The polynomials may have common factors and arbitrary multiplicities.
Writing $F=\sum_jz^jf_j(x,y)$, this includes every polynomial for
which the $f_j$ span a vector space of dimension at most two over
$\Bbbk$. The family
$H(y,z)^m(x^k+g(y,z))$, $m\ge1$, $k\ge2$, is an explicit application;
Corollary~\ref{thm:plane-cyclic} also supplies its direct calculation.
Theorem~\ref{thm:plane-linear} treats
$f_0(x,y)+\sum_j u_jf_j(x,y)$ with any finite number of linear
parameters, including parameters in a fixed nonempty algebraic open
set. A common plane principalization supplies the spectral and
arithmetic calculation. The quadratic case uses the full residue-field
trace of the exceptional configurations described above.

\subsection{Cayley families, castling and perturbations}

Let $Z\subset\A_{\Bbbk}^n$ be a nonempty reduced closed subscheme
of pure dimension two, let $P_1,\ldots,P_r$ generate its defining
ideal, and let $R\in\Bbbk[x_1,\ldots,x_n]$ be nonzero on each
component and vanish on $\Sing Z$.
For a fixed integer $h\ge0$ and all sufficiently large $M$,
Theorem~\ref{thm:cayley} proves holomorphy for
\[
 F_M(x,\lambda)=\sum_{j=1}^r\lambda_jP_j(x)+R(x)^M
\]
on $\OO_K^n\times\pp^h\OO_K^r$, under the all-point spectral
hypothesis for $F_M$. Its positive-contact contribution over the
specified base residue sets is zero. In particular, the theorem
includes the standard and origin integrals with their stated choices
of $h$ and $M$. The source can be nonnormal, non-Gorenstein and
not a local complete intersection, and the ideal generators may be
redundant. The ambient dimension can grow with the source and its
presentation.

The Cayley proof uses strong factorization
\cite[Theorem 7.3]{BEV2005}, a spectral comparison with the kernel
bundle on a resolution of $Z$, and the normal-surface graph relations
of \cite{Veys1999}. An exact parameter integration retains the
character conductor. The resulting kernel integral carries the
induced integral lattice and the pullback of its canonical rational
form. These data determine the arithmetic coefficients on the
eligible curves.

For integers $1\le r<m$, let $f$ be a nonzero homogeneous regular function
of degree $\delta>0$ on the cone of decomposable vectors in
$\bigwedge^r\Bbbk^m$, and put
$F_r(X)=f(x_1\wedge\cdots\wedge x_r)$ for an $m$-by-$r$ matrix $X$
with columns $x_1,\ldots,x_r$.
When $m/2<r<m$, Theorem~\ref{thm:plucker} produces a rank-$r-1$
point whose local spectrum contains every $\delta$-th root of unity.
Under the all-point spectral hypothesis, column scaling proves
vanishing of the standard and origin
integrals, and of every rank-deficient residue ball, at every finite
place and for every conductor. The incidence injection used here is
a case of Matsui's Grassmannian Radon theorem \cite{Matsui2006}.
The Haar factor belongs to the castling theory originating with
Igusa \cite{Igusa1988} and developed motivically by Loeser
\cite{Loeser2003}. We give its full matrix-lattice calculation and
apply it also to the projective divisors in
Theorem~\ref{thm:plucker-receivers}.

Finally, Theorem~\ref{thm:integral-determinacy} gives an integral
form of finite right determinacy. The algebraic finite-determinacy
method is classical; see \cite{BoubakriGreuelMarkwig2012}, and
\cite{Greuel2026} for convergent power series over valued fields.
For a polynomial $f$ with $f(0)=0$ and an isolated critical point
at zero, write $\mm=(x_1,\ldots,x_n)$ and
$J_f=(\partial f/\partial x_1,\ldots,\partial f/\partial x_n)$,
and start from certificates for $\mm^b\subset J_f$ in
$\Bbbk[x_1,\ldots,x_n]_{\mm}$. We choose one
finite set of places such that every integral perturbation of order
at least $2b+1$ has exactly the same origin character integrals as
$f$. The coordinate transformation and its inverse converge on the
whole origin ball and have absolute Jacobian one. The appendix
gives the arithmetic identities, all finite computation ranges and
complete verification programs; Example~\ref{ex:explicit-jet}
lists all thirty-six Jacobian certificates for $x^2+y^3+z^7$.

\section{Characters, nearby cycles and local integrals}
\label{sec:preliminaries}

Let $\Bbbk\subset\C$ be a number field and let $v$ be a finite place. Write
$K=\Bbbk_v$, $\OO=\OO_K$, $\pp=\pi\OO$, $q=\#(\OO/\pp)$,
and $p=\operatorname{char}(\OO/\pp)$.
The valuation satisfies $\ord(\pi)=1$, and $|x|=q^{-\ord(x)}$.
A bar denotes reduction modulo $\pp$. We normalize
additive Haar measure by $\vol(\OO^n)=1$ and set
$\ac(x)=\pi^{-\ord(x)}x$ for $x\ne0$. A character always means a
continuous finite-image character $\chi:\OO^\times\to\C^\times$;
we extend it by zero at zero, including when the character is trivial.
Its conductor is
\[
 a(\chi)=\min\{a\ge1:\chi(1+\pp^a)=1\}.
\]
A nontrivial character is tame when $a(\chi)=1$ and wild otherwise.
For a polynomial $f\ne0$ and a residual function $\Phi$, that is, a
function supported on $\OO^n$ and constant on each residue ball, put
\[
 Z_{f,\Phi}(\chi,s)=\int_{\OO^n}\Phi(x)
       \chi(\ac f(x))|f(x)|^s\,dx,
 \qquad T=q^{-s}.
\]
We write $Z_{f,0}$ for the integral over $\pp^n$ and $Z_f$ for the
integral over $\OO^n$. All changes of variables are first made for
$\Re(s)$ sufficiently large, where they are justified by absolute convergence.
The resulting equalities extend as rational functions of $T$.

For a point $x$ of the complex zero fibre, let $M_{f,x}$ be a
local Milnor fibre and let $T_{f,x}$ denote the automorphism of its
cohomology induced by counterclockwise continuation around zero.
On a singular variety we use the stratified local Milnor fibration.
We write $M_f,T_f$ when the point is understood. Milnor
cohomology is written over $\C$ after extension of scalars from $\Q$;
a tilde denotes reduced cohomology. A monodromy
subscript $\theta$ denotes the generalized $\theta$-eigensummand.
For an algebraic stratum $S$, put
$\ch(S)=\sum_j(-1)^j\dim H_c^j(S,\C)$.
For a complex $C$ with finite-dimensional cohomology, put
$\ch(C)=\sum_j(-1)^j\dim H^j(C)$.
The functors $\psi_f$ and $\phi_f$ denote unshifted nearby and
vanishing cycles. For a pure
$n$-dimensional variety $X$, $\IC_X$ is the perverse-normalized
rational intersection complex, whose restriction to the smooth
locus is $\Q[n]$. Eigenvalue decompositions use extension of
scalars to $\C$.

\begin{definition}
For $x\in f^{-1}(0)(\C)$, the condition $\Sat_d(f,x)$ means that no
eigenvalue of monodromy on any $H^j(M_{f,x},\C)$ has order divisible
by $d$. The condition $\Sat_d(f)$ means $\Sat_d(f,x)$ at every such
point. These conditions include unreduced $H^0$ and exclude every
eigenvalue whose order is a multiple of $d$.
\end{definition}

Denef's conjecture, in its published residual formulation, asserts that
$\Sat_{\ord\chi}(f)$ implies that $Z_{f,\Phi}(\chi,s)$ is entire for
all residual $\Phi$, outside a finite set of places depending on $f$
\cite[\S4.4.2]{Denef1991}.
The order $d=1$ never satisfies the spectral condition at a nonempty zero
fibre, and all substantive assertions below concern $d>1$.

We use the following reciprocal monodromy conventions:
\begin{equation}\label{eq:mon-conventions}
 \Zmon_{f,x}(t)=\prod_j\det(1-tT_{f,x}\mid H^j(M_{f,x},\C))^{(-1)^j},
 \qquad \zeta_{f,x}(t)=\Zmon_{f,x}(t)^{-1}.
\end{equation}
The convention $\Zmon$ is that of Gusein-Zade--Luengo--Melle-Hern\'andez.
The same alternating determinants define $\Zmon$ for a finite
cohomology complex with monodromy.
A nonzero exponent of a root in either convention detects an
eigenvalue. Individual eigencohomology groups will be identified
when a cohomological vanishing statement is required.

\subsection{The foundational comparison results}

We use resolution of singularities in characteristic zero, the
change-of-variables formula for a good integral resolution, proper base
change for nearby cycles, perversity of shifted nearby cycles on a smooth
space, and comparison and trace theorems for finite-order Kummer sheaves.
The following are the precise numerical consequences needed here.

If $\rho:Y\to\A^n$ resolves $f^{-1}(0)$, write
\[
 f\rho=u\prod_{i=1}^b y_i^{N_i},\qquad
 \rho^*(dx_1\wedge\cdots\wedge dx_n)
       =\epsilon\prod_{i=1}^b y_i^{\nu_i-1}dy_1\wedge\cdots\wedge dy_n,
\]
where $u,\epsilon$ are units. After deletion of finitely many places these are
good integral coordinates. For a tame character the integral is a finite
sum of actual residue-field character coefficients times products of
\begin{equation}\label{eq:resolution-factor}
 (q-1)\frac{q^{-\nu_i}T^{N_i}}{1-q^{-\nu_i}T^{N_i}}.
\end{equation}
The common factor $q^{-n}$ is included if the residue-field coefficients
are unnormalized sums. A stratum can contribute only if
$\chi^{N_i}=1$ for every normal divisor through it. This is Denef's
good-reduction formula \cite[\S\S3.4--3.6]{Denef1991}; its residue
coefficients are the indicated Kummer trace sums.

We also use the strict degree theorem \cite[Theorem 1.2]{Denef1993}:
for almost all $v$, if $f(0)=0$, $\chi$ is tame, and monodromy at $0$
has no eigenvalue of exact order $\ord\chi$, then
\begin{equation}\label{eq:strict-degree}
 \deg_T Z_{f,0}(\chi,s)<0,
 \qquad \deg_T0=-\infty.
\end{equation}
The degree is numerator degree minus denominator degree after
cancellation. The theorem applies to $f$ on the complete origin
residue ball.

A'Campo's formula, or its proper partial-resolution form
\cite[Theorem 1 and Corollary 1]{GLM1997}, will be used as follows. If
$\rho$ is proper and is an isomorphism away from $f^{-1}(0)$, then
\begin{equation}\label{eq:proper-euler-product}
 \Zmon_{f,x}(t)=
   \prod_{S\subset\rho^{-1}(x)}\Zmon_{f\rho,S}(t)^{\ch(S)}.
\end{equation}
Here the strata are chosen so that the stalk monodromy is constant.
One obtains the formula by proper nearby-cycle base change and Euler
integration of the alternating determinant. For a local system $L$ on
a stratum $S$, $\chi_c(S,L)=\rank(L)\chi_c(S)$, which explains why the
Euler product is valid for nonconstant local systems along the strata.

\subsection{Three elementary arithmetic observations}

\begin{lemma}[A two-puncture coefficient]\label{lem:two-puncture}
Let $C$ be a smooth proper geometrically rational curve, and let
$C^\circ$ be obtained by removing two geometric points. A rank-one
finite-order tame local system whose inertia at a removed point is
nontrivial has $R\Gamma_c(C^\circ,L)=0$. This remains true when the
two points are conjugate over the residue field. Consequently its
actual Frobenius trace sum is zero.
\end{lemma}
\begin{proof}
Over $\C$, identify $C^\circ$ with $\C^\times$. Its cellular cochain
complex is $[\C\xrightarrow{\alpha-1}\C]$, where $\alpha\ne1$ is
the monodromy of $L$. This complex is acyclic. Duality gives the same
assertion for compact supports.

Over an algebraic closure of a finite residue field, identify
$C^\circ$ with $\mathbb G_m$. Here cohomology is \emph{\'etale}
cohomology with $\overline{\Q}_\ell$ coefficients for a prime
$\ell\ne p$, and finite-order characters are identified with
their corresponding roots of unity. The geometric tame character is a
nontrivial character of a Kummer cover $t\mapsto t^N$, with
$N$ prime to the residue characteristic. Each deck transformation
extends to a degree-one automorphism of $\PP^1$ fixing $0$ and
$\infty$. It acts trivially on $H^*(\PP^1)$ and on
$H^*(\{0,\infty\})$. The compact-support exact sequence therefore
shows that it acts trivially on $H_c^1(\mathbb G_m)$ and
$H_c^2(\mathbb G_m)$; the other groups vanish. The nontrivial
character summand of the pushforward of the cover has zero
compactly supported cohomology. This is $R\Gamma_c(C^\circ,L)$.
Its Frobenius trace is zero, including when the two punctures are
conjugate.
\end{proof}

\begin{lemma}[Higher conductors]\label{lem:wild}
Fix a polynomial $f$ and a good resolution as above. After excluding
the primes dividing its positive multiplicities $N_i$, every wild
character has zero integral on each original residue ball on which
$\bar f=0$.
\end{lemma}
\begin{proof}
This is the positive-contact case of
\cite[Theorem 3.3]{Denef1991}. We give the coordinate calculation.
On a residue chart above such a ball at least one normal coordinate,
say $y_i$, belongs to $\pp$ and has $N_i>0$. Choose an integral
lift $a$ of the chart's residue point, and fix the other coordinates.
The principal unit $u(y)/u(a)$ has an $N_i$-th root, since $N_i$ is
a unit in $\OO$. Replace
$y_i$ by $y_i(u(y)/u(a))^{1/N_i}$. This map and its inverse are integral
analytic maps of the same ball; its derivative is $1$ modulo $\pp$.
It preserves valuations and Haar measure. The remaining integral over
the normal unit contains $\chi^{N_i}$ on $1+\pp$, which is nontrivial:
raising to the prime-to-$p$ power $N_i$ preserves a nontrivial character
of a finite $p$-group. Character orthogonality therefore makes this
integral zero. The residual weight is constant on the whole source
ball and factors out of this calculation.
\end{proof}

\begin{lemma}[Entire positive-contact integrals]\label{lem:entire-zero}
At a good place, a tame integral on a complete original zero residue
ball is zero if it is entire in $s$.
\end{lemma}
\begin{proof}
Formula \eqref{eq:resolution-factor} has degree at most zero in $T$.
The integral is regular at $T=0$ and has zero constant coefficient,
since every point of the ball has positive contact with $f=0$.
Entirety in $s$ excludes every finite nonzero pole in $T$, because
$q^{-s}$ takes every nonzero complex value. The rational function is
therefore a polynomial of degree at most zero. Its constant is zero.
\end{proof}

Whenever finitely many auxiliary covers or diagrams occur, the excluded
set of places can be chosen independently of $\chi$. Indeed, a nonzero
tame positive-contact term on one fixed resolution of the original
polynomial requires $d\mid N_i$ for at least one of its finitely many
positive multiplicities. There are only finitely many such orders $d$.
One spreads the corresponding finite collection of auxiliary data once
and takes the union of their finite exceptional sets. Higher conductors
are handled by Lemma~\ref{lem:wild} on this fixed resolution.

\section{Two ordinary homogeneous terms}
\label{sec:ordinary}

\begin{theorem}\label{thm:ordinary}
Let $G_m,H_a\in \Bbbk[x_1,x_2,x_3]$ be nonzero ordinary homogeneous
polynomials of degrees $1\le m<a$, and put $f=G_m+H_a$. Suppose that the
germ of $f$ at the origin is smooth or has an isolated critical point.
There is a finite set of places, depending only on $f$, such that
\[
 \Sat_d(f,0),\quad d=\ord\chi>1
 \quad\Longrightarrow\quad Z_{f,0}(\chi,s)=0
\]
at every remaining place, for characters of every conductor.
The tangent cone may have arbitrary component multiplicities and
arbitrary contact with $H_a=0$.
\end{theorem}

Throughout this section set $k_0=a-m>0$. All monodromy products in
the proof use $\Zmon$, the positive convention in
\eqref{eq:mon-conventions}. We first work over $\C$.

If $f$ is smooth at the origin, the assertion follows by using $f$
as a Hensel coordinate. We may therefore assume $m\ge2$. If the
two terms have a common factor, isolation forces $G_m\mid H_a$.
Indeed, a common factor of degree strictly smaller than $m$ writes
$f$ as a product of two nonunits, whose intersection is a curve of
critical points. In the divisible case $f=G_m(1+Q_{k_0})$, and
isolation implies that the projective curve of $G_m$ is reduced and
smooth. We return to this case at the end. Until then $G_m,H_a$ are
coprime. Factor geometrically
\begin{equation}\label{eq:ord-factorization}
 G_m=c\prod_{i=1}^b g_i^{r_i},\qquad
 e_i=\deg g_i,\qquad \sum_i r_i e_i=m,
\end{equation}
where the $g_i$ are distinct irreducible equations. Put
$C_i=(g_i=0)\subset\PP^2$, $C=\bigcup_iC_i$, and $D=(H_a=0)$.
The letter $D$ in this section denotes this projective divisor only.

\subsection{The transverse eigenlines}

\begin{lemma}\label{lem:ordinary-binomial}
For $u,v\in\C^\times$ and $r\ge1$, consider
$P(x,z)=z^m(ux^r+vz^{k_0})$. Its Milnor fibre is connected, and
\begin{equation}\label{eq:ordinary-Br}
 \det(1-tT_P\mid H^1(M_P))=(1-t)B_r(t),\qquad
 B_r(t)=\frac{(1-t^{ar/\gcd(r,k_0)})^{\gcd(r,k_0)}}{1-t^a}.
\end{equation}
Apart from the deck-trivial eigenvalue $1$, the simultaneous
eigenlines are indexed by
\begin{equation}\label{eq:ordinary-joint}
 \lambda^r=1,\quad\lambda\ne1,\quad
 \theta^a=\lambda^{k_0},\qquad \mu=\theta/\lambda.
\end{equation}
Each such pair has multiplicity one. As $u,v$ vary, its parameter
monodromies are $\lambda^{-1}$ and $\mu^{-1}$.
\end{lemma}
\begin{proof}
The polynomial is positively weighted homogeneous. Its local Milnor
fibre is represented by the global nonzero fibre. On $P=\epsilon$,
$z\ne0$ and
\[
 x^r=u^{-1}z^{-m}(\epsilon-vz^a).
\]
Projection to the punctured $z$-line is a cyclic cover of degree $r$,
branched at the $a$ simple roots of $\epsilon-vz^a$. The strict
branches of $ux^r+vz^{k_0}$ have multiplicity one, so the greatest
common divisor of the multiplicities of the complete zero divisor
is one. The fibre is connected.

Let $A(x,z)=(e^{2\pi i/r}x,z)$ be the deck transformation and choose
the weighted monodromy
\[
 T_P(x,z)=\bigl(e^{2\pi i k_0/(ar)}x,e^{2\pi i/a}z\bigr).
\]
Then $T_P^a=A^{k_0}$. For a nontrivial deck eigenvalue $\lambda$, the
direct image on the punctured $z$-line is a rank-one system, extended
by zero at its $a$ branch points. It has Euler characteristic $-a$,
and has neither $H^0$ nor $H^2$. Thus its $H^1$ has dimension $a$.
For $1\le j<a$, every $T_P^jA^l$ has no fixed point, since it rotates
the nonzero $z$ coordinate. The finite-order Lefschetz formula and
the deck projector show that the trace of $T_P^j$ on this $H^1$ block
is zero. Together with $T_P^a=\lambda^{k_0}$, this proves that each
root of $\theta^a=\lambda^{k_0}$ occurs once. The deck-trivial part
is $H^1(\C^\times)$, with monodromy one. Multiplication over the
nontrivial $r$-th roots gives \eqref{eq:ordinary-Br}.

When $u$ goes once around zero, a trivialization multiplies $x$ by
$e^{-2\pi i/r}$, hence induces $A^{-1}$. When $v$ goes once around
zero, it multiplies $(x,z)$ by
$(e^{2\pi i m/(ar)},e^{-2\pi i/a})$, hence induces $AT_P^{-1}$.
Their eigenvalues are precisely $\lambda^{-1}$ and
$\lambda\theta^{-1}=\mu^{-1}$.
\end{proof}

We denote by $\mathcal L_\lambda(U)$ the finite-order Kummer line
with parameter monodromy $\lambda^{-1}$; in its arithmetic
realization the geometric-Frobenius trace is the numerical character
$\lambda(\bar U)$. This inverse convention is the one in the
multivariate character formula of \cite[\S6]{Nicaise2004}.
On the normalization of the smooth open part of $C_i$ the line in
Lemma~\ref{lem:ordinary-binomial} is
\begin{equation}\label{eq:ordinary-line}
 \mathcal L_{i,\lambda,\mu}
 =\mathcal L_\lambda(G_m/g_i^{r_i})\otimes
   \mathcal L_\mu(H_a).
\end{equation}
It is a global line, although the two displayed functions are
written in local projective trivializations. Changing the normal
coordinate multiplies the first unit by an $r_i$-th power, killed by
$\lambda^{r_i}=1$. Changing the radial trivialization multiplies
the two units by powers $m$ and $a$, killed by
\begin{equation}\label{eq:ordinary-descent}
 \lambda^m\mu^a=\theta^a\lambda^{-k_0}=1.
\end{equation}
At a normalization branch $B$ its boundary inertia is the inverse
of $\lambda^{b_B}\mu^{e_B}$, where
\begin{equation}\label{eq:ordinary-contact-data}
 e_B=I(B,H_a),\qquad
 b_B=\sum_{j\ne i}r_jI(B,g_j).
\end{equation}
Contributions from other branches of the same $g_i$ have coefficient
$r_i$ and are killed by $\lambda^{r_i}=1$. To check this on the
normalization, use local dehomogenizations of $g_j$ and $H_a$ and
take a resolved chart meeting the strict transform of $B$, with
exceptional coordinate $s$ and strict branch coordinate $t$. Their
pullbacks have the form
\[
 g_i=s^\alpha t\epsilon_i,\qquad
 g_j=s^{\beta_j}\epsilon_j\ (j\ne i),\qquad
 H_a=s^e\epsilon_H,
\]
where all $\epsilon$ are units. The coordinate $s$ restricts to a
uniformizer on the normalization of $B$, so
$\beta_j=I(B,g_j)$ and $e=I(B,H_a)$. The adjacent exceptional vector is
\[
 N=r_i\alpha+\sum_{j\ne i}r_j\beta_j,\qquad M=e.
\]
Since $\lambda^{r_i}=1$, its character is
$\lambda^N\mu^M=\lambda^{b_B}\mu^{e_B}$.
This proves the asserted boundary formula, including a singular
branch or several local branches of the same global component.
The identity-resolution transverse case is the same calculation
without an exceptional coordinate.

\subsection{A plane product and its finite norm}

We record the plane-resolution fact in the form needed below. A
rupture means an exceptional component whose valency, counting all
strict-transform arrows, is at least three.

\begin{lemma}\label{lem:ordinary-plane-product}
Let $g,h$ be coprime plane germs, with $g$ critical and $h$ smooth
at their common zero. On the minimal embedded resolution of the
reduced support of $gh$, put $N_E=\ord_Eg$, $M_E=\ord_Eh$ and
$\delta_E=N_E-M_E$. Then $N_E>M_E>0$, and
\begin{equation}\label{eq:ordinary-A}
 A(U,V)=\prod_E(1-U^{N_E}V^{M_E})^{-\ch(E^\circ)}
\end{equation}
is a polynomial. If $E$ is a rupture, $r_E=\gcd(N_E,M_E)$, then
the factor
\[
 \Phi_{r_E}\bigl(U^{N_E/r_E}V^{M_E/r_E}\bigr)
\]
occurs in this polynomial with positive multiplicity. Here $\Phi_r$
is the $r$-th cyclotomic polynomial.
For $G=z^m(g+z^{k_0}h)$ one has
\begin{equation}\label{eq:ordinary-norm}
 \Zmon_{G,0}(t)=
 \Norm_{\lambda^{k_0}=t^a} A(\lambda,t/\lambda).
\end{equation}
Consequently this local monodromy product is a polynomial. A rupture
$E$ supplies an actual primitive eigenvalue of order
\begin{equation}\label{eq:ordinary-L}
 L_E=\frac{aN_E-mM_E}{\gcd(k_0,N_E-M_E)}.
\end{equation}
\end{lemma}
\begin{proof}
At the first blowup $N-M=\operatorname{mult}(g)-1>0$.
Along the successive centres on the strict transform of the smooth
$h$, a necessary centre still contains a strict branch of $g$;
the difference changes by its strict multiplicity minus one and
cannot decrease. At any other centre the new difference is the sum
of the differences of the parent exceptional components plus a
nonnegative strict $g$ multiplicity. Thus $N>M>0$ everywhere.

We use the plane-resolution argument in
\cite[\S2]{Veys1993} and its vector version in
\cite[\S8]{Nicaise2004}. Fix an irreducible binomial factor of
\eqref{eq:ordinary-A}. Its exceptional vertices have multiplicity
vectors in a single primitive direction, with the appropriate
divisibility of their scales. Every connected component of these
vertices has at least two outgoing edges, strict arrows included.
If its sole outgoing edge were exceptional, the coordinatewise
principal-divisor relation
\begin{equation}\label{eq:ordinary-intersection}
 \sum_{E'\sim E}(N_{E'},M_{E'})=(-E^2)(N_E,M_E)
\end{equation}
would force that edge to belong to the same component. If its sole
outgoing edge were a strict arrow, it would be the complete graph
with only one branch, whereas $g,h$ are coprime and both vanish.
For a tree component the sum of $\operatorname{val}(E)-2$ equals
its number of outgoing edges minus two. It is therefore nonnegative.
This is the exponent of the chosen binomial, proving polynomiality.

Strict positivity at the primitive factor follows from minimality
of the plane resolution. Assign each exceptional leaf
to the first rupture met along its dead bamboo. The negative
intersection matrix of such a bamboo has determinant $b\ge2$;
the principal-divisor recurrences give its tip vector as the
rupture vector divided by $b$. A rupture has at most two dead
bamboos. If it has two, their determinants are coprime. Along a dead
chain the negative self-intersections
$\kappa_j$ are at least two, since a rational $(-1)$-curve of valency
at most two could be removed while preserving normal crossings.
Successive determinants satisfy
\[
 D_{-1}=1,\quad D_0=\kappa_0,\quad
 D_j=\kappa_jD_{j-1}-D_{j-2}.
\]
They strictly increase, and elimination in the principal-divisor
equations gives the leaf vector as the rupture vector divided by the
last determinant. If a prime divided both dead determinants, each
chain matrix would have a nonzero kernel modulo that prime, with
nonzero entry at its attachment end by the tridiagonal recurrence.
Scale these two kernel vectors so their contributions at the common
rupture cancel, and set all other entries to zero. This would give
a kernel for the complete exceptional intersection matrix. That
matrix has determinant one in the integral total-transform basis
of point blowups, a contradiction. The grouped
factor at a rupture of valency $v$, vector $s(N',M')$, is thus
\[
 (1-W^s)^{v-2}\prod_{b\text{ a dead determinant}}(1-W^{s/b})^{-1},
 \qquad W=U^{N'}V^{M'}.
\]
Every cyclotomic exponent of this group is nonnegative except
possibly when $v=3$ and there are two dead bamboos. Such a rupture
is the unique initial rupture: at its birth both older directions
contain no eventual strict branch, and all branches continue through
its remaining direction. Every later rupture lies above that
direction and has coordinatewise no smaller multiplicity vector.
The possible negative indices at the initial rupture divide
$s/(b_1b_2)$ and are strictly smaller than $s$. They cannot affect
the primitive index at a later rupture with the same primitive
direction. The group of the selected rupture itself contributes
$v-2>0$ at its primitive index, since $s/b<s$ for every dead tip.
Groups in other primitive directions have no common irreducible
binomial factor. This proves the required strict positivity.

If the reduced divisor $gh=0$ already has normal crossings, choose
coordinates with $g=x^r$ and $h=y$, where $r\ge2$, by absorbing
the units into the coordinates. The resolution is the identity and
$A=1$. The function $G=z^m(x^r+z^{k_0}y)$ is positively weighted
homogeneous with weights $(k_0+1,r,r)$ on $(x,y,z)$. On a nonzero
fibre $G=\epsilon$, one has $z\ne0$ and
\[
 y=z^{-k_0}(\epsilon z^{-m}-x^r).
\]
Its fibre is therefore $\C\times\C^\times$, with coordinates
$(x,z)$, and represents the local Milnor fibre. Weighted monodromy
acts by scalar multiplication, hence trivially on its $H^0$ and
$H^1$; its higher cohomology is zero. Thus
$\Zmon_{G,0}(t)=(1-t)/(1-t)=1$, which is the empty norm product.

Take the product of the plane modification with the $z$-line. Its
nonisomorphism locus maps into the axis $g=h=0$, which is contained
in $G=0$. Thus the proper formula
\eqref{eq:proper-euler-product} applies to the original germ; this
is exactly the qualification in \cite[Remark 3]{GLM1997}.
Over an exceptional open stratum the normal equation, up to units,
is
\[
 x^M z^m(x^{N-M}+z^{k_0}).
\]
The units can be removed by actual complex analytic coordinates.
Write the two plane pullbacks as $u_g M_g$ and $u_h M_h$, with
$u_g,u_h$ units and $M_g,M_h$ monomials. The substitution
$z'=z(u_h/u_g)^{1/k_0}$ writes the germ as a unit $B$ times
\[
 P=z'^m(M_g+z'^{k_0}M_h).
\]
All the normal models occurring here admit positive weights. At
an exceptional open stratum choose weights $(k_0,N-M)$ on $(x,z')$.
At an exceptional intersection choose weights $k_0,k_0$ on its
two exceptional coordinates and $(N_1-M_1)+(N_2-M_2)$ on $z'$.
At a strict $g$ branch of multiplicity $r$, take weights
$(k_0,k_0,N-M+r)$ on $(x,y,z')$.
At the smooth strict $h$ branch, take weights
$(k_0+1,N-M,N-M)$ on $(x,y,z')$.
In each case the two monomials have the same positive degree $D_P$.
For a normal coordinate of weight $w_j$, put
$X_j'=X_j B^{w_j/D_P}$, using local analytic roots, and leave passive
tangential coordinates fixed. This map has invertible linear part,
and $P(X')=B(X)P(X)$.
We now compute with these normal models, suppressing the primes.
Set $b=\gcd(k_0,N-M)$ and $L=(aN-mM)/b$. Its positive primitive
weights are $k_0/b$ and $(N-M)/b$, and its degree is $L$.
Both coordinates are nonzero on a nonzero fibre. The weighted
quotient of this fibre construction is $\C^\times$ with the $b$
roots of $W^b=-1$ deleted, using
$W=x^{(N-M)/b}z^{-k_0/b}$. Its Euler characteristic is $-b$.
The fibre is a degree-$L$ cover of this quotient; its monodromy
is the deck action. Every nonidentity deck power has no fixed
point, because the two weights are coprime. The Lefschetz formula
therefore gives the normal monodromy product $(1-t^L)^{-b}$.

At an intersection stratum the analogous equation has three
coordinates. A circle action in the kernel of its two monomial
exponent vectors preserves the function and has no fixed point
on a nonzero fibre. The radial coordinate and at least one
exceptional normal coordinate are nonzero there. This action
commutes with a finite positive weighted monodromy, so each
monodromy fixed locus has Euler characteristic zero. Its monodromy
product is one. The same calculation covers a crossing with a
strict $g$ or $h$ branch; in the latter case, for
$z^m x^M(x^{N-M}+z^{k_0}y)$, one may use circle weights
$(m,aN-mM,-N)$ on $(x,y,z)$.
The proper Euler product now gives \eqref{eq:ordinary-norm}, since
direct multiplication over the roots of $\lambda^{k_0}=t^a$ gives
\begin{equation}\label{eq:ordinary-elementary-norm}
 \Norm(1-\lambda^{N-M}t^M)=(1-t^L)^b.
\end{equation}
The norm is the multiplication determinant in the finite free
algebra $\C[t^{\pm1},\lambda]/(\lambda^{k_0}-t^a)$.
Since $A$ is a polynomial, its norm lies in $\C[t^{\pm1}]$.
The product in \eqref{eq:ordinary-elementary-norm}, with the integral
exponents from \eqref{eq:ordinary-A}, is regular at $t=0$ and has
value one there, since every $L>0$. This Laurent polynomial has
no negative powers and therefore belongs to $\C[t]$.

It remains to check the precise order of a protected root. Write
$\delta=N-M$, $E_0=aN-mM$, $r=\gcd(N,M)$ and
$b=\gcd(k_0,\delta)$, so $L=E_0/b$. Choose an integer $q_0$ such
that
\[
 \gcd\bigl(k_0/b+(\delta/b)q_0,L\bigr)=1.
\]
For a prime dividing $L$, either it divides $\delta/b$ and does
not divide $k_0/b$, or it forbids only one residue class of $q_0$.
The Chinese remainder theorem makes the choice possible. Put
\[
 \lambda=\exp\frac{2\pi i(a-Mq_0)}{E_0},\qquad
 \mu=\exp\frac{2\pi i(-m+Nq_0)}{E_0}.
\]
Then
\[
 \lambda^{N/r}\mu^{M/r}=e^{2\pi i/r},\qquad
 \lambda^m\mu^a=1,\qquad
 \ord(\lambda\mu)=L.
\]
The primitive factor of $A$ therefore vanishes at a point of the
norm fibre over $t=\lambda\mu$. It gives a primitive $L$-th root
in the norm; polynomiality prevents cancellation by a denominator.
Its nonzero exponent detects an actual monodromy eigenvalue.
\end{proof}

We shall also use the following immediate divisibility consequence.
If $\lambda^{k_0}=\theta^a$, $\mu=\theta/\lambda$ and
$\lambda^N\mu^M=1$, then, with $b=\gcd(k_0,N-M)$,
\begin{equation}\label{eq:ordinary-eligible-order}
 \theta^{(aN-mM)/b}=1.
\end{equation}
Indeed, raise $\lambda^{N-M}\theta^M=1$ to the power $k_0/b$
and use $\lambda^{k_0}=\theta^a$.

\subsection{A global intersection budget}

\begin{lemma}\label{lem:ordinary-budget}
Fix $i$ with $r_i\ge2$. There is a normalization branch $B$ of
$C_i$ with $e_B>b_B$, using \eqref{eq:ordinary-contact-data}.
At its point $P$, the germ $h=H_a$ is smooth. On the minimal
resolution of the full local divisor $G_mH_a$, every exceptional
valuation satisfies
\begin{equation}\label{eq:ordinary-budget-bound}
 \ord_E(g_i)\ge\ord_E(h),\qquad N_E\ge r_iM_E.
\end{equation}
\end{lemma}
\begin{proof}
B\'ezout's theorem on the normalization gives
\[
 \sum_Be_B=ae_i,\qquad
 \sum_Bb_B=(m-r_i e_i)e_i.
\]
The difference is positive, so some branch has the required strict
inequality. Its point belongs to $H_a=0$. Since $r_i\ge2$, the
differential of $G_m$ vanishes there. If that of $H_a$ also vanished,
the punctured radial line in this direction would consist of
critical points of $f$, contradicting isolation at the origin.

Write $h=y$, choose $x$ transverse to $h=0$, and set $e=I(B,h)$.
The successive exceptional valuations along the strict $h$-path
are $v_j(x)=1$, $v_j(y)=j$. For a reduced branch equation $q$ put
$e_q=\ord_xq(x,0)$. Monomial inspection gives
$v_j(q)\ge\min(j,e_q)$. After $j-1$ blowups on this path, the
strict transform of $q$ passes through the intersection with
strict $h$ only if $v_{j-1}(q)<e_q$. Equality instead leaves a
nonzero constant term in the strict-transform equation.

For $j\le e$ the selected branch gives $v_j(g_i)\ge j$.
Suppose that a branch $q$ of a different global component kept
a centre on the $h$-path necessary at $j>e$. The preceding
criterion gives $e_q\ge j>e$, hence $v_e(q)\ge e$.
Along $B$, $\ord_Bx\ge1$ and $\ord_By=e$, so substitution
in every monomial gives $I(B,q)\ge v_e(q)\ge e$. This
contradicts $b_B<e$. Every remaining necessary centre on this
path is therefore maintained by $g_i$ itself. At such a centre
the new difference $\ord(g_i)-\ord(h)$ is its old difference
plus the strict $g_i$ multiplicity minus one, so it cannot
decrease. Off the strict $h$-path, the new difference is the
sum of the parent differences plus a nonnegative strict $g_i$
multiplicity. The first difference is
$\operatorname{mult}(g_i)-1\ge0$. This proves the first
inequality throughout the tree, and the second follows from
\eqref{eq:ord-factorization}.
\end{proof}

\subsection{The perverse argument and increasing multiplicities}

Blow up the origin, $\pi:Y\to\A^3$, with exceptional plane $E$.
For a nontrivial root of unity $\theta$ let
\[
 \mathcal P_\theta=(R\psi_{f\pi}\C_Y)_\theta[2].
\]
This is a perverse sheaf. On a sufficiently small representative
of the isolated original germ it is supported on $E$: away from
$E$ the zero fibre is smooth and has no nontrivial monodromy.
If $\theta^m\ne1$, it is supported on $C$, since on $E\setminus C$
the equation is $z^m$ times a unit. A supported perverse sheaf is
identified with a perverse sheaf on the supporting closed curve.

Fix $d>1$ with $\Sat_d(f,0)$ and write
\[
 \Gamma_d=\{\theta:\ d\mid\ord(\theta),\ \theta^m\ne1\}.
\]
Proper nearby-cycle base change gives
\begin{equation}\label{eq:ordinary-global-zero}
 R\Gamma(C,\mathcal P_\theta)=0\qquad(\theta\in\Gamma_d).
\end{equation}
All simple curve constituents have rank one generically, by
Lemma~\ref{lem:ordinary-binomial}. When $\theta^m\ne1$ the generic
labels satisfy $\mu\ne1$; otherwise $\theta=\lambda$ and
$\lambda^{k_0}=\theta^a$ would imply $\theta^m=1$.

\begin{proposition}\label{prop:ordinary-perverse}
For every $\theta\in\Gamma_d$, $\mathcal P_\theta$ has neither a
geometrically constant curve constituent nor a point constituent.
Each of its simple constituents has zero global cohomology, and
\begin{equation}\label{eq:ordinary-no-H2}
 \mathcal H^0(\mathcal P_\theta)_P=0\quad(P\in C).
\end{equation}
At a common point of $G_m,H_a$ where $G_m$ is critical, the entire
stalk of $\mathcal P_\theta$ is zero.
\end{proposition}
\begin{proof}
Suppose first that a constant curve constituent occurs on $C_i$.
Its labels have $\lambda^{r_i}=1$, $\lambda\ne1$ and $\mu\ne1$,
so $r_i\ge2$. Choose the branch in Lemma~\ref{lem:ordinary-budget}.
Constancy makes its boundary inertia trivial. On the resolved chart
adjacent to this strict branch it says
$\lambda^N\mu^M=1$. Thus the strict branch and its adjacent
exceptional divisor are both eligible, where eligible means that
this character is one. The $h$-arrow is not eligible, because
$\mu\ne1$. If the divisor were already a simple crossing, its
inertia would be $\mu\ne1$, an immediate contradiction. Otherwise
\eqref{eq:ordinary-intersection} shows that eligibility propagates
along every vertex of valency at most two. Since the graph is a
connected tree with a noneligible arrow, an eligible rupture must
be reached.

For this rupture put $b=\gcd(k_0,N-M)$ and $j=(N-M)/b$. By
\eqref{eq:ordinary-budget-bound}, $N\ge r_iM$; hence
\begin{equation}\label{eq:ordinary-protected-inequalities}
 L=aj+k_0M/b>a>m,
 \qquad L\nmid aR\quad(1\le R\le r_i).
\end{equation}
To check the second assertion, if $c_0=aR/L$ were integral then
\[
 R-c_0j=\frac{Rk_0M}{aN-mM}.
\]
The right side is strictly between zero and one, since
$aN-mM\ge[m(r_i-1)+k_0r_i]M>k_0RM$. The left side is integral.
Equation \eqref{eq:ordinary-eligible-order} shows $d\mid L$.

Lemma~\ref{lem:ordinary-plane-product} supplies a primitive
$L$-th root $\theta_L$ with positive exponent in the local
polynomial $\Zmon_{f\pi,P}$. Since the perverse shift is even,
this exponent is the Euler characteristic of its $\theta_L$
stalk. A simple curve IC sheaf has stalk cohomology only in
degree $-1$, hence has nonpositive stalk Euler characteristic.
A point simple has positive stalk Euler characteristic.
Therefore $\mathcal P_{\theta_L}$ has a point simple.

On a proper curve a nonconstant rank-one IC sheaf has no global
cohomology in degrees $-1$ and $1$: these groups are the invariant
sections of the line and their duals. Its Euler characteristic is
therefore nonnegative. A point simple has positive Euler
characteristic. The only simple constituents with negative global
Euler characteristic are constant lines on rational normalizations;
their IC Euler characteristic is $-2$. By
\eqref{eq:ordinary-global-zero}, the point simple just found must
be balanced by a constant curve constituent on some $C_j$.
The generic spectrum \eqref{eq:ordinary-Br} then requires
$L\mid ar_j$. Equation \eqref{eq:ordinary-protected-inequalities}
forces $r_j>r_i$.

Choose, among constant curve constituents for all
$\theta\in\Gamma_d$, one with maximal supporting multiplicity.
There are only finitely many possible supporting components, so
this maximum exists. The preceding argument contradicts its
maximality. There are consequently no constant curve constituents.

Only now apply global cohomology as an exact functor. On the
Serre category generated by nonconstant rank-one IC sheaves and
point sheaves, proper global cohomology is concentrated in degree
zero: this holds for each simple, and follows for extensions by
the long exact sequence. It is therefore exact on this category.
Equation \eqref{eq:ordinary-global-zero} implies that each simple
constituent is globally acyclic. In particular, no point simple
can occur. Extensions of curve IC sheaves have no degree-zero
stalk cohomology, proving \eqref{eq:ordinary-no-H2}.

At a common critical point the local product is a polynomial by
Lemma~\ref{lem:ordinary-plane-product}, so the stalk Euler
characteristic in a nontrivial eigenblock is nonnegative.
The remaining curve IC stalks lie only in degree $-1$, so it is
also nonpositive. With no degree-zero stalk cohomology, equality
forces the entire stalk to vanish.
\end{proof}

\subsection{Second cohomology at a unit point}

\begin{lemma}\label{lem:ordinary-H2}
Let $g:(\C^2,0)\to(\C,0)$ be nonzero with $g(0)=0$, possibly
nonreduced, and let $c\ne0$. For
$G=z^m(g+c z^{k_0})$ one has the degree-specific identity
\begin{equation}\label{eq:ordinary-H2}
 \det(1-tT_G\mid H^2(M_G))
   =\det(1-t^aT_g^{k_0}\mid H^1(M_g)).
\end{equation}
If $T_g$ has an eigenvalue of order $n$ on $H^1(M_g)$, then $T_G$
has an eigenvalue of order $an/\gcd(n,k_0)\ge a$ on $H^2(M_G)$.
\end{lemma}
\begin{proof}
Write $g=g_0^b$ analytically, taking a root of its unit, where
$b$ is the greatest common divisor of its branch multiplicities.
The Milnor fibre of $g_0$ is connected. Put
\[
 P_b(w,z)=z^m(w^b+c z^{k_0}),\qquad
 \varphi(x,z)=(g_0(x),z).
\]
This is a holomorphic map of families, with $G=P_b\varphi$.
Use closed plane Milnor tubes for $g_0$ and a closed $z$-disc.
The cofinal product-neighbourhood construction in
\cite[Theorem L1 and \S4, pp.~8--10]{Nemethi1991} gives a
representative of this map on the nonzero Milnor fibres which is
proper over the punctured value disc. The representatives are
intersections with $\{|g_0(x)|\le\eta,\ |z|\le\delta\}$ inside
a closed Milnor ball in $x$; sufficiently small nested choices are
deformation retracts of the local fibres. Projection by $\varphi$ maps
them to the corresponding compact plane fibre of $P_b$.

The base $M_{P_b}$ is connected and has graph homotopy type.
The locus $w=0$ on it consists of exactly $a$ points, the roots
of $c z^a=\epsilon$. Over every other point the fibre of $\varphi$ is
a connected Milnor fibre of $g_0$. Over a point with $w=0$ it is
the local central curve $g_0=0$ in a Milnor ball, which is
contractible by the local conical structure. Proper base change
therefore gives
\[
 R^0\varphi_*\C=\C,
 \qquad R^1\varphi_*\C=j_!L,
\]
where $j$ removes these $a$ points and $L$ is the fibre-cohomology
local system. The second equality is an equality of ordinary
sheaves: its stalk at each removed point is zero, and on the
complement it is locally constant. This sheaf has no global
sections. A section vanishes near a removed point, and hence,
by local constancy and connectedness of the punctured base,
vanishes everywhere. The low-degree Leray sequence now gives
\begin{equation}\label{eq:ordinary-H1-proper}
 \varphi^*:H^1(M_{P_b})\simeq H^1(M_G).
\end{equation}
It commutes with monodromy because $\varphi$ and these representatives
exist over the whole value circle.

The same bundle-and-cones construction gives connectedness of
$M_G$ and a CW model of dimension at most two. Indeed, the plane
base is a graph up to homotopy, the factor fibre is a graph,
and over its special points one attaches cones on that graph.
Lemma~\ref{lem:ordinary-binomial} and
\eqref{eq:ordinary-H1-proper} consequently give
\[
 \det(1-tT_G\mid H^1(M_G))=(1-t)B_b(t),\qquad
 \Zmon_G(t)=\frac{\det(1-tT_G\mid H^2(M_G))}{B_b(t)}.
\]
The partial-resolution calculation
\cite[Lemma 1, p.~249, and Remark 4, p.~255]{GLM1997} states
\begin{equation}\label{eq:ordinary-GLM-Hunit}
 \Zmon_G(t)=\frac{1-t^a}{\Zmon_g^{(k_0)}(t^a)},
\end{equation}
where the superscript means that $T_g$ is replaced by
$T_g^{k_0}$. Remark 4 extends the calculation to arbitrary plane
germs whose curve resolutions are isomorphisms off the origin.
The action on $H^0(M_g)$ is the cyclic permutation of its
$b$ connected components, so
\[
 \det(1-t^aT_g^{k_0}\mid H^0(M_g))
 =(1-t^{ab/\gcd(b,k_0)})^{\gcd(b,k_0)}
 =(1-t^a)B_b(t).
\]
Since a plane Milnor fibre has no cohomology above degree one,
substitution into \eqref{eq:ordinary-GLM-Hunit}, together with
\eqref{eq:ordinary-H1-proper}, proves \eqref{eq:ordinary-H2}.

If an eigenvalue $\xi$ has order $n$, then
$\xi^{k_0}$ has order $n/\gcd(n,k_0)$. Among its $a$-th roots
there is one of exact order $an/\gcd(n,k_0)$: write a primitive
root as $e^{2\pi i c/N}$, choose a numerator congruent to $c$
modulo $N$ and coprime to every additional prime divisor of $a$,
and use the Chinese remainder theorem. Formula
\eqref{eq:ordinary-H2} places this root in actual $H^2$.
\end{proof}

At a point where $h=H_a$ is a unit, the complex analytic change
$z'=z h^{1/a}$ transforms $z^m(g+z^{k_0}h)$ into
$z'^m(g'+z'^{k_0})$, with $g'=g h^{-m/a}$. The plane germs
$g'$ and $g$ have the same Milnor monodromy. This follows, for
example, by choosing a logarithm of the unit and applying the
stratified isotopy of the Milnor argument fibrations to
$g\exp(t\log(h^{-m/a}))$, $0\le t\le1$, on a common sufficiently
small link. The arithmetic normalization below uses the
principal-unit part of $h$ and retains its residue-unit coefficient.

In particular, Proposition~\ref{prop:ordinary-perverse} and
Lemma~\ref{lem:ordinary-H2} imply
\begin{equation}\label{eq:ordinary-plane-H1-exclusion}
 d\nmid \frac{an}{\gcd(n,k_0)}
 \quad\hbox{for every order $n$ occurring in $H^1(M_g)$}
\end{equation}
at every $h$-unit point. The order produced in
Lemma~\ref{lem:ordinary-H2} is at least $a>m$, so its primitive
root belongs to the range controlled by
\eqref{eq:ordinary-no-H2}.

\subsection{Eligible plane components and complete coefficients}

\begin{lemma}\label{lem:ordinary-plane-coefficients}
Resolve the reduced total divisor of plane germs $f_1,\ldots,f_s$
by point blowups. For finite-order characters $\eta_1,\ldots,\eta_s$
call a component $E$ eligible if
$\rho_E=\prod_j\eta_j^{\ord_Ef_j}=1$.
Suppose no exceptional rupture is eligible and some strict arrow
is noneligible. Then every eligible exceptional curve is isolated
among eligible components and is a rational curve with exactly two
noneligible neighbours. The corresponding Kummer line has zero
compactly supported cohomology. At a good arithmetic place, for
every tuple of contact orders $(n_1,\ldots,n_s)$,
\begin{equation}\label{eq:ordinary-contact-zero}
 \int_{\substack{\bar x=P\,;\ \ord f_j(x)=n_j\ (1\le j\le s)}}
       \prod_j\eta_j(\ac f_j(x))\,dx=0.
\end{equation}
The measure in this formula is the original smooth plane measure.
\end{lemma}
\begin{proof}
The principal-divisor intersection relation, coordinate by
coordinate, gives
$\prod_{E'\sim E}\rho_{E'}=\rho_E^{-E^2}$.
At an eligible vertex of valency one its neighbour is eligible.
At one of valency two an eligible neighbour forces the other
neighbour eligible. An eligible edge would therefore propagate
until it reached a rupture or filled the connected graph,
including every strict arrow. Both are excluded by the assumptions.
There are no eligible leaves; the only remaining eligible vertices
are isolated bivalent curves. Their two boundary inertias are
nontrivial and inverse. Their complete compact-support complex
vanishes by Lemma~\ref{lem:two-puncture}.

For the arithmetic statement, in a normal-crossings chart write
$f_j=u_j\prod_E y_E^{N_{Ej}}$. Normal-unit integration kills a
stratum unless every normal component is eligible. At an open
eligible exceptional curve the remaining coefficient is the
actual Frobenius trace of its Kummer line, and this trace is zero.
A crossing has a noneligible normal direction and again has
coefficient zero. Open strict transforms do not lie over the
original centre. The identity-resolution normal-crossings case is
handled directly by a noneligible normal variable. Prescribing
the contact orders imposes only the linear relations
$n_j=\sum_E N_{Ej}\ord(y_E)$ on the valuation variables.
The Jacobian contributes its usual factors
$q^{-\sum_E\nu_E\ord(y_E)}$. These factors multiply zero
coefficients before any valuation sums are performed. This proves
\eqref{eq:ordinary-contact-zero}, retaining all original Haar weights.
The trace interpretation is the multivariate formula in
\cite[Theorems 6.0.6--6.0.7]{Nicaise2004}, with the inverse geometric
character convention fixed above.
\end{proof}

Hereafter an actual character pair means
\begin{equation}\label{eq:ordinary-actual-pair}
 \lambda^{k_0}=\chi^a,\qquad \mu=\chi/\lambda.
\end{equation}
The corresponding equations can equally be read as equations
between complex roots of unity. Suppose $P\in\Sing(C)\setminus D$.
If $\ord(\lambda)\mid n$ for a plane $H^1$ eigenorder $n$, then
\[
 \frac{\ord(\lambda)}{\gcd(\ord(\lambda),k_0)}
 \ \bigm|\ \frac n{\gcd(n,k_0)}.
\]
The left side is the order of $\chi^a$, so
$d\mid an/\gcd(n,k_0)$, contradicting
\eqref{eq:ordinary-plane-H1-exclusion}.

In particular every plane rupture is $\lambda$-ineligible. To prove
this, suppose that the minimal plane resolution has a rupture.
Let $N_E$ be the multiplicity of $g$ along an exceptional component,
and let $b$ be the greatest common divisor of the strict-branch
multiplicities. A'Campo's formula and the cyclic action on the $b$
connected components give
\[
 \det(1-tT_g\mid H^1(M_g))
 =(1-t^b)\prod_E(1-t^{N_E})^{\operatorname{val}(E)-2}.
\]
Assign each exceptional leaf to its first rupture. The dead-chain
calculation in Lemma~\ref{lem:ordinary-plane-product}, applied to
scalar multiplicities, groups a rupture of multiplicity $N$ and
valency $v$ into
\[
 (1-t^N)^{v-2}
 \prod_{d_j\text{ a dead-chain determinant}}
       (1-t^{N/d_j})^{-1}.
\]
Every cyclotomic exponent of each group is nonnegative except
possibly at the unique initial rupture with valency three and two
dead chains. Its possible negative indices divide $N/(d_1d_2)$
and are strictly smaller than $N$. Every later rupture has
multiplicity at least this initial multiplicity. At a primitive
$N_E$-th root for a selected rupture $E$, its group contributes
$\operatorname{val}(E)-2>0$, its dead tips contribute zero, and
every other group contributes a nonnegative exponent. The factor
$1-t^b$ also contributes a nonnegative exponent. Thus a primitive
$N_E$-th root occurs in $H^1(M_g)$. Eligibility would give
$\ord(\lambda)\mid N_E$, contradicting the preceding exclusion.

There is also a noneligible strict $g$-arrow. To check the only
possible obstruction, write $g=g_0^b$ with connected fibre for
$g_0$. If all strict multiplicities are killed by $\lambda$,
then $\ord(\lambda)\mid b$. At a singular point of the reduced
curve, $H^1(M_{g_0})\ne0$. For several branches this follows from
the Wang sequence of the link fibration: the link complement has
first Betti number equal to the number of branches, leaving at
least one invariant fibre class after the base-circle class is
removed. For one singular branch $g_0$ is reduced and its positive
Milnor number is the dimension of $H^1$. If $\xi$ is any of
these eigenvalues of order $n$, the cyclic permutation of the
$b$ fibre components of $g$ has among its eigenvalues a $b$-th
root of $\xi$ of order $bn$. This contradicts the saturated
$H^1$ exclusion for $\lambda$. Lemma~\ref{lem:ordinary-plane-coefficients}
therefore applies at every such point. It also shows that an
eligible strict branch there has nontrivial adjacent boundary
inertia; an eligible adjacent exceptional would be an eligible
edge, which the proof of that lemma excludes.

At $P\in C\cap D$ where $g$ is critical, $h$ is smooth by
isolation. Every exceptional has $N>M>0$. An eligible rupture
for \eqref{eq:ordinary-actual-pair} would give
$d\mid L$, $L>a>m$, by
\eqref{eq:ordinary-eligible-order}. Its positive local exponent
in Lemma~\ref{lem:ordinary-plane-product} contradicts
Proposition~\ref{prop:ordinary-perverse}. Thus no rupture is
eligible. For $\mu\ne1$, the strict $h$-arrow is noneligible,
so the plane coefficient lemma applies immediately. We will
handle $\mu=1$ after proving the following global boundary statement.

\subsection{Two boundary points and the resonant line}

Let $C_i^\circ$ denote the normalization of $C_i$ with every point
above $\Sing(C)\cup D$ deleted. We call $C_i$ active for $d$ if
$r_i\ge2$ and
\begin{equation}\label{eq:ordinary-active}
 d\mid M_i,\qquad M_i=\frac{ar_i}{\gcd(r_i,k_0)}.
\end{equation}
For $r_i\ge2$, every pair \eqref{eq:ordinary-actual-pair} with
$\lambda^{r_i}=1$ makes $C_i$ active: raise
$\lambda^{k_0}=\chi^a$ to $r_i/\gcd(r_i,k_0)$.

\begin{proposition}\label{prop:ordinary-two-ends}
An active component has rational normalization and precisely two
deleted geometric points. For every actual pair with
$\lambda^{r_i}=1$, including $\lambda=1$ or $\mu=1$, the line
\eqref{eq:ordinary-line} on $C_i^\circ$ is nonconstant and
\begin{equation}\label{eq:ordinary-whole-curve-zero}
 R\Gamma_c(C_i^\circ,\mathcal L_{i,\lambda,\mu})=0.
\end{equation}
\end{proposition}
\begin{proof}
Choose a primitive $M_i$-th root $\theta$. It occurs in $B_{r_i}$:
if $M_i>a$ the denominator of \eqref{eq:ordinary-Br} cannot
cancel it, and if $M_i=a$ its exponent is $r_i-1>0$.
Since $M_i\ge a>m$ and $d\mid M_i$, its corresponding generic
line is a constituent of $\mathcal P_\theta$ in the forbidden
range. Proposition~\ref{prop:ordinary-perverse} makes that IC
constituent nonconstant and globally acyclic.

It is clean at every deleted normalization point. At an
$h$-unit singular point the preceding $H^1$ argument excludes
eligible ruptures and supplies a noneligible arrow, so an
eligible strict branch cannot have trivial adjacent inertia.
At a common critical point its auxiliary label has $\mu\ne1$,
and the same conclusion follows with the $h$-arrow noneligible.
At an already transverse intersection with $D$, its inertia is
directly $\mu^{-1}\ne1$. These are all boundary points. Thus
the IC extension is extension by zero at the full boundary.
If the normalization has genus $g_i'$ and $n_i$ deleted points,
global acyclicity gives
\[
 0=\chi_c(C_i^\circ,\mathcal L)=2-2g_i'-n_i.
\]
B\'ezout gives $n_i\ge1$, since $C_i$ meets $D$. Hence
$g_i'=0$ and $n_i=2$. These two geometric boundary points are
fixed for all subsequent characters.

Now take any actual pair on this component. If $\mu\ne1$ and
the line were constant, Lemma~\ref{lem:ordinary-budget} would
again give an eligible branch-edge with a noneligible $h$-arrow.
Propagation would produce an eligible rupture, forbidden by
Proposition~\ref{prop:ordinary-perverse} and
\eqref{eq:ordinary-eligible-order}. The same boundary argument
applies to the arithmetic channel $\lambda=1$.

It remains to treat $\mu=1$. Then $\lambda=\chi$,
$\chi^m=1$ and $\chi^{r_i}=1$. Suppose this line constant.
The complete contact excess is
\begin{equation}\label{eq:ordinary-excess}
 \sum_B(e_B-b_B)=(a-m+r_i e_i)e_i
                    =(k_0+r_i e_i)e_i\ge3.
\end{equation}
At each positive summand, the budget lemma applies. Constancy
gives an eligible adjacent branch-edge, and now the $h$-arrow
is also eligible. There is no eligible rupture, since its
$L>a>m$ would give a forbidden positive stalk exponent. If
some strict $g$-arrow were noneligible, the eligible edge
would propagate to that arrow or to a rupture, both impossible.
If every strict arrow were eligible, every exceptional would
be eligible, since its multiplicities are integral combinations
of the arrow multiplicities. A non-normal-crossing reduced plane
divisor with at least two branches has a rupture in its minimal
resolution. Thus the divisor at this point must already be
exactly two smooth transverse branches, one from $C_i$ and one
from $D$, with no other branch. Consequently $e_B=1$ and $b_B=0$.
Every positive summand in \eqref{eq:ordinary-excess} equals one.
There are at least three such normalization points, since
nonpositive summands can only increase the required number of
positive ones. This contradicts $n_i=2$.

Every actual line is therefore nonconstant on $\PP^1$ minus
two points. Its two inertias are nontrivial and inverse, and
Lemma~\ref{lem:two-puncture} proves
\eqref{eq:ordinary-whole-curve-zero}.
\end{proof}

We can now close the common-point case with $\mu=1$. If every
strict $g$-arrow were eligible, a non-normal-crossing divisor
would have an eligible rupture. The only remaining case is one
smooth repeated $g$-branch crossing the smooth $h$-branch. Its
component is active and the resonant line has trivial boundary
inertia, contradicting Proposition~\ref{prop:ordinary-two-ends}.
Some arrow is therefore noneligible in this case as well. For
all actual pairs, Lemma~\ref{lem:ordinary-plane-coefficients}
gives the complete coefficients
\begin{equation}\label{eq:ordinary-common-contact}
 C_{u,v}^{\lambda,\mu}(P)=
 \int_{\substack{\bar x=P\,;\ \ord g=u,\ \ord h=v}}
        \lambda(\ac g)\mu(\ac h)\,dx\,dy=0.
\end{equation}

\subsection{The original Haar calculation}

We now work at a good nonarchimedean place and first take $\chi$
tame. The finite exceptional set, uniform in the character, will
be fixed below. On the ordinary blowup the function and volume
form have the form
\[
 f\pi=z^m(g(x,y)+z^{k_0}h(x,y)),\qquad
 |\pi^*(dx_1dx_2dx_3)|=|z|^2\,dx\,dy\,dz.
\]
The origin ball corresponds to $z\in\pp$ and all projective
residue directions.

For characters of $\F_q^\times$, extended by zero at zero, put
$J(\alpha,\beta)=\sum_{t\in\F_q}\alpha(t)\beta(1-t)$.
Finite Fourier inversion gives, for $A,B\in\F_q^\times$,
\begin{equation}\label{eq:ordinary-radial-Fourier}
 \sum_{\beta\in\F_q^\times}\chi(\beta)^m\chi(A+B\beta^{k_0})
 =\sum_{\lambda^{k_0}=\chi^a}
   \lambda(A)\mu(B)\lambda^{-1}(-1)J(\lambda^{-1},\chi),
 \qquad\mu=\chi/\lambda.
\end{equation}
Here and below the sums are over characters of the original
residue field. To verify the coefficient of $\lambda(A)$,
multiply the left side by $\lambda^{-1}(A)$ and sum in $A$,
dividing by $q-1$. Substitute $A=B\beta^{k_0}t$.
The $\beta$-sum is $q-1$ precisely when
$\lambda^{k_0}=\chi^a$, and is zero otherwise. The remaining
sum is
$\mu(B)\lambda^{-1}(-1)J(\lambda^{-1},\chi)$, as stated.

At a common critical point fix $u=\ord g$, $v=\ord h$, and
$\ell=\ord z\ge1$. If $u<v+k_0\ell$, radial-unit averaging
is zero unless $\chi^m=1$; its plane character pair is then
$(\chi,1)$, which satisfies \eqref{eq:ordinary-actual-pair}.
If $u>v+k_0\ell$, it is zero unless $\chi^a=1$, with pair
$(1,\chi)$. At equality, \eqref{eq:ordinary-radial-Fourier}
gives exactly the actual pairs. Formula
\eqref{eq:ordinary-common-contact} kills all these coefficients,
with the original factor $|z|^2dz$ still present.

For the higher-contact terms, if $A+B\beta^{k_0}=0$ at a
nonzero residue $\beta$, its
derivative is $k_0B\beta^{k_0-1}$, a unit when $p\nmid k_0$.
On that entire radial unit ball the binomial is a Hensel
coordinate onto $\pp$. The factor $\chi(\beta)^m$ is constant
there, since $\chi$ is tame. Its complete higher-valuation tail
is a constant times
$\int_{\pp}\chi(\ac v)|v|^s\,dv=0$.

At an $h$-unit singular point choose $c\in\OO^\times$ with
$h/c\in1+\pp$. The substitution
$z'=z(h/c)^{1/k_0}$ is an integral analytic bijection of the
same radial ball, with unit Jacobian, preserving $\ord z$
and $|z|^2dz$. It leaves $g$ unchanged and removes the varying
unit from the inner binomial; its additional outer factor is
a principal unit, invisible to the tame character. Thus the
same Fourier calculation uses the one-variable plane contact
coefficients proved zero above. The high channel $\chi^a=1$
cannot occur at such a singular point under our spectral
hypothesis: $H^1(M_g)\ne0$, and every order supplied by
Lemma~\ref{lem:ordinary-H2} is a multiple of $a$. This also
accounts explicitly for the possible formal $\lambda=1$ channel.

We next consider a smooth point of a heavy component $C_i$,
away from $D$ and from the other components. Put $r=r_i\ge2$,
choose a normal coordinate $x=g_i$ and a tangential coordinate
$y$, and write
\[
 f\pi=z^m\bigl(U(x,y)x^r+z^{k_0}V(x,y)\bigr),
\]
where $U,V$ are units. For a fixed projective residue point $P$,
$n=\ord x\ge1$, $\ell=\ord z\ge1$, and unit residues
$\alpha,\beta$, the exact measure is
\begin{equation}\label{eq:ordinary-Haar-factor}
 q^{-1}\,q^{-n-1}\,q^{-3\ell-1}=q^{-n-3\ell-3}.
\end{equation}
The first factor is the tangent ball; the second is one normal
unit residue; the third is one radial unit residue including
the Jacobian $|z|^2$. The coordinate derivative defining $x$
is a unit, so no additional point-dependent absolute factor
occurs.

The full contribution for these fixed valuations and point is
as follows:
\begin{align}
 rn<k_0\ell:\quad&
 q^{-n-3\ell-3}(q-1)^2
 \one_{\chi^m=1}\one_{\chi^r=1}
 \chi(\bar U_P)T^{m\ell+rn};
 \label{eq:ordinary-Haar-low}\\
 rn>k_0\ell:\quad&
 q^{-n-3\ell-3}(q-1)^2
 \one_{\chi^a=1}\chi(\bar V_P)T^{a\ell};
 \label{eq:ordinary-Haar-high}\\
 rn=k_0\ell:\quad&
 q^{-n-3\ell-3}T^{a\ell}
 D_{\chi,r}(\bar U_P,\bar V_P),
 \label{eq:ordinary-Haar-balanced}
\end{align}
where
\begin{align}
 D_{\chi,r}(U,V)
 &=\sum_{\alpha,\beta\in\F_q^\times}
       \chi(\beta)^m\chi(U\alpha^r+V\beta^{k_0})
 \label{eq:ordinary-Ddefinition}\\
 &=(q-1)\sum_{\substack{\lambda^{k_0}=\chi^a\\\lambda^r=1}}
    \lambda(U)\mu(V)\lambda^{-1}(-1)J(\lambda^{-1},\chi).
 \label{eq:ordinary-double-Jacobi}
\end{align}
The second equality follows by applying
\eqref{eq:ordinary-radial-Fourier} to $A=U\alpha^r$ and summing
in $\alpha$. This contributes the factor $q-1$ precisely when
$\lambda^r=1$. The balanced zero-residue tails vanish by the
Hensel-coordinate calculation just given.

Every scalar in \eqref{eq:ordinary-Haar-low}--
\eqref{eq:ordinary-double-Jacobi} is independent of $P$ on the
same open component. The only point dependence is
$\lambda(\bar U_P)\mu(\bar V_P)$, exactly the trace of
\eqref{eq:ordinary-line}. The low term uses the resonant pair
$(\chi,1)$; the high term uses $(1,\chi)$. Both obey the same
eligibility conditions when their indicators are nonzero.
Summing over the complete open component therefore gives zero
by \eqref{eq:ordinary-whole-curve-zero}, separately for each
fixed $(n,\ell)$ and each actual pair on each complete open
component. If the component has no eligible pair, unit averaging
makes all three formulas zero.

Finally, at a smooth point of the reduced curve with $r_i=1$,
for fixed $y,z$ the map
\[
 x\longmapsto g(x,y)+z^{k_0}h(x,y)
\]
is a Hensel bijection of the complete normal residue ball onto
$\pp$, with unit derivative, including at $h(P)=0$.
Its integral is a constant times
$\int_{\pp}\chi(\ac v)|v|^s\,dv=0$. This treats the smooth
reduced directions. The common critical, $h$-unit
singular, smooth heavy and smooth reduced cases exhaust all
directions above $C$.

\subsection{Descent, the remaining radial term, and uniformity}

All coefficient cancellations just used take place over the
original local field. The plane coefficients are actual
Kummer--Frobenius trace coefficients. Each relevant geometric
two-puncture complex is zero, so a Frobenius permutation of
components or punctures still acts on a zero complex. On the
smooth part of $C$, a rational residue point lies on a unique
geometric component, which must be Frobenius-stable. On that
component the transition calculation
\eqref{eq:ordinary-descent} descends the actual character line.
The two omitted points may be conjugate. Lemma~\ref{lem:two-puncture}
still applies. A nonsplit crossing can equivalently be treated
by blowing up its closed point to strict relative normal
crossings; the inserted bivalent vertices preserve the
eligible-tree calculation.

All directions over $C$ have now contributed zero. For a
primitive $v\in\OO^3$ with $\bar G_m(v)\ne0$ and $\ell\ge1$,
\[
 f(\pi^\ell v)=\pi^{m\ell}
       \bigl(G_m(v)+\pi^{k_0\ell}H_a(v)\bigr).
\]
The angular character is that of $G_m(v)$ and its absolute
value is $q^{-m\ell}$. Therefore the entire original origin
integral is
\begin{equation}\label{eq:ordinary-final-radial}
 Z_{f,0}(\chi,s)=A_\chi(q)
       \frac{q^{-3}T^m}{1-q^{-3}T^m},
\end{equation}
where
$A_\chi(q)=\int_{\bar G_m(v)\ne0}\chi(\ac G_m(v))\,dv$
is an actual primitive-angular integral independent of $T$.
It is already zero if $\chi^m\ne1$. If it were nonzero in
any remaining case, \eqref{eq:ordinary-final-radial} would
have rational degree zero in $T$. The strict degree theorem
\eqref{eq:strict-degree}, applied to the original $f$ and
its complete origin residue ball, gives degree strictly less
than zero. Its exact-order hypothesis follows from
$\Sat_d(f,0)$. Hence $A_\chi(q)=0$.

In the earlier case $G_m\mid H_a$, the unit $1+Q_{k_0}$ is
a principal unit on the original origin ball at good places.
The tame $f$ integral equals the $G_m$ integral. The projective
curve of $G_m$ is smooth and reduced, so all its zero-direction
tubes vanish by the smooth-coordinate calculation. The
remaining expression is again \eqref{eq:ordinary-final-radial}.
The strict degree theorem is still applied to the original
$f$, and gives the same conclusion.

We finish by specifying the finite-place quantifier. Fix once
an embedded resolution of the original $f$, with positive
multiplicities $N_j$, and put $D_0=\lcm_jN_j$. If $d$ divides
none of the $N_j$, every original positive-contact coefficient
is already zero by a noneligible normal direction. It suffices
to handle the finite set of divisors of these multiplicities.
For an actual pair \eqref{eq:ordinary-actual-pair}, both
$\ord(\lambda)$ and $\ord(\mu)$ divide $k_0d$, hence divide
$k_0D_0$. The auxiliary $M_i$ form another fixed finite set.
Spread the finitely many normalizations, boundary points,
plane resolutions and Kummer covers of these orders, and
remove their bad-reduction places together with the primes
dividing $k_0$, the relevant $r_i$, the original $N_j$, the
coefficient denominators, and the finite set in
\eqref{eq:strict-degree}. The reduced finite schemes of
singular and common projective points spread etale in this
process. All equations, inertia conditions
and unit derivatives used above then remain valid. Thus one
finite set works for all tame characters and all residue
degrees. Lemma~\ref{lem:wild}, on the fixed resolution of the
original $f$, proves the remaining higher-conductor cases.
This completes the proof of Theorem~\ref{thm:ordinary}.

\section{Two terms of relatively prime weighted degrees}
\label{sec:weighted}

The ordinary multiplicity in the following theorem is the order for
the usual maximal ideal.

\begin{theorem}\label{thm:weighted}
Let $G,H\in \Bbbk[x_1,x_2,x_3]$ be nonzero weighted homogeneous polynomials
for the same primitive positive integral weights $w_1,w_2,w_3$.  Let
their weighted degrees be $m<a$, and suppose that
\[
 \gcd(m,a)=1,\qquad F=G+H,\qquad \ord_0F\geq10,
\]
and that $0$ is an isolated critical point of $F$.  There is a finite
set of finite places, depending only on $F$ and the weights, such that
outside this set
\[
 \Sat_d(F,0),\quad d=\ord\chi>1
       \quad\Longrightarrow\quad Z_{F,0}(\chi,s)=0.
\]
The assertion includes characters of arbitrary conductor and the
complete original residue ball $\pp^3$.
\end{theorem}

Fix $d>1$ with $\Sat_d(F,0)$ for the proof.

\subsection{The two actions and their character lattices}

Put $k=a-m$ and $W=w_1+w_2+w_3$.  The weighted blowup is conveniently
regarded as the smooth stack
\[
 \mathcal Y=\Tot\OO_{\mathcal E}(-1),\qquad
 \mathcal E=\PP(w_1,w_2,w_3).
\]
On a covering chart its equation is
\begin{equation}\label{eq:w-local}
 f=z^m(g+z^kh).
\end{equation}
The chart group is cyclic, acts faithfully on $z$, and has order at
most $\max w_i$.  If its order is $e_0$, choose its generator so that
$z\mapsto\zeta z$.  Then $g$ and $h$ have characters $\zeta^{-m}$
and $\zeta^{-a}$, respectively.  A finite group quotient below always
means this given action, including its action on coefficients.

There are two commuting operators on nearby cycles.  On the logarithmic
cover of the punctured value disc they are represented by
\[
 T_f(x,u)=(x,u+2\pi i),\qquad
 A(x,u)=(\xi^{w_1}x_1,\xi^{w_2}x_2,\xi^{w_3}x_3,
                         u+2\pi im/k),
 \quad \xi=e^{2\pi i/k}.
\]
They satisfy $A^k=T_f^m$.  We denote their simultaneous generalized
characters by
\begin{equation}\label{eq:w-three-chars}
 T_f=\theta,\qquad A^{-1}=\mu,\qquad \lambda=\theta/\mu,
 \qquad \lambda^k=\theta^a,\quad \lambda^m\mu^a=1.
\end{equation}
These formulas fix the joint-character convention throughout the proof.

Let $\mathcal P=\psi_f\C_{\mathcal Y}[2]$ on the special fibre and
restrict its nontrivial $T_f$ blocks to $\mathcal E$.  Since $F$ has no
critical point in a sufficiently small punctured neighbourhood of the
origin, these blocks are supported on $\mathcal E$.  Proper base change
identifies their global cohomology with the corresponding cohomology
of $M_{F,0}$, shifted by two.  On $\mathcal E\setminus\{G=0\}$ the
operator $A$ is the identity: its rotation of the radial coordinate is
cancelled by its prescribed lift of the value angle.  Consequently
$\mathcal P_{\theta,\mu}$ is supported on the curve $C=\{G=0\}$ if
$\mu\ne1$.  We henceforth call a sector \emph{saturated} when
$d\mid\ord\theta$.  Its global nearby-cycle complex is zero under
$\Sat_d(F,0)$.

At a general point of a component of $C$ of multiplicity $r$, write
$g=U x^r$, $h=V$, with $U,V$ units.  Let $e$ be the generic chart
stabilizer and let $0\le\beta<e$ represent its character on $x$.  Then
\begin{equation}\label{eq:w-QC}
 A_C=\frac ae,\qquad L_C=\frac{m+\beta r}{e},\qquad
 Q_C=\{(\lambda,\mu):\lambda^r=1,
                              \lambda^{L_C}\mu^{A_C}=1\}.
\end{equation}
Here $e\mid a$, since $h$ is a unit.  The genuine curve nearby-cycle
layers are the rank-one lines
\begin{equation}\label{eq:w-line}
 \mathcal L_\lambda(U)\otimes\mathcal L_\mu(V),
            \qquad (\lambda,\mu)\in Q_C,\quad\lambda\ne1.
\end{equation}
For completeness, the transverse fibre of $z^m(x^r+z^k)$ projects
to the $z$-annulus.  Away from its $a$ zeros of $x^r$, its $r$ sheets
are permuted regularly; its reduced sheet module is the sum of the
nontrivial $\lambda^r=1$ lines.  Returning around the value circle
gives $\lambda^k=\theta^a$.  Imposing the actual deck transformation
of order $e$ gives the second equation of \eqref{eq:w-QC}.  This proves
\eqref{eq:w-line}, including its coefficient units.

At a common point resolve the plane divisor $gh$.  On an exceptional
component $E$ put $N=v_E(g)$, $M=v_E(h)$, let $e$ be its generic
stabilizer and let $0\le\beta<e$ represent its normal character.
The corresponding lattice is
\begin{equation}\label{eq:w-QE}
 \begin{split}
 p_E&=(m+\beta N)/e,\qquad q_E=(a+\beta M)/e,\\
 Q_E&=\{(\lambda,\mu):\lambda^N\mu^M=1,
                              \lambda^{p_E}\mu^{q_E}=1\},\\
 |Q_E|&=(aN-mM)/e.
 \end{split}
\end{equation}
The quotient torus imposes the second relation.
Both $Q_C$ and $Q_E$ are cyclic.  Indeed, the first invariant factor
of their two by two integral presentation matrices is the gcd of the
entries.  A common divisor of these entries divides both $m$ and $a$,
by $m=ep_E-\beta N$ and $a=eq_E-\beta M$, or their analogues for
$Q_C$.  It is therefore one.  A generator of either finite cyclic
group has maximal order under every character of that group.  This
elementary fact will make simultaneous character selection possible.

We also record the numerical consequence of the ordinary multiplicity.
For each coordinate axis, some monomial $x_i^r x_j$ of $F$, allowing
$j=i$, must have nonzero gradient along that axis.  Otherwise the
whole axis would be critical.  Its usual degree is at least ten, so
$r\ge9$.  Its weighted degree is at most $a$.  Hence
\begin{equation}\label{eq:w-large}
 a\ge9w_i+w_j>9w_i,
 \qquad a/e_0>9
\end{equation}
for every chart order $e_0$.

We may first assume that $G$ and $H$ are coprime.  If they have a
common irreducible factor $P$, write $F=P Q$.  Unless $Q$ is a unit
at the origin, the intersection $P=Q=0$ has positive dimension and
is critical for $F$, a contradiction.  Weighted homogeneity then
implies $G=cP$ and $H=PR$ with $R(0)=0$.  Thus
$F=G(1+R/c)$, and $G$ itself has an isolated critical point.
Writing $u=1+R/c$, choose the analytic roots with value one and put
$\phi_i(x)=x_i u(x)^{w_i/m}$.  The derivative of $\phi$ at zero is
the identity, and weighted homogeneity gives $G\circ\phi=Gu=F$.
Thus the central Milnor fibrations, including their actual monodromy
cohomology, agree.
For tame characters its origin integral is that of $G$, since
$1+R/c$ is a principal unit on $\pp^3$ at good places.
We treat this weighted homogeneous
case together with the open part in \S\ref{subsec:w-open}; the wild
case is covered by Lemma~\ref{lem:wild}.

In the coprime case, if $g$ is critical at a common point, then $h$
is smooth there.  Otherwise the weighted orbit of the point would
be critical for $F$.  If $g$ is smooth, the analytic change
$x'=g+z^kh$ makes \eqref{eq:w-local} equal to $z^m x'$.  It respects
the chart action and the complete original valuation domain, and
integration in the normal unit gives zero for every nontrivial tame
character.  Such points need no further argument.

\subsection{Monodromy on the quotient fibre}

The next calculation will be used both for topology and for all
characters which occur in an arithmetic Fourier expansion.

\begin{lemma}\label{lem:w-transport}
Let $g:(\C^2,0)\to(\C,0)$ be a nonzero plane germ and put
$f=z^m(g+z^k)$, $a=m+k$.  Suppose a cyclic group of order $e$ acts
by $(p,z)\mapsto(Bp,\zeta z)$, with
$g(Bp)=\zeta^k g(p)$ and $e\mid a$.  Choose equivariant angular
transport $P(t)$ for $g$ and put
\[
 T_g=P(1),\qquad C=P(k/e)B^{-1},\qquad \ell=a/e.
\]
Then $C^e=T_g^k$, and on the actual quotient Milnor fibre
\begin{equation}\label{eq:w-induction}
 \det(1-tT_f\mid H^2(M_f/\mu_e))
          =\det(1-t^\ell C\mid H^1(M_g)).
\end{equation}
More precisely, a simultaneous eigenpair $(T_g,C)=(\lambda,\rho)$
on $H^1(M_g)$ produces every root $\theta^\ell=\rho$, with
$\mu=\theta/\lambda$, on the actual $H^2$.  This assertion concerns
eigencharacters and their multiplicities.
\end{lemma}

\begin{proof}
Use product Milnor representatives, made equivariant by taking the
intersection of their finitely many translates.  The product-fibration
construction for $z^m(g+z^k)$ gives the projection
\[
 q:M_f\longrightarrow P_\varepsilon,\qquad(p,z)\longmapsto(g(p),z),
 \qquad P_\varepsilon=\{z^m(c+z^k)=\varepsilon\}.
\]
With the induced cutoffs, $P_\varepsilon$ is a compact annulus.  The
set $Q=\{c=0\}$ consists of $a$ interior points.  These representatives
and their naturality in the value are given by
\cite[Theorem L1 and \S4]{Nemethi1991}.  Let $j:P_\varepsilon\setminus Q\hookrightarrow
P_\varepsilon$.  The central plane fibre is contractible, and therefore
\[
 R^1q_*\C=j_!\mathcal V,\qquad R^i q_*\C=0\quad(i>1),
\]
where $\mathcal V$ has fibre $H^1(M_g)$.  To check the remaining Leray
term when $g$ is nonreduced, write $g=g_0^b$ with the Milnor fibre of
$g_0$ connected.  Then $R^0q_*\C$ is the finite pushforward of the
constant sheaf from the bordered curve
$z^m(w^b+z^k)=\varepsilon$.  Its cohomology in degrees at least two
is zero.  Also $H^0(P_\varepsilon,j_!\mathcal V)=0$ because $Q$ is
nonempty, and $H^2(P_\varepsilon,j_!\mathcal V)=0$.  The latter can
be seen from the relative cellular complex of a compact surface with
its outer boundary: the relative degree-zero group on the dual side
is zero.  Leray consequently gives the natural identification
\begin{equation}\label{eq:w-Leray}
 H^2(M_f)=H^1(P_\varepsilon,j_!\mathcal V).
\end{equation}

The canonical value turn on the annulus is
\[
 (c,z)\longmapsto(e^{2\pi ik/a}c,e^{2\pi i/a}z).
\]
Denote its lift to \eqref{eq:w-Leray} by $S$.  Then $S^a=T_g^k$,
and the given deck transformation on this module is
$S^\ell C^{-1}$.  The relative annulus complex shows
\begin{equation}\label{eq:w-traces}
 \Tr(S^nC^j)=
 \begin{cases}
 0,&a\nmid n,\\
 a\Tr(T_g^{kv}C^j\mid H^1(M_g)),&n=av.
 \end{cases}
\end{equation}
Here is a direct trace interpretation of the first line.  Cut the
annulus into $a$ congruent sectors with one point of $Q$ in each.
The relative cochain complex is a cyclic permutation of these
sectors, with return $T_g^k$.  If $a\nmid n$ no sector is fixed.
For $n=av$ every sector has the displayed return.  There are no
degree-zero or degree-two terms left in \eqref{eq:w-Leray}, so this
alternating trace is its actual degree-one trace.

Average \eqref{eq:w-traces} over the deck group.  The trace of the
actual quotient monodromy is
\[
 \frac1e\sum_{j=0}^{e-1}\Tr(S^{n+\ell j}C^{-j})
 =\begin{cases}
 0,&\ell\nmid n,\\
 \ell\Tr(C^q\mid H^1(M_g)),&n=\ell q.
 \end{cases}
\]
In the second line the unique index with $e\mid q+j$ has been used,
together with $C^e=T_g^k$.  The logarithmic determinant identity
$-\log\det(1-tB)=\sum_{n\ge1}\Tr(B^n)t^n/n$ proves
\eqref{eq:w-induction}.  The construction commutes with $T_g$,
which proves the joint assertion.  The action on $M_f$ is free
because $z\ne0$, so taking invariants really gives the cohomology of
the stated quotient.
\end{proof}

Write $\varphi$ for Euler's totient function.  If $\rho$ has order $n$,
the equation $\theta^\ell=\rho$ has
$\varphi(\ell n)/\varphi(n)$ solutions of order $\ell n$.  To see
this, write $\rho=e^{2\pi ib/n}$, $(b,n)=1$; the solutions of maximal
order are $e^{2\pi ic/(\ell n)}$ with $c\equiv b\pmod n$ and
$(c,\ell n)=1$.  Counting prime by prime gives the formula and the
inequality
\begin{equation}\label{eq:w-primitive-count}
 \varphi(\ell n)/\varphi(n)\ge\varphi(\ell).
\end{equation}
For $\ell>9$ there are at least four.  In particular, one can avoid
one specified value of $\theta$ while keeping its maximal order.

\subsection{Positive common-point support, before and after quotient}

The local Euler module at a common point is represented by the
following nonnegative module. The quotient calculation also identifies
characters with positive multiplicity.

\begin{lemma}\label{lem:w-positive}
Let $g,h$ be coprime plane germs, with $h$ smooth and $g$ critical at
$0$.  Let $f=z^m(g+z^kh)$.  On the minimal equivariant embedded
resolution of $gh$ every exceptional component has $N>M$.  In the
actual quotient, the joint Euler module of the local Milnor fibre of
$f$ is a genuine nonnegative module.  Group the exceptional divisors
by attaching each dead bamboo to its first rupture.  Each group has
nonnegative multiplicity in every joint character.  If an actual
rupture lattice $Q_E$ contains a saturated character, a generator of
$Q_E$ has positive multiplicity in its group, except that in the
one-fixed-point case described below its fixed-point character must
also be nontrivial.  A generator has this property automatically.
\end{lemma}

\begin{proof}
At the first blowup, $N-M=\ord(g)-1>0$.  A necessary later centre on
the strict transform of $h$ is free, since a smooth branch never
passes through a satellite corner in its embedded resolution.  Some
strict transform of $g$ passes through that centre, and the new
difference is the old difference plus its multiplicity minus one.
At a centre away from $h$ the differences of the exceptional parents
and the nonnegative strict-$g$ multiplicity add.  This proves $N>M$.

Consider the surface and its function
\[
 S=\{g+z^kh=0\},\qquad R=z^mg|_S=-z^ah|_S.
\]
The map $(g,h)$ is finite.  The fibre $R=t$ is the finite inverse
image of
\[
 g=t z^{-m},\qquad h=-t z^{-a}.
\]
Using the rug $|g|^2+|h|^2+|z|^2$, its image in the $z$-plane is a
closed annulus, since
$|t|^2r^{-2m}+|t|^2r^{-2a}+r^2$ is strictly convex in $\log r$.
This is an actual nearby fibre.  We give the needed collar check.
A discriminant branch of the finite map has a Puiseux expression
$g=u h^c(1+o(1))$, $c>0$.  Choose the outer rug level small enough
to exclude every nonzero solution of $z^k=-u$ coming from $c=1$.
The coordinate discriminant branches cannot meet a fibre $t\ne0$.
If branch points on the above annuli had a limit outside every
smaller rug level as $t\to0$, their equations would give either a
point of a noncoordinate discriminant branch on a punctured axis,
or $g=h=0$, $z\ne0$.  The former is impossible after shrinking the
representative, and the latter is exactly the excluded $c=1$ case.
Thus all branch points enter every smaller fixed collar, uniformly
in $\arg t$.  The intervening annular covers are unramified; radial
retractions lift and commute with the finite chart group and value
transport.  These cofinal retractions identify the annular fibre
with the Milnor fibre $M_R$, with its actions.

Every connected component of $M_R$ maps with positive degree to the
annulus.  The pullback of $dz/z$ is nonzero on each component.  Hence
there is an equivariant injection $H^0(M_R)\hookrightarrow H^1(M_R)$.
Write
\begin{equation}\label{eq:w-positive-module}
 V_R=H^1(M_R)/H^0(M_R).
\end{equation}
The injection makes $V_R$ a representation with nonnegative multiplicities.

We next compare the two Euler modules on the same resolution.  Over
an exceptional component the normal model is
\[
 x^M z^m(x^{N-M}+z^k),\qquad B_E=aN-mM>0.
\]
The torus map
\begin{equation}\label{eq:w-torus-map}
 (x,z)\longmapsto(U,V)=(x^Nz^m,x^Mz^a)
\end{equation}
has kernel $D_E$ of order $B_E$.  The fibre $U+V=1$ is the
$D_E$-cover of $\PP^1\setminus\{0,1,\infty\}$, whose equivariant
Euler module is $-\C[D_E]$.  Indeed every nonidentity translation
has no fixed point, and the ordinary Euler characteristic of the
cover is $-B_E$.  The normal fibre of $R$ is $U=t,V=-t$, a
$D_E$-torsor with Euler module $+\C[D_E]$.  Their two commuting
actions are represented in this kernel by
\[
 T_f=(e^{2\pi ik/B_E},e^{2\pi i(N-M)/B_E}),\qquad
 A=(e^{2\pi im/B_E},e^{-2\pi iN/B_E}).
\]
These formulas also fix the coefficient lines along the component.
If the two coefficients are units $u,v$, the simultaneous
normalization is
\[
 x'=x u^{a/B_E}v^{-m/B_E},\qquad
 z'=z u^{-M/B_E}v^{N/B_E}.
\]
Its changes of branch lie in the same $D_E$ and therefore give the
same transition lines for the two comparisons.  At a crossing, the
kernel contains a $\C^\times$ factor on which the finite actions
are translations; its equivariant Euler module is zero.  Refine
the crossing strata so that stabilizers preserve their components.
Proper nearby-cycle base change and additivity over these strata
now give, equivariantly,
\begin{equation}\label{eq:w-Euler-comparison}
 \sum_j(-1)^j[H^j(M_f)]=-\sum_j(-1)^j[H^j(M_R)]=[V_R].
\end{equation}
Taking the exact finite invariants functor proves nonnegativity for
the actual quotient.  In our convention its determinant is
$\Zmon_f(t)=\det(1-tT_f\mid V_R)$.

To identify a character with positive multiplicity, group the
exceptional components as follows.  For a joint character choose
$n,L,J$ with $\lambda=e^{2\pi iL/n}$,
$\mu=e^{2\pi iJ/n}$.  The single root cover
\begin{equation}\label{eq:w-global-root}
 w^n=g^Lh^J,
 \qquad w\longmapsto\zeta^{-c}w,\quad
 c=(mL+aJ)/n\in\Z
\end{equation}
fixes all its local linearizations: it is obtained from the
invariant expression $(wz^c)^n=(gz^m)^L(hz^a)^J$.  At an eligible
crossing the same normalized line, with its full stabilizer action,
occurs on both sides, with compatible phases.

A dead bamboo consists of a leaf and its bivalent chain up to a
rupture.  If $(N,M)$ is the valuation vector at the rupture, the
multiplicity vector at its dead tip is $(N,M)/c_0$ for an integer
$c_0\ge2$; this is obtained by successively eliminating the
intersection equations along the chain, whose determinant is
$c_0$.  Bivalent terms have zero ordinary Euler characteristic.
A negative leaf term survives only when the root line extends
through its attaching point with trivial full inertia.  It is
therefore charged to the same eligible rupture character.  The
smooth $h$ supplies one distinguished fixed direction.  There are
at most two dead directions, and the initial valence-three
configuration with two dead directions cannot occur: it would
require the smooth $h$ to pass through a satellite corner.  If
two older directions are present, they were created at different
stages and cannot be exchanged by a stabilizer.

Here is the quotient calculation of this charge.  Let $E_0$ be the
setwise stabilizer, $e$ the generic stabilizer, and $b=|E_0|/e$.
For $b=1$ the positive cost of the punctured rupture is
$\val(E)-2$.  For $b>1$ its effective cyclic action has two fixed
points.  If $r_E$ is the number of puncture orbits and $t_E(\alpha)$
is the number of interior fixed points at which the selected line
has nontrivial inertia, the cost in character $\alpha$ is
\begin{equation}\label{eq:w-cost}
 r_E-2+t_E(\alpha).
\end{equation}
To verify this formula, remove both fixed points, pass to the free
quotient, and take the Euler characteristic of its rank-one line.
This gives $r_E-2$ after restoring each punctured fixed point.
Restoring an interior fixed point adds one exactly when its
inertia is trivial.  Moving these additions to the negative Euler
cost gives precisely the displayed expression.  If a dead
direction is present, both fixed points are punctures and there
is at least a third orbit; at most one dead charge remains in
this case.  With no dead direction, the expression is nonnegative.
Its only possible zero for a rupture is one fixed $h$-direction,
one nonfixed puncture orbit, and trivial inertia at the other
fixed point.  These observations prove nonnegativity of every
group, including after quotient.

They also prove strictness for a generator.  Put $s=\gcd(N,M)$.
The character
$\gamma=\lambda^{N/s}\mu^{M/s}$ on $Q_E$ has image of order $s$.
A generator gives a primitive image; its value
$\gamma^{s/c_0}$ at a dead tip is nontrivial.  Thus the potentially
negative leaf cannot cancel the positive rupture cost.  In the
exceptional no-dead case let the full stabilizer at the remaining
fixed point have order $eb$ and use its normal weight $\beta_0$.
Its additional character is
\[
 \sigma=\lambda^{(m+\beta_0N)/(eb)}
                  \mu^{(a+\beta_0M)/(eb)}.
\]
The full point lattice is the kernel of $\sigma$ in $Q_E$, of
index $b$.  A generator has $\sigma\ne1$ and makes
\eqref{eq:w-cost} positive.  Finally a generator maximizes the
order of $\theta=\lambda\mu$, so it remains saturated whenever
any character in $Q_E$ was saturated.  This proves all assertions.
\end{proof}

\subsection{Eliminating constant curve constituents}

We first work with $\mu\ne1$.  On a proper curve, a nonconstant
rank-one intersection complex has global cohomology only in degree
zero: its possible degrees $-1$ and $1$ are respectively invariants
and coinvariants of the rank-one representation, and are zero.
Its Euler characteristic is nonnegative.  A point simple has
Euler characteristic one.  A constant rank-one curve complex can
have negative Euler characteristic only on a rational normalization.
These statements remain valid after finite coarse pushforward.

\begin{lemma}\label{lem:w-nonconstant}
In every saturated sector with $\mu\ne1$, there is no geometrically
constant curve constituent of $\mathcal P_{\theta,\mu}$.
Every occurring curve intersection complex is acyclic, and there
is no point simple constituent.  In particular every actual local
$H^2$ in such a sector is zero.
\end{lemma}

\begin{proof}
Suppose there is a constant constituent on a component $C_i$ of
multiplicity $r_i\ge2$.  Choose such a component of maximal
multiplicity, allowing all saturated sectors with $\mu\ne1$.
There are finitely many constituents and hence this maximum exists.
Write
$G=c\prod_i g_i^{r_i}$, with weighted degrees $\delta_i$; thus
$\sum_i r_i\delta_i=m$.

The stack intersection calculation on the normalization of $C_i$
provides a common point where the contact with $H$ is larger than
the contact with the other components of $G$.  Here are the
denominators in that calculation.  For a covering branch $B$, put
\[
 e_B=I(B,H),\qquad
 b_B=\sum_{j\ne i}r_j I(B,g_j).
\]
The sums below run over branch orbits on the normalization of $C_i$
above its intersections with $H=0$ and the other components of $G=0$;
an intersection multiplicity is zero when the corresponding function
is a unit. An orbit with stabilizer $H_B$ contributes
$e_B/|H_B|$ and $b_B/|H_B|$, respectively. Stack B\'ezout gives
\[
 \sum_B\frac{e_B}{|H_B|}
       =\frac{a\delta_i}{w_1w_2w_3},\qquad
 \sum_B\frac{b_B}{|H_B|}
       =\frac{(m-r_i\delta_i)\delta_i}{w_1w_2w_3}.
\]
The first is strictly larger.  Therefore one actual covering
branch has $e_B>b_B$, with the generic stabilizers included in both sums.

At this point $h$ is smooth.  On its free blowup path, the valuation
of a branch $q$ at the $j$th point is at least
$\min(j,I(q,h))$.  Until the chosen branch leaves $h$, its
contribution gives $N\ge r_i M$.  After that separation a different
global component could keep the same centre on $h$ only if its
intersection with $B$ were at least $e_B$, contrary to $b_B<e_B$.
If the chosen component alone continues, its valuation minus that
of $h$ cannot decrease.  Off this path the differences of parent
valuations add.  Thus every component needed between this branch
and its first rupture has
\begin{equation}\label{eq:w-growth-bound}
 N\ge r_i M.
\end{equation}
The assumed constant \emph{coarse} line extends at the puncture
with its full stabilizer character.  In the root cover
\eqref{eq:w-global-root}, eligibility propagates along a bivalent
chain to a rupture.  It cannot end at $h$, whose character is
$\mu\ne1$.  If the pair was already transverse, the puncture
character is $\mu$ itself, which directly contradicts constancy.

For the reached rupture, the image orders of the coordinate
characters of $Q_E$ are, by the two by two presentation,
\begin{equation}\label{eq:w-images}
 B_\lambda=\frac{aN-mM}{\gcd(eM,a+\beta M)},\qquad
 B_\mu=\frac{aN-mM}{\gcd(eN,m+\beta N)}.
\end{equation}
Indeed the first denominator is the gcd of the entries in the
other column after multiplying by $e$, and likewise for the second.
Using \eqref{eq:w-growth-bound} and \eqref{eq:w-large},
\[
 B_\lambda\ge\frac{aN-mM}{eM}
       >\frac{a(r_i-1)}e>9(r_i-1)>r_i,
 \qquad
 B_\mu\ge\frac{a-m/r_i}{e}>\frac{9(r_i-1)}{r_i}>2.
\]
Choose a generator of $Q_E$.  It is saturated, its $\mu$ is not
one, and Lemma~\ref{lem:w-positive} gives a positive actual local
Euler multiplicity.  In a curve-supported perverse sheaf such a
positive stalk Euler multiplicity requires a point constituent:
curve intersection complexes have stalk only in degree $-1$ at
the point.  Since the global complex of this sector is zero,
additivity of Euler characteristic forces a negative curve
constituent somewhere.  It is a constant rational curve line.
Its generic layer has $\lambda^{r_j}=1$, so
$r_j\ge\ord\lambda=B_\lambda>r_i$.  This contradicts the choice
of $r_i$.

All remaining simples are nonconstant curve complexes and point
complexes.  Global cohomology on the Serre category they generate
is concentrated in degree zero and is exact, as follows at once
from the long exact sequence and the preceding cohomological
calculation for each simple.  Since the global complex of the
sector is zero, every simple is acyclic; no point simple can occur.
Their stalks, and hence all their extensions, have zero ordinary
degree-zero stalk.  This stalk is the actual local $H^2$ of $f$.
\end{proof}

Two local details are needed to exclude constant lines with $\mu=1$.
We state them together and give the actual boundary comparison.

\begin{lemma}\label{lem:w-boundary}
At an $h$-unit point a geometrically constant coarse puncture line
of a saturated genuine layer forces $g$ to be a power of a smooth
branch.  At a common point, a constant layer with
$\lambda=\theta$, $D=\ord\theta>1$, $D\mid m$, forces the local
leading branch to be unique and smooth and transverse to $h$.
\end{lemma}

\begin{proof}
For the first assertion use the same compact representatives as in
Lemma~\ref{lem:w-transport}, but restrict the plane coordinate to
the boundary of its Milnor representative.  Let this vertical
boundary be $Y$, and put
$B=H^0(\partial M_g)$, $U=H^0(M_g)$.  For a $T_g$-character
$\lambda\ne1$, the projection to $P_\varepsilon$ has
$R^1q_*\C=j_!B_\lambda$; the central boundary action has only the
trivial plane character.  The same vanishing of the base degree-two
term as in \eqref{eq:w-Leray} gives
\[
 H^2(Y)_\lambda=H^1(P_\varepsilon,j_!B_\lambda).
\]
The actions $S,C$ and the quotient average are unchanged.  On the
other hand, project $Y$ onto each actual branch-link circle.  The
normal plane fibre $z^m(u^r+z^k)$ is connected: its non-$z$ factor
is reduced.  Its nontrivial $\theta$-part of $H^0$ is zero.
The circle Leray sequence therefore identifies the selected $H^2$
with $H^1$ of the actual coefficient line on that coarse circle.
A constant puncture line gives a nonzero group, and hence the
specific pair
\begin{equation}\label{eq:w-Bpair}
 (T_g,C)=(\lambda,\theta^{a/e})
\end{equation}
in $B$.  This includes branch orbits, because the comparison is
equivariant before taking the exact finite invariants functor.

The boundary sequence of a compact oriented surface gives an
equivariant surjection
$H^1(M_g)\twoheadrightarrow B_0$, where
$B_0=\ker(B\to U)$, and $B=U\oplus B_0$ as a representation of
the finite semisimple characters in question.  If
\eqref{eq:w-Bpair} occurs in $B_0$, Lemma~\ref{lem:w-transport}
and \eqref{eq:w-primitive-count} give a saturated $\theta'\ne\lambda$,
and thus a nonzero actual $H^2$ with $\mu'\ne1$.  This contradicts
Lemma~\ref{lem:w-nonconstant}.  If the pair occurs only in $U$,
choose its orbit of connected components under $C$, of length $b$.
If their $H^1$ were nonzero, transport around this orbit would
induce a $C$-eigencharacter of order divisible by $b$ and therefore
by the order of the selected character in $U$.  The same maximal
lift argument again gives the contradiction.  All components of
a plane Milnor fibre are diffeomorphic.  It follows that
$H^1(M_g)=0$.

We use here the elementary plane-curve criterion: $H^1(M_g)=0$
if and only if $g$ is a power of one smooth branch, up to a unit.
To check the possibly nonreduced case, let $b$ be the gcd of its
branch multiplicities and write $g=g_0^b$, absorbing a root of the
unit.  The fibre of $g_0$ is connected.  If its reduced support has
$r$ branches, the link complement has first Betti number $r$,
generated by meridians.  The Wang sequence of its Milnor fibration
then gives an invariant subspace of dimension $r-1$ in
$H^1(M_{g_0})$.  Thus $H^1=0$ forces $r=1$.  In that case $g_0$
is reduced, its first Betti number is its Milnor number, and this
number is zero precisely when the branch is smooth.  The fibre
of $g$ consists of $b$ diffeomorphic copies.  This proves the
criterion and the first assertion.

For the second assertion let $B$ be the selected branch of
multiplicity $r$, so $D\mid r$.  Follow its constant root line
from the puncture to the first rupture of the pair $gh$.  If $B$
and $h$ are not transverse, their common free path has
$v(B)-v(h)\ge0$.  Additional branches and blowups off $h$ preserve
this inequality by addition, so the first reached rupture has
$N\ge rM\ge DM$.  If $B$ and $h$ are transverse, the same argument
applies unless every other branch follows $h$.  In that remaining
case the first exceptional multiplicities are $N=r+S$, $M=1$.
Eligibility gives $D\mid r+S$, hence $D\mid S$ and $S\ge D$.
At the first separation ray $(p,q)$, writing $h=y$ and $B=x$,
the exact valuation is
\[
 N=rp+qS+\text{nonnegative earlier contributions}\ge Dq=DM.
\]
The root cover \eqref{eq:w-global-root} propagates eligibility
with the full stabilizer along the intermediate chain.
Thus, unless $g$ is one smooth branch transverse to $h$, an actual
eligible rupture satisfies $N\ge DM$.  Formula \eqref{eq:w-images}
gives
\[
 B_\mu\ge(a-m/D)/e>9(1-1/D)\ge9/2.
\]
A generator of its cyclic $Q_E$ is saturated, has $\mu\ne1$, and
has positive actual support by Lemma~\ref{lem:w-positive}, contrary
to Lemma~\ref{lem:w-nonconstant}.  The no-rupture case is precisely
the smooth transverse pair.  If other branches were present,
their separation would itself provide a rupture.  This proves
the claimed uniqueness as well.
\end{proof}

\begin{lemma}\label{lem:w-muone-constant}
No saturated genuine curve layer with $\mu=1$ is geometrically
constant.
\end{lemma}

\begin{proof}
Suppose such a layer is constant on $C_i$ and put
$D=\ord\theta$.  Then $D\mid m,r_i$.  Lemma~\ref{lem:w-boundary}
makes this stack curve smooth, disjoint from all other leading
components, and transverse to $H$ at their intersections.  Distinct
positive-degree curves on $\mathcal E$ have positive intersection,
so there are no other components: $G=cP^r$.

Let $e$ be the generic stabilizer of $C_i$, let
$A=a/e>9$, and rigidify the generic gerbe.  On the resulting smooth
orbifold curve $\overline C$, the line bundle
$L_0=\OO_{C_i}(e)$ has positive degree $\delta$.  At a point let
$b_P$ be the relative stabilizer order; its full order is $eb_P$.
Since every intersection with $H$ is simple in a covering chart,
\begin{equation}\label{eq:w-orbdegree}
 A\delta=\sum_{P\in C_i\cap H}\frac1{b_P}>0.
\end{equation}
Choose $\sigma$ primitive of order $A$.  Since
$\gcd(D,A)=1$, the sector with $\lambda=\theta$, $\mu=\sigma$
has new value character of order $DA$ and is saturated.  It is
an actual generic layer, by \eqref{eq:w-QC}, and it is nonconstant
and acyclic by Lemma~\ref{lem:w-nonconstant}.  At an $H$-unit
orbifold point, $b_P\mid A$ and changing $\mu$ multiplies the
coarse inertia by $\sigma^{A/b_P}$, which has order $b_P$.
The original line was constant.  Thus every such orbifold point
is visible to the new line.  At a zero of $H$, its pullback inertia
is $\sigma$, since the zero is simple; trivial coarse inertia
would imply trivial pullback inertia.  Hence every $H$ point is
also visible.  There are no other punctures.

For a rank-one nonconstant line on a compact curve of genus $g$,
with $v$ nontrivial puncture inertias, the Euler characteristic of
its intersection complex is $2g-2+v$.  Acyclicity and $v\ge1$
force $g=0$, $v=2$.  Write the relative orders at these two points
as $b_1,b_2$, allowing $b_i=1$.  They include every orbifold point.
The $\lcm(b_1,b_2)$th power of $L_0$ descends to the coarse
$\PP^1$, so
\[
 \delta\ge1/\lcm(b_1,b_2).
\]
If there is one $H$ point, \eqref{eq:w-orbdegree} implies
$a\le eb_2$; if there are two, it implies
$a\le e(b_1+b_2)$.  Every full point stabilizer $eb_i$ is at
most $\max w_j$.  Both inequalities contradict
\eqref{eq:w-large}.  Thus the original constant line cannot exist.
\end{proof}

\subsection{The normal cover and the entire leading fibre}
\label{subsec:w-bulk}

For the full-support term with $\mu=1$, we first compute the
exceptional cohomology of the normal cover.

\begin{lemma}\label{lem:w-normal-local}
Fix $D>1$ with $D\mid m$ and a saturated character $\chi_0$ of
order $D$.  At every point of $C$, normalize the cyclic surface
cover $w^D=g$ with its actual chart linearization.  The
$\chi_0$-part of the $H^1$ of its exceptional fibre is zero.
Moreover, with
\begin{equation}\label{eq:w-Czero}
 C_0=P(-m/e_0)B^{-1},\qquad C_0^{e_0}=T_g^{-m},
\end{equation}
one has
\begin{equation}\label{eq:w-whole-page}
 H^1(M_g)_{(T_g,C_0)=(\chi_0,1)}=0.
\end{equation}
This means the entire simultaneous generalized block.
\end{lemma}

\begin{proof}
The actual lift is $w\mapsto\zeta^{-m/D}w$: it comes from the
invariant root of $z^mg$ after dividing it by $z^{m/D}$.  Let $E'$ be
the exceptional fibre of an equivariant resolution and $L$ its
oriented link.  A regular neighbourhood retracts onto $E'$.
Its intersection matrix is negative definite.  The long exact
sequence of the neighbourhood and its boundary, using
$H^3(E')=0$, gives equivariantly
\begin{equation}\label{eq:w-link-exceptional}
 H^1(E',\Q)=H^1(L,\Q).
\end{equation}
This is applied on each connected normal component.  The open
book of $w$ on $L$ has page $M_g$ and return $T_g^D$.
Restriction $H^1(L)\to H^1(M_g)$ is injective.  Indeed, by the
Wang sequence a class in its kernel is an angular base class on
each orbit of page components.  Every such orbit has binding.
A meridian at its binding bounds a disc in $L$ but winds a
positive nonzero number of times around the angular base.  The
coefficient of that angular class must therefore vanish.
The deck character on the page is $T_g$, and the chart return is
$C_0$ in \eqref{eq:w-Czero}.  Exact finite invariants yield
\begin{equation}\label{eq:w-exceptional-inject}
 H^1(E'_{\mathrm{actual}})_{\chi_0}
       \hookrightarrow H^1(M_g)_{(\chi_0,1)}.
\end{equation}
Additional cyclic quotient resolutions only add rational chains.

At an $h$-unit point,
$C=T_g^{a/e_0}C_0$.  A nonzero target in
\eqref{eq:w-exceptional-inject}, or in
\eqref{eq:w-whole-page}, gives the pair
$(T_g,C)=(\chi_0,\chi_0^{a/e_0})$ in
Lemma~\ref{lem:w-transport}.  Maximal lifting with $a/e_0>9$
produces a saturated value character different from $\chi_0$.
This contradicts Lemma~\ref{lem:w-nonconstant}.

At a common point we first prove the exceptional assertion.  In
the minimal resolution of $gh$, count only exceptional and
strict-$g$ neighbours when defining a \emph{$g$-rupture}; the
strict-$h$ arrow is not counted.  If the exceptional $H^1$ of
the normal root cover has a nonzero actual $\chi_0$ part, some
$g$-rupture must be eligible:
\begin{equation}\label{eq:w-g-eligible}
 \chi_0^N=1,
 \qquad \chi_0^{(m+\beta N)/e}=1.
\end{equation}
Here is a graph proof which also includes the stabilizers.
Normalize the root cover over the plane resolution.  A component
with $g$-valence at most two has a cyclic cover branched at at
most two points, so its normalized components are rational.
Their component $H^1$ is zero.  For the graph part use
\[
 0\to H^0(E')\to\bigoplus_v H^0(E'_v)
 \to\bigoplus_{vw}H^0(E'_v\cap E'_w)
 \to H^1(\text{dual graph})\to0.
\]
A selected edge requires both normal meridians and the full
crossing stabilizer to act trivially.  The principal-divisor
relation propagates such eligibility through a bivalent vertex.
The normalized root line there extends to a constant line on
$\PP^1$, with the identical attaching representation; this
follows also directly from the single cover
\eqref{eq:w-global-root}.  In the absence of an eligible
$g$-rupture, every surviving selected graph complex is consequently
a finite path with identical one-dimensional vertex and edge
lines.  Its $H^1$ is zero.  Finite invariants preserve this
calculation, including orbits of paths.  This proves
\eqref{eq:w-g-eligible}.

Every $g$-rupture satisfies
\begin{equation}\label{eq:w-g-rupture-bound}
 N\ge2M.
\end{equation}
To prove this bound for the $g$-ruptures, choose $h=y$ and a transverse parameter
$x$.  For a reduced branch $B_i$ write $n_i$ for its multiplicity,
$r_i$ for its multiplicity in $g$, and
$\alpha_i=I(B_i,h)/n_i$ for its first contact.  At a first
separation ray $(p,q)$ on the path to $h$,
\[
 M=q,\qquad N=\sum_i r_i n_i\min(q,p\alpha_i).
\]
If $p>1$, a branch departing at that contact has $p\mid n_i$,
so the sum of $r_i n_i$ still present is at least two.  The
same conclusion holds for $p=1$ unless just one smooth reduced
branch remains.  That exception creates only the chain separating
two smooth branches and no $g$-rupture.  Otherwise the displayed
formula gives $N\ge2q$.  Subtrees off the $h$ path attach where
a singular, multiple, or several-branch collection departs;
the same inequality holds there and is preserved by addition
of parent differences $N-2M$.  Earlier subdivision components
have $g$-valence at most two.  This proves
\eqref{eq:w-g-rupture-bound} for exactly the vertices needed.

The eligible pair $(\chi_0,1)$ belongs to $Q_E$.  By
\eqref{eq:w-images} and \eqref{eq:w-g-rupture-bound},
\[
 B_\mu\ge(a-m/2)/e>9/2.
\]
A generator of $Q_E$ is saturated and has $\mu\ne1$, and
Lemma~\ref{lem:w-positive} gives strictly positive actual
support.  This contradicts Lemma~\ref{lem:w-nonconstant}.
Thus $H^1(E'_{\mathrm{actual}})_{\chi_0}=0$.

It remains to strengthen this to the whole page in
\eqref{eq:w-whole-page}.  Let $L^\circ$ be the binding complement.
The Wang sequence surjects from $H^1(L^\circ)$ onto the
$T_g^D$-invariant part of the page, and the binding Thom sequence
contains
\begin{equation}\label{eq:w-binding}
 H^1(L)_{\chi_0}\longrightarrow
 H^1(L^\circ)_{\chi_0}\longrightarrow
 H^0(\text{binding})_{\chi_0}(-1).
\end{equation}
The first term is zero by the exceptional assertion.  A nonzero
selected invariant page would therefore give a nonzero actual
binding character.  Above a branch of multiplicity $r$, its
normal inertia has order $D/\gcd(D,r)$ and acts trivially on
the binding.  A faithful character can occur only if $D\mid r$.
Writing $g=x^r v$, the normalized binding root is
$u=w/x^{r/D}$ with $u^D=v|_B$.  Its inherited chart character is
$\zeta^{-(m+\beta r)/D}$, including the corresponding exceptional
factors at a corner.  A binding invariant thus says exactly that
this root line is constant around the coarse puncture with its
full stabilizer action.
Lemma~\ref{lem:w-boundary} and its weak-rupture argument exclude
this unless $g$ is a power of one smooth branch; that case already
has zero page $H^1$.

Finally, on a nonzero simultaneous generalized
$(\chi_0,1)$ block, the nilpotent operator $T_g^D-1$ has a
nonzero kernel.  On that kernel $C_0^{e_0}=T_g^{-m}=1$.
Hence $C_0$ is semisimple there and its selected character is
still one.  Such a block would give the forbidden invariant
page.  The same proof applies to $\chi_0^{-1}$.
\end{proof}

\begin{proposition}\label{prop:w-leading-fibre}
Under the hypotheses of Theorem~\ref{thm:weighted},
$\Sat_d(F,0)$ implies
\begin{equation}\label{eq:w-SAT-fibre}
 H^j(\{G=1\},\C)_\theta=0
 \quad\text{for every }j\text{ and every }d\mid\ord\theta.
\end{equation}
All saturated actual local $H^2$ groups of the weighted blowup
also vanish, including $\mu=1$.
\end{proposition}

\begin{proof}
Fix a saturated $\chi_0$ of order $D$ dividing $m$.  Normalize
the cyclic cover $u^D=G$ on $\mathcal E$, where $u$ is a section
of $\OO_{\mathcal E}(m/D)$, and take its coarse normal surface
$X$.  It is finite over the coarse weighted projective plane.
Every deck-character summand of the direct image of $\OO_X$
is rank-one reflexive: normal surfaces are Cohen--Macaulay,
finite pushforward preserves the depth condition, and character
summands preserve it.  On a well-formed weighted projective
plane such sheaves are $\OO(t)$.  Their $H^1$ is zero, by the
graded local-cohomology calculation for the polynomial ring:
its depth is three, so the local-cohomology module of degree
two supported at the irrelevant ideal vanishes.  A
non-well-formed plane is regraded to its well-formed coarse
plane; the divisor class and the root linearization are carried
along.  Thus $H^1(X,\OO_X)=0$.  The analytic exponential
sequence, whose map on global constants $\C\to\C^\times$
is surjective on each proper connected component, gives
\begin{equation}\label{eq:w-normal-Hone}
 H^1(X,\Q)=0.
\end{equation}

For a projective equivariant resolution $\pi:Y\to X$, connected
fibres and the low-degree Leray sequence give
\[
 H^1(Y,\Q)\hookrightarrow
       \bigoplus_P H^1(\pi^{-1}(P),\Q).
\]
The selected part on the right vanishes by
Lemma~\ref{lem:w-normal-local}.  Outside $G$ only quotient
singularities of smooth sheets occur, and their resolutions
have rational trees.  Hence $H^1(Y)_{\chi_0}=0$.
The decomposition theorem for a resolution of a normal surface
adds only point-supported degree-two terms to its intersection
complex.  Thus $IH^1(X)_{\chi_0}=0$; duality and the inverse
character give $IH^3(X)_{\chi_0}=0$ as well.

Let $K_{\chi_0}$ be the full-support intersection complex
extending the initial root line, on the coarse plane.  Equivalently
it is the selected summand of the finite pushforward of $\IC_X$.
It follows that
\[
 \ch(\mathcal E,K_{\chi_0})
   =\dim IH^0(X)_{\chi_0}+\dim IH^2(X)_{\chi_0}
                         +\dim IH^4(X)_{\chi_0}\ge0.
\]
It is the unique full-support constituent of
$\mathcal P_{\chi_0,1}$.  Every curve constituent is nonconstant
by Lemma~\ref{lem:w-muone-constant} and has nonnegative Euler
characteristic; a point constituent has characteristic one.
The global nearby-cycle complex is zero.  Additivity therefore
forces $K_{\chi_0}$ to be acyclic, every occurring curve complex
to be acyclic, and the absence of point simples.  Normal-surface
intersection complexes have point stalks only in degrees
$-2,-1$; curve complexes only in degree $-1$.  Exact sequences
then show that every selected local degree-zero stalk of
$\mathcal P_{\chi_0,1}$ is zero.  This is the asserted actual
local $H^2$ vanishing.

To pass from the compact bulk to the entire open fibre we need
the actual boundary morphism.  Let
$j:U=\mathcal E\setminus C\hookrightarrow\mathcal E$.
This is affine: a Cartier multiple of the leading divisor has
the same complement.  Thus $Rj_*$ is perverse exact on
$\mathcal L_{\chi_0}[2]$.  Finite coarse pushforward is exact
as well.  Put
\[
 Q_{\chi_0}=Rj_*\mathcal L_{\chi_0}[2]/K_{\chi_0}.
\]
We verify the sheaf identity
\begin{equation}\label{eq:w-boundary-IC}
 Q_{\chi_0}=\bigoplus_{C_i}\IC_{C_i}(\mathcal L_i),
\end{equation}
where only the eligible $\mu=1$ lines occur.

At a point, the local twisted Wang sequence and
\eqref{eq:w-whole-page} give $R^2j_*\mathcal L_{\chi_0}=0$;
$R^1j_*\mathcal L_{\chi_0}$ is the selected connected-component
module $U_g=H^0(M_g)$.  The degree $-2$ stalk of $K_{\chi_0}$
is the same normal-component module as that of $Rj_*$, since
removing a divisor from a normal connected germ does not
disconnect it.  Its degree $-1$ stalk is the local exceptional
$H^1$, which is zero.  Consequently
$Q_{\chi_0}=(R^1j_*\mathcal L_{\chi_0})[1]$ as an ordinary
shifted sheaf.  This calculation also controls possible
unipotent terms: on a generalized block, $T_g^D-1$ has kernel
and cokernel with the same $C_0$-character, and the whole selected
block is zero by Lemma~\ref{lem:w-normal-local}.

There is a natural meridian-residue map from this sheaf to the
sum of the normalization extensions of the branch lines.
Its target stalk is $B_g=H^0(\partial M_g)$ in the selected
character.  Its source is $U_g$, and on a visible branch of
multiplicity $r$ it is
\begin{equation}\label{eq:w-residue-map}
 c\longmapsto(r/D)c.
\end{equation}
Indeed $w=x^{r/D}u$ gives
$d\log w=(r/D)d\log x+d\log u$.  The positive factors in
\eqref{eq:w-residue-map} form an invertible diagonal matrix
commuting with all finite actions.  The surface boundary
sequence injects $B_g/U_g$ into $H^1(M_g)^\vee$.  Equation
\eqref{eq:w-whole-page}, for the character and its inverse,
makes this quotient zero in the actual selected block.  Thus
the residue map is an isomorphism on every stalk, including
singular, multiple-branch and orbifold points.  This proves
\eqref{eq:w-boundary-IC}.

Every summand in \eqref{eq:w-boundary-IC} occurs generically in
$\mathcal P_{\chi_0,1}$ and is acyclic, as just proved.
The bulk is acyclic too, so $R\Gamma(U,\mathcal L_{\chi_0})=0$.
Finally $\{G=1\}$ is the actual $\mu_m$-cover of the weighted
projective complement stack.  Its selected cohomology is
exactly this complex, with the finite stabilizer invariants
retained on the coarse space.  All its eigenvalues have order
dividing $m$, and this proves \eqref{eq:w-SAT-fibre}.
\end{proof}

The open-part calculation in \S\ref{subsec:w-open} applies
\eqref{eq:w-SAT-fibre} to the coordinate fixed fibres of $G=1$.

\subsection{Character integrals on a normal surface}
\label{subsec:w-normal-receiver}

The $h$-unit charts will lead to an integral on a normal quotient
surface, with a differential form supported on its zero divisor.
The following precise version keeps that form.

\begin{lemma}\label{lem:w-normal-receiver}
Let $o$ be a rational point of a normal algebraic surface $X$ over
$\Bbbk\subset\C$. Let $h$ be a nonzero regular function with $h(o)=0$,
suppose $X\setminus h^{-1}(0)$ is smooth, and let $\eta$ be a rational
two-form with no zeros or poles there. For a good place and a tame
character $\lambda$ of order $D>1$, put
\[
 Z_{h,o,\eta}(\lambda,s)=
 \int_{\operatorname{red}^{-1}(\bar o)\cap X_{\rm reg}(K)}
             \lambda(\ac h)|h|^s\,|\eta|,
\]
where $\operatorname{red}$ is the reduction map of a fixed integral
model. If $\Sat_D(h,o)$ holds for the complex germ, then this
integral, and each coefficient with a specified value of $\ord h$,
is zero outside finitely many places. Zeros and poles of $\eta$
on $h^{-1}(0)$ are allowed. The same assertion holds at a closed
point, with its residue extension and descent data.
\end{lemma}

\begin{proof}
Take a minimal good resolution of the normal pair, with
exceptional multiplicities $N_i>0$, intersection numbers
$-b_i$, genera $g_i$, and valencies counting the strict
transform arrows. Valencies and sums count intersection edges,
including repeated edges. On each dead bamboo contract rational $(-1)$
components whose contraction preserves the normal-crossing pair.
All self-intersection numbers on the resulting dead bamboo, including
its leaf, satisfy $b_i\ge2$. The principal-divisor equations are
\begin{equation}\label{eq:w-principal}
 b_iN_i=\sum_{j\sim i}N_j.
\end{equation}
The Euler exponent of $i$ is $2-2g_i-\val(i)$.  Call a vertex
eligible if $D\mid N_i$.  There can be no eligible vertex with
negative Euler exponent.  Indeed choose one of maximal
multiplicity $B$.  A primitive $B$th root occurs in its factor
in the monodromy Euler product.  To cancel it there must be a
positive exponent, hence a rational leaf of multiplicity
divisible by $B$.  Follow its dead bamboo.  Along a minimal
dead bamboo the intermediate self-intersections have
$b_i\ge2$; \eqref{eq:w-principal} makes its multiplicities
strictly increasing positive multiples of the leaf multiplicity.
The other endpoint is a vertex of negative Euler exponent
with multiplicity greater than $B$.  If it ended at a strict
arrow without such a vertex, the whole connected graph would
be that chain and there would be no initially chosen negative
vertex. This contradicts maximality. The recurrence uses only
these dead bamboos and applies equally when the rest of the graph
contains cycles or positive-genus vertices.

The same argument excludes an eligible rational leaf.  Thus
every eligible vertex is rational bivalent.  A genus-one
valency-zero vertex cannot occur in the connected graph of a
nonzero principal divisor with a strict arrow.  If two adjacent
normal divisors are eligible, \eqref{eq:w-principal} propagates
eligibility along their bivalent chains.  Either it reaches
a forbidden vertex or the whole graph is a rational chain
between two eligible strict arrows.  The latter is also
excluded by the following $H^0$ calculation.
For a primitive $D$th root, its $R^0\psi$ line has trivial
meridians at every crossing of this chain.  It extends as a
constant one-dimensional line on each $\PP^1$, and the
attaching lines coincide by the single normalized root cover
of $h$.  The chain is a tree, so the lines glue to a nonzero
global section.  Proper nearby-cycle base change gives a
nonzero central $H^0$ of that character, contrary to
$\Sat_D(h,o)$.

Every remaining eligible component is therefore an isolated
\(\PP^1\) with two ineligible ends.  All other charts have a
nontrivial normal unit character and integrate to zero.
On an isolated eligible component the coefficient line has
nontrivial inertia at an end.  Lemma~\ref{lem:two-puncture}
makes its full Frobenius coefficient zero.  In local resolution
coordinates write
$\eta=v\prod y_i^{\nu_i-1}dy_1\wedge dy_2$.
The factors $q^{-\nu_i n_i}$ depend on the normal valuations
but not on the point of the open component; thus its zero
coefficient occurs before these factors are multiplied.
This proves vanishing with the given form, even when some
$\nu_i$ are nonpositive.  Work first in the half-plane where
the complete integral converges; equivalently the argument
can be applied one bounded valuation region at a time.
Nonsplit components or intersections cause no change: the
normal characters on residue extensions are composed with
surjective norm maps, and a zero geometric compact-support
complex has zero trace for every descent datum.  Strict open
arrows do not lie above the central tube.  If the pair was
already smooth with normal crossings, the same conclusion
is obtained directly by its normal unit averages (or by one
blowup).

Every valuation coefficient is a finite sum of the just
described zero coefficients.  Alternatively introduce the
variable $T^{\ord h}$ in an absolutely convergent half-plane;
uniqueness of its power series gives the same fixed-valuation
assertion.  All reductions use a fixed resolution and finitely
many root covers, so deleting finitely many primes suffices.
\end{proof}

\subsection{The complete unit tubes and all Fourier characters}
\label{subsec:w-hunit}

At an $h$-unit point the actual chart order $e$ divides $a$ and
$\gcd(m,e)=1$.  Absorb the harmless unit $h$ in the topological
calculation, but retain its residue constant in the integral.
Put $Y=\C^2/\mu_e$ and
\[
 h_0=g^e\in\OO_Y,
 \qquad eu+mv=1,\qquad \ell=a/e.
\]
The character of $g$ is faithful, so $Y\setminus h_0^{-1}(0)$
is smooth.  Its fibre $h_0=\varepsilon$ is identified with one
$g$-fibre, with all its connected components.  Its actual
monodromy is
\begin{equation}\label{eq:w-J}
 J=P(1/e)B^v,
 \qquad J^e=T_g,\qquad J^k=C.
\end{equation}
The last identity uses $vk\equiv-1\pmod e$.  This identifies
the root of $T_g$ determined by the chart action.

The original quotient torus has the invariant coordinate
\begin{equation}\label{eq:w-S}
 S=z g^v,\qquad R=z^e,\quad w=z^mg,
 \qquad S=R^u w^v,\quad
 R=S^e h_0^{-v},\quad w=S^m h_0^u.
\end{equation}
Thus on $g\ne0$ it is $\mathbb G_m\times(Y\setminus h_0^{-1}(0))$.
These are integer identities of invariant coordinate rings.
They describe every original $K$-point, including those whose
covering-chart lift requires a ramified extension.  At a nonvertex toric slice with nonzero
coordinate weights $(ep_1,ep_2)$, $\gcd(p_1,p_2)=1$, choose
integers $c_1,c_2$ with $p_1c_1+p_2c_2=1$.
The monomials $X_1^{c_1}X_2^{c_2}$ and $X_1^{p_2}X_2^{-p_1}$ give
the integral radial and tangent coordinates. Their exponent matrix
has determinant $-p_1c_1-p_2c_2=-1$, so they form a unimodular
lattice basis and give the cyclic normal slice used in \eqref{eq:w-S}.

On the cover,
the original form is $z^{W-1}dz\wedge dx\wedge dy$ up to a
nonzero constant.  If the determinant character of the plane
chart is $\delta$ modulo $e$, choose $\tau$ with
$m\tau\equiv\delta\pmod e$.  Then
$\eta=g^\tau dx\wedge dy$ descends to a rational form on $Y$
whose zeros and poles are supported on $h_0=0$.  Invariance of
the original form gives $W+\delta\equiv0\pmod e$, and hence
\begin{equation}\label{eq:w-hunit-form}
 \Omega=S^W h_0^\beta\frac{dS}{S}\wedge\eta,
 \qquad \beta=-(vW+\tau)/e\in\Z.
\end{equation}
For $n=\ord h_0$ and $r=\ord S$, the original radial condition
$\ord R>0$ is exactly
\begin{equation}\label{eq:w-hunit-domain}
 r\ge\lfloor vn/e\rfloor+1.
\end{equation}
The remaining coordinates range over the complete central
$Y$-tube.  For nonvertex slices the same statement holds after
the displayed unimodular change: the other fixed valuations
only alter integral cutoffs, and never the full unit variables.

In these coordinates the actual function is
\begin{equation}\label{eq:w-full-hunit}
 F=S^m h_0^u+H(y)S^a h_0^{-v\ell}.
\end{equation}
The ratio $H(y)/H(o)$ belongs to $1+\pp$ on the complete base
tube.  Exclude primes dividing $k$ and replace
$S$ by $S(H(y)/H(o))^{1/k}$.  This analytic principal-unit
change preserves every valuation and every cutoff.  Its base
derivatives disappear after wedging with $\eta$.  The function
is multiplied by a principal unit of tame character one and
absolute value one.  Thus $H(y)$ may be replaced by its actual
constant $c=H(o)$.

Set $b=(1+vk)/e$.  The identities
\begin{equation}\label{eq:w-covariance-numbers}
 mb+uk=\ell,\qquad ab-v\ell k=\ell
\end{equation}
show that $(h_0,S)\mapsto(t^k h_0,t^b S)$ multiplies the
function in \eqref{eq:w-full-hunit} by $t^\ell$.  Fix $n,r$,
write $h_0=\pi^n\tau_0$, and integrate over the complete unit
part of $S$.  Denote its angular and absolute-value kernel
by $K_{n,r}(\tau_0;s)$.  Equation
\eqref{eq:w-covariance-numbers} gives exactly
\begin{equation}\label{eq:w-covariance}
 K_{n,r}(t^k\tau_0;s)=\chi(t)^\ell K_{n,r}(\tau_0;s).
\end{equation}
It remains true on the balanced locus and on every deeper
cancellation locus.  Since raising principal units to the
$k$th power is bijective, this kernel is constant on their
cosets.  Its finite Fourier expansion on the residue units
can therefore contain only characters satisfying
\begin{equation}\label{eq:w-all-Fourier}
 \lambda^k=\chi^\ell.
\end{equation}

\begin{lemma}\label{lem:w-hunit-zero}
If the plane germ $g$ is not a power of one smooth branch,
the integral over the complete original $h$-unit tube is zero
for every tame $\chi$ with $\Sat_{\ord\chi}(F,0)$.
\end{lemma}

\begin{proof}
Let a character $\lambda$ satisfying \eqref{eq:w-all-Fourier}
have order $L$.  If an eigenvalue $\nu$ of $J$ on $H^1(M_g)$
has order divisible by $L$, write $n=\ord\nu$ and
$B=\ord(\nu^k)=n/\gcd(n,k)$.  Then
\[
 \frac{d}{\gcd(d,\ell)}=\ord(\lambda^k)\mid B,
 \qquad d\mid\ell B.
\]
The actual pair in Lemma~\ref{lem:w-transport} is
$(T_g,C)=(\nu^e,\nu^k)$ by \eqref{eq:w-J}.
Its maximal lifts have order $\ell B$, and at least four
exist by \eqref{eq:w-primitive-count}.  Choose one different
from $\nu^e$.  It is saturated and has $\mu\ne1$, contradicting
Lemma~\ref{lem:w-nonconstant}.  Thus every such $\lambda$
has saturated spectral absence on $H^1$ of the actual
$h_0$-fibre.  If $\lambda=1$, the same argument applies to
every $\nu$ and forces $H^1(M_g)=0$, which is the excluded
smooth-power case.

It remains to include $H^0$.  If a nontrivial $\lambda$ occurs
there, its order divides the number $b_0$ of components of
the fibre.  Actual monodromy permutes these components in a
single cycle, since the punctured total space of the normal
germ is connected.  If their $H^1$ is nonzero, the cyclic
companion matrix has characteristic polynomial
$\det(1-t^{b_0}J_0)$, where $J_0$ is the return on one
component.  A maximal lift of any eigenvalue of $J_0$ has
order divisible by $b_0$, hence by $L$.  This is forbidden
by the preceding paragraph.  Therefore an $H^0$ obstruction
also forces $H^1=0$, again a smooth power.  We have proved
the full central condition $\Sat_L(h_0,o)$ for every
occurring Fourier character; none is trivial.

Apply Lemma~\ref{lem:w-normal-receiver} with its actual form
$\eta$.  Each fixed-$n$ coefficient is zero.  On a fixed
pair $n,r$ the remaining factors in \eqref{eq:w-hunit-form}
are constant, and the cutoff \eqref{eq:w-hunit-domain} is
independent of angular components.  Substituting the finite
Fourier expansion from \eqref{eq:w-all-Fourier} therefore
makes each such original sector zero.  Sum in the convergence
half-plane and then use rational continuation.  This proves
the complete-tube assertion.
\end{proof}

\subsection{Smooth multiple curves: the original measure and two ends}
\label{subsec:w-curves}

We first justify the common-point cleanness needed to identify
the ends.  Suppose a saturated pair $(\lambda,\mu)$, with
$\mu\ne1$, gives a constant actual puncture line on a strict
$g$-branch at a common point.  This includes the formal
$\lambda=1$ line.  The single root cover
\eqref{eq:w-global-root} extends this full inertia along the
bivalent path.  It cannot end on $h$, whose character is
$\mu\ne1$.  It reaches an eligible rupture unless the pair
is already smooth transverse, when its puncture inertia is
$\mu$ and is not trivial.  At a rupture, a generator of
$Q_E$ is saturated and strictly supported by
Lemma~\ref{lem:w-positive}.  Proposition~\ref{prop:w-leading-fibre}
has now killed every actual saturated point $H^2$, including
$\mu=1$, so this is impossible.  To justify this last use
of positivity directly, $g+z^kh$ is reduced: a repeated
factor would divide its $z$-derivative $kz^{k-1}h$, contrary
to $\gcd(g,h)=1$.  Hence $z^m(g+z^kh)$ has connected Milnor
fibre.  In a nontrivial $\theta$ block its $H^0$ is zero and
its positive Euler multiplicity is
$\dim H^2-\dim H^1>0$, which entails nonzero $H^2$.
Thus the puncture line has nontrivial full inertia.

Let $C_i$ have multiplicity $r\ge2$, and suppose $Q_C$ admits
a saturated sector.  Choose its generator.  Its $\lambda$
has order $r$, and its $\mu$ has order
\[
 rA_C/\gcd(r,L_C)\ge A_C>9.
\]
It is a genuine layer and is acyclic by
Lemma~\ref{lem:w-nonconstant}.  Every nonsmooth or
multiple-branch $h$-unit point is a visible puncture, by the
boundary comparison in Lemma~\ref{lem:w-boundary}.
Every common point is visible by the preceding cleanness.
At a smooth $h$-unit orbifold point with full stabilizer
$eb$, the actual point lattice is an index-$b$ subgroup of
$Q_C$; the generator has nontrivial quotient inertia there.
Thus this one line sees all genuine ends and all relative
orbifold ends of the normalization.  There is at least one
common point because $H|_{C_i}$ has positive degree.
The Euler formula $2g-2+v=0$ for its acyclic intersection
complex gives
\begin{equation}\label{eq:w-two-ends}
 \overline C_i=\PP^1,\qquad
 C_i^\circ=\PP^1\setminus\{P_1,P_2\}.
\end{equation}
On $C_i^\circ$ the generic stabilizer is constant and all
normal coefficients are units.

Every actual genuine saturated layer is nonconstant by
Lemmas~\ref{lem:w-nonconstant} and
\ref{lem:w-muone-constant}.  It consequently has nontrivial
inertia at both points of \eqref{eq:w-two-ends}.  A formal
layer with $\lambda=1$, $\mu=\theta\ne1$ is also nonconstant:
at one of the nonempty set of $H$ points its inertia is
nontrivial by the just proved common-point cleanness.  On
the two-puncture curve it is therefore nontrivial at both
ends as well.  Lemma~\ref{lem:two-puncture} gives zero
compact-support cohomology for \emph{all} these coefficient
lines. The formal channels use these rank-one coefficient lines.

Here is the complete arithmetic calculation on this open
curve.  We first justify an exact normal form on the entire tube.
The units in $g=x^ru(x,y)$ and $h=v(x,y)$ need not initially be
independent of $x$.  Put $U(y)=u(0,y)$, $V(y)=v(0,y)$,
$b=u/U$, and $c=v/V$.  On the complete normal residue tube,
$b,c$ are principal units.  Outside the primes dividing $ar$,
the unique principal-unit roots define
\[
 z'=z c^{1/a},\qquad
 x'=x\bigl(bc^{-m/a}\bigr)^{1/r}.
\]
Direct substitution gives the exact identity
\[
 z^m(x^ru+z^kv)=(z')^m\bigl((x')^rU(y)+(z')^kV(y)\bigr).
\]
This map and its inverse are analytic on the complete tube,
preserve all valuations, and have unit Jacobian.  The units
$u,v,U,V$ are invariant under the generic chart stabilizer,
because $e\mid a$ and $e\mid m+\beta r$.  Hence the change is
equivariant. More explicitly, in the invariant coordinates
$R=z^e$ and $X=z^{-\beta}x$ the change is
\[
 R'=R c^{1/A_C},\qquad X'=X b^{1/r}c^{-L_C/(A_C r)}.
\]
These are defined over the original field and preserve its entire
integral valuation lattice, including sectors whose covering lift
is ramified.  Their Jacobian changes the absolute monomial density
only by a unit. Drop the prime marks and put $t=L_C-A_C$. Then
\begin{equation}\label{eq:w-open-function}
 F=U(y)R^{L_C}X^r+V(y)R^{A_C}.
\end{equation}
The full original valuation domain is
\[
 \rho=\ord R\ge1,\qquad \xi=\ord X\in\Z,\qquad
                 \xi+\beta\rho/e>0.
\]
These are invariant torus coordinates.  Thus arbitrary
integral $\rho,\xi$ in this domain, including the fractional
covering-chart sectors, are included.  With $B=(W+\beta)/e\in\Z$,
the original differential form is
\begin{equation}\label{eq:w-open-form}
 \Omega=\frac1e R^B X\,\frac{dR}{R}\wedge\frac{dX}{X}\wedge dy.
\end{equation}
For fixed valuations, two specified nonzero residue units,
and one specified tangent residue point, its measure is
$q^{-B\rho-\xi-3}$ at a good prime.  The factor $1/e$ in the
form has absolute value one.

If $t\rho+r\xi<0$, the sum of the two unit variables is
\begin{equation}\label{eq:w-low}
 (q-1)^2\one_{\chi^{L_C}=1}\one_{\chi^r=1}
       \chi(U)T^{L_C\rho+r\xi}.
\end{equation}
If $t\rho+r\xi>0$, it is
\begin{equation}\label{eq:w-high}
 (q-1)^2\one_{\chi^{A_C}=1}\chi(V)T^{A_C\rho}.
\end{equation}
The latter is the formal channel $(\lambda,\mu)=(1,\chi)$.
On the balanced locus both monomials have valuation $A_C\rho$.
The contribution before its Haar factor is $T^{A_C\rho}$ times
the residue sum
\begin{equation}\label{eq:w-balanced}
 (q-1)\sum_{\substack{\lambda^r=1\\
                          \lambda^t=\chi^{-A_C}}}
 \lambda(-U)(\chi\lambda^{-1})(V)
                      J(\lambda^{-1},\chi),
 \qquad J(\alpha,\beta)=\sum_{x\in\F_q}
                                \alpha(x)\beta(1-x).
\end{equation}
To verify its normalization, let $v=R^tX^r$ on residue
units.  The weighted count of its preimages is
$(q-1)\sum\lambda^{-1}(v)$ with the two displayed character
conditions.  Substitute $x=-Uv/V$ to obtain
\eqref{eq:w-balanced}.  All characters in this identity
are characters of the actual residue-field multiplicative
group. The two displayed constraints are the character
relations of the quotient lattice.

The balanced zeros lift to smooth normal residue tubes in
the logarithmic torus.  Indeed $et=\beta r-k$, and at a
prime not dividing $ek$ the vector $(t,r)$ cannot vanish
modulo the residue characteristic.  Hensel coordinates
then make $F$ a normal parameter times a unit.  Its full
deeper tube has zero nontrivial angular integral.  Thus
\eqref{eq:w-balanced} already includes the complete balanced
contribution after these zero tails are accounted for.

Under a frame change $R'=\alpha R$, $X'=\gamma X$ the units
change by $U'=\alpha^{-L_C}\gamma^{-r}U$ and
$V'=\alpha^{-A_C}V$.  The line factor in a balanced term
is unchanged, because
\[
 \chi^{-A_C}(\alpha)\lambda^{-t}(\alpha)
                         \lambda^{-r}(\gamma)=1.
\]
The low and high factors have the same property under
their displayed eligibility conditions.  Hence they glue
as the actual lines \eqref{eq:w-line} on $C_i^\circ$.
Their trace sums are zero by \eqref{eq:w-two-ends} and
Lemma~\ref{lem:two-puncture}.  All Haar weights in
\eqref{eq:w-open-form} are constant for a fixed valuation
pair, so this zero occurs before multiplying by the
weights or summing a geometric series.

At a smooth orbifold end the full point lattice imposes
the additional inertia relation.  Every one of the
coefficient lines just considered has nontrivial end
inertia, so its full radial unit average is zero there.
This makes every allowed integral valuation sector zero,
including those whose covering-chart lift is ramified.  If $Q_C$ has no
saturated sector, the same unit character equations have
no solution and every term is zero directly.  Finally,
components with $r=1$ are handled by the equivariant
normal change $x'=g+z^kh$ already described after
\eqref{eq:w-large}.  We have proved the complete
original smooth-curve contribution is zero.

\subsection{Common endpoints in the original quotient lattice}
\label{subsec:w-common-arithmetic}

We now verify the endpoint contribution coefficient by coefficient.
At a critical common point $h$ is smooth and coprime to $g$.  There
is no rupture $E$ for which $Q_E$ contains a saturated pair.  If
there were, its cyclic generator would have strictly positive
actual support by Lemma~\ref{lem:w-positive}, and hence nonzero
actual $H^2$, contrary to Proposition~\ref{prop:w-leading-fibre}.
This statement includes all generators, even ones with $\mu=1$.

On a resolution chart at a general point of $E$ the actual
invariants are $R=z^e$, $X=xz^{-\beta}$ and a tangent parameter.
The function has the form
\begin{equation}\label{eq:w-E-original}
 F=R^{p_E}X^N u+R^{q_E}X^M v.
\end{equation}
Here too the two units can be made tangent-only on the complete
original tube.  Let $u_0,v_0$ be their restrictions to the open
component and set $b=u/u_0$, $c=v/v_0$.  With
\[
 \Delta=p_EM-q_EN=-\frac{aN-mM}{e}\ne0,
\]
the principal-unit changes
\[
 R'=R b^{M/\Delta}c^{-N/\Delta},\qquad
 X'=X b^{-q_E/\Delta}c^{p_E/\Delta}
\]
satisfy, exactly,
\[
 R^{p_E}X^Nu+R^{q_E}X^Mv
 =(R')^{p_E}(X')^Nu_0+(R')^{q_E}(X')^Mv_0.
\]
Indeed the exponents of $b,c$ in the first new monomial are
$1,0$, and those in the second are $0,1$.  The determinant
primes are excluded once.  The map is an analytic bijection of
the original complete tube, with unit Jacobian and unchanged
valuation domain and absolute density.  We henceforth suppress
the primes and use $u,v$ for these tangent restrictions.
Let $\rho=\ord R$, $\xi=\ord X$, so that the original tube is
\[
 \rho\ge1,\qquad \xi\in\Z,\qquad \xi+\beta\rho/e>0.
\]
Write $\pi_{\rm pl}$ for the plane resolution and
$\nu_E=\ord_E(\operatorname{Jac}\pi_{\rm pl})+1$. In local
covering-plane coordinates $u_1,u_2$, its form is
\[
 \pi_{\rm pl}^*(du_1\wedge du_2)
       =\epsilon x^{\nu_E-1}dx\wedge dy,
       \qquad \epsilon\text{ a unit}.
\]
The pullback of the original three-form is therefore
\begin{equation}\label{eq:w-E-form}
 \begin{split}
 \Omega
 &=\epsilon z^W x^{\nu_E}
           \frac{dz}{z}\wedge\frac{dx}{x}\wedge dy\\
 &=\frac{\epsilon'}e R^{(W+\beta\nu_E)/e}X^{\nu_E}
           \frac{dR}{R}\wedge\frac{dX}{X}\wedge dy.
 \end{split}
\end{equation}
The exponent $(W+\beta\nu_E)/e$ is an integer. Indeed, the unit
coefficient is a semi-invariant nonzero at a point fixed by the
generic stabilizer, so its character is trivial; invariance of
$\Omega$ forces $e\mid W+\beta\nu_E$. At a retained place
$|\epsilon'/e|=1$. For fixed $\rho,\xi$, two specified nonzero
angular residues and one tangent residue point have measure
\begin{equation}\label{eq:w-E-measure}
 q^{-((W+\beta\nu_E)/e)\rho-\nu_E\xi-3}.
\end{equation}
Each logarithmic unit coordinate contributes $q^{-1}$, as does
the tangent residue ball.

Put
\[
 b_1=p_E\rho+N\xi,\qquad b_2=q_E\rho+M\xi.
\]
The complete angular coefficients, before multiplication by
\eqref{eq:w-E-measure}, are
\begin{equation}\label{eq:w-E-coefficients}
 \begin{aligned}
 b_1<b_2:\quad&
 (q-1)^2\chi(u)T^{b_1}
               \one_{\chi^{p_E}=1}\one_{\chi^N=1},\\
 b_2<b_1:\quad&
 (q-1)^2\chi(v)T^{b_2}
               \one_{\chi^{q_E}=1}\one_{\chi^M=1},\\
 b_1=b_2=b:\quad&
 (q-1)T^b
 \sum_{\substack{\lambda\mu=\chi\\
                  \lambda^N\mu^M=1\\
                  \lambda^{p_E}\mu^{q_E}=1}}
       \lambda(-u)\mu(v)J(\lambda^{-1},\chi).
 \end{aligned}
\end{equation}
For the last equality, set $\tau=R^{p_E-q_E}X^{N-M}$ on the
residue torus. Character orthogonality gives
\[
 \sum_{R^{p_E-q_E}X^{N-M}=\tau}\chi(R^{q_E}X^M)
 =(q-1)\sum_{\substack{
       \lambda^{p_E-q_E}=\chi^{-q_E}\\
       \lambda^{N-M}=\chi^{-M}}}\lambda^{-1}(\tau).
\]
Substitution $t=-u\tau/v$ in the remaining sum gives
\[
 \sum_{\tau\ne0}\lambda^{-1}(\tau)\chi(u\tau+v)
   =\lambda(-u)(\chi\lambda^{-1})(v)J(\lambda^{-1},\chi).
\]
Thus, with $\mu=\chi\lambda^{-1}$, every term has the coefficient
line $\mathcal L_\lambda(u)\otimes\mathcal L_\mu(v)$ and satisfies
\begin{equation}\label{eq:w-E-Fourier}
 \lambda\mu=\chi,\qquad
 \lambda^N\mu^M=1,\qquad
 \lambda^{p_E}\mu^{q_E}=1.
\end{equation}
The unequal cases are the pairs $(\chi,1)$ and $(1,\chi)$.
The scalar $\lambda(-1)J(\lambda^{-1},\chi)$ and the powers of
$q,T$ are independent of the tangent point. At a balanced residue
zero, the logarithmic derivative of the two-term sum is a nonzero
unit multiple of $(p_E-q_E,N-M)$. This vector is nonzero modulo
every retained residue characteristic, since
$Nq_E-Mp_E=(aN-mM)/e$ is a unit. A Hensel normal coordinate
therefore carries the complete deeper root tube onto a full
zero ball. Its nontrivial-character integral is zero.

Call a crossing eligible when both normal meridians and its
\emph{full} crossing stabilizer act trivially on the single
root line \eqref{eq:w-global-root}.  There are no eligible
crossings.  Starting from one, the principal-divisor equations
propagate eligibility through a bivalent chain.  A cyclic
stabilizer fixes the direction toward the unique $h$ arrow
and cannot exchange the two ends of such a chain.  It reaches
a rupture, which has just been excluded, or a strict arrow.
The $h$ arrow is ineligible if $\mu\ne1$.  At a strict $g$
arrow the resulting constant puncture line is excluded by
the common-point cleanness of \S\ref{subsec:w-curves} when
$\mu\ne1$, including $\lambda=1$.  If $\mu=1$, then
$\lambda=\chi\ne1$, the strict multiplicity is at least two,
and its actual line is nontrivial at both global ends by
\eqref{eq:w-two-ends}.  This also excludes the crossing.
An unbranched chain with no rupture and only a smooth
transverse pair is the already handled smooth-normal case.

Consider the remaining eligible components individually.
A bivalent component, away from its two ends, has coarse
free quotient $\mathbb G_m$.  Its actual coefficient line
cannot be constant, for then it would extend at an end
and give an eligible crossing.  Its compact-support
complex is therefore zero.  A leaf has covering open
part $\A^1$.  If its effective stabilizer is trivial,
its constant line would likewise extend to its attaching
point, again impossible.  If the effective stabilizer
is nontrivial, it has one interior fixed point.  Trivial
inertia there gives the same contradiction.  Nontrivial
inertia gives a nonconstant line on the free quotient
$\mathbb G_m$, with zero compact-support cohomology.
This accounts for the free part of the leaf.

At an interior fixed point of $E$, let the full stabilizer have
order $e_0$, and represent its normal and tangent characters by
$0\le\beta_0,\alpha_0<e_0$. The invariant torus coordinates are
\[
 R=z^{e_0},\qquad X=xz^{-\beta_0},\qquad Y=yz^{-\alpha_0}.
\]
For $\rho=\ord R$, $\xi=\ord X$, $\upsilon=\ord Y$, the original
domain is
\begin{equation}\label{eq:w-full-point-domain}
 \rho\ge1,\qquad
 \xi+\beta_0\rho/e_0>0,\qquad
 \upsilon+\alpha_0\rho/e_0>0,
 \qquad \rho,\xi,\upsilon\in\Z.
\end{equation}
Coordinate hyperplanes have measure zero. Put
\[
 p_0=\frac{m+\beta_0N}{e_0},\qquad
 q_0=\frac{a+\beta_0M}{e_0},\qquad
 \nu_0=\frac{W+\beta_0\nu_E+\alpha_0}{e_0}.
\]
The function and original form are
\begin{equation}\label{eq:w-interior-function-form}
 \begin{split}
 F&=uR^{p_0}X^N+vR^{q_0}X^M,\\
 \Omega&=\frac{\epsilon'}{e_0}R^{\nu_0}X^{\nu_E}Y
     \frac{dR}{R}\wedge\frac{dX}{X}\wedge\frac{dY}{Y}.
 \end{split}
\end{equation}
The unit coefficient of the form is a semi-invariant nonzero at
the fixed point. Its character is trivial, and invariance of
$\Omega$ gives $\nu_0\in\Z$. Three specified nonzero angular
residues in a fixed valuation sector have measure
\begin{equation}\label{eq:w-interior-measure}
 q^{-\nu_0\rho-\nu_E\xi-\upsilon-3}.
\end{equation}
Since $Nq_0-Mp_0=(aN-mM)/e_0\ne0$, the two-coordinate
principal-unit change above replaces $u,v$ by their values at
this point while keeping $Y$ fixed. Put
$b_1=p_0\rho+N\xi$ and $b_2=q_0\rho+M\xi$. The angular
coefficients are
\begin{equation}\label{eq:w-interior-coefficients}
 \begin{aligned}
 b_1<b_2:\quad&
 (q-1)^3\chi(u)T^{b_1}
                 \one_{\chi^{p_0}=1}\one_{\chi^N=1},\\
 b_2<b_1:\quad&
 (q-1)^3\chi(v)T^{b_2}
                 \one_{\chi^{q_0}=1}\one_{\chi^M=1},\\
 b_1=b_2=b:\quad&
 (q-1)^2T^b
 \sum_{\substack{\lambda\mu=\chi\\
                  \lambda^N\mu^M=1\\
                  \lambda^{p_0}\mu^{q_0}=1}}
     \lambda(-u)\mu(v)J(\lambda^{-1},\chi).
 \end{aligned}
\end{equation}
The extra factor $q-1$ relative to
\eqref{eq:w-E-coefficients} is the sum over the $Y$ unit.
Every term therefore requires the full radial relation
\begin{equation}\label{eq:w-fixed-inertia-average}
 \lambda^{p_0}\mu^{q_0}=1.
\end{equation}
The nontrivial fixed-point inertia established above makes this
relation fail. Hence every sector
\eqref{eq:w-full-point-domain} contributes zero.

At a crossing $P$ of two normal divisors $E_i,E_j$, use diagonal
normal characters $\beta_0,\alpha_0$ and the same invariant
coordinates. The direction toward the unique $h$ arrow is
preserved by the cyclic action, so each of the two branches is
preserved. Write
$\nu_i=\ord_{E_i}(\operatorname{Jac}\pi_{\rm pl})+1$ and
$\nu_j=\ord_{E_j}(\operatorname{Jac}\pi_{\rm pl})+1$;
a strict-transform branch has $\nu=1$. The formulas are
\begin{equation}\label{eq:w-crossing-function-form}
 \begin{split}
 p_0&=\frac{m+\beta_0N_i+\alpha_0N_j}{e_0},\qquad
 q_0=\frac{a+\beta_0M_i+\alpha_0M_j}{e_0},\\
 F&=uR^{p_0}X^{N_i}Y^{N_j}
       +vR^{q_0}X^{M_i}Y^{M_j},\\
 \nu_0&=\frac{W+\beta_0\nu_i+\alpha_0\nu_j}{e_0},\\
 \Omega&=\frac{\epsilon'}{e_0}R^{\nu_0}X^{\nu_i}Y^{\nu_j}
       \frac{dR}{R}\wedge\frac{dX}{X}\wedge\frac{dY}{Y}.
 \end{split}
\end{equation}
The same fixed-point invariance proves $\nu_0\in\Z$. The original
domain is \eqref{eq:w-full-point-domain}, and the measure for three
specified angular residues is
\begin{equation}\label{eq:w-crossing-measure}
 q^{-\nu_0\rho-\nu_i\xi-\nu_j\upsilon-3}.
\end{equation}

The exponent columns $(p_0,N_i,N_j)$ and $(q_0,M_i,M_j)$ have
rank two. If their normal entries were proportional,
$(N_i,N_j)=c(M_i,M_j)$, the exceptional direction would give
$c>1$, whereas proportional radial entries would require
$m=ca$. The latter contradicts $a>m$. A strict arrow gives
independent normal entries directly. Choose a nonzero two-by-two
minor, with columns $(\alpha_1,\alpha_2)$ and
$(\gamma_1,\gamma_2)$, and put
$\Delta_0=\alpha_1\gamma_2-\alpha_2\gamma_1$.
If $U,V$ are the corresponding two coordinates among $R,X,Y$,
the changes
\[
 \begin{split}
 U'&=U\,(u/u(P))^{\gamma_2/\Delta_0}
                  (v/v(P))^{-\alpha_2/\Delta_0},\\
 V'&=V\,(u/u(P))^{-\gamma_1/\Delta_0}
                  (v/v(P))^{\alpha_1/\Delta_0}
 \end{split}
\]
replace both units by $u(P),v(P)$ and keep the third coordinate
fixed. Multiplication of the exponents gives $(1,0)$ in the first
monomial and $(0,1)$ in the second. Excluding the prime divisors
of $\Delta_0$ makes these principal-unit roots analytic on the
whole tube, with unit Jacobian. All valuations and the absolute
density \eqref{eq:w-crossing-measure} are preserved.

Put
\[
 b_1=p_0\rho+N_i\xi+N_j\upsilon,\qquad
 b_2=q_0\rho+M_i\xi+M_j\upsilon.
\]
The complete crossing coefficients are
\begin{equation}\label{eq:w-crossing-coefficients}
 \begin{aligned}
 b_1<b_2:\quad&
 (q-1)^3\chi(u)T^{b_1}
   \one_{\chi^{p_0}=1}\one_{\chi^{N_i}=1}\one_{\chi^{N_j}=1},\\
 b_2<b_1:\quad&
 (q-1)^3\chi(v)T^{b_2}
   \one_{\chi^{q_0}=1}\one_{\chi^{M_i}=1}\one_{\chi^{M_j}=1},\\
 b_1=b_2=b:\quad&
 (q-1)^2T^b
 \sum_{\substack{\lambda\mu=\chi\\
   \lambda^{N_i}\mu^{M_i}=1,\ \lambda^{N_j}\mu^{M_j}=1\\
   \lambda^{p_0}\mu^{q_0}=1}}
     \lambda(-u)\mu(v)J(\lambda^{-1},\chi).
 \end{aligned}
\end{equation}
For the balanced coefficient, character orthogonality in the
ratio monomial divides the three independent unit sums by
$q-1$, giving $(q-1)^2$; the substitution used in
\eqref{eq:w-E-coefficients} gives the displayed Jacobi sum.
The selected minor also makes the logarithmic derivative at a
balanced zero nonzero. Its complete Hensel root tube has zero
nontrivial-character integral. All remaining terms require the
two normal relations and the full stabilizer relation, which
were excluded by the no-eligible-crossing argument.

Every free-component coefficient has zero compact-support
cohomology, and every fixed-point or crossing coefficient is zero
by these unit averages. Geometric vanishing gives zero Frobenius
trace under every descent datum, including permutations of
components or ends. The density factors
\eqref{eq:w-E-measure}, \eqref{eq:w-interior-measure} and
\eqref{eq:w-crossing-measure} depend only on the fixed valuations.
Summing over their original domains therefore proves zero for the
complete common-point contribution.

\subsection{The initial open part and the fixed binary fibres}
\label{subsec:w-open}

It remains to treat the part where the initial $G$ is a unit.
Write
\[
 T_G(x_1,x_2,x_3)
   =(e^{2\pi iw_1/m}x_1,e^{2\pi iw_2/m}x_2,
                                      e^{2\pi iw_3/m}x_3)
\]
for the weighted monodromy on $\{G=1\}$. The valuation sectors
involve its coordinate fixed loci. We compute their cohomology,
including the binary case.

We use a small fact about cyclic Euler modules.  If a
finite cyclic group of order $m$ acts on a complex
algebraic variety, its equivariant Euler characteristic
is a virtual sum
\begin{equation}\label{eq:w-Burnside}
 \sum_{s\mid m}a_s[\text{orbit of length }s].
\end{equation}
One obtains this expression by an equivariant
triangulation, or by adding the free orbit strata.
The multiplicity of a primitive $\ell$th character is
$n_\ell=\sum_{\ell\mid s}a_s$.  If $n_\ell=0$ for all
$d\mid\ell$, descending divisibility gives $a_s=0$ for
all $d\mid s$. Taking the fixed set of the $j$th power of a generator
retains exactly the orbits with $s\mid j$.  Its virtual
Euler module consequently has the same saturated
absence. This computation is in the cyclic Burnside group and
its representation ring. The cohomology of the fixed fibres
is computed next.

\begin{lemma}\label{lem:w-fixed-fibres}
Suppose \eqref{eq:w-SAT-fibre} holds, and let $I$ be a
proper coordinate subset which is the fixed set of a
power of the weighted monodromy on $\{G=1\}$.  At good
places put
\[
 S_I(\chi,q)=\sum_{u\in\F_q^I}\chi(G_I(u)),
 \qquad G_I=G|_{\{x_j=0:j\notin I\}}.
\]
For the relatively prime two-term singularity of the
theorem, $S_I(\chi,q)=0$ for every $\chi$ of order $d>1$.
The same conclusion holds in the earlier
case $F=G\cdot\text{unit}$ with $G$ isolated.
\end{lemma}

\begin{proof}
If $G_I=0$ there is nothing to prove.  For a one-variable
fixed set its fibre is zero-dimensional, so the virtual
absence supplied by \eqref{eq:w-Burnside} is absence in
actual cohomology.  The Kummer trace sum is zero.

Let $I$ contain two coordinates.  Write their weights
as $(ep_1,ep_2)$ with $\gcd(p_1,p_2)=1$.  Since the fixed set is
proper, $e>1$.  Since $G_I\ne0$, $e\mid m$.  Put
$M=m/e$, the primitive weighted degree.  If $d\nmid M$,
the change $(y,z)\mapsto(t^{p_1}y,t^{p_2}z)$ in the original
finite-field sum multiplies it by $\chi(t)^M$; choosing
a nontrivial value proves zero.  Hence assume $d\mid M$.

Over $\C$ factor the binary form as
\begin{equation}\label{eq:w-binary-factor}
 G_I=c\,y^\alpha z^\beta
              \prod_{j=1}^s(z^{p_1}-c_jy^{p_2})^{n_j},
 \qquad
 M=p_1\alpha+p_2\beta+p_1p_2\sum_jn_j,
\end{equation}
where the nonzero $c_j$ are distinct.  Its fibre has
the following exact cyclic Euler module:
\begin{equation}\label{eq:w-binary-Euler}
 -s[\text{orbit }M]
 +\one_{\alpha=0}[\text{orbit }M/p_2]
 +\one_{\beta=0}[\text{orbit }M/p_1].
\end{equation}
For the first term, quotient the nonzero-coordinate
torus by primitive weighted scaling.  Its base is
$\mathbb G_m$ with $s$ points removed, of Euler
characteristic $-s$, and its generic fibre has an
orbit of length $M$.  On $y=0$ the fibre is present
exactly when $\alpha=0$, and consists of a single
orbit of length $M/p_2$; the other axis gives the last
term.  This proves every term and its orbit order.

The primitive $M$ character must have Euler
multiplicity zero, by \eqref{eq:w-Burnside} and
$d\mid M$.  Equation \eqref{eq:w-binary-Euler} gives
\begin{equation}\label{eq:w-binary-equation}
 s=\one_{\alpha=0,\ p_2=1}+
                       \one_{\beta=0,\ p_1=1}.
\end{equation}
This forces the reduced support to be either one
smooth branch or two transverse smooth branches.
Here is the complete case check.  If $p_1,p_2>1$, then
$s=0$ and only the coordinate axes occur.  If
$p_1=1<p_2$, then $s=0$ when $\beta>0$, and $s=1$
when $\beta=0$.  In the latter case the change
$z'=z-c_1y^{p_2}$ preserves the weights and leaves
$c\,y^\alpha(z')^{n_1}$.  The case $p_2=1<p_1$ is
the symmetric one.  If $p_1=p_2=1$, equation
\eqref{eq:w-binary-equation} gives zero, one or
two noncoordinate factors according as two,
one or no axes already occur; there are exactly
two reduced lines in total.  A linear change of
the equal-weight coordinates makes them the
coordinate axes.

For a single smooth power the fibre is a finite
union of affine lines.  Its Euler module is its
actual $H^0$, so virtual saturated absence is
actual absence.  For the two-branch case write,
after the displayed weighted coordinate change,
\begin{equation}\label{eq:w-node}
 G_I=c\,U^rV^s,\qquad r,s>0,\qquad
 M=p_1r+p_2s.
\end{equation}
Its fibre is a union of $b=\gcd(r,s)$ copies of
$\C^\times$.  Its $H^0$ and $H^1$ are both the
regular permutation module of the $b$ components:
weighted monodromy permutes them cyclically and
acts by translations, hence trivially on $H^1$
of each component.  The only way virtual absence
can fail to be actual absence is therefore
\begin{equation}\label{eq:w-node-exception}
 d\mid b,\quad\text{equivalently}\quad d\mid r, s.
\end{equation}
This is the complete $H^0/H^1$ cancellation.

We exclude \eqref{eq:w-node-exception} geometrically.
Let $x_0$ be the remaining coordinate and let
$L=\{x_0=0\}\subset\mathcal E$.  Its two endpoint
orders in \eqref{eq:w-node} are at least two.
Primitivity of all three weights gives
$\gcd(w_0,e)=1$.  Since $\gcd(m,a)=1$ and $e\mid m$,
one has $e\nmid a$; consequently $H|_L=0$.
The normal powers occurring in $G$ are multiples
of $e$, so $dG=0$ at either endpoint of
\eqref{eq:w-node}.  Isolation forces the smallest
normal power of $H$ there to be one, with a
nonzero coefficient.  Thus locally $h=x_0$ times
a unit and is smooth.  In the case $F=G$ times
a unit, the already obtained $dG=0$ at a nonzero
weighted orbit directly contradicts isolation,
and no further argument is needed.

In the coprime two-term case we compute the
actual root line at the endpoints.  Choose a
primitive $d$th character $\chi_0$.  On the chart of the
endpoint $U=0,V\ne0$ the full group has order
$ep_2$.  The root $w^d=g$ has weight $-m/d$;
after normalization by $U^{r/d}$ its remaining
weight is
\begin{equation}\label{eq:w-node-inertia}
 -\frac{m-ep_1r}{d}=-\frac{ep_2s}{d}\equiv0\pmod{ep_2}.
\end{equation}
At the other endpoint the corresponding weight
is $-ep_1r/d\equiv0\pmod{ep_1}$.  The root line
on the punctured $h$-arrow is thus constant
with its full stabilizer. The weighted
coordinate changes used above preserve these
weights and hence this calculation.

The same normalized root cover propagates this
eligibility from the $h$-arrow along its
bivalent chain.  If it reaches a rupture,
$(\lambda,\mu)=(\chi_0,1)$ is a saturated
element of $Q_E$.  A cyclic generator has
strictly positive actual support by
Lemma~\ref{lem:w-positive}, contradicting the
actual local $H^2$ vanishing in
Proposition~\ref{prop:w-leading-fibre}.
If there is no rupture, the reduced local
pair is already two smooth transverse
branches.  Indeed any unresolved tangency
creates a dead direction and a separation
rupture, and a singular or several-branch
$g$ creates a rupture on its embedded
resolution.  Thus at each endpoint $g$ is
one smooth branch of multiplicity $r$ or
$s$, transverse to $L$.

Every global component of $G$ has positive
intersection with the positive-degree
coordinate line $L$, which is not a component
of $G$.  Its intersection is one of these
two endpoints, and its multiplicity is
therefore $r$ or $s$.  Equation
\eqref{eq:w-node-exception} makes every
global component multiplicity divisible
by $d$.  Hence $G=cP^d$ over $\C$.
The fibre $G=1$ then has a nonzero primitive
$d$th character in $H^0$, contradicting
\eqref{eq:w-SAT-fibre}.  This excludes
the sole virtual cancellation exception.

We have proved actual saturated cohomological
absence on each proper fixed fibre.  To
identify its arithmetic consequence, use
the finite cover
\[
 \{G_I=1\}\times\mathbb G_m\longrightarrow
                   \{G_I\ne0\},\qquad
 (u,t)\longmapsto(t^{p_1}u_1,t^{p_2}u_2),
\]
of group $\mu_M$.  The pullback of the
$\chi$-Kummer sheaf is constant in the
$\mathbb G_m$ factor when $d\mid M$;
the deck character on the other factor
is the selected $\chi$ character.
Its compact-support complex is zero by
the just proved actual absence, duality
and K\"unneth.  The trace formula gives
$S_I(\chi,q)=0$.  The same reasoning
handles the one-variable case.  All
geometric exclusions were over $\C$;
spreading the finite covers gives the
assertion even for nonsplit axes or
branches over the original residue field.
\end{proof}

We finish by computing the original open-part
partition.  Ignore coordinate hyperplanes, a
set of Haar measure zero.  For an original
point in $\pp^3$ put
\[
 \alpha=\min_i\frac{\ord x_i}{w_i}=n+t,
 \qquad n\in\Z_{\ge0},\quad0\le t<1,
 \qquad I_t=\{i:tw_i\in\Z\}.
\]
Only finitely many $t$ occur, with denominators
dividing one of the weights.  Write
$B_i=nw_i+\lceil tw_i\rceil$ and
$x_i=\pi^{B_i}y_i$.  The initial unit part
can occur only if $mt\in\Z$; its residue
condition is $G_{I_t}(\bar y_{I_t})\ne0$.
All other coordinates have strictly higher
weighted value, and $H$ has strictly higher
valuation because $a\alpha>m\alpha$.
The exact original contribution of this
sector is
\begin{equation}\label{eq:w-original-sector}
 q^{-nW-\sum_i\lceil tw_i\rceil}
 T^{nm+mt}\,q^{-|I_t|}S_{I_t}(\chi,q).
\end{equation}
The original origin cutoff allows $n\ge0$
for $t>0$ and $n\ge1$ for $t=0$.

If $d\nmid m$, the full weighted unit
action $y_i\mapsto u^{w_i}y_i$ makes
each sector zero by character
orthogonality.  If $d\mid m$ and
$I_t$ is proper, it is exactly the
coordinate fixed set of $T_G^{mt}$
on $\{G=1\}$, and
Lemma~\ref{lem:w-fixed-fibres} makes
\eqref{eq:w-original-sector} zero.
For $I_t$ equal to all coordinates,
use \eqref{eq:w-SAT-fibre} itself
and the same finite cover
$\{G=1\}\times\mathbb G_m\to\{G\ne0\}$
with weights $w_i$ and degree $m$.
Its selected compact-support complex
is zero, so the full trace sum is
zero as well.  In the preliminary
case $F=G\cdot\text{unit}$ the
whole-fibre condition is immediate
from the weighted homogeneous
Milnor fibration of $G$ and its
central spectral hypothesis.
This also completes that case.

\subsection{Assembly and uniformity in the character}

The preceding calculations form a partition
of the original origin ball, apart from
sets of measure zero.  The initial unit
sectors are \eqref{eq:w-original-sector}.
Above the leading divisor, a smooth
reduced branch has its direct normal
unit average; a nonsmooth $h$-unit
point has the complete-tube calculation
of Lemma~\ref{lem:w-hunit-zero};
the open smooth multiple curves and
their smooth orbifold ends are treated
in \S\ref{subsec:w-curves}; and
critical common endpoints, with all
their fixed-point and ramified sectors,
are treated in
\S\ref{subsec:w-common-arithmetic}.
Each zero was obtained on actual
invariant coordinates before its
valuation weights were summed.
Consequently $Z_{F,0}(\chi,s)=0$
for every tame character in the
theorem.

We check that the excluded set of
places is independent of the character.
Fix one embedded resolution of the
original polynomial $F$.  A nonzero
tame positive-contact coefficient
requires $d$ to divide one of its
finitely many positive multiplicities.
There are only finitely many such
$d$.  For each, the genuine root
covers, the groups $Q_C,Q_E$, the
normal covers, the discriminants and their algebraic
resolutions are a finite collection.
The extra Fourier orders in
\eqref{eq:w-all-Fourier} divide
$k\ell d$ and are finite in number.
Spread these data and the differential
forms over one ring of integers
with finitely many primes inverted.
Also exclude the finitely many
primes dividing the chart orders,
$k$, the integers $ar$ in the finitely many curve charts,
and the nonzero determinants
in the torus calculations.  Comparison,
tame base change and the trace formula
then apply to all the coefficient
complexes simultaneously.  If $d$
is outside the initial finite list,
the original resolution already
makes the integral zero.  Finally
Lemma~\ref{lem:wild}, applied to
that fixed original resolution,
kills every higher-conductor
character at the same remaining
places.  This proves
Theorem~\ref{thm:weighted}.

\begin{corollary}\label{cor:weighted-residual}
For the polynomials in
Theorem~\ref{thm:weighted}, the
all-point hypothesis $\Sat_d(F)$
implies, at almost all places,
\[
 Z_{F,\Phi}(\chi,s)=0
\]
for every residual function $\Phi$
supported on original residue
balls contained in
$\{\overline F=0\}$, and every
character $\chi$ of order $d>1$.
For an arbitrary residual function
the integral is entire; its only
remaining terms are the constant
unit-residue contributions.
\end{corollary}

\begin{proof}
The origin ball is covered by
Theorem~\ref{thm:weighted}.
Proposition~\ref{prop:nonzero}
covers the nonzero zero-fibre
balls under the all-point
hypothesis.  On a unit residue
ball, $|F|=1$ and the integral
is independent of $s$.
Summing the finitely many
residual values proves the
assertion.
\end{proof}

\begin{example}\label{ex:weighted-nonreduced}
Put
\[
 Q=x^2+y^3+z^6,\qquad
 G=Q^5,\qquad H=xy^{14}+z^{31},\qquad F=G+H.
\]
The primitive weights $(3,2,1)$ give $Q$ degree six and give
$G,H$ degrees $30,31$. These degrees are coprime. The unique
lowest ordinary-degree term of $G$ is $x^{10}$; all its other
terms have degree at least eleven. The two terms of $H$ have
ordinary degrees fifteen and thirty-one. Hence $\ord_0F=10$.

The derivatives are
\[
 \begin{aligned}
 F_x&=10xQ^4+y^{14},\\
 F_y&=15y^2Q^4+14xy^{13},\\
 F_z&=30z^5Q^4+31z^{30}.
 \end{aligned}
\]
Their weighted Euler identity is
\[
 \begin{aligned}
 3xF_x+2yF_y+zF_z
 &=30x^2Q^4+30y^3Q^4+30z^6Q^4\\
 &\quad +(3+28)xy^{14}+31z^{31}\\
 &=30Q^5+31H.
 \end{aligned}
\]
If $F(p)=0$ and $\nabla F(p)=0$, then
\[
 Q(p)^5+H(p)=0,\qquad 30Q(p)^5+31H(p)=0.
\]
Subtracting thirty times the first equation from the second gives
$H(p)=0$ and then $Q(p)=0$. Since $d(Q^5)=5Q^4dQ$ vanishes
there, the three critical equations reduce to
\[
 y^{14}=0,\qquad 14xy^{13}=0,\qquad 31z^{30}=0.
\]
Thus $y=z=0$ and $Q=x^2=0$, so $p=0$. The zero fibre is smooth
at every nonzero point.

The origin is also an isolated critical point of the function germ.
Otherwise a positive-dimensional irreducible analytic component
of its critical locus would pass through zero. The differential
of $F$ vanishes on its smooth locus, so $F$ is constant there
and, by continuity, is identically zero on that component.
This contradicts the preceding critical-zero calculation.
The displayed derivatives vanish at zero. Consequently $F$
satisfies the hypotheses of Theorem~\ref{thm:weighted}.

The compact Newton face selected by $(3,2,1)$ has face polynomial
$Q^5$. Choose $z_0\ne0$ with $z_0^6=-2$ and set $p=(1,1,z_0)$.
Then
\[
 Q(p)=1+1-2=0,\qquad
 \nabla(Q^5)(p)=5Q(p)^4\nabla Q(p)=0.
\]
The face is therefore degenerate in these coordinates, and the
weighted principal term has a nonisolated critical locus.
\end{example}

\section{From the origin to residual test functions}
\label{sec:nonzero}

For two terms of different degrees, the following reduction passes
from the origin integral to residual test functions. It applies to
ordinary degrees and to common positive weights.

\begin{proposition}\label{prop:nonzero}
Let $w_1,w_2,w_3$ be positive integers and let $G_m,H_a\in
\Bbbk[x_1,x_2,x_3]$ be nonzero weighted homogeneous polynomials of degrees
$1\le m<a$. Suppose that $f=G_m+H_a$ is smooth or has an isolated critical
point at the origin. Apart from the origin, every singular germ of
$f^{-1}(0)$ is either a transverse product of two smooth factors or
is analytically contact equivalent to
\begin{equation}\label{eq:Al-model}
 UV+c z^\ell,\qquad c\ne0,\quad \ell\ge2.
\end{equation}
If $G_m$ and $H_a$ are coprime, there are only finitely many such
nonzero singular points. If the origin integral is zero at almost all
places under $\Sat_d(f,0)$, then $f$ satisfies Denef's residual
holomorphy conjecture under $\Sat_d(f)$.
\end{proposition}

\begin{proof}
Let $E=\sum_iw_i x_i\partial_{x_i}$ be the weighted Euler vector
field. At a nonzero critical point $p$ of the zero fibre,
\[
 G_m(p)+H_a(p)=0,\qquad mG_m(p)+aH_a(p)=E(f)(p)=0.
\]
Since $m\ne a$, both $G_m(p)$ and $H_a(p)$ vanish. Their differentials
are opposite. They cannot both be zero. If they were zero, weighted
scaling would make their differentials zero at every point of the
orbit $t\cdot p=(t^{w_1}p_1,t^{w_2}p_2,t^{w_3}p_3)$, $t\ne0$.
This orbit approaches the origin and would contradict the assumed
isolation there.

First suppose that $G_m,H_a$ are coprime. The common zero set in the
weighted projective plane is finite: two effective divisors without
a common component on this projective surface have zero-dimensional
intersection. Near $p$, choose a smooth slice to the nonzero vector
field $E$, and use a scaling coordinate $t$ close to a nonzero value
$t_0$. The slice and scaling give analytic coordinates. Since
$dH_a(p)\ne0$ and $E(H_a)(p)=0$, the restriction of $H_a$ to the
slice has nonzero differential. Use it as the coordinate $U$ and
complete it to coordinates $(U,z)$. In these coordinates
\[
 f=t^m\bigl(g(U,z)+t^{a-m}U\bigr).
\]
Write $k=a-m$, $g(U,z)=g_0(z)+U b(U,z)$ and put
$V=t^k+b(U,z)$. The derivative with respect to $t$ is
$kt_0^{k-1}\ne0$, so this is an analytic coordinate change. Thus
\begin{equation}\label{eq:contact-normal}
 f=t^m\bigl(UV+g_0(z)\bigr).
\end{equation}
The series $g_0$ is not identically zero. Otherwise the two divisors
would have a common local branch on the slice and hence a common
irreducible algebraic component. Since the point is critical,
$\ord_0g_0=\ell\ge2$. A univariate change of coordinate gives
$g_0=c z^\ell$. Equation \eqref{eq:contact-normal} proves the stated
contact normal form.

There are only finitely many nonzero critical points. On each of the
finitely many common projective directions the condition is
$dg+t^k dU=0$. The two differentials do not both vanish, and this
equation fixes $t^k$, so it has finitely many solutions.

If $G_m,H_a$ have a common factor, isolation at the origin forces
$G_m\mid H_a$. To see this, write their greatest common divisor as
$A$, so that $f=A(B+C)$. If $\deg_w A<m$, both factors vanish at
the origin, and their intersection contains a curve of critical
points. Hence $\deg_w A=m$, as asserted. Write
$f=G_m(1+Q)$ with $Q$ of positive weighted degree $k$. The cone
$G_m=0$ is smooth away from the origin, again by isolation and
weighted scaling. At an intersection with $1+Q=0$,
\[
 E(G_m)=0,\qquad E(1+Q)=kQ=-k.
\]
The two differentials are independent. Their product is therefore
the transverse model $UV$. This applies along the possibly
positive-dimensional intersection.

We give the arithmetic details of the last assertion. In the coprime
case the finite reduced scheme of nonzero singular points spreads as
a finite \emph{etale} scheme after finitely many primes are removed.
Its distinct geometric points then have distinct reductions. A
rational singular residue point lifts uniquely to a point defined
over $K$, where the scaling coordinate can also be chosen.
At a lifted critical point $p$, choose $j$ with $p_j\ne0$ and
invert the finitely many places at which $w_jp_j$ is not a unit.
On its complete residue ball put
\[
 t=(x_j/p_j)^{1/w_j}\in1+\pp,
 \qquad s_i=t^{-w_i}x_i.
\]
The root is the principal-unit root. Then $s_j=p_j$, so the
remaining $s_i$ are coordinates on an algebraic slice. This is
an integral analytic bijection with unit Jacobian. The nonzero
slice derivative of $H_a$ makes $U=H_a|_{s_j=p_j}$ a Hensel
coordinate. Finally $\partial V/\partial t=k t^{k-1}$ is a unit
after excluding the primes dividing $k=a-m$.
Thus each of the changes used in the complex normal form exists
over $K$ on the complete original residue ball.
The slice coordinates, implicit coordinate $U$, and change to $V$
are integral analytic coordinates on the entire corresponding
residue ball after deletion of finitely many further places. Their
Jacobian determinants are units. This follows directly from the
implicit-function theorem with a unit derivative: the successive
coefficients are obtained by division by the same nonzero leading
Jacobian determinant. Invert this determinant and the finitely many
leading coefficients once. The resulting power series and inverses
converge on the complete residue ball.

For the univariate normalization write
$g_0=c z^\ell(1+z b_1(z))$. At primes not dividing $\ell c$,
the principal-unit $\ell$-th root gives the integral bijection
$z\mapsto z(1+zb_1(z))^{1/\ell}$, with unit Jacobian. A tame
character of the factor $t^m$ in \eqref{eq:contact-normal} is constant
on this ball. Thus the original integral equals a constant times the
integral of \eqref{eq:Al-model}, with its original Haar normalization.

The unit in this normal form is removed by the following complex
right equivalence. Put $P=UV+cz^\ell$ and
write the function as $B(U,V,z)P$, where $B(0)\ne0$. Choose local
complex roots of $B$. The analytic map
\[
 (U,V,z)\longmapsto
 (U B^{1/2},V B^{1/2},z B^{1/\ell})
\]
has an invertible linear part and its composite with $P$ is $BP$.
For its spectrum use $U=X+iY$, $V=X-iY$, so $UV=X^2+Y^2$.
The reduced $H^0$ of the Milnor fibre of each square is
one-dimensional with monodromy $-1$. The fibre of $cz^\ell$
consists of $\ell$ cyclically permuted points, so its reduced
$H^0$ has eigenvalues $e^{2\pi i j/\ell}$, $1\le j<\ell$.
Sebastiani--Thom, with its two degree shifts, puts the tensor
product in reduced $H^2$ of \eqref{eq:Al-model}; the two signs
multiply to one. All other reduced groups vanish, and
\[
 \det(1-tT_P\mid\widetilde H^2(M_P))
 =\prod_{j=1}^{\ell-1}(1-te^{2\pi i j/\ell})
 =\frac{1-t^\ell}{1-t}.
\]
In particular a primitive $\ell$-th root occurs. The condition
$\Sat_d(f)$ therefore gives
$d\nmid\ell$, or $\chi^\ell\ne1$. Choose $b\in\OO^\times$ with
$\chi(b)^\ell\ne1$. The substitution
\[
 (U,V,z)\longmapsto(b^\ell U,V,bz)
\]
preserves the complete origin ball and Haar measure and multiplies
$UV+cz^\ell$ by $b^\ell$. Its character integral must be zero.
For the transverse model $UV$, scaling $U$ proves the same result
for every nontrivial character.

The divisors in the common-factor case are algebraically transverse
away from the origin. Their finite collection of smooth charts
spreads with the same transversality after finitely many places are
removed. The $UV$ argument therefore applies uniformly, even along
their positive-dimensional intersection. Smooth zero points are
handled by using $f$ itself as one Hensel coordinate. There are no
additional singular reductions after shrinking the integral model:
this is the Jacobian criterion applied to the fixed finite-type
schemes and the stated open charts. Wild characters are handled by
Lemma~\ref{lem:wild} on a fixed resolution of the original $f$.

We have proved that every nonzero zero residue ball contributes zero.
The origin ball contributes zero by the hypothesis of the proposition,
since $\Sat_d(f)$ implies $\Sat_d(f,0)$. A residue ball on which
$\bar f\ne0$ contributes a constant in $s$. A residual function is a
finite linear combination of these original balls. Its zeta function
is consequently constant in $s$, and in particular entire.
\end{proof}

\begin{corollary}\label{cor:ordinary-residual}
Every ordinary two-term polynomial in Theorem~\ref{thm:ordinary}
satisfies Denef's residual holomorphy conjecture. Its origin integral
satisfies the stronger central vanishing assertion of that theorem.
\end{corollary}
\begin{proof}
Apply Proposition~\ref{prop:nonzero} with all three weights equal to one.
\end{proof}

\section{Plane graphs and their arithmetic coefficients}
\label{sec:plane-graphs}

We treat families with a smooth plane as coefficient space. Their
coefficients may have common components and arbitrary multiplicities.
A plane function means a regular function on a fixed smooth algebraic
surface over $\Bbbk$, considered in a fixed finite collection of
algebraic charts. The global spectral condition is imposed at every
point of the zero fibre. In a local assertion at an algebraic centre
$P$, it is imposed at every zero-fibre point in a sufficiently small
complex neighbourhood of $P$.

All assertions about integrals below concern complete original residue
balls. A residual weight is constant on such a ball, and therefore has
one common value on every part of the exceptional fibre above it. The
conclusions will be zero on zero residue balls and a constant in $s$ on
the full residual domain. Lemma~\ref{lem:wild} handles higher conductors;
until the final assembly of each theorem, characters are tame and
nontrivial.

Lemma~\ref{lem:plane-local-residual} below gives the local form of
Veys' residual plane theorem \cite[Theorem 3.1 and \S3.3]{Veys1993}
on these smooth charts, with their nonvanishing two-forms.

\subsection{The complete exceptional lattice}

Let $g,h$ be nonzero plane germs at a common zero $P$. Resolve the
reduced support of $gh$ by its geometric minimal embedded resolution.
For each exceptional component or strict arrow set
\[
 V_i=(N_i,M_i)=(\ord_{E_i}g,\ord_{E_i}h).
\]
Both entries are positive on the exceptional fibre above $P$; an arrow
can have one zero entry. Let $v_i$ be the valency, including arrows,
and, for an exceptional component, write $E_i^2=-\kappa_i$.
Principal divisors have zero intersection
with an exceptional curve, so
\begin{equation}\label{eq:plane-vector-recurrence}
 \kappa_i V_i=\sum_{j\sim i}V_j.
\end{equation}
The sum includes arrows. We call an exceptional vertex a rupture if
$v_i\ge3$, and a dead bamboo a chain from a rupture to an exceptional
leaf containing no arrow and no other rupture.
For a single plane function the same notation and every graph argument
below apply with $V_i=(N_i,0)$; the second coordinate can simply be
deleted from the principal-divisor equations.

\begin{lemma}[Dead bamboos and protected factors]
\label{lem:plane-protection}
For a dead bamboo with tip $L$ and first rupture $B$, there is an integer
$b\ge2$ such that $V_B=bV_L$. Equality $b=2$ means that the entire
bamboo consists of one $(-2)$-leaf. At most two dead bamboos meet a
rupture, and their determinants are coprime if there are two.

Fix a primitive nonnegative vector $(p,q)$ and write $V_B=s(p,q)$ for a
rupture in this direction. In the product
\begin{equation}\label{eq:plane-colored-product}
 \Delta(u,v)=\prod_{E_i\ \text{exceptional}}
       (1-u^{N_i}v^{M_i})^{v_i-2},
\end{equation}
the primitive factor $\Phi_s(u^pv^q)$ has positive exponent. If $s$ is
even, every other rupture group has nonnegative exponent at the
half-index $s/2$. The contribution of the selected group there is
\begin{equation}\label{eq:plane-half-deficit}
 v_B-2-\#\{\text{dead bamboos of determinant two at }B\}.
\end{equation}
Consequently a missing half-index can occur only when $v_B=3$ and
$B$ has one $(-2)$-leaf.
\end{lemma}

\begin{proof}
Write the bamboo from the node toward its tip as $C_1,\ldots,C_a$.
Every $\kappa_j\ge2$: a $(-1)$-curve in this arrow-free chain could be
contracted without destroying the embedded normal-crossing property.
For its negative intersection matrix the continuants satisfy
\[
 D_0=1,\quad D_1=\kappa_1,\quad
 D_j=\kappa_jD_{j-1}-D_{j-2}.
\]
Induction gives $D_j\ge j+1$. Solving
\eqref{eq:plane-vector-recurrence} on the chain, separately in each
coordinate, gives $V_B=D_aV_L$. Thus $b=D_a\ge2$, with $b=2$ precisely
when $a=1$ and $\kappa_1=2$.

Every centre needed in a minimal embedded resolution lies on a current
strict transform: the exceptional divisor alone has simple normal crossings (SNC). A
direction created by a later blowup and followed by that strict
transform eventually leads to an arrow. A dead direction from a
rupture must therefore be one of its directions toward older
exceptional curves. A newly created curve meets at most two older
curves, which proves the bound of two.

Let $Q$ be the negative intersection matrix of the entire exceptional
divisor. In the integral basis of total transforms of the exceptional
curves created at the successive point blowups its Gram matrix is the
identity. Hence $\det Q=1$. If two dead chains of determinants
$b_1,b_2$ meet $B$, elimination of the chains changes the diagonal at
$B$ by $a_1/b_1+a_2/b_2$, with integers $a_1,a_2$. Clearing
denominators in the determinant leaves expressions of the form
\[
 b_1b_2A-a_1b_2D-a_2b_1D.
\]
Every common divisor of $b_1,b_2$ divides $\det Q=1$. Thus they are
coprime; in particular they cannot both equal two.

Assign each exceptional leaf denominator in
\eqref{eq:plane-colored-product} to its first rupture. Bivalent
vertices have exponent zero. In the direction $W=u^pv^q$ a group is
\begin{equation}\label{eq:plane-node-group}
 \frac{(1-W^s)^{v_B-2}}{
         \prod_{L\ \text{assigned to} B}(1-W^{s/b_L})}.
\end{equation}
It has nonnegative cyclotomic exponents unless $v_B=3$ and two dead
bamboos meet $B$. There is at most one such rupture. Indeed, at its
birth both old directions are dead: their final parts contain no
strict branch and no other rupture. All strict branches continue
through the remaining direction. Every other rupture is born later
above that direction. It cannot again have two old dead directions,
since its backward direction contains the first rupture. Moreover
each later exceptional multiplicity is the sum of its parent
multiplicities and nonnegative strict-transform multiplicities.
The initial vector is therefore coordinatewise no larger than every
later rupture vector, by birth ancestry.

If this unique initial group belongs to the chosen direction, write
its scale as $s_*\le s$. Its negative indices divide both
$s_*/b_1$ and $s_*/b_2$, and hence divide
$s_*/(b_1b_2)<s_*/2\le s/2$. They cannot affect the indices $s$ and
$s/2$. Groups in different primitive directions cannot cancel:
in the unique factorization domain (UFD) of Laurent polynomials their irreducible binomial factors
$1-\xi u^pv^q$ are distinct. The selected group has positive exponent
at $s$, and at $s/2$ it loses one copy exactly for each determinant-two
bamboo. This proves the assertions.
\end{proof}

The normalization of \eqref{eq:plane-colored-product} matters. For at
least two reduced branches the multivariable Alexander product, after
the substitutions $t_j=u^{n_j}v^{h_j}$ using the actual branch
multiplicities, is a polynomial with constant term one
\cite[\S2.1, Proposition 1 and the following remarks]{CDGZ2003}.
For one reduced singular branch $b$, write
$g=\epsilon_g b^n$ and $h=\epsilon_h b^e$, where
$\epsilon_g,\epsilon_h$ are units. If $T_b$ denotes monodromy
on $H^1(M_b)$, the raw exceptional product is
\begin{equation}\label{eq:plane-one-branch-denominator}
 \frac{\Delta_b(u^nv^e)}{1-u^nv^e},
 \qquad \Delta_b(t)=\det(1-tT_b\mid H^1(M_b)).
\end{equation}
We retain this denominator below. A single smooth branch is treated
in a normal coordinate.

\begin{lemma}[Orders in a nonidentity norm]\label{lem:plane-orders}
Let $s,k\ge1$, $k\ge2$, and let $a$ be an integer. Among products of a
primitive $s$-th root and $\rho^a$, with $\rho^k=1$ and $\rho\ne1$,
the largest achievable order is
$\lcm(s,k/\gcd(k,a))$, with one exception:
\[
 k=2,\quad a\text{ odd},\quad s\equiv2\pmod4.
\]
In the exception it is $s/2$. A root of order $R$ has a $b$-th root
of exact order $bR$ for every $b\ge1$.
\end{lemma}

\begin{proof}
Work prime by prime in the cyclic group of roots of unity. If the
two primary orders are unequal, the larger order survives in their
product. If they are equal, choose the two primitive numerators so
that their sum is not divisible by the prime. This is possible at
every odd prime. At two, the product of two primitive factors of
the same primary order always loses that maximal two-power order.
If their common order is at least four, choose the multiplier with
a strictly smaller two-primary order instead; it can still be
nonidentity and the larger order then survives. If the common
order is two, avoiding the loss requires a multiplier with trivial
two-primary part. If the exponent
map $\mu_k\to\mu_{k/\gcd(k,a)}$ has nontrivial kernel, its image on
$\mu_k\setminus\{1\}$ includes the identity, and this obstruction
disappears. If its image has more than two elements one can instead
choose a multiplier avoiding the offending primary component.
The only forced loss is thus the displayed exception; multiplication
by $-1$ then removes the single factor of two. The choices at distinct
primes combine by the Chinese remainder theorem.

For the last assertion, write the given root as $\exp(2\pi i c/R)$,
$\gcd(c,R)=1$. A $b$-th root has numerator $c+jR$ and denominator
$bR$. Primes dividing $R$ never divide this numerator. For each
additional prime dividing $b$, choose $j$ to avoid its one prohibited
residue class. The Chinese remainder theorem supplies all choices
simultaneously.
\end{proof}

\subsection{Kummer coefficients}

For a pair of finite characters $(\lambda,\mu)$ call a component
eligible when $\lambda^{N_i}\mu^{M_i}=1$. Normal-unit integration
kills every stratum incident with a noneligible normal divisor. On
an eligible open curve the remaining coefficient is the actual
Kummer trace of the leading units of $g,h$. Its inertia at a boundary
component $j$ is $\lambda^{N_j}\mu^{M_j}$. Relation
\eqref{eq:plane-vector-recurrence} implies that an eligible vertex
cannot have exactly one noneligible neighbour. An isolated eligible
bivalent curve has two nontrivial inverse inertias and zero
compact-support cohomology by Lemma~\ref{lem:two-puncture}. Its
coefficient is zero with both valuations prescribed, before any
geometric series or discrepancy weight is applied.

\begin{lemma}[The complete quadratic pair]\label{lem:plane-dyadic}
Suppose an eligible component consists of a valency-three curve $B$
and its eligible $(-2)$-leaf $L$, with the two exterior neighbours
noneligible, and $V_B=2V_L$. Let $X,Y$ be formal variables recording
the two valuations. For a nonvanishing plane form $\omega$, put
$\nu_i-1=\ord_{E_i}(\pi^*\omega)$. Set
\[
 U=q^{-\nu_L}X^{N_L}Y^{M_L}.
\]
For the original plane Haar measure its entire contribution is
\begin{equation}\label{eq:plane-dyadic-full}
 q^{-2}C(q-1)\left[
 q\frac{U}{1-U}-\frac{qU^2}{1-qU^2}
 +(q-1)\frac{qU^3}{(1-U)(1-qU^2)}\right],
\end{equation}
where $C$ is one actual Frobenius scalar. If a selected linear parity
of $V_L$ is odd, the even part for that parity is identically zero.
\end{lemma}

\begin{proof}
Adjunction on $L$ gives
\[
 -2(\nu_L-1)+(\nu_B-1)=0,
 \qquad \nu_B=2\nu_L-1.
\]
Thus the normal geometric-series variable for $B$ is $qU^2$.
At $P=L\cap B$ use the same coordinates to write both functions.
Changing a normal frame multiplies its leading unit by powers killed
by eligibility. The extension fibres on $L$, on $B$, and at $P$ are
the same one-dimensional arithmetic representation. Denote its
Frobenius scalar by $C$.

Filling $P$ on $L$ extends the sheaf to a geometrically constant
sheaf on $\PP^1$. The trace on its open affine line is $qC$.
Filling $P$ on $B$ leaves a two-punctured rational curve with
nontrivial inverse inertias, whose whole compact-support complex is
zero. Removing $P$ therefore leaves trace $-C$. The crossing itself
has trace $C$. Consequently
\begin{equation}\label{eq:plane-three-traces}
 C_L=qC,\qquad C_B=-C,\qquad C_{LB}=C.
\end{equation}
The open strata have one factor $(q-1)$, the crossing has two, and
the common plane normalization is $q^{-2}$. These facts give
\eqref{eq:plane-dyadic-full}.

For the even projection, the leaf normal valuation must be even;
the $B$ valuation is unrestricted. The result is
\begin{equation}\label{eq:plane-dyadic-even}
 q^{-2}C(q-1)\left[
 \frac{qU^2}{1-U^2}-\frac{qU^2}{1-qU^2}
 +\frac{(q-1)qU^4}{(1-U^2)(1-qU^2)}\right]=0.
\end{equation}
The complete numerator after a common denominator is
\[
 qU^2-q^2U^4-qU^2+qU^4+(q^2-q)U^4=0.
\]
This proves the stated even subseries with both valuation variables.
\end{proof}

\begin{lemma}[A parity test on the full lattice]
\label{lem:plane-parity}
Let $C$ be a connected component of the graph of eligible exceptional
vertices in the specified region of a plane resolution, possibly after
sign-separating point blowups. Let $e_i$ be, modulo two,
either $N_i$ or $N_i-M_i$. Assume that every eligible rupture in $C$
has $e_B=0$ and a designated noneligible $(-2)$-leaf, that every
eligible strict arrow has even selected parity, and that an eligible
boundary of the region under consideration has already been excluded.
Suppose also that a nonrupture of $C$ with a noneligible neighbour
would be an isolated bivalent curve. Then every $e_i$ in every
component other than these isolated bivalent curves is zero.
\end{lemma}

\begin{proof}
On the \emph{complete} exceptional graph put $w_i=e_i$ for $i\in C$.
For each rupture $B\in C$ put
\[
 w_{L_B}=\sum_{j\in C,\ j\sim B}e_j\pmod2
\]
on its designated leaf. Put zero on every other outside vertex.
We check all rows of the complete negative intersection matrix $Q$.

At a nonrupture of $C$, there is no noneligible neighbour, since the
isolated bivalent case has been set aside. The principal-divisor
recurrence for $g$, or for $g/h$, is its row of $Qw=0$; arrow terms
are even. At a rupture, $w_B=0$, and the assigned leaf cancels the
sum of its eligible neighbours. At an assigned leaf the row is
$2w_L-w_B=0$. Finally an unassigned outside vertex can meet $C$ only
at a rupture, whose entry is zero; the excluded eligible boundary
prevents an omitted endpoint of the region. It cannot meet an
assigned leaf at any other point, because that leaf has valency one.
These are all rows, including the rows outside $C$.

Every added point blowup preserves unimodularity of the full
exceptional lattice, so $\det Q=1$ and $Q$ is invertible over
$\F_2$. Hence $w=0$. In particular every possible
remaining normal valuation expression has even selected parity.
\end{proof}

\subsection{Arithmetic descent}
\label{subsec:plane-descent}

Distinct conjugate exceptional curves are disjoint. They are born in
the same blowup stage over distinct conjugate centres, and subsequent
blowups cannot make their strict transforms intersect. A rational
point on an exceptional fibre therefore lies on Frobenius-fixed
components. At an SNC crossing containing an exceptional curve the
unique second component is fixed too. A contributing pair $(B,L)$
has a rational unique intersection, so the scalar $C$ in
\eqref{eq:plane-three-traces} is over the actual residue field. Its
two other punctures may be conjugate: the geometric vanishing in
Lemma~\ref{lem:two-puncture} still gives zero Frobenius trace.

There is a separate original SNC possibility: two conjugate strict
branches meeting without an exceptional component. At a good place
their splitting field is an unramified quadratic extension $K'/K$.
In one $K'$ coordinate $w$, viewed as two coordinates over $K$, the
original chart has
\begin{equation}\label{eq:plane-nonsplit-norm}
 g=\epsilon_g\Norm_{K'/K}(w)^N,\qquad
 h=\epsilon_h\Norm_{K'/K}(w)^M.
\end{equation}
Here $\epsilon_g,\epsilon_h$ are units. Galois invariance gives
the same multiplicities on the two branches.
On a fixed valuation shell the unit factor is constant and the
remaining character is
$(\lambda^N\mu^M)(\Norm\bar w)$. If it is nontrivial, its sum is
\[
 \sum_{a\in\F_{q^2}^{\times}}
  (\lambda^N\mu^M)(a^{q+1})
 =(q+1)\sum_{b\in\F_q^{\times}}(\lambda^N\mu^M)(b)=0.
\]
The norm is onto and every nonzero fibre has $q+1$ elements. The
$K$-domain and its Haar measure retain the coupled valuation
$\ord\Norm(w)=2\ord(w)$.
We shall verify nontriviality from neighbouring original transverse
spectra in each application.

\subsection{Residual integrals on a smooth surface}

\begin{lemma}[Residual plane integrals]\label{lem:plane-local-residual}
Let $X$ be a smooth algebraic surface over $\Bbbk$, let $f$
be a nonzero regular function on $X$, and let $\omega$ be a
nowhere-vanishing regular two-form on each of a fixed finite
collection of charts. Suppose that $\Sat_d(f)$ holds, $d>1$.
Outside a finite set of places depending on these algebraic
data and not on $d$ or the character,
\[
 \int_{\operatorname{red}^{-1}(\bar Q)}
       \chi(\ac f)|f|^s\,|\omega|=0
\]
for every zero residue point $\bar Q$ on a retained chart and every
character $\chi$ of order $d$; here $\operatorname{red}$ is its
reduction map. For a fixed algebraic centre $P\in f^{-1}(0)$, include its coordinates
in the coefficient field. On $\operatorname{red}^{-1}(\bar P)$ it
suffices to require $\Sat_d(f,Q)$ for every
$Q\in f^{-1}(0)\cap U$, where $U$ is a sufficiently small complex
neighbourhood of $P$.
\end{lemma}

\begin{proof}
Fix a minimal embedded resolution of the reduced divisor
$f=0$. Write $N_i=\ord_{E_i}f$ and
$\nu_i-1=\ord_{E_i}\pi^*\omega$. Spread the resolution, its
components, intersections and units over the integers with
finitely many primes inverted. First consider a geometric
exceptional fibre and a tame character $\chi$.

Call a component eligible when $d\mid N_i$. A strict
component is ineligible: at a neighbouring smooth point
its transverse function is a unit times $x^{N_i}$, and its
reduced $H^0$ contains every nontrivial $N_i$-th root.
An eligible rupture is impossible by the scalar case of
Lemma~\ref{lem:plane-protection}: the positive
$\Phi_{N_i}$ exponent in the local A'Campo quotient gives
an actual eigenvalue of exact order $N_i$.

An eligible exceptional leaf forces its neighbour to be
eligible by $\kappa_iN_i=\sum_{j\sim i}N_j$. Repeating
along its bamboo reaches a rupture or a strict component,
both already excluded. All eligible exceptional components
therefore have valency two. At a bivalent component the
same relation shows that one eligible neighbour forces the
other to be eligible. An eligible subgraph containing an
edge would consequently have no endpoint in the finite
resolution tree. Thus the eligible components are isolated
bivalent curves with two ineligible neighbours.

Normal-unit integration kills every stratum incident with
an ineligible component. On an eligible curve, the residual
coefficient is the Frobenius trace of a Kummer line on
$\mathbb P^1$ minus its two neighbouring intersection
points. The local inertias are $\chi^{N_{j_1}}$ and
$\chi^{N_{j_2}}$. They are nontrivial and inverse, because
$\kappa_iN_i=N_{j_1}+N_{j_2}$. The compactly supported
cohomology of this two-puncture line is zero. Hence its
trace is zero for each fixed normal valuation. Multiplying
by the radial Haar and Jacobian factors preserves this
zero. The remaining unit in $\pi^*\omega$ has absolute
value one, since $\omega$ is nowhere vanishing on the
original good integral chart.

A complete original residue ball includes the whole
exceptional fibre over its residue point. Its residual
weight is one constant on the whole punctured curve.
Smooth zero points and identity-SNC charts are handled
directly by normal-unit integration.

For descent, conjugate exceptional curves have disjoint
birth centres and do not meet. An original rational point
of the exceptional fibre therefore lies on a Frobenius-fixed
component. The vanishing compactly supported complex on a
fixed bivalent component gives trace zero even when its two
punctures are conjugate. At a conjugate strict-node chart
the normal character $\rho=\chi^N$ is nontrivial, where $N$ is
the common branch multiplicity. Its angular sum is
\[
 \sum_{u\in\mathbb F_{q^2}^{\times}}
 \rho(\operatorname{Norm}_{\mathbb F_{q^2}/\mathbb F_q}u)
 =(q+1)\sum_{v\in\mathbb F_q^\times}\rho(v)=0.
\]
This norm computation retains the original
two-dimensional residue ball and Haar measure.

Only character orders dividing one of the fixed positive
$N_i$ require a residual Kummer calculation. There are
finitely many such orders. Spread their covers together
with the fixed resolution and volume forms, and exclude
their finitely many bad places. All other tame orders
vanish by normal-unit integration. After also excluding
primes dividing the resolution multiplicities,
Lemma~\ref{lem:wild} handles every higher conductor.

For the local assertion, apply this calculation to the complete
exceptional fibre over $P$. The spectra used above are those at $P$
and at smooth points of the strict branches arbitrarily close to $P$;
they lie in $U$. The same finite resolution and covers give the stated
localization. The descent calculation applies at every completion
where the marked centre is rational.
\end{proof}

\section{Plane suspensions}
\label{sec:plane-quadratic}

\begin{theorem}\label{thm:plane-suspension}
Let $f\in \Bbbk[x,y]$, let $c\in \Bbbk^\times$, and let $k_0\ge2$. For the
nonzero polynomial $F=f+c z^{k_0}$, the condition $\Sat_d(F)$ implies,
outside one finite set of places independent of the character and its
conductor, zero integral on each complete original zero residue ball
for every character of order $d>1$. Thus every residual integral is
constant in $s$. At a fixed algebraic zero $P$ of $f$, the conclusion
on its plane residue ball times $\pp$ follows from the same spectral
condition at every zero-fibre point in a sufficiently small complex
neighbourhood of $(P,0)$.
\end{theorem}

The case $k_0\ge3$ is the plane suspension theorem of
Denef--Veys \cite[Theorem 3.1 and Corollary 3.4]{DenefVeys1995}.
We give its argument on complete product residue balls before
turning to the quadratic case.

We first treat constant $f$, for every $k_0\ge2$. If $f=0$,
the spectral condition for $cz^{k_0}$ implies
$\chi^{k_0}\ne1$, and normal-unit integration is zero.
If $f$ is a nonzero constant, exclude places where $f$,
$c$, or $k_0$ is not a unit. Every zero residue then has
$\bar z\ne0$, so $ck_0z^{k_0-1}$ is a unit; the $F$
coordinate carries the complete Hensel ball onto $\pp$
and gives zero. For nonconstant $f$, the same argument
treats balls with $\bar z\ne0$. It remains to consider
$D\times\pp$, where $D$ is a complete plane residue ball
with $\bar f=0$.

Fix a nontrivial additive character $\Psi:K\to\C^\times$ which
is trivial on $\OO$ and nontrivial on $\pi^{-1}\OO$.
Assume $k_0\ge3$ and first let $\chi$ be tame. Put
\[
 A(s,\rho)=
 \begin{cases}
 q^{s+1}-1,&\rho=1,\\
 1,&\rho\ne1.
 \end{cases}
\]
After excluding finitely many places, every nonzero
critical value of $f$ is a unit. Indeed, in characteristic
zero $f$ is constant on each irreducible component of its
critical locus, so there are finitely many algebraic
critical values. Invert their denominators and their
nonzero norms. Every critical point in $D$ then has
value zero. The only critical value of
$g(z)=cz^{k_0}$ is also zero.

For a compact open set $B$ write
\[
 E_{f,B}(\xi)=\int_B\Psi(\xi f(x))\,dx.
\]
The two characteristic functions $\mathbf1_D$ and
$\mathbf1_{\pp}$ are Schwartz--Bruhat functions, and
Fubini gives
\[
 E_{F,D\times\pp}(\xi)=
 E_{f,D}(\xi)E_{g,\pp}(\xi).
\]
The exponential-integral expansion with these weights
states that every pole of
$A(s,\rho)Z_{f,D}(\rho,s)$ occurs with a nonzero term
in the large-$|\xi|$ expansion of $E_{f,D}$; the same
holds for $g$ and $F$. Multiplication of the finite
expansions shows that every pole of
$A(s,\chi)Z_{F,D\times\pp}(\chi,s)$ is a sum of poles
of
\[
 A(s,\rho)Z_{f,D}(\rho,s),\qquad
 A(s,\sigma)Z_{g,\pp}(\sigma,s),\qquad
 \rho\sigma=\chi.
\]
This is the Schwartz--Bruhat argument of
\cite[\S\S2.3--2.5]{DenefVeys1995}, with these product
characteristic functions. In particular, the
trivial-character factor is $A(s,1)=q^{s+1}-1$.

Normal-unit integration computes the second factor:
\[
 Z_{g,\pp}(\sigma,s)=
 \begin{cases}
 0,&\sigma^{k_0}\ne1,\\[2mm]
 \displaystyle
 \sigma(c)(1-q^{-1})
 \frac{q^{-1-k_0s}}{1-q^{-1-k_0s}},
 &\sigma^{k_0}=1.
 \end{cases}
\]
Thus every contributing $\sigma$ has order
$d_2\mid k_0$. Since the residue characteristic does
not divide $k_0$, $\sigma$ is tame, and so is
$\rho=\chi\sigma^{-1}$. Put $d_1=\ord\rho$.

If $\rho\ne1$ and its factor has a pole,
Lemma~\ref{lem:plane-local-residual} implies the
existence of an actual base eigenvalue of order $R$
divisible by $d_1$. Since $R>1$, it occurs in reduced
Milnor cohomology.

If $\rho=1$ and its factor has a pole, $f$ has a
critical zero. In fact, if the zero fibre is smooth,
good reduction and the local coordinate $f$ give
\[
 Z_{f,D}(1,s)=q^{-1}(1-q^{-1})
             \frac{q^{-1-s}}{1-q^{-1-s}},
\]
and multiplication by $q^{s+1}-1$ is constant.
At a critical zero $P$, reduced Milnor cohomology is
nonzero. To verify this, let $\mu\ge2$ be the local
multiplicity and begin the resolution by blowing up
the point. Every one-divisor stratum lying over that
point has multiplicity at least $\mu$. Strict
transforms over the point meet the exceptional divisor
and give no one-divisor stratum. A'Campo's product therefore satisfies
\begin{equation}\label{eq:plane-critical-linear-term}
 \Zmon_{f,P}(t)=1+O(t^\mu).
\end{equation}
If reduced Milnor cohomology vanished, this determinant would be
$1-t$, a contradiction.
Choose an eigenvalue on this reduced cohomology and
let $R$ be its order. Here $d_1=1\mid R$.

Rational monodromy supplies all primitive conjugates of an
occurring eigenvalue in the same cohomological degree.
Thom--Sebastiani and Lemma~\ref{lem:plane-orders},
with $a=1$ and $k=k_0\ge3$, produce an actual
eigenvalue of $F$ of exact order
$\operatorname{lcm}(R,k_0)$. The nonzero coefficient
$c$ does not affect the complex spectrum. But
\[
 d=\ord(\rho\sigma)
 \mid\operatorname{lcm}(d_1,d_2)
 \mid\operatorname{lcm}(R,k_0),
\]
contrary to $\Sat_d(F)$. Hence
$Z_{F,D\times\pp}(\chi,s)$ has no poles.
Lemma~\ref{lem:entire-zero} makes it zero because
$F\in\pp$ on the whole product ball.
For a marked centre, use the local part of
Lemma~\ref{lem:plane-local-residual}; its eigenvalue witness lies
in the prescribed complex neighbourhood. At a smooth marked zero
the submersion formula above makes the corrected trivial-character
factor constant. At a critical marked zero the reduced eigenvalue
is chosen at that zero itself, so the Thom--Sebastiani contradiction
also lies in the prescribed neighbourhood. This proves the local
assertion. Lemma~\ref{lem:wild}, on one fixed
resolution of $F$, treats all higher conductors.

For the remainder of this section let $k_0=2$.

\subsection{Every character of order greater than two}

Let $\eta$ be the quadratic residue character and let
\[
 J(\alpha,\beta)=\sum_{a\in\F_q}\alpha(a)\beta(1-a),
\]
with every character extended by zero at zero. For $a=\pi^n u$,
$n\ge1$, and $\chi^2\ne1$, direct integration gives, with
$t=s+\tfrac12$,
\begin{equation}\label{eq:plane-quadratic-fibre}
 \int_{\pp}\chi(\ac(a+cz^2))|a+cz^2|^s\,dz
 =\begin{cases}
 q^{-1/2}\chi(\bar u)q^{-nt},&n\text{ odd},\\
 q^{-1}\eta(-\bar c)J(\eta,\chi)(\chi\eta)(\bar u)q^{-nt},
       &n\text{ even}.
 \end{cases}
\end{equation}
Here is the complete shell calculation. On $2\ord z<n$ the angular
average contains $\chi^2$, so is zero. If $n$ is odd, the remaining
ball has measure $q^{-(n+1)/2}$ and leading term $a$. If $n=2j$,
put $z=\pi^j w$. Every nonzero residue root of $u+cw^2$ has unit
derivative; the map $w\mapsto u+cw^2$ carries its entire Hensel ball
onto $\pp$ with unit Jacobian, and its character integral is zero.
The remaining contribution is
$q^{-j-1}q^{-ns}\sum_w\chi(u+cw^2)$. Counting square roots yields
\begin{align*}
 \sum_w\chi(u+cw^2)
 &=\sum_b(1+\eta(b/c))\chi(u+b)\\
 &=\eta(c)\sum_b\eta(b)\chi(u+b)\\
 &=\eta(-c)(\chi\eta)(u)J(\eta,\chi),
\end{align*}
which proves \eqref{eq:plane-quadratic-fibre} with the residue-unit
factor $\eta(c)$.

For a fixed original plane zero ball $D$ put
\[
 A_n(\rho)=\int_{D\cap\{\ord f=n\}}\rho(\ac f)\,dx\,dy,
 \quad E_\rho(t)=\sum_{n\ \text{even}}A_n(\rho)q^{-nt},\quad
 O_\rho(t)=\sum_{n\ \text{odd}}A_n(\rho)q^{-nt}.
\]
Fubini gives the exact identity
\begin{equation}\label{eq:plane-quadratic-transform}
 Z_{F,D\times\pp}(\chi,s)=
 q^{-1}\eta(-c)J(\eta,\chi)E_{\chi\eta}(s+\tfrac12)
 +q^{-1/2}O_\chi(s+\tfrac12).
\end{equation}

Thom--Sebastiani on reduced Milnor cohomology multiplies a base
eigenvalue by $-1$ \cite[\S1.2]{DenefVeys1995}. Its effect on an
exact order $r$ is
\begin{equation}\label{eq:plane-negative-order}
 \sigma(r)=\begin{cases}2r,&r\text{ odd},\\
 r/2,&r\equiv2\pmod4,\\r,&4\mid r.
 \end{cases}
\end{equation}
If $d$ is odd, $d\mid r$ would imply $d\mid\sigma(r)$; both orders
$d$ and $2d=\ord(\chi\eta)$ therefore satisfy base saturated
exclusion. If $4\mid d$, both character orders equal $d$, and the
same conclusion follows. Finally let $d=2b>2$, $b$ odd. If no base
eigenorder is divisible by $d$, an eigenorder divisible by $b$ would
either be even, contradicting that fact, or odd, contradicting
$d\nmid\sigma(r)$. Again the orders of $\chi$ and $\chi\eta$
satisfy base exclusion. In all these cases
Lemma~\ref{lem:plane-local-residual} gives $A_n(\chi)=A_n(\chi\eta)=0$
for every $n\ge1$.

The remaining case is $d=2b>2$ with $b$ odd and some base order
divisible by $d$. The original spectral condition excludes every
odd base order divisible by $b$ and every base order divisible by
$4b$. It also excludes a strict branch multiplicity divisible by
$b$: at a neighbouring smooth point that branch has transverse
function $x^r$, whose reduced $H^0$ contains a primitive $b$-th
root; suspension produces order $2b$. This explicitly treats
nonreduced branches.

Use the one-coordinate version of Lemma~\ref{lem:plane-protection},
with vectors $(N_i,0)$, on the minimal plane resolution of $f$.
The $H^0$ characteristic factor of $f$ is $1-t^e$, where $e$ is the
gcd of its strict multiplicities. Since $b\nmid e$, this factor
cannot interfere with any order divisible by $b$. Every rupture
multiplicity $N_B$ is an actual eigenorder by primitive protection.
If $b\mid N_B$, the two exclusions just obtained force
$N_B\equiv2\pmod4$. Its odd half $N_B/2$ is forbidden. Half-index
protection forces the valency-three configuration with one
$(-2)$-leaf $L$ described in \cite[Lemma 6.17]{AGGL2026}, with
\[
 N_B=2N_L,\qquad N_L\text{ odd},\qquad b\mid N_L,
 \qquad \nu_B=2\nu_L-1.
\]

For completeness, this describes the entire $b$-divisible graph.
A divisible leaf propagates divisibility toward a rupture. At a
divisible bivalent vertex one divisible neighbour forces the other
by \eqref{eq:plane-vector-recurrence}. At the displayed rupture,
the other two neighbours are either both divisible or both
nondivisible. If they were both divisible, follow a nonleaf
direction. Each subsequent bivalent vertex propagates, and each
subsequent rupture has its own leaf and propagates through its other
nonleaf direction. A finite tree cannot continue this path forever
or close a cycle; it must end at a strict arrow, which is impossible.
Thus the rupture and its leaf form an isolated pair. Every remaining
divisible component is one isolated bivalent curve.

For $\psi=\chi\eta$ of order $b$, isolated bivalent coefficients
vanish by Lemma~\ref{lem:two-puncture}; the even series of every pair
vanishes by \eqref{eq:plane-dyadic-even}, with $Y=1$ and $X=q^{-t}$.
Hence $E_\psi=0$. On a good resolution a nonzero normal coefficient
for $\chi$ requires $d\mid N_i$ for every positive normal exponent
involved. All such exponents are even, so their valuation sums are
even. Consequently $O_\chi=0$. For an original nonsplit strict node,
\eqref{eq:plane-nonsplit-norm} applies: the order-$b$ normal character
is nontrivial, and the order-$2b$ character either averages to zero
or has only even norm valuations. This proves
\eqref{eq:plane-quadratic-transform} is zero for every $d>2$.

\subsection{The quadratic character and the plane spectrum}

We give the plane spectral classification of
\cite[Lemma 6.15]{AGGL2026} with its calculation.
Assume now $d=2$. By \eqref{eq:plane-negative-order}, every
eigenvalue of the reduced Milnor cohomology of $f$ has order
$2\pmod4$. If its reduced support has $b>1$ branches, its $H^1$
has an eigenvalue one. Indeed the link complement has first Betti
number $b$; in the Wang sequence of its Milnor fibration the
invariants of $H^0$ of the fibre have dimension one, leaving a
nonzero invariant $H^1$ part when $b>1$. Thus there is one reduced
branch, and we can write $f=ug^r$ with $g$ reduced and irreducible.
The nontrivial $r$-th roots occur on reduced $H^0$ by cyclic
permutation of the $r$ components. If $r>2$, either an odd prime
divisor or a factor four gives an impermissible order. Hence
$r=1$ or $2$. If $r=2$ and $g$ is singular, any eigenvalue $\alpha$
on the nonzero $H^1(M_g)$ gives both roots $\beta,-\beta$ with
$\beta^2=\alpha$ for $g^2$. Their orders cannot both be
$2\pmod4$. The nonreduced possibility is therefore a double smooth
branch.

For a reduced singular branch let
\[
 1<\beta_0<\beta_1<\cdots<\beta_a,\quad
 e_j=\gcd(\beta_0,\ldots,\beta_j),\quad
 n_j=e_{j-1}/e_j\ge2,
 \qquad e_a=1
\]
be its minimal semigroup data. We record the entire calculation of
the characteristic polynomial, including the one-branch
normalization. The standard unique semigroup expansion
\cite[\S2.3]{CDGZ2003} is
\[
 S=\left\{a_0\beta_0+\sum_{j=1}^a a_j\beta_j:
        a_0\ge0, 0\le a_j<n_j\right\}.
\]
Thus, as formal power series,
\begin{align}
 \sum_{v\in S}t^v
 &=\left(\sum_{a_0\ge0}t^{a_0\beta_0}\right)
   \prod_{j=1}^a\left(\sum_{a_j=0}^{n_j-1}t^{a_j\beta_j}\right)
 \notag\\
 &=\frac1{1-t^{\beta_0}}
   \prod_{j=1}^a\frac{1-t^{n_j\beta_j}}{1-t^{\beta_j}}.
 \label{eq:plane-semigroup-series}
\end{align}
The one-branch identity \cite[\S2.1, Remark 2]{CDGZ2003} gives
\begin{equation}\label{eq:plane-semigroup-determinant}
 \det(1-tT_f\mid H^1(M_f))
 =\frac{(1-t)(1-t^{n_1\beta_1})}
        {(1-t^{\beta_0})(1-t^{\beta_1})}
   \prod_{j=2}^a\frac{1-t^{n_j\beta_j}}{1-t^{\beta_j}}.
\end{equation}
Here $T_f$ is monodromy on $H^1(M_f)$; the factor $1-t$
comes from the one-branch normalization.

Put $M_j=n_j\beta_j$. Each $M_j$ is an actual primitive eigenorder:
it exceeds $\beta_0,\beta_1$, its own denominator does not contain
it, and every quotient for $j\ge2$ is already a polynomial.
Therefore $v_2(M_j)=1$. If $j\ge2$ and $n_j>2$, the odd integer
$M_j/2$ exceeds $\beta_j$ and the two possible external denominator
orders. It survives in \eqref{eq:plane-semigroup-determinant}, a
contradiction. Hence $n_j=2$ and $\beta_j$ is odd for every $j\ge2$.
If $a\ge2$, then $e_1$ and $\beta_1$ are even, whereas
$v_2(n_1\beta_1)=1$ makes $n_1$ odd, at least three. Write
$\beta_0=n_1e_1$, $\beta_1=m_1e_1$, with $m_1>n_1$. The odd order
$M_1/2$ exceeds both $\beta_0$ and $\beta_1$ and again survives,
a contradiction. Thus $a=1$. Coprimality of $\beta_0,\beta_1$ and
the same half-product argument force $\beta_0=2$ and
$\beta_1=2n+1$. We have proved that the possibilities are a smooth
reduced branch, a double smooth branch, and a reduced $A_{2n}$
branch. In the singular cases the plane Hessian has rank one.

\subsection{Coordinates and Gaussian cancellation on the original ball}

At a good place choose integral linear coordinates with unit
determinant so that the coefficient $a$ of $y^2$ is a unit.
The equation
$f_y(x,h(x))=0$ has a unique integral analytic solution on the whole
$x\in\pp$ ball, because $f_{yy}(0)=2a$ is a unit. Taylor expansion
gives
\[
 f(x,h(x)+v)=b(x)+v^2A(x,v),\qquad A(0,0)=a.
\]
On the whole ball $A/a\in1+\pp$. Its unique principal-unit square
root defines $w=v(A/a)^{1/2}$, a bijection of the original $v$-ball
with unit Jacobian. Hence $f=b(x)+aw^2$. In the $A_{2n}$ case,
$b(x)=b_0x^rV(x)$ with $r=2n+1$, $b_0\ne0$, and $V(0)=1$.
After excluding primes dividing $r$ and $b_0$, the further change
$x'=xV(x)^{1/r}$ is a whole-ball bijection of unit Jacobian. It gives
\begin{equation}\label{eq:plane-quadratic-normal}
 F=aw^2+cz^2+b_0(x')^r,\qquad r\text{ odd}.
\end{equation}
For a double smooth branch $b\equiv0$; the identity follows after
complexification and hence over the coefficient-field series too.
There is then a passive $x$ variable. A smooth reduced branch is
handled directly by its submersion coordinate. All constants in
\eqref{eq:plane-quadratic-normal} remain in the original field.

These coordinate assertions are uniform. The isolated $A_{2n}$
points form a fixed finite algebraic scheme; after removing its
discriminant and collision primes, a rational residue point has a
unique lift over $K$. The smooth double-branch locus has a finite
cover by smooth algebraic normal-coordinate charts. Their unit
implicit derivatives and the finitely many nonzero leading
coefficients can all be inverted in one ring of integers.
Principal-unit $r$-th roots are integral when the residue
characteristic does not divide $r$; infinitely many formal-series
coefficients introduce no infinite set of denominators.

For the multiplicative Fourier calculation use the additive character
$\Psi$ fixed above, and let $\bar\Psi(a)=\Psi(\pi^{-1}\widetilde a)$,
where $\widetilde a\in\OO$ is any lift of $a\in\F_q$. For any
integral-valued analytic $P$ on the original ball $D$ define
\[
 E_P(\pi^{-M}u)=\int_D\Psi(\pi^{-M}uP(x))\,dx,
 \qquad V_n(P,\eta)=\int_{D\cap\{\ord P=n\}}\eta(\ac P)\,dx.
\]
Put $\tau=\sum_{a\ne0}\eta(a)\bar\Psi(a)$. Complex conjugation
and the substitution $a\mapsto-a$ give
$\overline\tau=\eta(-1)\tau$. Substituting $a=bt$ in its squared
absolute value gives
\begin{equation}\label{eq:plane-Gauss-norm}
\begin{aligned}
 |\tau|^2
 &=\sum_{t\in\F_q^\times}\eta(t)
       \sum_{b\in\F_q^\times}\bar\Psi\bigl(b(t-1)\bigr)\\
 &=(q-1)-\sum_{t\in\F_q^\times\setminus\{1\}}\eta(t)=q.
\end{aligned}
\end{equation}
Here the inner additive sum is $q-1$ for $t=1$ and $-1$
otherwise, and $\sum_{t\ne0}\eta(t)=0$. Consequently
$\tau^2=\eta(-1)q\ne0$. With \emph{additive} Haar measure on
$\OO^\times$, of mass $1-q^{-1}$, for every $M\ge1$ we have
\begin{equation}\label{eq:plane-exact-Fourier}
 \int_{\OO^\times}\eta(u)E_P(\pi^{-M}u)\,du
       =q^{-1}\tau V_{M-1}(P,\eta).
\end{equation}
To prove this, fix $P(x)=\pi^n v$ with $v$ a unit. If $M-n\le0$,
the additive character is trivial and the multiplicative unit
average is zero. If $M-n\ge2$, variation over principal units
annihilates the additive character. At $M-n=1$ the integral is
\[
 q^{-1}\sum_{a\ne0}\eta(a)\bar\Psi(av)
       =q^{-1}\tau\eta(v).
\]
The locus $P=0$ gives zero as well. Fubini proves
\eqref{eq:plane-exact-Fourier}, including its precise mass.

For $b,u\in\OO^\times$ set
$G_t(bu)=\int_\OO\Psi(\pi^{-t}bu x^2)\,dx$. Then
\[
 G_0=1,\qquad G_1=q^{-1}\eta(bu)\tau,
 \qquad G_t=q^{-1}G_{t-2}\quad(t\ge2).
\]
For $G_1$, the number of square roots of $y\in\F_q$ is
$1+\eta(y)$, so
\[
 qG_1=\sum_{x\in\F_q}\bar\Psi(\overline{bu}\,x^2)
 =\sum_{y\in\F_q}(1+\eta(y))\bar\Psi(\overline{bu}\,y)
 =\eta(bu)\tau.
\]
The unweighted additive sum is zero, and scaling by
$\overline{bu}$ gives the last equality.
For $t\ge2$, every nonzero residue class has unit derivative $2bu x$ and zero
additive integral; $x=\pi X$ gives the recurrence. Therefore
\[
 G_{2j}=q^{-j},\qquad
 G_{2j+1}=q^{-j-1}\eta(bu)\tau.
\]
For $Q=aw^2+cz^2$ put $\epsilon=\eta(-ac)$. Multiplication of the
two one-variable answers gives $q^{-t}\epsilon^t$ on $\OO^2$.
On the \emph{original} ball $\pp^2$, for every $M\ge2$,
\begin{equation}\label{eq:plane-Gaussian-original}
 E_{Q,\pp^2}(\pi^{-M}u)
 =q^{-2}q^{-(M-2)}\epsilon^{M-2}
 =q^{-M}\epsilon^M.
\end{equation}
This is independent of $u$ and includes nonsplit binary forms.
It is also \eqref{eq:certificate-Gauss-ball}; the appendix supplies
the exact finite computation alongside the general recurrence.

For $h(x)=b_0x^r$ on $\pp$, $r$ odd, every $V_n(h,\eta)$ is zero:
on a nonempty shell the unit character is $\eta(v)^r=\eta(v)$.
Equation~\eqref{eq:plane-exact-Fourier} makes every corresponding
unit Fourier coefficient of $E_h$ zero. On the original product
ball $E_{Q+h}=E_QE_h$. By
\eqref{eq:plane-Gaussian-original}, its quadratic Fourier
coefficient is zero for every $M\ge2$; applying
\eqref{eq:plane-exact-Fourier} again gives
\[
 V_n(Q+h,\eta)=0\quad\hbox{for every }n\ge1.
\]
The case $M=2$ gives $n=1$; every point of a zero residue ball
has positive valuation. For the double smooth branch take
$h=0$; its additive integral is the constant mass of the passive
variable, whose nontrivial multiplicative unit average is zero.
This proves the entire quadratic case and, with
Lemma~\ref{lem:wild}, Theorem~\ref{thm:plane-suspension}.

\section{A prefactored suspension and its comparison correction}
\label{sec:plane-prefactored-input}

For $z^m(f+cz^k)$ with $m\ge1$, a resolution of $f$ has a
comparison complex supported on $f=0$. On that support the function
is $cz^{m+k}$, which determines the correction to the Euler product.

\begin{proposition}\label{prop:plane-prefactored-input}
Let $f$ be a plane function, let $c\in\Bbbk^\times$, and let
$m,k\ge1$. If $G=z^m(f+cz^k)$ satisfies $\Sat_d(G)$, then
at all good places every complete zero residue ball has zero integral
for every character of order $d>1$. For a fixed algebraic centre $P$,
the assertion on its plane reduction ball times $\pp$ only requires
$\Sat_d(G,Q)$ for all zero-fibre points $Q$ in a sufficiently small
complex neighbourhood of $(P,0)$.
\end{proposition}

\begin{proof}
We first prove the nearby-cycle identity on a smooth complex
base $X$, fixing $b\in f^{-1}(0)$ with $f$ not the zero germ.
Write $a=m+k$. The superscript $(k)$ denotes the alternating
determinant formed with the $k$-th power of the monodromy operator. Put
$\widetilde\Zmon_f=\Zmon_f/(1-t)$ for reduced cohomology. We claim
\begin{equation}\label{eq:plane-prefactor-corrected}
 \Zmon_{G,(b,0)}(t)
 =\frac{1-t^a}{\Zmon_{f,b}^{(k)}(t^a)}
 =\bigl[\widetilde\Zmon_{f,b}^{(k)}(t^a)\bigr]^{-1}.
\end{equation}

Let $\pi:Y\to X$ be a resolution of $f$, let
$D=\pi^{-1}(b)$, and let
$C=\operatorname{Cone}(\Q_X\to R\pi_*\Q_Y)$. It is supported on
$H=f^{-1}(0)$. With $i:H\hookrightarrow X$ and $C_H=i^*C$,
recollement identifies it with $i_*C_H$.
Proper base change for $\pi\times\id$ gives the comparison triangle
\[
 \Q_{X\times\C}\longrightarrow
 R(\pi\times\id)_*\Q_{Y\times\C}\longrightarrow
 C\boxtimes\Q_\C\xrightarrow{+1}.
\]
On $H\times\C$ the function is $cz^a$. For any constructible
complex $A$ on $H$,
\[
 \psi_{cz^a}(A\boxtimes\Q_\C)=A\otimes\Q[\mu_a].
\]
Indeed, on the universal cover of the punctured target the equation
$cz^a=e^\tau$ has $a$ branches, each a product with a contractible
left half-plane in $\tau$. Shrinking the neighbourhood in $H$
gives $a$ copies of each stalk of $A$; a target turn cyclically
permutes these copies. Thus the correction at $(b,0)$ is exactly
$C_b\otimes\Q[\mu_a]$, and
$\ch(C_b)=\ch(D)-1$. Taking alternating determinants gives
\begin{equation}\label{eq:plane-comparison-cone}
 \Zmon\bigl(R\Gamma(D,\psi_{G\circ(\pi\times\id)}\Q)\bigr)
 =\Zmon_{G,(b,0)}(t)(1-t^a)^{\ch(D)-1}.
\end{equation}

We compute the left side explicitly, using the local models also
appearing in \cite[\S3.1]{GLM1997}. For one positive exponent,
$P=z^m(y^N+z^k)$ has weights $(k,N)$ and degree $aN$.
Its monodromy $T_P$ is
$(y,z)\mapsto(e^{2\pi i k/(aN)}y,e^{2\pi i/a}z)$.
Since $z\ne0$ on $P=1$, projection to $z\in\C^\times$ is an
$N$-sheeted cover with $a$ exceptional fibres of one point. Its
Euler characteristic is $-a(N-1)$. With $L=aN/\gcd(N,k)$,
the fixed-locus Lefschetz numbers are
\[
 \Lambda(T_P^j)=a\one_{a\mid j}-aN\one_{L\mid j},
\]
so its alternating monodromy determinant is
$(1-t^a)/(1-t^L)^{\gcd(N,k)}$.
For $r\ge2$ positive exponents the model is
$P=z^m(y_1^{N_1}\cdots y_r^{N_r}+z^k)$. A nonzero product fibre
is a finite union of $(\C^\times)^{r-1}$, with Euler number zero;
each of the $a$ zero-product fibres has Euler number one.
Give every $y_i$ weight $k$ and $z$ weight $\sum N_i$.
For each monodromy power fixing $z$, either the full fibre is fixed
or all $y_i$ are zero; both fixed loci have Euler number $a$.
Thus $\Lambda(T_P^j)=a\one_{a\mid j}$ and the local factor is
$1-t^a$.

Every stratum of $D$ therefore contributes $1-t^a$ once per Euler
characteristic, and a one-divisor stratum $S_i$ contributes the
additional denominator
$(1-t^{aN_i/\gcd(N_i,k)})^{\gcd(N_i,k)\ch(S_i)}$.
A'Campo's formula for $f$ identifies that denominator with
$\Zmon_{f,b}^{(k)}(t^a)$. The factor $(1-t^a)^{\ch(D)}$
and \eqref{eq:plane-comparison-cone} cancel exactly as in
\eqref{eq:plane-prefactor-corrected}.

The reduced vanishing-cycle complex
$\phi_f\Q_X[\dim X-1]$ is perverse. If a reduced eigenorder $r$
occurs, take its rational primitive-$R$ primary block for $T_f^k$,
where $R=r/\gcd(r,k)$. Generalized primary decomposition is made
inside the finite-length perverse category. This nonzero block,
on a smooth dense part of a maximal support component arbitrarily
near the original point, is a nonzero local system in one shift.
Consequently its alternating determinant has a nonzero
$\Phi_R$ exponent at such a point. For a primitive $aR$-th root
$\xi$, $\xi^a$ has exact order $R$, so
\[
 \Phi_{aR}(t)\mid\Phi_S(t^a)\quad\Longleftrightarrow\quad S=R.
\]
The roots are simple, so no other primary block cancels it in
\eqref{eq:plane-prefactor-corrected}. Thus $aR$ is an actual order
for $G$ at a neighbouring point. This argument includes $R=1$:
the primitive-one block of reduced vanishing cycles is included.
This is the support-generic argument for monodromy detection; compare
\cite[Lemma 4.6]{Denef1993}.

Equation~\eqref{eq:plane-critical-linear-term} shows that a critical
base zero has nonzero reduced Milnor cohomology. Thus it produces a
reduced eigenorder and hence an eigenorder of $G$ divisible by $a$.
If all reduced vanishing-cycle stalks vanish, the zero fibre is smooth
and reduced.

We now return to the original arithmetic domain. At a generic
$z=0$, $f\ne0$ point, the transverse type is $z^m$; hence
$\chi^m\ne1$. If the base has a critical zero, the preceding
paragraph gives $\chi^a\ne1$. For any residue-field character
$\lambda$ satisfying $\lambda^k=\chi^a$, its order $r$ is then
greater than one. If $r$ divided a base eigenorder $N$, the identity
\[
 \frac d{\gcd(d,a)}=\frac r{\gcd(r,k)}
       \ \Bigm|\ \frac N{\gcd(N,k)}
\]
would imply $d\mid aN/\gcd(N,k)$, an actual neighbouring $G$
order by the primary-block argument. Thus every such $\lambda$
satisfies saturated exclusion for $f$.
Lemma~\ref{lem:plane-local-residual} gives zero for each of its
positive valuation coefficients.

For fixed $\ord z=j\ge1$ and $\ord f=n$, the region $n<kj$
has a $\chi^m$ unit average and is zero; the region $n>kj$ has a
$\chi^a$ average and is zero. At $n=kj$, after removing the
constant $q$ and $T$ factors, the complete unit sum is
\[
 S(u)=\sum_{w\ne0}\chi\bigl(w^m(u+cw^k)\bigr).
\]
Its exact Fourier expansion is
\begin{equation}\label{eq:plane-prefactor-Fourier}
 S(u)=\sum_{\lambda^k=\chi^a}
       \chi(c)\lambda^{-1}(-c)J(\lambda^{-1},\chi)\lambda(u).
\end{equation}
To check the coefficient, multiply by $\lambda^{-1}(u)$, sum over
$u\ne0$, divide by $q-1$, and substitute $u=-cw^k t$.
The $w$ sum is $q-1$ precisely when
$\chi^a\lambda^{-k}=1$, and zero otherwise; the $t$ sum is the
displayed Jacobi sum. A balanced nonzero root has derivative
$kc w^{a-1}$, a unit. The \emph{whole} polynomial on that unit
ball is an actual Hensel coordinate, so its entire root tail is
zero. Every remaining term of
\eqref{eq:plane-prefactor-Fourier} is a base valuation coefficient
already proved zero.

If the base zero fibre is smooth and reduced, use the coordinate
$y=f+cz^k$ directly. The function is $z^m y$, and integration in
the full $y$ ball gives zero.
If $f$ is a nonzero constant, the $z=0$ ball is killed by
$\chi^m$, and every nonzero-$z$ zero is smooth. If $f=0$, the
function is $cz^a$ and saturated exclusion gives $\chi^a\ne1$.
On any unit-$z$ zero ball for a general $f$, differentiation on
$f+cz^k=0$ gives $\partial G/\partial z=kc z^{a-1}$, a unit at
good places. For a marked plane centre, a smooth base zero uses
the coordinate $y'=f+cz^k$ above. At a critical marked zero,
choose the reduced vanishing-cycle support germ at that point;
its generic support points can be taken inside the prescribed
complex neighbourhood. The spectral witnesses and the local
part of Lemma~\ref{lem:plane-local-residual} therefore use only
that neighbourhood. This completes all tame zero balls. One fixed
resolution and Lemma~\ref{lem:wild} complete the proof.
\end{proof}

\begin{lemma}[Uniform unit coefficients]\label{lem:plane-unit-uniformity}
Fix a plane function $f$ and the integer exponents. Suppose the fixed
complex model $f+z^k$, with $k\ge2$, satisfies $\Sat_d$, respectively
that $z^m(f+z^k)$, with $m,k\ge1$, satisfies $\Sat_d$.
Outside one finite set of places depending on these fixed data,
the corresponding tame zero-ball conclusion holds for
$f+cz^k$, respectively $z^m(f+cz^k)$, simultaneously for every
$c\in\OO^\times$ and every tame character of order $d>1$.
The same statement holds on a marked reduction ball under the
local spectral condition stated above for the fixed complex model.
These assertions also hold over a fixed algebraic open subset
$W\subset\A^2_{\Bbbk}$. In this form the spectral conditions are
imposed at the zero-fibre points over $W(\C)$, and the arithmetic
conclusion concerns complete original residue balls whose plane
reduction belongs to a fixed spread of $W$. The exceptional set
may also depend on $W$.
\end{lemma}

\begin{proof}
For a nonzero complex coefficient $c$, the change $z'=c^{1/k}z$
identifies $f+cz^k$ with $f+z'^k$, and gives
\[
 z^m(f+cz^k)=c^{-m/k}z'^m(f+z'^k).
\]
A nonzero constant multiple has the same local monodromy. Thus the
spectral hypothesis is expressed by the fixed model with coefficient
one, while the arithmetic coefficient can be any unit of $K$.

In the arithmetic calculation the resolution graphs and multiplicities
come from the fixed base data. For $k\ge3$, the coefficient enters the
monomial integral only through $\sigma(c)$. In the quadratic shell
formula it enters through $\eta(-c)$, and the binary Gauss calculation
holds for every pair of unit coefficients. In the prefactored balanced
shell its factor is $\chi(c)\lambda^{-1}(-c)$. At a nonzero balanced
root the derivative is $kcw^{m+k-1}$, a unit when the residue
characteristic does not divide $k$. The analogous derivative in the
ordinary suspension is $kcw^{k-1}$.

The base resolution, its volume forms, the finitely many critical
values, and the leading coefficients of the base normal forms are fixed.
Inverting their bad primes, the exponent denominators, and the primes
needed for the finitely many Kummer covers therefore gives one finite
set for all $c\in\OO^\times$. The calculation on a marked ball uses
the same local part of the fixed diagram.

For the open-set form, choose a finite principal cover
$W=\bigcup_\nu D(h_\nu)$ and spread it together with the fixed
resolution diagrams and their finite algebraic stratifications.
On a residue ball reducing into $D(\bar h_\nu)$, the function
$h_\nu$ remains a unit on the entire ball. Every inverse image
of that ball stays in the diagram restricted over $D(h_\nu)$,
so the local calculations and spectral witnesses use only that
open set. The finitely many restricted charts, multiplicities,
incidence conditions, Kummer covers and normal-form leading
coefficients give one exceptional set. Its union over $\nu$
works for every such ball and every arithmetic unit $c$.
\end{proof}

\section{Linear parameters on a plane}
\label{sec:plane-linear}

\begin{theorem}\label{thm:plane-linear}
Let $f_0,\ldots,f_r\in \Bbbk[x,y]$, $r\ge1$, and let
$U\subset\A_{\Bbbk}^r$ be a nonempty algebraic open set over $\Bbbk$. Suppose
\[
 L(x,y,\mathbf u)=f_0(x,y)+\sum_{j=1}^r u_jf_j(x,y)\ne0
\]
satisfies $\Sat_d(L,P)$ at every complex zero with parameter in
$U$. Outside one finite set of places depending on the fixed
polynomials and $U$, every character of order $d>1$ has zero
integral on each complete original zero residue ball whose parameter
reduction belongs to $U$. The set of places is independent of the
parameter, the character and its conductor. Every residual integral
over this parameter domain is consequently constant in $s$.
\end{theorem}

\begin{proof}
The case $f_1=\cdots=f_r=0$ follows from
Lemma~\ref{lem:plane-local-residual}, multiplied by the parameter-box
measure $q^{-r}$. Individual generators may be zero. Principalize the nonzero ideal
$I=(f_0,\ldots,f_r)$ by a minimal log principalization
$\pi:Y\to\A^2$, fixed before any parameter is chosen. Write
\[
 I\OO_Y=\OO_Y(-D),\qquad
 f_j=JA_j,\qquad (A_0,\ldots,A_r)=1.
\]
The support of $D$ consists of exceptional components and the strict
common factors.
The lifted function is
\begin{equation}\label{eq:plane-linear-graph}
 L\circ(\pi\times\id)=J S_{\mathbf u},\qquad
 S_{\mathbf u}=A_0+\sum_{j=1}^r u_jA_j.
\end{equation}
On $S_{\mathbf u}=0$, some $A_j$, $j\ge1$, is a unit: otherwise
the equation would force $A_0=0$ too. Thus $S_{\mathbf u}$ is an
actual parameter coordinate. The graph is smooth and transverse
to every fixed SNC stratum of $D$. Since all centres of $\pi$ lie in the
base locus, the product modification is an isomorphism away from
$L=0$.

For an exceptional $E\simeq\PP^1$ above a base point $P$, write
$N_E=\ord_E I$, let $k_E$ count its boundary points in the support
of $D$, and put $E^\circ=E\setminus\partial_D E$.
The residual sections define a morphism
$\rho_E:E\to\PP^r$ and a basepoint-free line bundle of degree
$b_E=\deg\rho_E^*\OO(1)$. The proper Euler product gives, for
every parameter,
\begin{equation}\label{eq:plane-total-linear-zeta}
 \Zmon_{L,(P,\mathbf u)}(t)
 =\prod_{E\subset\pi^{-1}(P)}
  (1-t^{N_E})^{\ch(E^\circ\setminus V(S_{\mathbf u}|_E))}.
\end{equation}
Off the graph, a single positive normal coordinate has local factor
$1-t^{N_E}$. At a $D$ crossing or at the graph there are at least
two positive normal coordinates and the local monomial torus
fibre has determinant one. The moving graph has multiplicity one.
These computations give the formula for the fixed divisor $D$.

Choose a general $\mathbf u\in U$ after fixing
the finite principalization diagram. The affine hyperplanes whose
$A_0$ coefficient is one form a dense open subset of hyperplane
space. Bertini and avoidance of finitely many valuation
cancellations ensure that the member $l_{\mathbf u}$ has
$\ord_E l_{\mathbf u}=N_E$ on every component of the fixed
diagram, and that its moving strict part is reduced, smooth,
transverse to $D$, and avoids its corners. Formula
\eqref{eq:plane-total-linear-zeta} is then also A'Campo's formula
for that plane member, so the two determinants agree at the chosen
general parameter.

Each strict common factor of multiplicity $a$ has transverse type
$t^a$ at a generic original zero-fibre point with parameter in
$U$; choose the parameter to avoid cancellation of its leading
coefficient. Thus $d\nmid a$. Each moving strict branch has
multiplicity one. The $H^0$ orders of the plane member divide the
gcd of its strict multiplicities, so contain no order divisible by
$d$. Since a plane Milnor fibre has cohomology only in degrees
zero and one, a forbidden $H^1$ order cannot cancel against $H^0$
in its determinant. Equality with
\eqref{eq:plane-total-linear-zeta} therefore transfers saturated
exclusion to this generic plane member.

On its minimal embedded resolution the eligible exceptional
vertices, those with $d\mid N_E$, are isolated and bivalent.
Indeed choose a largest eligible rupture multiplicity $N_*$.
A leaf capable of cancelling its primitive root has multiplicity
divisible by $N_*$; its rupture has a strictly larger eligible
multiplicity, a contradiction. Leaves propagate divisibility
toward ruptures, and at a bivalent eligible vertex one eligible
neighbour forces the other. A finite eligible chain would have to
end at a rupture, a leaf or a strict arrow, all excluded. The only
remaining eligible vertices are isolated bivalent ones.

We justify transfer of this property to the fixed ideal model.
The fixed principalization resolves the generic member and
dominates its minimal embedded resolution. An additional centre
away from the member's strict transform has residual member a
unit. If it were an ideal base point, the new ideal valuation
would exceed the sum of the parent valuations, whereas the member
valuation would equal that sum. This contradicts their equality
on the new divisor, included when the generic parameter was
chosen. If the ideal is already principal with SNC support at
that centre, the whole later subtree confined above it is
unnecessary for log principalization, contrary to minimality.
Every additional centre is therefore an SNC centre on a strict
member. At a crossing multiplicities add. One eligible and one
noneligible component create a noneligible component; two
noneligible components can create only an isolated eligible
bivalent component. Eligible components never meet. A first
blowup on a smooth strict branch has its noneligible multiplicity.
This proves on the fixed model
\begin{equation}\label{eq:plane-fixed-ideal-bivalence}
 d\mid N_E\quad\Longrightarrow\quad
 k_E+b_E=2,\qquad
 E\text{ meets no other eligible component of }D.
\end{equation}

For a special parameter $\mathbf u$, a restricted section may be
identically zero, even when $b_E>0$. In that case the entire open
curve is removed in \eqref{eq:plane-total-linear-zeta}, and its
exponent is zero. Otherwise let $n_E(\mathbf u)$ count the distinct
zeros in $E^\circ$. For an eligible component its exponent is
\begin{equation}\label{eq:plane-special-exponent}
 2-k_E-n_E(\mathbf u)=b_E-n_E(\mathbf u)\ge0.
\end{equation}
If one were positive, a primitive $N_E$-th root would occur in the
actual total-family determinant: any other factor containing it
also has eligible multiplicity, so has nonnegative exponent.
The spectral hypothesis excludes this. Consequently
\begin{equation}\label{eq:plane-good-sections}
 S_{\mathbf u}|_E\equiv0\quad\hbox{or}\quad
 n_E(\mathbf u)=b_E\qquad(\mathbf u\in U).
\end{equation}
In the second case all zeros are simple interior points, with no
boundary zero.

This condition spreads uniformly. For every eligible $E$, form
the constructible incidence locus of parameters for which a
nonzero restricted section has a repeated zero or a zero at one
of the fixed boundary points. Remove the linear subspace of
identically zero sections when forming it. Its intersection with
$U$ is empty in characteristic zero by
\eqref{eq:plane-good-sections}. On a finite affine cover,
elimination and the Nullstellensatz express that emptiness by
finitely many polynomial identities with nonzero denominators.
Inverting these denominators keeps the intersection empty in
every geometric residue fibre. These fixed incidence data give one
finite exceptional set.

Fix now an original plane and parameter residue box. On a graph
tube choose $j\ge1$ with $A_j$ a unit. For each fixed base point
and the other parameters, $u_j\mapsto S_{\mathbf u}$ maps the
entire original $u_j$ ball bijectively onto $\pp$, with unit
Jacobian. Integration kills it by the nontrivial character. This
also kills an identically zero restricted section and every graph
crossing. Off the graph the parameter-box measure is exactly
$q^{-r}$, and its unit character is constant on that box.
Noneligible normal divisors kill their terms. The eligible
exceptional curves are isolated by
\eqref{eq:plane-fixed-ideal-bivalence}; by
\eqref{eq:plane-good-sections}, every surviving open curve has
exactly two punctures. At a $D$ boundary its inertia is a
nontrivial character $\chi^{N_j}$; at a simple moving zero it is
$\chi$. Lemma~\ref{lem:two-puncture} gives zero for its actual
trace before multiplication by the original normal series and
discrepancy factors.

If the ideal is already principal with SNC support, write
$I=(J)$. Its positive strict multiplicities are noneligible by
the transverse argument above. Off the graph a normal average
vanishes, and on the graph the parameter average vanishes. If
$J$ is a unit a zero graph ball is itself a parameter-coordinate
ball. Proportional generators and constant nonzero generators
are included. For two conjugate strict branches the norm
calculation \eqref{eq:plane-nonsplit-norm} gives the same zero
with their noneligible common multiplicity. Exceptional descent
is as in Subsection~\ref{subsec:plane-descent}.

Only finitely many orders divide the positive multiplicities on
one fixed resolution of the original $L$. Spread the finitely
many corresponding incidences and Kummer systems, and use
Lemma~\ref{lem:wild} for every higher conductor. This completes
the proof with the stated uniform finite set.
\end{proof}

\section{Ramified two-function pencils}
\label{sec:plane-ramified}

\begin{proposition}\label{prop:plane-unprefactored}
Let $g,h\in \Bbbk[x,y]$ and $k\ge2$, with $F=g+z^kh\ne0$.
Under $\Sat_d(F)$, every original zero residue ball has zero
character integral outside one finite set of places. For the
assertion on the plane reduction ball of a fixed algebraic centre
$P\in g^{-1}(0)$ times $\pp$, it suffices to impose $\Sat_d(F,Q)$ at every
zero-fibre point $Q$ in a sufficiently small complex neighbourhood
of $(P,0)$.
\end{proposition}

\subsection{Analytic units in the normal forms}
\label{subsec:plane-unit-normal-forms}

The following changes give the complex normal forms used in the
spectral calculation. For local units $\epsilon_g,\epsilon_h$, set
$z'=z(\epsilon_h/\epsilon_g)^{1/k}$. Then
\begin{align*}
 \epsilon_g t^N+\epsilon_h t^M z^k
   &=\epsilon_g t^M(t^{N-M}+z'^k),\\
 z^m(\epsilon_g t^N+\epsilon_h t^M z^k)
   &=\epsilon_g(\epsilon_g/\epsilon_h)^{m/k}
        z'^m t^M(t^{N-M}+z'^k).
\end{align*}
For the cyclic form, $x'=x\epsilon_g^{-1/k}$ gives
\[
 \epsilon_h^m t^A(x^k+\epsilon_g t^N)
 =\epsilon_h^m\epsilon_g t^A(x'^k+t^N).
\]
All roots here are local holomorphic roots of units. When $N-M>0$,
the remaining binomial has positive integral weights. If $P$ is
weighted homogeneous of degree $D$ with weights $w_j$, a common unit
$B$ is absorbed by the coordinate map
$X_j\mapsto X_jB^{w_j/D}$, since
\[
 P(X_1B^{w_1/D},\ldots,X_aB^{w_a/D})=B P(X_1,\ldots,X_a).
\]
Its derivative at the origin is the invertible diagonal matrix with
entries $B(0)^{w_j/D}$. At a crossing with a positive difference,
choose positive normal weights $w_1,w_2$ with
$(N_1-M_1)w_1+(N_2-M_2)w_2>0$, and choose the positive $z$ weight
so that $kw_z$ equals this sum; clearing denominators gives integral
weights. When both differences are nonpositive, the local function
is a monomial times a unit. The arithmetic calculations below retain
the residue-unit coefficients and use principal-unit roots.

\subsection{The positive cone and the total-pencil determinant}

First assume that $g,h$ are nonzero and $g(P)=h(P)=0$. On the
minimal embedded resolution of $gh$ put
$\delta_E=N_E-M_E$. For $\delta_E>0$, the normal function is
$t^{M_E}(t^{\delta_E}+z^k)$. With
$b_E'=\gcd(k,\delta_E)$ and $L_E=kN_E/b_E'$, its alternating monodromy determinant
is
\begin{equation}\label{eq:plane-unprefactor-normal}
 \frac{1-t^{N_E}}{(1-t^{L_E})^{b_E'}}.
\end{equation}
To verify it, the positive weighted fibre projects to the
nonzero $t$ line as a $k$-sheeted cover with $N_E$ totally
ramified points. Its Lefschetz numbers are
$N_E\one_{N_E\mid j}-kN_E\one_{L_E\mid j}$.
If $\delta_E\le0$, the germ is a unit times $t^{N_E}$.
At a crossing with both $g$ exponents positive the
function-preserving circle action has weights
\[
 (kN',-kN,NM'-MN')
\]
on the two normal coordinates and $z$. It has no fixed point on
a nonzero fibre, and commutes with the finite diagonal
monodromy; the crossing factor is one. If one direction is a
pure-$h$ arrow, its $g$ exponent is zero and the fixed locus is
instead its zero coordinate together with $z=0$, with
$t^{N_E}$ equal to the fibre value. Its factor is $1-t^{N_E}$.
This latter term fills back a pure-$h$ point and must be kept.

All centres over the common point lie in $F=0$ for every $z$,
so the product modification is an isomorphism off the original
zero fibre. Let
\[
 \Delta_+(u,v)=\prod_{\delta_E>0}
       (1-u^{N_E}v^{M_E})^{v_E-2},
 \qquad H(x,y,c)=g(x,y)+ch(x,y).
\]
The proper product of the local factors, including the filled
pure-$h$ points, gives
\[
 \Zmon_{F,(P,0)}(t)
 =\Zmon_{g,P}(t)\prod_{\rho^k=1}\Delta_+(\rho t,\rho^{-1}).
\]
Doing the same calculation for $k=1$ identifies
$\Zmon_{H,(P,0)}=\Zmon_{g,P}\Delta_+(t,1)$, and hence
\begin{equation}\label{eq:plane-total-pencil-identity}
 \Zmon_{F,(P,0)}(t)=\Zmon_{H,(P,0)}(t)
     \prod_{\rho^k=1,\ \rho\ne1}\Delta_+(\rho t,\rho^{-1}).
\end{equation}
The first factor is the determinant of the total three-variable pencil.

If there are at least two reduced branches, $\Delta_+$ is a
whole polynomial factor of the colored product. Indeed a
primitive direction has one fixed sign of $N-M$, and the
Laurent-binomial UFD argument in
Lemma~\ref{lem:plane-protection} permits cancellation only within
that direction. Since the full colored product is a polynomial,
each complete sign group is one as well. If the support is one
branch, with multiplicities $(n,e)$, the positive group is empty
when $n\le e$ and otherwise is
$\Delta_b(u^nv^e)/(1-u^nv^e)$. Every root of its nonidentity-norm
denominator has order dividing
\[
 L_0=\frac{kn}{\gcd(k,n-e)}.
\]
At a neighbouring smooth point of that shared branch,
\eqref{eq:plane-unprefactor-normal} has a primitive $L_0$ order:
if $L_0>n$ it cannot cancel, and if $L_0=n$ the denominator has
net exponent $k-1>0$. Thus $d\nmid L_0$. No forbidden root can
be removed by this denominator.

\subsection{The special parameter and the complete nonpositive region}

Take the fixed minimal principalization of $I=(g,h)$, with
$g=JA$, $h=JB$, $(A,B)=1$. The proof of
Theorem~\ref{thm:plane-linear} applies over $c\ne0$, because
$z\mapsto z^k$ is locally unramified there and the original
spectral hypothesis transfers to the total pencil. For a local
version one chooses a generic nonzero $c$ sufficiently close to
zero. The same finite fixed-diagram argument gives
\eqref{eq:plane-fixed-ideal-bivalence}. Therefore every eligible
exponent of the total pencil at $c=0$ is nonnegative. For a nonconstant map $[A:B]|_E$ of degree $b_E$, that
exponent is $b_E-q_E(0)$, where $q_E(0)$ counts distinct interior
zeros. Constant maps have exponent zero, including when their
whole open component is on the graph.

The other factor in \eqref{eq:plane-total-pencil-identity} has
nonnegative exponents at every forbidden root, by the polynomial
and denominator argument just proved. Original saturated
exclusion consequently forces
\begin{equation}\label{eq:plane-zero-degree}
 q_E(0)=b_E
 \quad\text{for every eligible nonconstant }E.
\end{equation}
Thus all those zeros are simple interior points. Integrating
the whole original $c\in\pp$ ball on the fixed ideal model now
gives zero by exactly the graph-coordinate and two-puncture
calculations in Theorem~\ref{thm:plane-linear}.

For fixed plane variables write $n=\ord g$, $l=\ord h$. If
$n>l$, translation $c\mapsto c+g/h$ preserves $\pp$, so its
character integral is zero. If $n\le l$, its value is exactly
$q^{-1}\chi(\ac g)|g|^s$. Fubini therefore proves the aggregate
identity
\begin{equation}\label{eq:plane-nonpositive-aggregate}
 \int_{D\cap\{\ord g\le\ord h\}}
       \chi(\ac g)|g|^s\,dx\,dy=0.
\end{equation}
The identity sums the complete region before integration in $z$.

Resolve $gh$ further from the ideal model only over $A=0$ or
$B=0$, which are disjoint. Each new divisor over $A=0$ has
positive difference, and each over $B=0$ has negative difference,
by addition of parent differences and strict multiplicities.
Every zero-difference exceptional divisor was already on the
ideal model. Equivalently one can start with the minimal $gh$
graph and insert the bivalent sign-separating vertices.
If an eligible zero-difference divisor met a positive exceptional
divisor, its zero on the ideal model would either be at a
$D$ boundary or be a multiple interior zero; a simple interior
zero already is SNC and requires no further blowup. Either
possibility contradicts \eqref{eq:plane-zero-degree}. A positive
shared strict branch and a multiple pure-$g$ end are excluded in
the same way. The one allowed case is a simple reduced pure-$g$
end, which will be integrated as a whole ball below. This proves
the zero-difference boundary assertion needed for the full-lattice
parity argument.

\subsection{The exact shell expansion}

Let $g=\pi^nu$, $h=\pi^lv$ and $T=q^{-s}$. On the original
$z$ shell $\ord z=j\ge1$ the three contributions are
\begin{equation}\label{eq:plane-twofunction-shells}
 \begin{array}{ll}
 n<l+kj:&(1-q^{-1})q^{-j}\chi(u)T^n,\\[2pt]
 n>l+kj:&(1-q^{-1})q^{-j}\one_{\chi^k=1}\chi(v)T^{l+kj},\\[2pt]
 n=l+kj:&q^{-j-1}T^n
           \displaystyle\sum_{w\in\F_q^\times}\chi(u+vw^k).
 \end{array}
\end{equation}
At a nonzero balanced root the derivative $kvw^{k-1}$ is a unit,
and its entire root ball has zero character integral. Thus the
sum in \eqref{eq:plane-twofunction-shells} includes all remaining
contributions with the convention $\chi(0)=0$.
Power-map counting and $a=-vw^k/u$ give the exact identity
\begin{equation}\label{eq:plane-twofunction-Jacobi}
 \sum_{w\ne0}\chi(u+vw^k)
 =-\chi(u)+
   \sum_{\substack{\rho^k=1\\\rho\ne1}}
   \rho(-1)J(\rho,\chi)(\chi\rho)(u)\rho^{-1}(v).
\end{equation}
In detail, the number of $k$-th roots of a nonzero $b\in\F_q$
is $\sum_{\rho^k=1}\rho(b)$. The trivial-$\rho$ term is
$\sum_{b\ne0}\chi(u+vb)=-\chi(u)$; the other terms are the
displayed Jacobi sums over the character group of $\F_q^\times$. The plane pairs are
\begin{equation}\label{eq:plane-unprefactor-pairs}
 (\lambda,\mu)=(\chi\rho,\rho^{-1}),\qquad\rho^k=1.
\end{equation}
They include $(\chi,1)$, and, when $\chi^k=1$, $(1,\chi)$.

For $n-l\le0$, summing the first line of
\eqref{eq:plane-twofunction-shells} gives
$q^{-1}\chi(u)T^n$, killed by
\eqref{eq:plane-nonpositive-aggregate}. For $n-l=ka+r>0$,
$0\le r<k$, the entire $g$-dominant tail has value
$q^{-a-1}\chi(u)T^n$. When $r=0$, it cancels the
$-\chi(u)$ term of the balanced shell exactly. When $r>0$ it
remains. The $z^kh$-dominant shells are $1\le j<a$ if $r=0$,
and $1\le j\le a$ if $r>0$. These are the ranges used below.

\subsection{Positive components and the quadratic remainder}

For a positive rupture write $(N,M)=s(p,q)$, $p>q$. The
nonidentity norm in \eqref{eq:plane-total-pencil-identity} uses
$u^pv^q=\rho^{p-q}t^p$. Lemmas~\ref{lem:plane-protection}
and \ref{lem:plane-orders} give an actual primitive order
\begin{equation}\label{eq:plane-unprefactor-period}
 L=\frac{kN}{\gcd(k,N-M)},
\end{equation}
except when $k=2$, $p-q$ is odd and $s\equiv2\pmod4$.
Eligibility for \eqref{eq:plane-unprefactor-pairs} implies
$\chi^N\rho^{N-M}=1$, hence $d\mid L$. Thus for $k\ge3$ there
is no eligible positive rupture. For $k=2$ the protected primitive
factor in the exception supplies order $N_B/2$. Since
$\chi^{N_B}=1$ but $d\nmid N_B/2$, necessarily
$\chi^{N_B/2}=-1$. A surviving half-index would supply order
$N_B$, so half-index protection forces
\begin{equation}\label{eq:plane-unprefactor-dyadic}
 V_B=2V_L,\quad \delta_L\text{ odd},\quad
 \chi^{N_L}=-1,\quad
 v_B=3,\quad L^2=-2,\quad \nu_B=2\nu_L-1.
\end{equation}

A shared positive strict branch is ineligible by its actual
transverse spectrum \eqref{eq:plane-unprefactor-normal}. A pure
$g$ branch of multiplicity $n\ge2$ has transverse suspension
$x^n+z^k$. Thom--Sebastiani and Lemma~\ref{lem:plane-orders}
give a primitive $\lcm(n,k)$ order except $n=k=2$.
In the potentially exceptional case $k=2$, $n\equiv2\pmod4$,
$n>2$, take instead a primitive $n/2$-th root in the reduced
$H^0$ of $x^n$. Since $n/2>1$ is odd, multiplying it by $-1$
gives a primitive $n$-th root. Only $n=k=2$ lacks this
nontrivial base root. Eligibility
is therefore possible only for a reduced pure-$g$ end with
$\lambda=1$, or for $n=k=2$ with $\chi$ quadratic. The
$n=1$ germ is smooth.

For $k\ge3$, a positive eligible leaf propagates to a rupture,
which is impossible. A nonisolated eligible bivalent chain must
end at a rupture, an eligible strict end or an eligible
zero-difference boundary. The last is excluded above. Two
reduced pure-$g$ ends would exhaust the connected graph and leave
no $h$ branch at the common point. Alternatively, on a minimal
positive chain the difference recurrence is
\[
 \kappa_i\delta_i=\delta_{i-1}+\delta_{i+1},\qquad
 \kappa_i\ge2.
\]
A positive integer sequence cannot join endpoints zero and one:
starting from zero, its positive successive differences are
nondecreasing, so the other endpoint would exceed one. Inserted
positive sign-separating vertices also have self-intersection at
most $-2$, since a positive new $(-1)$-vertex still meets a
negative one and must be blown up again. The remaining
exceptional components are isolated bivalent curves, and all
their fixed-$n,l$ coefficients are zero.

At the remaining reduced end choose coordinates with
\begin{equation}\label{eq:plane-ratio-coordinate}
 g=t^M u(t,x)x,\qquad h=t^M v(t,x),\qquad r=g/h=xu/v.
\end{equation}
For fixed $t$, $r$ maps the complete $x$ ball bijectively onto
$\pp$, with unit derivative. The angular value and norm of $h$,
and the absolute Jacobian unit, are constant in this ball.
For every original $z\in\pp$, translation $r\mapsto r+z^k$
preserves $\pp$; integration of $h(r+z^k)$ in $r$ is zero.
This cone lies in $n>l$, so its removal does not affect
\eqref{eq:plane-nonpositive-aggregate}. For an identity SNC chart
with opposite signs, $r=y^{-b}x(u/v)$ maps the complete cone
$\ord x>b\ord y$ onto $\pp$. Its inverse Jacobian norm is
$|y|^b$, independent of $r$, and the same translation proves
zero.

Now let $k=2$, let $\eta$ be the quadratic residue character, and
remove these full translation cones. For the
balanced pair $(\chi\eta,\eta)$, every rupture has its eligible
leaf by \eqref{eq:plane-unprefactor-dyadic}. For a connected
eligible positive component $C$ let $a(C)$ count eligible strict
arrows and $b(C)$ count noneligible boundary edges. The tree
identity is
\[
 \sum_{E\in C}(v_E-2)=a(C)+b(C)-2.
\]
There is a noneligible boundary on a path toward an $h$-containing
arrow, and exactly one is impossible by the principal-divisor
character relation. Hence $b(C)\ge2$. Every displayed exponent
is nonnegative. At the forbidden root in
\eqref{eq:plane-total-pencil-identity} their sum is zero, so
$a(C)=0$, $b(C)=2$. A nonrupture boundary vertex is then an
isolated bivalent curve. At a rupture boundary vertex its eligible designated
leaf forces both exterior neighbours to be noneligible: exactly
one cannot occur. Its component is exactly the pair $(B,L)$.
Thus these are all balanced components. Their even-$\delta$
series vanish by \eqref{eq:plane-dyadic-even}, with both $n,l$
variables retained.

For the pair $(\chi,1)$ the designated leaf is noneligible,
every eligible rupture has even $\delta$, and every remaining
eligible strict end has even $\delta$ (only the multiplicity-two
exception remains). Apply Lemma~\ref{lem:plane-parity} with
$e_i=N_i-M_i$. Its outside-row condition is exactly the
zero-difference boundary assertion proved above; the full matrix
includes every sign-separating vertex. Every nonzero possible
coefficient has even $\delta$, so the odd-$\delta$ tail is zero.

The $z^2h$-dominant range requires an additional argument when
$\chi=\eta$. In that case its pair $(1,\eta)$ is also the
balanced pair. Suppose a balanced dyadic pair existed. Leaf
eligibility gives $M_L$ even, while $\delta_L$ odd makes $N_L$
odd. Both exterior neighbours of $B$ have odd $M$. The
difference-divisor recurrence at $B$ makes their differences of
opposite parity; choose the odd one $J$. After sign separation
it is positive. Then $N_J=M_J+\delta_J$ is even, so $J$ and
$B$ are both eligible for $(\eta,1)$. If $J$ is exceptional,
their nonsingleton component contradicts the full-matrix parity
conclusion. If $J$ is strict, a shared arrow is spectrally
ineligible, while a pure-$g$ arrow has $M_J=0$, also impossible.
Therefore this balanced pair has no dyadic component at all.
Every one of its valuation coefficients is zero by the remaining
isolated bivalent curves. This kills every retained
$z^2h$-dominant shell.

The nonpositive aggregate, the full translation cones, the
coefficientwise $k\ge3$ vanishing, and these three quadratic
conclusions account for every term of
\eqref{eq:plane-twofunction-shells}. They prove zero on the
original common-point $z\in\pp$ ball.

\subsection{Other balls and degenerate inputs}

A single smooth shared branch has its own normal coordinate;
its transverse spectrum excludes the normal character. In an identity SNC
chart normal-unit averaging leaves only the full reduced-end
cones just treated and the nonpositive aggregate. The
multiplicity-two pure-$g$ exception deserves an explicit check.
It requires $k=2$ and $\chi=\eta$. In the original SNC chart,
complex analytic unit changes in $x,z$ put its function in the form
\[
 F=y^a x^2+y^b z^2,\qquad a\ge0,\quad b>0.
\]
These complex changes are used only for the spectral calculation;
the arithmetic coefficients retain the original residue constants.
If $a>b$, a generic point of $y=0$ with $x,z\ne0$ has
transverse multiplicity $b$, so $b$ is odd. At a neighbouring
point with $x\ne0$ and $y=z=0$, the transverse function is
$y^b(z^2+c y^{a-b})$. Its actual maximal order is
$2a/\gcd(2,a-b)$. If $a$ were even this order would be even,
contrary to $\Sat_2(F)$; hence $a$ is odd as well.
If $0<a\le b$, the generic transverse multiplicity instead
forces $a$ odd. If $b$ is even, necessarily $b>a$, and at a
point with $z\ne0$ and $x=y=0$ the transverse function
$y^a(x^2+c y^{b-a})$ has actual primitive order $2b$, again
forbidden. Thus in every allowed case with $a>0$, both $a,b$
are odd. The three low, balanced and high plane characters
are respectively $(\eta,1)$, $(1,\eta)$ and $(1,\eta)$;
their $y$-unit characters are $\eta^a,\eta^b,\eta^b$, all
nontrivial. Each coefficient therefore averages to zero on
the original $y$ units, at every fixed valuation pair.
Finally, if $a=0$, the plane function $y^bz^2$ has two
reduced branches. Its Wang sequence supplies an eigenvalue
one on $H^1$; Thom--Sebastiani with $x^2$ supplies an actual
eigenvalue $-1$ for $F$, contradicting $\Sat_2(F)$.
This exhausts the identity-SNC multiplicity-two exception.
For a nonsplit strict node, the two branch vectors are equal;
in the positive case the shared-branch spectrum excludes its
common normal character, and in the nonpositive case the
original transverse monomial excludes the low character.
Equation~\eqref{eq:plane-nonsplit-norm} therefore proves zero
over $K$ itself. Exceptional descent is already covered by
Subsection~\ref{subsec:plane-descent}.

Where $h$ is a unit, put $c=h(P)$ at an integral lift of the
residue centre and set $z'=z(h/h(P))^{1/k}$. This principal-unit
change maps the whole ball onto itself with unit Jacobian and gives
$F=g+c z'^k$. On the fixed complex open set $D(h)$, choose a
local root of $h$ and put $w=zh^{1/k}$, so $F=g+w^k$.
This transfers the required spectra to the fixed coefficient-one
model over $D(h)$. Theorem~\ref{thm:plane-suspension} and the
open-set form of Lemma~\ref{lem:plane-unit-uniformity} apply on the whole ball with
one finite exceptional set for all unit values of $c$. Where $g$ is a unit and $z\in\pp$, the function is
a unit. On a unit-$z$ ball, $c=z^k$ maps the whole ball
bijectively onto a parameter ball with unit Jacobian; the
total-pencil condition over $c\ne0$ and
Theorem~\ref{thm:plane-linear} apply.

If $h=0$, the assertion is Lemma~\ref{lem:plane-local-residual} with a passive
$z$ variable. If $g=0$, the function is $z^kh$. At a generic
point of $z=0$ with $h\ne0$, saturated exclusion gives
$d\nmid k$, so its $z=0$ balls vanish by a normal average;
on unit-$z$ balls Lemma~\ref{lem:plane-local-residual} for $h$ applies. Constant
nonzero $g$ or $h$ are included in the corresponding unit cases.
Only $F\equiv0$ is excluded. Fixed principalizations,
sign-separated diagrams, original resolutions and incidence
loci determine a finite set of bad places. As before only
finitely many tame orders can contribute, and
Lemma~\ref{lem:wild} treats every other conductor. This proves
Proposition~\ref{prop:plane-unprefactored}.

\subsection{A positive outer power}

\begin{proposition}\label{prop:plane-prefactored-twofunction}
For arbitrary plane $g,h$ and integers $m,k\ge1$, let
$F=z^m(g+z^kh)\ne0$. Under $\Sat_d(F)$, the conclusion of
Proposition~\ref{prop:plane-unprefactored} holds. In particular
the plane reduction ball of a fixed algebraic centre $P$ times
$\pp$ has zero integral when $\Sat_d(F,Q)$ holds at every zero-fibre
point $Q$ in a sufficiently small complex neighbourhood of $(P,0)$.
\end{proposition}

\begin{proof}
Put $a=m+k$. At a common plane zero use the minimal $gh$
resolution and $\delta_E=N_E-M_E$. For $\delta_E>0$ put
\[
 c_E=\gcd(k,\delta_E),\qquad
 W_E=aN_E-mM_E,\qquad L_E=W_E/c_E.
\]
The normal function is
$x^{M_E}z^m(x^{\delta_E}+z^k)$. Both $x,z$ are nonzero on its
nonzero fibre. The map
\[
 (x,z)\longmapsto(U,V)=(x^{N_E}z^m,x^{M_E}z^a)
\]
is a torus isogeny of degree $W_E$, restricted to
$U+V=1$, $U,V\ne0$. This base is a three-punctured projective
line, so its equivariant Euler class is minus the regular
representation of the isogeny kernel. Ordinary Milnor monodromy
has phases $(k/W_E,\delta_E/W_E)$ and exact order $L_E$;
indeed $\gcd(W_E,k,\delta_E)=\gcd(k,\delta_E)$. Its restriction
is $c_E$ regular cyclic representations with negative sign, and
the normal alternating monodromy determinant is $(1-t^{L_E})^{-c_E}$.

For $\delta_E\le0$ the germ is a monomial in two positive
normal coordinates times a unit, so all Lefschetz numbers are
zero. At an exceptional crossing, the two-monomial torus map
has a positive-dimensional torus kernel when balance is
possible. Its nonzero fibres have zero Euler number, including
every monodromy fixed locus. If a strict coordinate can be
zero, the boundary fibre is a monomial torus fibre in the
remaining exceptional and $z$ coordinates and also contributes
zero. The product modification over the common plane point is
an isomorphism off $F=0$. The proper Euler product therefore gives
\begin{equation}\label{eq:plane-prefactored-period-product}
 \Zmon_{F,(P,0)}(t)
 =\prod_{\delta_E>0}(1-t^{L_E})^{c_E(v_E-2)}.
\end{equation}

No positive rupture has $d\mid L_E$. For a dead tip $L$ with
$V_B=bV_L$, Lemma~\ref{lem:plane-protection} gives
\begin{equation}\label{eq:plane-prefactor-period-ratio}
 \frac{L_B}{L_L}
 =\frac{b\gcd(k,\delta_L)}{\gcd(k,b\delta_L)}
 =\frac{b}{\gcd(b,k/\gcd(k,\delta_L))}\in\Z_{\ge1}.
\end{equation}
If a positive eligible rupture exists, take its largest eligible
period $L_*$. A negative leaf exponent at a primitive
$L_*$-th root requires $L_*\mid L_L$; its rupture period is a
multiple of $L_L$ and eligible, so maximality forces
$L_B=L_L=L_*$. In this equality case $c_L=c_B/b$.
Grouping each cancelling leaf with its rupture, the net
exponent is at least
\[
 c_B(1-1/b)>0,
 \quad\text{or}\quad
 c_B(1-1/b_1-1/b_2)\ge c_B(1-1/2-1/3)>0.
\]
The two determinants are coprime. Every possible negative group
at this root has been included in this same maximal-period
argument. Hence \eqref{eq:plane-prefactored-period-product}
has a genuine primitive $L_*$ order, a contradiction.

We calculate the original angular channels. At a generic
$z=0$, $g\ne0$ point the transverse function is $z^m$, so
$\chi^m\ne1$. Write $g=\pi^nu$, $h=\pi^lv$ and
$\ord z=j\ge1$. The three shell integrals, with $T=q^{-s}$,
are respectively
\begin{equation}\label{eq:plane-prefactored-shells}
 \begin{array}{ll}
 n<l+kj:&0,\\[2pt]
 n>l+kj:&(1-q^{-1})q^{-j}\one_{\chi^a=1}
                       \chi(v)T^{l+aj},\\[2pt]
 n=l+kj:&q^{-j-1}T^{n+mj}
        \displaystyle\sum_{w\ne0}\chi(w^m(u+vw^k)).
 \end{array}
\end{equation}
The first zero is the $\chi^m$ unit average. The balanced
nonzero roots have derivative $kvw^{a-1}$ for the whole
polynomial and full Hensel tails of zero integral. Exact
two-variable Fourier inversion gives
\begin{equation}\label{eq:plane-prefactored-pairs}
 \sum_{w\ne0}\chi(w^m(u+vw^k))
 =\sum_{\lambda^k=\chi^a}
   \lambda^{-1}(-1)J(\lambda^{-1},\chi)
   \lambda(u)(\chi\lambda^{-1})(v).
\end{equation}
One may verify the coefficient by multiplying by
$\lambda^{-1}(u)\mu^{-1}(v)$, summing over $u,v\ne0$,
dividing by $(q-1)^2$, and substituting $u=-vw^k t$.
The $v$ and $w$ sums force, respectively,
\begin{equation}\label{eq:plane-prefactored-channel-relations}
 \lambda\mu=\chi,\qquad \lambda^k=\chi^a,
 \qquad \lambda^m\mu^a=1.
\end{equation}
Their two factors of $q-1$ cancel the Fourier normalization;
the remaining sum is the Jacobi sum in
\eqref{eq:plane-prefactored-pairs}. The dominant pair
$(1,\chi)$ when $\chi^a=1$ satisfies the same relations.
Every surviving region has $n>l$, and $\mu=1$ would imply
$\chi^m=1$, so never occurs.

For a divisor on which $g,h$ have multiplicities $N>M$, put
$W=aN-mM$ and $L=W/\gcd(k,N-M)$.
Eligibility also imposes
$\lambda^N\mu^M=1$. The order of $(1,1)$ in
\[
 \Z^2/\langle(N,M),(m,a)\rangle
\]
is $W/\gcd(W,k,N-M)=L$: expressing a multiple $b(1,1)$ in
the two rows requires $kb/W$ and $(N-M)b/W$ to be integers.
Thus the order $d$ of $\lambda\mu$ divides $L$. No positive
rupture is eligible by the maximal-period argument.

For a pure-$g$ strict branch of multiplicity $n\ge2$, the
original transverse function $z^m(x^n+cz^k)$ has determinant
\[
 \frac{1-t^a}{(1-t^{an/\gcd(n,k)})^{\gcd(n,k)}}.
\]
Its indicated maximal primitive order survives, including
$n\mid k$, when the remaining denominator exponent is
$n-1>0$. Eligibility is impossible by the same order
calculation. A positive shared strict branch is excluded by
the torus calculation above. The only eligible positive strict
end is therefore a reduced pure-$g$ branch with $\lambda=1$.

After sign separation every positive bivalent exceptional has
self-intersection at most $-2$. An original $(-1)$ bivalent
curve could otherwise be contracted while preserving SNC; a
new positive $(-1)$ curve still touches a negative component
and must be blown up again. An eligible leaf propagates to a
rupture. A bivalent eligible curve either has two noneligible
neighbours, and its Kummer cohomology is zero, or belongs to
a chain of eligible vertices. Such a chain has nonpositive
endpoints or reduced pure-$g$ endpoints. Two nonpositive
endpoints contradict the maximum principle for
$\kappa_i\delta_i=\delta_{i-1}+\delta_{i+1}$, $\kappa_i\ge2$.
An endpoint zero and an endpoint one contradict the increasing
positive differences proved above. Two reduced pure-$g$ ends
would exhaust the connected graph and leave no $h$ branch at
the common point. Hence all exceptional terms vanish with
both original plane valuations fixed.

The remaining simple end is exactly
\eqref{eq:plane-ratio-coordinate}. On its whole $r=g/h\in\pp$
ball the integrand, up to a factor independent of $r$, is
\[
 \chi(\ac(z^m(r+z^k)))|z|^{ms}|r+z^k|^s\,dr.
\]
For each original $z$, translation by $z^k$ gives zero. This
kills its dominant and balanced pieces together. In an
identity SNC chart the same coordinate
$r=y^{-b}x(u/v)$ maps the original positive cone onto $\pp$
with inverse Jacobian norm $|y|^b$, independent of $r$.
Normal averaging excludes every other positive coordinate
axis; the complementary $g$-dominant region was already zero
in \eqref{eq:plane-prefactored-shells}. One smooth shared
branch is treated by its normal character. For conjugate
strict branches, the original norm-unit character in
\eqref{eq:plane-nonsplit-norm} is nontrivial by the shared
transverse period, and its sum is zero. This proves all
common-point $z=0$ balls over the original field.

Where $g$ is a unit, the first shell argument applies. Where
$h$ is a unit, set $U=h/h(P)$ and $a=m+k$ and make the
principal-unit change $z'=zU^{1/a}$. It preserves the entire
ball and its Haar measure, and gives exactly
\[
 F=(z')^m\bigl(gU^{-m/a}+h(P)(z')^k\bigr).
\]
Proposition~\ref{prop:plane-prefactored-input} applies through its
fixed-data local calculation. On the plane ball $U\in1+\pp$, so
$gU^{-m/a}$ has exactly the valuations and tame angular components
of $g$. Thus all base valuation coefficients in that proof are those
of the fixed polynomial $g$.

On the fixed complex open set $D(h)$, choose a local root of $h$
and put $w=zh^{1/k}$. Then
\[
 F=h^{-m/k}w^m(g+w^k).
\]
Multiplication by a nonvanishing holomorphic unit preserves local
monodromy. Choose a
local logarithm of the unit; adding it to the value coordinate
identifies the pullbacks over the universal cover of the punctured
target and commutes with deck translation. Shrinking the two Milnor
representatives makes them cofinal. Thus the original spectrum gives
the fixed coefficient-one model's spectrum over $D(h)$, and the
base spectra used in the prefactored argument are those of $g$.
The principal-unit root only requires the primes dividing $a$ to be
excluded. The fixed algebraic $g,h$, their resolution and their unit
charts account for the remaining data, while
the open-set form of Lemma~\ref{lem:plane-unit-uniformity} handles every unit $h(P)$ with
the same finite exceptional set. The comparison correction is
\eqref{eq:plane-comparison-cone}.

For unit $z$, the parameter $c=z^k$ is unramified, and $z^m$
is an analytic unit with constant tame character on each
original residue ball. Theorem~\ref{thm:plane-linear} over
$c\ne0$ proves zero. If $g=0$ the function is the separated
product $z^{m+k}h$; if $h=0$ it is $z^m g$. Generic transverse
spectra exclude the indicated outer exponent, so normal
averaging handles $z=0$, and Lemma~\ref{lem:plane-local-residual} handles unit
$z$. Nonzero constant inputs fall in these unit cases. The
same finite-diagram argument and Lemma~\ref{lem:wild} give
uniformity and all conductors, completing the proof.
\end{proof}

\subsection{Arbitrary univariate coefficients}

\begin{theorem}\label{thm:plane-twofunction}
Let $A,B\in \Bbbk[z]$ and $g,h\in \Bbbk[x,y]$, and suppose
\[
 F(x,y,z)=A(z)g(x,y)+B(z)h(x,y)\ne0.
\]
If $\Sat_d(F)$ holds, then, outside one finite set
of places depending only on these fixed data, every character
of order $d>1$ has zero integral on each complete original
zero residue ball. Every original residual integral is
constant in $s$. The set of places works for all orders and
conductors.
\end{theorem}

\begin{proof}
We first record the separated case $F=G(z)L(x,y)$, with
$G,L$ nonzero. At a generic point of a zero of $G$ of
multiplicity $m$ and with $L\ne0$, saturated exclusion gives
$d\nmid m$. On its original residue ball a principal-unit
normalization of $G/t^m$ preserves the full $t$ ball, and the
normal $\chi^m$ average is zero independently of the plane
variables. On a $G$-unit ball the spectrum is that of $L$
with a passive variable, so Lemma~\ref{lem:plane-local-residual} gives
zero on its zero balls. This includes constant $L$, constant
$G$, and any identically zero member among $A,B,g,h$ when
the total polynomial is nonzero. It also includes proportional
plane coefficients.

Write $A=Ga$, $B=Gb$ with $\gcd(a,b)=1$. If $[a:b]$ is
constant, the preceding case applies. Otherwise it defines
a nonconstant morphism $\varphi:\PP^1_z\to\PP^1$.
Let $E$ be the source open set where $z$ is finite, $G\ne0$,
and $\varphi$ is unramified. Its image $V=\varphi(E)$ is
open. Every geometric target value in $V$ has at least one
finite unramified preimage where $G$ is a unit. On the chart
$a\ne0$, use $R=b/a$ and the total pencil $g+ch$; on the
other chart swap $g,h$. The actual original germ at that
preimage is a nonvanishing analytic unit times the total
pencil after the coordinate $c=R(z)$. Thus original saturated
exclusion transfers to the total pencil over $V$. A critical
value with some unramified preimage is included: one good
preimage is sufficient.

At a good place each original $z$ ball reducing into $E$
maps bijectively under $R$ to its complete parameter ball,
with unit Jacobian, and $Ga$ has constant tame character
and unit norm. The algebraic inclusion
$\varphi^{-1}(\PP^1\setminus V)\subset\PP^1\setminus E$
spreads after inverting finitely many incidence resultants.
Hence its target reduction lies in $V$ at every remaining
place. The arbitrary-open-set version of
Theorem~\ref{thm:plane-linear} applies, including target
parameters with residue zero in a chosen affine chart.

Only finitely many source points remain: the finite zeros of
$G$ and the finite ramification points of $\varphi$. Spread
their reduced finite scheme etale, remove collision primes,
and invert the norms of their finitely many nonzero local
leading coefficients. A rational exceptional residue point
has a unique $K$-rational lift $\alpha$. A nonrational residue
factor labels no rational $z$ ball. The following coordinate change
therefore takes place over $K$.

Use the chart $a(\alpha)\ne0$ and put $t=z-\alpha$. Write
\[
 Ga=t^m v(t),\quad v(0)\ne0,\qquad
 R=c_0+c t^k u(t),\quad c\ne0,\quad u(0)=1.
\]
Here $m\ge0$ and $k\ge1$ are fixed local multiplicities.
At the good places $u\in1+\pp$ on the whole $t\in\pp$
ball. Excluding primes dividing $k$, set
\begin{equation}\label{eq:plane-univariate-Hensel}
 w=t\,u(t)^{1/k}.
\end{equation}
This is an integral analytic bijection of $\pp$ onto $\pp$:
it is $t+O(t^2)$, and Hensel's lemma gives a unique solution
of $w(t)=w_0$ for every $w_0\in\pp$. Its derivative and
inverse derivative are units throughout the ball. Only a
principal unit was rooted; the constant $c$ remains.
The function becomes
\begin{equation}\label{eq:plane-univariate-normal-form}
 F=v_\alpha(w)w^m
       \bigl(g+c_0h+w^k(ch)\bigr),
\end{equation}
where $v_\alpha$ is a unit whose tame angular value is
constant on the whole ball. This equality retains the
original parameter domain and Haar measure.

If $m\ge1$, apply
Proposition~\ref{prop:plane-prefactored-twofunction}; if
$m=0,k\ge2$, apply
Proposition~\ref{prop:plane-unprefactored}; if $m=0,k=1$,
use the linear-parameter theorem. The first two propositions
need only the central and neighbouring spectra along $w=0$.
These conditions hold at every zero-fibre point in a sufficiently
small complex neighbourhood of the marked centre, by the local
coordinate and unit in \eqref{eq:plane-univariate-normal-form}.
The generic nonzero parameter used to select a member of the fixed
ideal diagram can be chosen in that same neighbourhood.
Multiplication by a nonvanishing analytic unit preserves the
local Milnor monodromy, as is seen by choosing a local
logarithm and deforming the argument map through the same
Milnor fibration class. Arithmetically that unit is retained
as the constant tame factor above.

The two target charts, finite source scheme, fixed
principalizations, graph refinements and local models form a
finite set of algebraic data. Together with one resolution of
the original $F$, they determine a finite exceptional set.
Only finitely many tame orders divide its positive resolution
multiplicities; the requisite incidence and Kummer checks are
therefore uniform. Wild characters are treated on that
original resolution by Lemma~\ref{lem:wild}. Every
original residue ball has now been covered. Unit-value balls
contribute constants in $s$, which proves the theorem.
\end{proof}

\section{A cyclic suspension with an arbitrary plane factor}
\label{sec:plane-cyclic}

\begin{corollary}\label{thm:plane-cyclic}
Let $g,H\in \Bbbk[y,z]$, $H\ne0$, and let $m\ge1$, $k\ge2$.
Put
\[
 F(x,y,z)=H(y,z)^m\bigl(x^k+g(y,z)\bigr).
\]
If $\Sat_d(F)$ holds, then outside one finite set of places
depending only on the fixed data, every character of order
$d>1$ has zero integral on each complete original zero residue
ball. In particular all original residual integrals are
constant in $s$. The plane functions may be nonreduced and
may share arbitrary components; the excluded set is uniform
over the character and its conductor.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:plane-twofunction} with parameter $x$,
univariate coefficients $x^k,1$, and plane coefficients $H^m,H^m g$.
We also give the direct local calculation.

First consider the degenerate inputs. If $g=0$,
the separated product is $H^m x^k$. At a generic point of
$x=0$ where $H\ne0$, the transverse spectrum gives
$d\nmid k$. Thus integration over every $x\in\pp$ ball is
zero by its $\chi^k$ unit average, independently of the plane
variables. On a unit-$x$ ball the original spectral condition
implies that for $H^m$, and Lemma~\ref{lem:plane-local-residual} gives zero on
its zero balls. If $H$ is a nonzero constant, apply
Theorem~\ref{thm:plane-suspension}; its constant factor has no
effect on vanishing. A nonzero constant $g$ is included in
the unit cases below.

At any plane point, choose $x\ne0$ with $x^k+g\ne0$.
The original function there is a unit times $H^m$ with a
passive variable. Thus the original all-point condition
implies $\Sat_d(H^m)$. If $x$ has nonzero residue, the bracket
is either a unit or a coordinate with unit $x$ derivative.
In the first case its tame factor is constant on the original
ball and Lemma~\ref{lem:plane-local-residual} for $H^m$ applies; in the second,
integration of the bracket coordinate is zero. If $x\in\pp$
and $g$ is a unit, again the bracket is a unit and the plane
theorem applies. If $H$ is a unit, its tame character is
constant on the whole ball and
Theorem~\ref{thm:plane-suspension} applies. It remains to
consider a common plane zero $P$ with $x\in\pp$.

\subsubsection*{Neighbouring strict branches and the actual determinant}

Use the minimal plane resolution and write
$V_i=(N_i,M_i)=(\ord_{E_i}g,\ord_{E_i}H)$. All exceptional
entries above $P$ are positive. The plane angular pairs
which occur after integrating $x$ are
\begin{equation}\label{eq:plane-boundary-pairs}
 (\lambda,\mu)=(\chi\rho,\chi^m),\qquad \rho^k=1.
\end{equation}
The pair $(1,\chi^m)$ occurs when
$\chi^k=1$ and is already included by $\rho=\chi^{-1}$.
Every $H$-containing strict arrow, with multiplicities
$(n,h)$ and $h>0$, is noneligible for every such pair.
If $n=0$, its transverse type at generic nonzero $x$ is
$t^{mh}$, so $d\nmid mh$. If $n>0$, the actual transverse
germ at $x=0$ is
\[
 \phi(t,x)=t^{mh}(x^k+t^n).
\]
Set $b=\gcd(k,n)$, $D=n+mh$, $L_0=kD/b$. Its alternating monodromy
determinant is
\begin{equation}\label{eq:plane-boundary-transverse}
 \Zmon_\phi(t)=\frac{1-t^D}{(1-t^{L_0})^b}.
\end{equation}
The primitive $L_0$ order survives: if $L_0>D$ it cannot
cancel, while if $L_0=D$ then $b=k$ and the remaining
denominator exponent is $k-1>0$. Eligibility would imply
$\chi^D\rho^n=1$, and hence $d\mid L_0$, a contradiction.
This is the all-point shared-branch input.

Here is the proper calculation at the common point. Along
an exceptional open curve the normal function is
$t^A(x^k+t^N)$ with $A=mM>0$. It has positive weights
$(N/\gcd(k,N),k/\gcd(k,N))$ in $(x,t)$. Projection of its
nonzero fibre to $t\in\C^\times$ is a $k$-fold cover with
$A+N$ totally ramified points. Its monodromy fixed-locus
Euler numbers are
\[
 (A+N)\one_{A+N\mid j}
 -k(A+N)\one_{k(A+N)/\gcd(k,N)\mid j}.
\]
They give \eqref{eq:plane-boundary-transverse} with
$D=A+N$. At a crossing the normal function is
$t_1^At_2^B(x^k+t_1^Nt_2^{N'})$.
It is preserved by the circle action with integer weights
\[
 (w_x,w_1,w_2)
 =\bigl(BN-AN',\ k(B+N'),\ -k(A+N)\bigr).
\]
Indeed the weights of its two monomials are
\begin{align*}
 Aw_1+Bw_2+kw_x
   &=k\{A(B+N')-B(A+N)+BN-AN'\}=0,\\
 (A+N)w_1+(B+N')w_2
   &=k\{(A+N)(B+N')-(B+N')(A+N)\}=0.
\end{align*}
At least one normal direction is exceptional; take it to be $t_1$,
so $A,N>0$. The other direction has $B+N'>0$. Thus $w_1,w_2$
are nonzero, and every circle-fixed point has $t_1=t_2=0$.
If $w_x=0$, the remaining fixed $x$ axis is contained in the zero
fibre. The action commutes with diagonal monodromy, so its restriction
to every monodromy fixed locus in a nonzero fibre has no fixed point.
Circle-action localization gives Euler number zero on each such
locus, so its determinant is one. The product modification is an isomorphism off
$F=0$, since its centres lie above $H=0$. The proper Euler
product therefore gives
\begin{equation}\label{eq:plane-boundary-norm}
 \Zmon_{F,(0,P)}(t)=
  \prod_{\substack{\rho^k=1\\\rho\ne1}}
                  \Delta(\rho t,t^m).
\end{equation}
Indeed
\[
 \prod_{\rho^k=1}(1-\rho^N t^{N+mM})
   =(1-t^{k(N+mM)/\gcd(k,N)})^{\gcd(k,N)},
\]
which converts each transverse factor into the corresponding
nonidentity norm with exponent $v_E-2$.

For one reduced singular shared branch with multiplicities
$(n,h)$, use the explicit denominator
\eqref{eq:plane-one-branch-denominator}. Its norm roots have
orders dividing $k(n+mh)/\gcd(k,n)$, excluded by the
neighbouring spectrum \eqref{eq:plane-boundary-transverse}.
No forbidden numerator factor can be removed by this
denominator. For a single smooth branch, use its normal
coordinate; the character just proved nontrivial makes
every valuation coefficient zero directly.

\subsubsection*{Protected periods and the two quadratic channels}

At a rupture write $(N,M)=s(p,q)$ with $\gcd(p,q)=1$.
In \eqref{eq:plane-boundary-norm} the primitive monomial is
$\rho^p t^{p+mq}$. Lemmas~\ref{lem:plane-protection} and
\ref{lem:plane-orders}, including the exact root-lifting
assertion, give the primitive order
\begin{equation}\label{eq:plane-boundary-period}
 \frac{k(N+mM)}{\gcd(k,N)}
\end{equation}
except when $k=2$, $p$ is odd and $s\equiv2\pmod4$.
Eligibility for \eqref{eq:plane-boundary-pairs} implies that
$d$ divides \eqref{eq:plane-boundary-period}. Thus for
$k\ge3$ no rupture is eligible. A finite eligible component
without a rupture has no eligible edge: at a bivalent
vertex one eligible neighbour forces the other, and a
leaf propagates toward a rupture. Following a finite
chain must encounter a rupture or a strict arrow; a chain
between two eligible pure-$g$ ends would exhaust the tree
and leave no $H$ arrow at the common point. Since all
$H$-containing arrows are noneligible, the only remaining
components are isolated bivalent curves. Their actual
coefficients with $\ord g$ and $\ord H$ separately
prescribed are zero.

For $k=2$ let $\eta$ be the quadratic residue character.
An eligible rupture must satisfy
$N_B\equiv2\pmod4$, $M_B$ even. Put $D_B=N_B+mM_B$.
Eligibility gives $\chi^{D_B}=1$. Primitive protection
in the exceptional case supplies an eigenorder $D_B/2$,
so $d$ is even and
\[
 \chi^{D_B/2}=-1.
\]
A surviving half-index would supply order $D_B$, which is
forbidden. Equation~\eqref{eq:plane-half-deficit} forces
exactly one $(-2)$-leaf $L$ at a valency-three rupture,
with
\begin{equation}\label{eq:plane-boundary-dyadic}
 V_B=2V_L,\qquad N_L\text{ odd},\qquad
 \nu_B=2\nu_L-1.
\end{equation}

For the balanced pair $(\chi\eta,\chi^m)$, the designated
leaf is eligible, since its character is
\[
 \chi^{N_L+mM_L}(-1)^{N_L}=(-1)(-1)=1.
\]
At the root $t$ represented by $\chi$, original saturated
exclusion gives zero exponent in
$\Delta(-t,t^m)$. For a connected eligible exceptional
component $C$, let $a(C)$ count eligible arrows and
$b(C)$ its noneligible boundary edges. As before
\[
 \sum_{E\in C}(v_E-2)=a(C)+b(C)-2.
\]
There is a noneligible boundary on a path to an $H$ arrow,
and there cannot be precisely one. Hence $b(C)\ge2$.
All component exponents are nonnegative, so their zero
sum forces $a(C)=0$, $b(C)=2$. A nonrupture boundary
vertex is an isolated bivalent curve. A rupture boundary
vertex has its eligible leaf and therefore both exterior
neighbours noneligible; its entire component is just
$(B,L)$. These are all balanced components. Lemma
\ref{lem:plane-dyadic} gives their actual coefficients
$qC,-C,C$, and their even-$\ord g$ series vanish by
\eqref{eq:plane-dyadic-even} with both valuation variables.

For the other pair $(\chi,\chi^m)$, the designated leaf
is noneligible, whereas every eligible rupture has even
$N_B$. An eligible strict arrow is pure $g$, and
$\chi^n=1$ with $d$ even makes its multiplicity even.
Apply the full-matrix Lemma~\ref{lem:plane-parity} with
$e_i=N_i$. A nonrupture with a noneligible neighbour is
an isolated bivalent curve; there is no omitted regional
boundary in this full common-point graph. Its four row
checks therefore apply on the entire exceptional lattice.
Every nonzero possible coefficient has even $\ord g$.
In particular the odd-$\ord g$ coefficients of this pair
are zero.

\subsubsection*{The quadratic dominant range}

Let $\chi=\eta$. At a generic point of
every $H$ branch the transverse exponent is $mh$. The
spectral condition implies that $mh$ is odd, so $m$ is odd.
The balanced pair is now $(1,\eta)$, also the pair in the
$x^2$-dominant range. Suppose it had a dyadic pair.
Leaf eligibility gives $M_L$ even, whereas
\eqref{eq:plane-boundary-dyadic} gives $N_L$ odd.
Both exterior neighbours of $B$ have odd $M$, being
noneligible for $(1,\eta)$. The principal $g$-divisor
relation at $B$ makes their $N$ sum odd. Exactly one
exterior neighbour $J$ has odd $N$ and odd $M$, hence is
eligible for $(\eta,\eta^m)=(\eta,\eta)$.

It cannot be a strict $H$-containing branch by the
neighbouring transverse exclusion, and a pure-$g$ arrow
has $M=0$. Thus $J$ is exceptional and joins the eligible
$B$ in a nonsingleton component of the latter pair.
Its odd $N$ contradicts the full-matrix parity conclusion.
There is no balanced dyadic pair for $\chi=\eta$.
Every remaining balanced component is an isolated
bivalent Kummer-zero curve, and consequently
\begin{equation}\label{eq:plane-boundary-all-high}
 \int_{\{\ord g=n,\ \ord H=l\}}
       \eta(\ac H)\,dy\,dz=0
 \quad\text{for every }n,l
\end{equation}
on the complete common-point ball.

\subsubsection*{All original shells and their root tails}

Fix $g=\pi^n u$, $H=\pi^l v$, $n,l\ge1$, and put
$T=q^{-s}$. Multiply each of the following $x$-integrals
by the retained common factor $\chi^m(v)T^{ml}$.
For $k=2$ and $\ord x=j\ge1$ the exact contributions are
\begin{equation}\label{eq:plane-boundary-shells}
 \begin{array}{ll}
 2j<n:&(1-q^{-1})q^{-j}T^{2j}\one_{\chi^2=1},\\[2pt]
 2j>n:&(1-q^{-1})q^{-j}T^n\chi(u),\\[2pt]
 2j=n:&q^{-j-1}T^n
            \displaystyle\sum_{w\in\F_q^\times}\chi(u+w^2).
 \end{array}
\end{equation}
At a nonzero balanced root, $2w$ is a unit. Its full
Hensel ball maps to $\pp$ under $u+w^2$, so its whole
tail is zero, as recorded by $\chi(0)=0$ in the finite sum.

If $\chi^2\ne1$, the first range vanishes. At $n=2a$,
the entire second-range tail has measure $q^{-a-1}$;
it cancels the omitted $w=0$ term of the balanced sum.
The result is
\[
 q^{-a-1}T^n\eta(-1)J(\eta,\chi)(\chi\eta)(u).
\]
For $n=2a+1$ there is no balance, and the remaining
tail is $q^{-a-1}T^n\chi(u)$. The even balanced
coefficients and odd unbalanced coefficients have
already been proved zero with $l$ fixed.

If $\chi=\eta$, the exact finite sum is
$\sum_{w\in\F_q}\eta(u+w^2)=-1$ for $u\ne0$.
The even block is therefore independent of $u$ and is
killed by \eqref{eq:plane-boundary-all-high}. Each retained
$2j<n$ shell is killed by the same equation, with its
actual finite range $1\le j<n/2$. The odd second-range
part is killed by the full-matrix parity assertion.
This accounts for every quadratic dominant shell.

For general $k\ge3$ replace $2j$ by $kj$ in
\eqref{eq:plane-boundary-shells}; the first range contains
$\one_{\chi^k=1}$ and the balanced sum is
$\sum_{w\ne0}\chi(u+w^k)$. Its expansion is
\eqref{eq:plane-twofunction-Jacobi} with $v=1$.
For $n=ka+r$, $0\le r<k$, the whole $g$-dominant
tail is $q^{-a-1}\chi(u)T^n$; it cancels the
$-\chi(u)$ balanced term when $r=0$, and remains
when $r>0$. The $x^k$-dominant shells are $j<a$
in the first case and $j\le a$ in the second.
All these channels are precisely
\eqref{eq:plane-boundary-pairs}, whose separate $n,l$
coefficients were proved zero. This establishes the
original common-point integral with every shell bound
and Haar factor unchanged.

\subsubsection*{Arithmetic descent and the common finite set}

In a split identity SNC chart, at least one strict branch
contains $H$. Its character is nontrivial in every actual
pair by \eqref{eq:plane-boundary-transverse}, so normal
unit averaging kills every fixed pair of plane valuations.
For a nonsplit two-branch node, the original norm expression
\eqref{eq:plane-nonsplit-norm}, now with $h=H$, has equal
branch vectors and a nontrivial common normal character.
Its sum is zero on every $K$ valuation shell. On the
exceptional fibre, conjugate curves are disjoint and
the pair's unique intersection is rational whenever
it contributes; the scalar $C$ in the dyadic computation
is therefore its original-field Frobenius scalar.

Choose once the algebraic plane resolution, the fixed
resolutions of $F$ and $H^m$, and the finite algebraic
charts used above. A nonzero tame zero-tube term on the
original resolution requires its order to divide one
of finitely many positive multiplicities. The relevant
Kummer covers and incidence data can thus be spread
after excluding one finite set, along with primes
dividing $k$ and the fixed multiplicities. For wild
characters use Lemma~\ref{lem:wild} on the original
$F$ resolution. Every residual weight remains one
constant on the complete source ball throughout all
cancellations. Unit-value balls contribute the stated
constant in $s$, completing the proof.
\end{proof}

\section{Cayley families from reduced surfaces}
\label{sec:cayley}

Let $Z\subset\A_{\Bbbk}^n$ be a nonempty reduced closed subscheme, pure of
dimension two, and put $c=n-2$. In this section $c\ge1$. Choose generators
$P_1,\ldots,P_r$ of the defining ideal $I_Z$, and put $k_0=r-c$.
Any generating set is allowed. Let $R\in \Bbbk[x]$ be nonzero on
every irreducible component of $Z$,
and suppose that
\begin{equation}\label{eq:cayley-source-assumptions}
 \Sing Z\subset V(R).
\end{equation}
For $M\ge1$ define polynomials in the original $n+r$ variables by
\[
 F_0(x,\lambda)=\sum_{j=1}^r\lambda_jP_j(x),\qquad
 F_M(x,\lambda)=F_0(x,\lambda)+R(x)^M.
\]
For a closed $S\subset Z\cap V(R)$ and an integer $h\ge0$ write
\begin{equation}\label{eq:cayley-original-domain}
 Z_{M,S,h}(\chi,s)=
 \int_{\substack{x\in\OO^n,\ \bar x\in S(\F_q)\\
                 \lambda\in\pp^h\OO^r}}
       \chi(\ac F_M(x,\lambda))|F_M(x,\lambda)|^s\dd x\dd\lambda.
\end{equation}
Models over a localization of the ring of integers of $\Bbbk$ are understood.

\begin{theorem}\label{thm:cayley}
Fix the preceding data and $h$. There is an integer $M_0$, specified in
\eqref{eq:cayley-threshold}, with the following property. For every fixed
$M\ge M_0$, outside a finite set of places independent of the character,
\[
 \Sat_e(F_M),\qquad e=\ord\chi>1,
 \quad\Longrightarrow\quad Z_{M,S,h}(\chi,s)=0.
\]
Characters of every conductor are allowed. Under the same spectral
hypothesis the integral over $\OO^n\times\pp^h\OO^r$ is independent of
$s$, and hence entire. In particular the standard full-space integral
and the complete origin residue integral satisfy holomorphy, taking
$h=0$ and $h=1$, respectively, and choosing $M$ accordingly.
\end{theorem}

The spectral hypothesis concerns every point of the zero fibre of
$F_M$, including every parameter vector $\lambda$. The parameter
domain is the zero-centred ball $\pp^h\OO^r$, and $h$ is fixed before
$M_0$ is chosen. For $c=0$, the polynomial is $R^M$ on $\A^2$ with
unused parameters, and the plane-curve result applies.

\subsection{A fixed factorization and the size of the power}

Use a strong factorizing resolution of the reduced ideal
\cite[Theorem 7.3]{BEV2005}. Thus $\pi:W\to\A^n$ is proper, $W$ is
smooth, and the strict transform $Y$ of $Z$ is smooth and transverse
to the exceptional boundary. Moreover,
\begin{equation}\label{eq:cayley-factorization}
 I_Z\OO_W=\OO_W(-A)I_Y,\qquad A=\sum_i a_iE_i.
\end{equation}
The resolution is an isomorphism over the complement of $Z\cap V(R)$.
Resolve the function $R|_Y$ and its boundary
by additional point blowups on $Y$, realized by ambient blowups. Finish
these operations before choosing $M$. We can and do arrange that the
boundary on $Y$ has simple normal crossings and that all exceptional
centres lie over $Z\cap V(R)$.  We also arrange that each component
of $Y$, viewed over the corresponding normalization component of
$Z$, dominates its minimal good resolution of $R=0$.  Further
point blowups achieve this before $M$ is chosen. Consequently
\[
 b_i=\ord_{E_i}(\pi^*R)>0
\]
for every exceptional divisor relevant to \eqref{eq:cayley-factorization}.
Set $R_0=R|_Y$. In local coordinates near $Y$ one has
\begin{equation}\label{eq:cayley-local-factorization}
 \begin{aligned}
 Y&=\{u_1=\cdots=u_c=0\},&
 \pi^*I_Z&=z^a(u_1,\ldots,u_c),\\
 \pi^*R&=z^b r(z,u,w),&
 \pi^*\dd x&=\epsilon(z,u,w)z^{\nu-1}\dd z\dd u\dd w.
 \end{aligned}
\end{equation}
Here $z$ denotes the exceptional coordinates through the point, the
multi-index notation denotes their products, and $\epsilon$ is a unit.
On $Y$, the two base coordinates are distributed between $z$ and $w$.
The strict zero divisors of $R_0$ are also included in its surface
normal-crossing boundary; their order in $A$ is zero.

The polynomial $F_0$ is nonzero because $c\ge1$. Choose any fixed global
log resolution of $F_0$, and let $B_0$ be the maximum of its positive
total-transform multiplicities. Every eigenorder of every local
monodromy of $F_0$ divides one of those multiplicities, by the
normal-crossing nearby-cycle description. In particular it is at most
$B_0$. One sufficient choice is
\begin{equation}\label{eq:cayley-threshold}
 M_0=\max\left\{2,h+1,B_0+1,
       \max_i\left\lceil\frac{a_i+h+1}{b_i}\right\rceil\right\}.
\end{equation}
The last maximum is omitted if the factorization has no exceptional
divisors. This choice gives
\begin{equation}\label{eq:cayley-positive-tail}
 Mb_i-a_i\ge h+1,\qquad M\ge h+1,\qquad M>B_0.
\end{equation}
It is independent of the order and conductor of a character.

After excluding finitely many places, every displayed resolution,
coordinate system and relevant minor has good integral reduction. The
normalized original generators $z^{-a}\pi^*P_j$ generate $I_Y$. Select
$c$ of them with independent conormal classes, and use these as the
normal coordinates $u_i$. Every remaining normalized generator is an
exact regular linear combination of the $u_i$. Subtracting these
combinations in the generator list is an invertible integral triangular
operation. Its transpose on the parameters is an actual integral
$\mathrm{GL}_r$ change. It preserves $\pp^h\OO^r$ and Haar measure and
puts the linear part of the phase into $z^a\sum_{i=1}^c u_i\lambda_i$.
The unused $k_0$ parameters remain present.

Write $r_0(z,w)=r(z,0,w)$. The identity
\[
 r^M-r_0^M=(r-r_0)\sum_{j=0}^{M-1}r^j r_0^{M-1-j}
             =\sum_{i=1}^c u_iS_i
\]
is an exact identity of regular functions. The parameter translations
$\lambda_i\mapsto\lambda_i+z^{Mb-a}S_i$ therefore give
\begin{equation}\label{eq:cayley-exact-split-phase}
 F_M\pi=R_0^M+z^a\sum_{i=1}^c u_i\lambda_i.
\end{equation}
On a residue disk with an exceptional coordinate in $\pp$, the first
inequality in \eqref{eq:cayley-positive-tail} puts every translation in
$\pp^h$. If there is no such coordinate, the relevant base disk has
$R\equiv R_0\equiv0\pmod\pp$; the divided power sum in the preceding
display belongs to $\pp^{M-1}$. Thus $M\ge h+1$ gives the same conclusion.
These translations preserve the whole original parameter ball, at every
conductor. At a complex marked point over $Z\cap V(R)$ they vanish,
which is needed in the later monodromy comparison.

\subsection{The exact calculation at arbitrary conductor}

\begin{lemma}\label{lem:cayley-parameter-average}
Let $\chi\ne1$, put $a_\chi=a(\chi)$, and fix $x$ with $R(x)\ne0$.
Set
\[
 b(x)=\min_j\ord P_j(x),\qquad m(x)=M\ord R(x),
\]
using $b(x)=+\infty$ if all $P_j(x)$ vanish. Then
\begin{equation}\label{eq:cayley-parameter-average}
 \int_{\pp^h\OO^r}\chi(\ac F_M)|F_M|^s\dd\lambda
 =q^{-hr}\one_{\{b(x)+h\ge m(x)+a_\chi\}}
       \chi^M(\ac R(x))|R(x)|^{Ms}.
\end{equation}
\end{lemma}
\begin{proof}
The image of the parameter map $\lambda\mapsto\sum\lambda_jP_j(x)$ is
$\pp^{b(x)+h}$. Its pushforward Haar measure is uniform on that ideal
and has total mass $q^{-hr}$. If $b(x)+h\le m(x)$, addition of $R(x)^M$
preserves the ideal. Every nonzero valuation shell then contains the
average of the nontrivial character $\chi$ over $\OO^\times$, so its
contribution is zero. The phase-zero point has measure zero. This
calculation is made in a convergent right half-plane.

If $b(x)+h>m(x)$, write $L=b(x)+h-m(x)\ge1$. The valuation of the phase
is $m(x)$, and its remaining multiplicative factor ranges uniformly
over $1+\pp^L$. The normalized additive measure on this coset is also
its normalized multiplicative Haar measure: multiplication by a member
of $1+\pp^L$ has absolute Jacobian one. Its character average is one
exactly when $\chi|_{1+\pp^L}=1$, and is zero otherwise. The former
condition is $L\ge a_\chi$. This proves the formula, including the case
$b(x)=+\infty$. The set $R=0$ has ambient Haar measure zero and can be
discarded before this calculation.
\end{proof}

Apply the lemma to \eqref{eq:cayley-exact-split-phase}. For fixed base
coordinates on $Y$, put $m=M\ord R_0$ and $a_0=\ord z^a$. The surviving
normal vectors are exactly
\begin{equation}\label{eq:cayley-normal-cutoff}
 u\in\pp^{m-a_0-h+a_\chi}\OO^c.
\end{equation}
The exponent is at least one by \eqref{eq:cayley-positive-tail}, both
on exceptional disks and on disks of a strict zero divisor of $R_0$.
In particular this is a full ball inside the original normal residue
disk. Larger conductor shrinks it and requires no increase of $M$.
The volume of the normal ball, multiplied by the original parameter
volume, is
\begin{align}
 q^{-hr}q^{-c(m-a_0-h+a_\chi)}
  &=q^{-c a_\chi-h(r-c)}q^{-cm+ca_0}\notag\\
  &=q^{-c a_\chi-hk_0}|R_0|^{Mc}|z|^{-ca}.
 \label{eq:cayley-volume-calculation}
\end{align}
The absolute value of $\epsilon$ in
\eqref{eq:cayley-local-factorization} is one on a good residue disk,
so this integration replaces it by its restriction at $u=0$. A chart
away from $Y$ has a normalized generator which is a unit. On such a
chart \eqref{eq:cayley-positive-tail} gives $b(x)+h\le m(x)$, so
Lemma~\ref{lem:cayley-parameter-average} makes its contribution zero.
Properness supplies the lift of every original arc whose generic point
is off the exceptional image. The excluded arcs form a measure-zero
set. Thus the calculation has included the whole original domain.

\subsection{The kernel and its canonical differential}

Put $Z^\circ=Z\setminus V(R)$, which is smooth by
\eqref{eq:cayley-source-assumptions}. Define
\begin{equation}\label{eq:cayley-main-kernel}
 \mathcal K^\circ=\{(x,\lambda):x\in Z^\circ,
                   \textstyle\sum_j\lambda_j\dd P_j(x)=0\},
 \qquad \mathcal K=\overline{\mathcal K^\circ}_{\mathrm{red}}.
\end{equation}
This is the reduced closure of a vector bundle of rank $k_0$ over the
smooth surface $Z^\circ$. Therefore $\mathcal K$ is pure of dimension
$D=2+k_0$, and $\mathcal K\setminus V(R)=\mathcal K^\circ$ is smooth.

The normalized original generators on $Y$ give the exact sequence
\begin{equation}\label{eq:cayley-conormal-sequence}
 0\longrightarrow E\longrightarrow\OO_Y^r
 \longrightarrow N^*_{Y/W}\otimes\OO_Y(-A)
 \longrightarrow0.
\end{equation}
In particular $E$ is an actual subbundle of the original trivial
parameter bundle. It is classified by a morphism
$\gamma:Y\to\Gr(k_0,r)$. Its total space is closed in
$Y\times\A^r$, and the induced morphism
\[
 q_E:\Tot E\longrightarrow \mathcal K
\]
is proper and is an isomorphism over $R\ne0$. The image is exactly the
closure in \eqref{eq:cayley-main-kernel}, since the image is closed and
the open vector bundle is dense in every component of $\Tot E$.

We record the differential, including its transition functions. On
$Z^\circ$, choose $c$ independent original equations $P_i$ indexed by
$I$, and let $J$ be the complementary parameter indices. The equations
$\sum\lambda_j\dd P_j=0$ solve the parameters $\lambda_I$ in terms of
$\lambda_J$. Let $\omega_I$ be the residue form specified by
\[
 \bigwedge_{i\in I}\dd P_i\wedge\omega_I
       =\dd x_1\wedge\cdots\wedge\dd x_n,
\]
with signs determined by the displayed ordering. The local top form on
$\mathcal K^\circ$ is $\omega_I\wedge\bigwedge_{j\in J}\dd\lambda_j$, with
the complementary ordering sign. If another set of independent
equations satisfies $\dd P_{I'}=C\dd P_I$ on $Z^\circ$, the residue
form is multiplied by $(\det C)^{-1}$. The determinant of the induced
change of the free kernel coordinates is $\det C$, with precisely the
complementary sign. These factors cancel. Thus the forms glue to a
nowhere-zero form $\Omega_{\mathcal K}$ on $\mathcal K^\circ$.

The same construction follows from determinants in
\eqref{eq:cayley-conormal-sequence}:
\begin{align}
 \det E&=\det N_{Y/W}\otimes\OO_Y(cA),\notag\\
 \omega_{\Tot E}
  &=p^*(\omega_Y\otimes(\det E)^{-1})
    =p^*((\omega_W\otimes\OO_W(-cA))|_Y).
 \label{eq:cayley-canonical-bundle}
\end{align}
Here $p:\Tot E\to Y$ is the projection, and adjunction was used in the
last equality. Since $P_i\pi=z^a u_i$, restriction to the conormal
submodule $N^*_{Y/W}\subset\Omega_W^1|_Y$ gives
\[
 (\dd(P_i\pi))|_Y=z^a(\dd u_i)|_Y.
\]
Dividing the ambient form by the wedge of these restricted ambient
differentials and retaining the free parameter coordinates gives
\begin{equation}\label{eq:cayley-actual-form}
 q_E^*\Omega_{\mathcal K}
    =\epsilon(z,0,w)z^{\nu-ca-1}\dd z\dd w
          \dd\kappa_1\cdots\dd\kappa_{k_0}.
\end{equation}
This rational form is translation invariant along the vector fibres.
Its divisorial zeros and poles are supported on $R_0=0$.

Let $D_{\mathcal K,0}\subset\Tot E(K)$ consist of pairs
$(y,\lambda)$ satisfying
\[
 \pi(y)\in\OO^n,\qquad
 \overline{\pi(y)}\in S(\F_q),\qquad
 \lambda\in\OO^r.
\]
A unit minor in \eqref{eq:cayley-conormal-sequence} supplies an integral left
inverse to $E\hookrightarrow\OO_Y^r$, so in those coordinates the
condition is precisely $\kappa\in\OO^{k_0}$. Combining
\eqref{eq:cayley-volume-calculation} and
\eqref{eq:cayley-actual-form} proves the exact identity
\begin{equation}\label{eq:cayley-exact-haar-reduction}
 Z_{M,S,h}(\chi,s)=q^{-c a_\chi-hk_0}
  \int_{D_{\mathcal K,0}}\chi^M(\ac R_0)
       |R_0|^{M(s+c)}|q_E^*\Omega_{\mathcal K}|.
\end{equation}
The kernel lattice on the right has depth zero. The factor for depth
$h$ is already outside the integral. All possible negative exponents of
the rational density are on divisors of positive $R_0$ multiplicity;
thus a common right half-plane ensures convergence before any rational
continuation is used.

\subsection{A monodromy identity at every parameter vector}

We next transfer the spectral hypothesis on $F_M$ to the same kernel
that occurs in \eqref{eq:cayley-exact-haar-reduction}.

\begin{lemma}\label{lem:cayley-monodromy-identity}
For every original point $p=(x,\lambda)$ with $x\in Z\cap V(R)$,
\begin{equation}\label{eq:cayley-monodromy-identity}
 \Zmon_{F_M,p}(t)=\Zmon_{F_0,p}(t)\Zmon_{R|_{\mathcal K},p}(t^M).
\end{equation}
The last factor is interpreted as one off $\mathcal K$.
\end{lemma}
\begin{proof}
The cone of the natural map
$\Q_{\mathcal K}\to Rq_{E*}\Q_{\Tot E}$ is supported on $R=0$, since $q_E$ is
an isomorphism off that fibre. Nearby cycles kill a complex supported
on the zero fibre and commute with proper pushforward. Consequently
\begin{equation}\label{eq:cayley-proper-nearby}
 Rq_{E*}\psi_{R_0}\Q_{\Tot E}
          \simeq\psi_{R|_{\mathcal K}}\Q_{\mathcal K}.
\end{equation}
In the factorizing charts the exact transformations leading to
\eqref{eq:cayley-exact-split-phase} fix the marked fibre. At a point over
$Y$ which is outside $\Tot E$, one normal parameter is nonzero. The tail can then be
absorbed in its paired normal coordinate; its positive orders guarantee
that this change fixes the point. Away from $Y$, a normalized generator
is a unit and a parameter translation absorbs the tail. Hence the
quotient of local monodromy functions is supported on $\Tot E$.

At a point of $\Tot E$, use the two surface normal-crossing coordinates
and suppress passive smooth coordinates. The remaining germ is
\begin{equation}\label{eq:cayley-local-monomial-pair}
 z^a\left(\sum_{i=1}^c u_iv_i+u_0(z)z^b\right),
 \qquad b_j>0,
\end{equation}
where $u_0$ is an analytic unit and $a+b$ is the multiplicity vector of
$R_0^M$. There is an explicit unit removal. Replace $v_i$ by
$v_i/u_0(z)$, so the expression is a unit times
$P=z^a(\sum u_iv_i+z^b)$. Give each active $z_j$ weight $2$ and each
$u_i,v_i$ weight $\sum b_j$. Then $P$ has positive weighted degree
$D_P=2\sum(a_j+b_j)$. If $B$ is its remaining unit, choose a local
analytic $D_P$-th root and set
\[
 X_j'=X_jB(X)^{w_j/D_P}
\]
in each active coordinate of weight $w_j$. The derivative at the marked
origin is an invertible diagonal matrix, and weighted homogeneity gives
$P(X')=B(X)P(X)$. Thus this is an actual local coordinate equivalence.
The same argument removes the common unit in the corresponding
$z^a\sum u_iv_i$ model. Passive coordinates are unchanged.

For a polynomial with positive weights, weighted radial contraction
identifies its local Milnor fibre with its affine fibre of value one,
compatibly with the finite diagonal monodromy $T_P$
\cite[Example 2.10]{Maxim2020}. On the affine fibre of $P$, the
algebraic action
\[
 (u,v,z)\longmapsto(\rho u,\rho^{-1}v,z),\qquad\rho\in\C^\times,
\]
commutes with every power $T_P^j$ of that finite monodromy. Finite-order
Lefschetz and Euler localization for this torus give
\[
 \sum_i(-1)^i\Tr(T_P^j\mid H^i(P^{-1}(1)))
   =\ch\bigl((P^{-1}(1))^{T_P^j}\bigr)
   =\ch\bigl((\{z^{a+b}=1\})^{T_P^j}\bigr).
\]
Indeed, the torus-fixed locus is precisely $u=v=0$. For
$z^a\sum u_iv_i$, the corresponding fixed locus in its value-one fibre
is empty, so every alternating trace is zero. The identity
\[
 \log\Zmon(t)=-\sum_{j\ge1}
        \left(\sum_i(-1)^i\Tr(T_P^j\mid H^i)\right)\frac{t^j}{j}
\]
therefore gives, at the kernel point,
\[
 \frac{\Zmon_{F_M\pi}(t)}{\Zmon_{F_0\pi}(t)}
       =\Zmon_{R_0^M}(t)=\Zmon_{R_0}(t^M).
\]
The final equality follows from the $M$ cyclically permuted nearby
fibres of $R_0^M$. The hyperbolic torus acts on the affine fibre
used in this computation.

The ambient modification $\pi\times\id$ is proper and is an
isomorphism away from both original zero fibres, because every centre
lies over $Z\cap V(R)$. Apply the proper Euler product
\eqref{eq:proper-euler-product} over its entire fibre above $p$.
The local quotient just computed and
\eqref{eq:cayley-proper-nearby} identify the quotient with
$\Zmon_{R|_{\mathcal K},p}(t^M)$. This proves
\eqref{eq:cayley-monodromy-identity} at every original parameter vector.
\end{proof}

\subsection{Spectral exclusion on the kernel and on the source}

We detect each nonzero monodromy block at a general point of its
support.

\begin{lemma}\label{lem:cayley-spectral-transfer}
Suppose $\Sat_e(F_M)$, and put $d=e/\gcd(e,M)$. If $\mathcal K\cap V(R)$ is
nonempty, then $d>1$ and $\Sat_d(R|_{\mathcal K})$. The same exclusion holds on
$Z$ and on every branch of its normalization.
\end{lemma}
\begin{proof}
If a reduced pure $D$-dimensional variety $X$ has smooth dense
$U=X\setminus V(f)$, then
$\IC_X|_U=\Q_U[D]$. Nearby cycles depend only on this restriction, so
\begin{equation}\label{eq:cayley-perverse-comparison}
 \psi_f\Q_X[D-1]\simeq\psi_f[-1]\IC_X
\end{equation}
is perverse. In particular this applies to $X=\mathcal K$. A nonzero generalized
monodromy eigenblock has, on a smooth open subset of a maximal support
component, precisely one nonzero stalk degree and positive rank. Its
alternating multiplicity is consequently nonzero at some point. This
uses the perverse normalization of $\IC_X$ and the exactness of
$\psi_f[-1]$ on perverse sheaves \cite[Theorem 4.21]{Maxim2020}.

Suppose that the kernel has an eigenvalue $\alpha$ of order $b$ with
$d\mid b$. The preceding argument supplies a point at which the
multiplicity of $\alpha$ in $\Zmon_{R|_{\mathcal K}}$ is nonzero. There is an
$M$-th root of $\alpha$ of exact order $Mb$. To see this, write
$\alpha=\exp(2\pi i a/b)$ with $\gcd(a,b)=1$. Choose an integer
$a'\equiv a\pmod b$ coprime to every prime dividing $M$ but not $b$,
using the Chinese remainder theorem. Then
$\beta=\exp(2\pi i a'/(Mb))$ has the required properties. The elementary
valuation criterion
\[
 e\mid Mb\quad\Longleftrightarrow\quad
       e/\gcd(e,M)\mid b
\]
shows that $\beta$ is forbidden by $\Sat_e(F_M)$. Its order exceeds
$B_0$, so the $F_0$ factor in
\eqref{eq:cayley-monodromy-identity} cannot cancel it. This contradiction
proves $\Sat_d(R|_{\mathcal K})$.

If $d=1$ and the zero fibre is nonempty, choose a point reached by the
nearby nonempty fibres. Their unreduced $H^0$ contains the invariant
constant class. The corresponding nearby eigensheaf is nonzero, hence
is detected somewhere by \eqref{eq:cayley-perverse-comparison}. Its
primitive $M$-th lift contradicts $M>B_0$ and the original spectral
condition exactly as above. Hence $d>1$.

The kernel is conical in the original parameter coordinates and
contains the zero section $Z$. At $(x_0,0)$ the homotopy
$(x,\lambda)\mapsto(x,t\lambda)$, $0\le t\le1$, preserves $\mathcal K$, the
function $R$, and a small ball about $(x_0,0)$. It retracts the complete
nearby family onto the nearby family of $R|_Z$. This is a homotopy over
the punctured target, so the resulting cohomology isomorphism commutes
with monodromy. Thus every source stalk inherits $\Sat_d$.

Finally let $\rho:Z^\nu\to Z$ be the finite normalization. It is an
isomorphism over $R\ne0$, because this open part is smooth. The same
nearby-cycle comparison as in \eqref{eq:cayley-proper-nearby} identifies
the source stalk at $x$ with the direct sum of the normalization stalks
over the finite fibre $\rho^{-1}(x)$, degree by degree. This gives the
claimed exclusion on every normal branch.
\end{proof}

\subsection{The normal-surface graph}

We give the surface graph argument needed for the arithmetic step. This
is the geometric part of Veys's normal-surface holomorphy proof
\cite[\S\S3.1--3.4]{Veys1999}.

\begin{lemma}\label{lem:cayley-minimal-graph}
Let $f$ be a nonzero regular function on a normal surface, with
$\Sat_d(f)$ and $d>1$. In a minimal good resolution of $f$ near a zero
point, every divisor of multiplicity divisible by $d$ is exceptional.
Each such exceptional curve is rational and has exactly two boundary
points, each lying on a component whose multiplicity is not divisible
by $d$. In particular these exceptional curves are pairwise disjoint.
\end{lemma}
\begin{proof}
Call a multiplicity, or its divisor, eligible when it is divisible by
$d$. A strict divisor is not eligible: at a generic smooth point of
that divisor the function is a unit times a transverse coordinate to
its multiplicity, whose $H^0$ contains every root of that order.

Let $C_i$ be the exceptional curves, let $N_i$ be their multiplicities,
and let $C_i^\circ$ be the curve with all intersections with other zero
divisors removed. The total zero divisor is connected near the marked
point. For an eligible connected block $B$, let $v$ be its number of
vertices, $a$ its number of internal edges counted with multiplicity,
and $b$ its number of external boundary edges. Let $g_i$ be the genera.
The first Betti number of the connected graph is $b_1(B)=a-v+1$. Then
\begin{equation}\label{eq:cayley-block-euler}
 \sum_{i\in B}\ch(C_i^\circ)
   =2v-2\sum_{i\in B}g_i-2a-b
   =2-2b_1(B)-2\sum_{i\in B}g_i-b.
\end{equation}
There is at least one external edge: otherwise connectedness would
put the strict zero divisors in this exceptional block. There cannot
be exactly one. At its attachment curve the principal-divisor
intersection identity
\begin{equation}\label{eq:cayley-principal-intersection}
 -\kappa_iN_i+\sum_{j\ne i}(C_i\cdot C_j)N_j=0,
 \qquad\kappa_i=-C_i^2,
\end{equation}
would force the multiplicity of the single external neighbor to be
divisible by $d$. Thus $b\ge2$, and
\eqref{eq:cayley-block-euler} is nonpositive.

A'Campo's formula and $\Sat_d(f)$ show that the sum of these Euler
characteristics over all eligible curves is zero. Since each block
has a nonpositive sum, each block has sum zero. The same statement
holds with any positive multiple of $d$ in place of $d$.

Suppose that a vertex in an eligible block has positive open Euler
characteristic. It is a rational leaf. Follow its dead chain of
rational two-valent curves until the first vertex of negative open
Euler characteristic. Such a vertex exists because the block sum is
zero. Every intermediate vertex is still eligible by
\eqref{eq:cayley-principal-intersection}. Along a minimal dead chain
the two neighbours of every intermediate vertex are distinct, and
the self-intersection numbers are $-\kappa_j$ with $\kappa_j\ge2$:
a rational $(-1)$-curve of valency at most two on that chain could
otherwise be contracted while preserving a good resolution. If the
leaf multiplicity is $N$, the identities
\[
 N_1=\kappa_0N,\qquad
 N_{j+1}=\kappa_jN_j-N_{j-1}
\]
give $N_{j+1}=D_jN$, where
$D_{-1}=1$, $D_0=\kappa_0$, and
$D_j=\kappa_jD_{j-1}-D_{j-2}$. These positive integers strictly
increase. Hence the terminal negative vertex has multiplicity
$N'=D N>N$, with $D\ge2$.

Apply the zero block sum with $N'$ in place of $d$. The block containing
that negative vertex has a positive vertex of multiplicity divisible
by $N'$. Starting at this positive leaf repeats the construction and
strictly increases the multiplicity of a positive vertex. Finiteness
of the graph makes this impossible. Therefore every eligible vertex
has nonpositive open Euler characteristic, and the zero block sums
make all of them zero.

A zero open Euler characteristic means a rational two-valent curve
or an elliptic curve with no boundary points. The latter, and a closed
cycle of rational two-valent curves, cannot meet the strict zero
divisor, contradicting connectedness. The remaining eligible blocks
are chains of rational curves with two external edges. If a chain
has at least two vertices, its endpoint has one eligible neighbor and
one external neighbor. Equation~\eqref{eq:cayley-principal-intersection}
again forces that external neighbor to be eligible, a contradiction.
Thus every block consists of one rational curve with two boundary
points, both incident to noneligible components.
\end{proof}

The fixed surface model $Y$ may dominate this minimal model. We next
descend its kernel bundle while simplifying the eligible graph.

\subsection{Constancy of the kernel planes on eligible curves}

\begin{lemma}\label{lem:cayley-grassmann-constant}
Under the hypothesis of Theorem~\ref{thm:cayley}, the classifying map
$\gamma:Y\to\Gr(k_0,r)$ is constant on every eligible curve for
$d=e/\gcd(e,M)$, and on each connected union of such curves.
\end{lemma}
\begin{proof}
The assertion is automatic if $k_0=0$. Every eligible curve maps to a
point $x_0$ of $Z$: a curve dominating a divisor on the normalization
would contradict the generic transverse spectrum, as in
Lemma~\ref{lem:cayley-minimal-graph}.

Suppose that $\gamma$ is nonconstant on an eligible irreducible curve
$C$. Set
\[
 W_C=\bigcap_{y\in C}E_y\subset\C^r.
\]
Then $\dim W_C\le k_0-1$. For a parameter vector
$\lambda\notin W_C$, the incidence subset
$\{y\in C:\lambda\in E_y\}$ is a proper closed subset of the proper
curve $C$, and is therefore finite. It follows that the image $V_C$ of
$\Tot(E|_C)$ in the original parameter space has dimension $k_0+1$.

The whole fibre over $x_0$ has finitely many curves and isolated
points. In $V_C$, avoid the following finite
union: the $k_0$-plane associated to every curve on which $\gamma$ is
constant; the planes over every boundary crossing and every isolated
point of the base fibre; and the common kernel $W_D$ for every other
nonconstant curve $D$ in the fibre. Each of these sets has dimension at
most $k_0$, and none can cover $V_C$. Choose $\lambda$ outside their
union. The complete fibre $q_E^{-1}(x_0,\lambda)$ is finite, and each
of its points lies on the smooth stratum of a single divisor of $R_0$.

At such a point the nearby fibre of $R_0$ is that of a unit times
$z^{N_i}$, with passive smooth factors. Its cohomology is concentrated
in $H^0$ and contains every $N_i$-th root. By
\eqref{eq:cayley-proper-nearby}, the complete nearby cohomology of the
kernel at $(x_0,\lambda)$ is the direct sum of these $H^0$ groups.
The primitive $N_C$-th root supplied by a point on $C$ cannot cancel.
Since $d\mid N_C$, this contradicts
Lemma~\ref{lem:cayley-spectral-transfer}. Thus $\gamma|_C$ is constant.
At the intersection of two eligible curves the two constant planes
are their common fibre $E_y$, so constancy holds on every connected
eligible block.
\end{proof}

\subsection{Contraction with the original bundle and lattice}

The smooth model $Y$ dominates the minimal good model by finitely many
point blowups over the zero divisor. At a free point the new
multiplicity is the old one; at a crossing it is the sum of the two
old ones. Thus there are five possibilities:
\[
\begin{array}{c|c}
\text{centre}&\text{new divisor}\\ \hline
\text{free point on an eligible curve}&\text{eligible leaf}\\
\text{eligible--eligible crossing}&\text{eligible subdivision}\\
\text{eligible--noneligible crossing}&\text{noneligible}\\
\text{noneligible--noneligible crossing}&
                  \text{noneligible or an isolated eligible curve}\\
\text{free point on a noneligible curve}&\text{noneligible}.
\end{array}
\]
Starting with Lemma~\ref{lem:cayley-minimal-graph}, induction shows that
each eligible block is a rational tree with exactly two noneligible
external edges. Both attach to one distinguished curve: the original
isolated curve, or the isolated curve born at a crossing of two
noneligible curves. Every other vertex in the block was created above
a free point of this distinguished curve. All multiplicities above
such a free point remain divisible by $d$, even after further sums.
Consequently no noneligible descendant obstructs the reversal of
these blowups.

Contract just these forests, in reverse order, preserving the
distinguished curves and all noneligible divisors. The resulting
eligible curves are disjoint rational curves with two boundary
points on noneligible components. The contraction is defined by the
retained divisorial valuations; they are Galois invariant. Equivalently one can contract
complete Galois orbits of disjoint terminal $(-1)$-curves at each
stage. Thus the resulting model and morphism are defined over the
original number field.

For one such contraction $b:Y\to Y'$, the map $\gamma$ is constant on
the contracted curve by Lemma~\ref{lem:cayley-grassmann-constant}.
Consider the reduced image of $(b,\gamma)$ in
$Y'\times\Gr(k_0,r)$. Its projection to $Y'$ is proper and has a
single geometric point in every fibre, hence is finite. It is
birational to the normal surface $Y'$, and therefore is an
isomorphism. It follows that
\begin{equation}\label{eq:cayley-bundle-descent}
 \gamma=\gamma' b,\qquad E=b^*E',\qquad
                 E'\subset\OO_{Y'}^r.
\end{equation}
The base map to the affine variety $Z$ also descends, using
$b_*\OO_Y=\OO_{Y'}$. The induced total-space map to $\mathcal K$ remains
proper and agrees with the old one off $R=0$.

The rational differential on the common open part remains
$\Omega_{\mathcal K}$. Equation~\eqref{eq:cayley-bundle-descent} shows that its
birational pullbacks involve exactly the ordinary Jacobian of the
base blowup. For example, if its base density has order $\delta-1$
along a curve, a free point blowup gives
$\delta_{\mathrm{new}}=\delta+1$. At the crossing of two curves it
gives $\delta_{\mathrm{new}}=\delta_1+\delta_2$. These identities follow
by substituting $(x,y)=(t,tu)$ into
$x^{\delta_1-1}y^{\delta_2-1}\dd x\dd y$.

After good reduction, a unit minor of
$E'\hookrightarrow\OO_{Y'}^r$ again supplies an integral left inverse.
Therefore the original condition $\lambda\in\OO^r$ is equivalent to
$\kappa\in\OO^{k_0}$ in a bundle chart. Its fibre volume is one.
Properness preserves the lifted original base residue tube. These
facts show that every contraction preserves the precise right side
of \eqref{eq:cayley-exact-haar-reduction}, including its rational form
and its original lattice.

\subsection{The original angular coefficient}

We finish the proof of Theorem~\ref{thm:cayley}. If $Z\cap V(R)$ is
empty, the centre integral is empty. Otherwise
Lemma~\ref{lem:cayley-spectral-transfer} gives $d>1$ for
$\eta=\chi^M$, whose order is $d$.

First suppose that $\chi$, and hence $\eta$, is tame. On the contracted
surface model, a stratum meeting a noneligible normal divisor has zero
integral, because the average of $\eta^{N_i}$ over its normal unit
coordinate is zero. This also handles crossings containing a
noneligible component. No two eligible components intersect. It
remains to inspect the open stratum $C^\circ$ of one eligible curve.

Geometrically $C^\circ=\PP^1\setminus\{P,Q\}$. Since $\gamma$ is
constant on $C$, one affine chart of the Grassmannian, and hence one
unit minor, works on a neighborhood of the entire curve. The integral
kernel coordinates there are consistent, the fibre volume is one,
and \eqref{eq:cayley-actual-form} is a rational base two-form times
$\dd\kappa$. In coordinates with $C=\{z=0\}$ write
\[
 R_0=z^{N_C}u,\qquad
 |q_E^*\Omega_{\mathcal K}|=|z|^{\delta_C-1}|\dd z\dd w\dd\kappa|
\]
on the open stratum, with the remaining coefficient a unit. It has
absolute value one at good places. For normal valuation $\ell\ge1$
the radial factor is determined by
$q^{-\ell\delta_C-M(s+c)\ell N_C}$ and is independent of the residue
point of $C^\circ$.

The angular sheaf is the actual Kummer sheaf associated with
$\eta(u|_{C^\circ})$. It is independent of the normal trivialization:
changing $z$ multiplies $u$ by an $N_C$-th power, and $\eta^{N_C}=1$.
Its inertias at the missing points are $\eta^{N_P}$ and
$\eta^{N_Q}$, where $N_P,N_Q$ are the multiplicities of the components
through the respective boundary points; the components may coincide.
Both inertias are nontrivial. Lemma~\ref{lem:two-puncture} now gives
\[
 R\Gamma_c(C^\circ_{\overline{\F}_q},\mathcal L_\eta)=0.
\]
Thus its actual Frobenius trace coefficient is zero, including any
constant arithmetic twist, before multiplication by a radial factor.
The remaining density and parameter-lattice factors have constant norm
on the stratum. Moreover $C$ maps to one point of $Z$, so a complete
base residue tube includes its whole open stratum or excludes it.

These statements are over the original field. If the punctures are
conjugate, the same geometrically zero cohomology complex still has
zero Frobenius trace. In a nonsplit normal-crossing presentation, an
unramified norm coordinate gives the corresponding normal average;
the norm on residue units is surjective, so composing a nontrivial
character with it gives zero average. Equivalently one spreads the
strict normal-crossing model and its finite descent data and applies
the trace formula to the same geometric strata.

Now suppose that $\chi$ is wild. Exclude the primes dividing $M$ and
the finitely many positive multiplicities of $R_0$ on the original
fixed surface model. Then $\eta=\chi^M$ remains nontrivial on principal
units, and so does every $\eta^{N_i}$. On a residue disk above $R_0=0$,
choose an active normal coordinate $z_i$. The principal-unit part of
the unit multiplying $\prod z_i^{N_i}$ has an $N_i$-th root. Absorbing
it into $z_i$ is an integral analytic bijection of the same normal
disk, with unit Jacobian and unchanged valuation. The average of
$\eta^{N_i}$ over its principal units is zero. The density has constant
unit norm, and the other variables still range over full base disks
and the full kernel lattice. Thus the right side of
\eqref{eq:cayley-exact-haar-reduction} is zero for every wild character,
even when the original parameter depth is greater than one.

There is a single finite exceptional set independent of the character.
For tame $\eta$, if $d$ divides no multiplicity on the fixed surface
model, every stratum already vanishes by normal-unit averaging. Only
the finitely many positive divisors of its multiplicities require the
contraction and Kummer constructions. Spread those finitely many
models and covers, and discard their bad places together with the
fixed coordinate denominators and the primes dividing $M$ and the
multiplicities. The wild argument used the fixed model and does not
add a conductor-dependent set. This proves the asserted vanishing.

Finally partition the whole base $\OO^n$ by residues. Where $R$ is a
unit, Lemma~\ref{lem:cayley-parameter-average} gives either zero or a
term of valuation zero, independent of $s$. Where $R$ is a nonunit
but some $P_j$ is a unit, one has $b(x)=0$ and
$m(x)\ge M\ge h+1$, so that same lemma gives zero. The remaining
residues form $Z\cap V(R)$ and have just been treated. This proves the
constant full-base assertion and completes the theorem.

\subsection{A surface formed by two planes}

The following example displays both the differential and the need to
retain all parameter vectors in the spectral assumption. Let
\begin{equation}\label{eq:cayley-two-planes}
 Z=V(x,y)\cup V(z,w)\subset\A^4,\quad
 I_Z=(xz,xw,yz,yw),\quad R=xy+zw.
\end{equation}
The surface is reduced and pure, is not a local complete intersection
at the origin, and satisfies \eqref{eq:cayley-source-assumptions}.
In the $x$-chart of the blowup of the origin, put
$x=t$, $y=tu$, $z=tv$, $w=tw'$. Direct substitution gives
\[
 (xz,xw,yz,yw)=t^2(v,w',uv,uw'),\quad
 R=t^2(u+vw'),\quad
 \dd x\dd y\dd z\dd w=t^3\dd t\dd u\dd v\dd w'.
\]
The strict transform in this chart is $Y=\{v=w'=0\}$, and
\begin{equation}\label{eq:cayley-example-form}
 R_0=t^2u,\qquad
 E_u=\ker\begin{pmatrix}1&0&u&0\\0&1&0&u\end{pmatrix},\qquad
 q_E^*\Omega_{\mathcal K}=t^{-1}\dd t\dd u\dd\kappa_1\dd\kappa_2.
\end{equation}
Indeed $c=2$, $r=4$, $a=2$, and $\nu=4$, so
$\nu-ca-1=4-4-1=-1$. Take $h=2$, $a_\chi=3$,
$\ord t=\ell$, and $\ord u=j$. Formula~\eqref{eq:cayley-normal-cutoff}
becomes
\[
 u_{\mathrm{normal}}\in
 \pp^{(2M-2)\ell+Mj+1}\OO^2.
\]
The normal volume times the four original parameter volumes is exactly
\[
 q^{-8}q^{-2((2M-2)\ell+Mj+1)}
       =q^{-10}q^{-(4M-4)\ell-2Mj},
\]
and the outside exponent in
\eqref{eq:cayley-exact-haar-reduction} is
$-c a_\chi-hk_0=-6-4=-10$.

For the spectral calculation, the exceptional curve has multiplicity
two and its kernel plane varies with $u$. A generic parameter vector
with all coordinates nonzero and
$\lambda_1\lambda_4=\lambda_2\lambda_3$ has one preimage on this
component, with $u=-\lambda_1/\lambda_3$. It also has one preimage on
the other surface component, whose ratio is
$w/z=-\lambda_1/\lambda_2$. These are the two points of the complete
proper fibre. At each, $R_0$ is a unit times the square of a smooth
coordinate. The nearby kernel cohomology is the direct sum of their
two $H^0$ groups, and each contains the eigenvalue $-1$. At the zero
parameter the source is the disjoint union of the two
plane product nearby fibres; each has the homotopy type of $\C^\times$
and monodromy eigenvalue one only. The two eigenvalues $-1$ occur at
the indicated nonzero parameters.
The example also verifies the canonical density using the redundant
original generator list and the original Haar normalization.

\section{Pl\"ucker polynomials and the larger side of castling}
\label{sec:plucker}

Let $V=\Bbbk^m$ with its standard basis, let $1\le r<m$, and let
$Y_r\subset\bigwedge^rV$ be the affine cone of decomposable vectors.
Let $f$ be a nonzero regular function on $Y_r$ defined over $\Bbbk$,
homogeneous of degree $\delta>0$
in the Pl\"ucker coordinates. Its pullback to matrices is
\[
 F_r(X)=f(x_1\wedge\cdots\wedge x_r),\qquad
 X=(x_1,\ldots,x_r)\in\operatorname{Mat}_{m,r}.
\]
It has ordinary degree $r\delta$. Put
$D=\{f=0\}\subset\Gr(r,V)$, with arbitrary component multiplicities
and singularities. The complex arguments below use the base change
$V\otimes_{\Bbbk}\C$ through the fixed embedding of $\Bbbk$.

\begin{theorem}\label{thm:plucker}
Suppose $m/2<r<m$. At some matrix of rank $r-1$, local monodromy
of $F_r$ has every $\delta$-th root of unity as an actual eigenvalue.
Consequently, if $d=\ord\chi>1$ and $\Sat_d(F_r)$ holds, then
\begin{equation}\label{eq:plucker-zero}
 \int_{\operatorname{Mat}_{m,r}(\OO)}\chi(\ac F_r)|F_r|^s\,dX=0,
 \qquad
 \int_{\pi^h\operatorname{Mat}_{m,r}(\OO)}
       \chi(\ac F_r)|F_r|^s\,dX=0\quad(h\ge1).
\end{equation}
These equalities hold at every finite place and for every conductor.
Each individual residue ball whose reduction has rank less than $r$
also has zero integral.
\end{theorem}

The proof separates an Euler-incidence argument over $\C$ from an
exact symmetry of the original nonarchimedean integral. The incidence
injectivity is a special case of the Grassmannian Radon transform
\cite[Theorem 1.1]{Matsui2006}; its short proof is included.

\subsection{A relative homogeneous calculation}

\begin{lemma}\label{lem:relative-homogeneous}
Let $A$ be smooth and let $H(a,z)$ be a nonzero analytic germ which
is homogeneous of degree $\delta>0$ in $z\in\C^n$. At $(a_0,0)$,
\begin{equation}\label{eq:relative-homogeneous}
 \Zmon_{H,(a_0,0)}(t)=
 (1-t^\delta)^{\ch(\PP^{n-1}\setminus\{H(a_0,z)=0\})}.
\end{equation}
The assertion concerns the parameter-dependent germ. It remains
valid when the frozen polynomial $H(a_0,z)$ is identically zero.
\end{lemma}
\begin{proof}
Blow up $A\times\{0\}$. This proper map is an isomorphism where
$H\ne0$. A chart has pullback $t_0^\delta h(a,w)$, with $h$
independent of $t_0$, and its fibre over $(a_0,0)$ is $\PP^{n-1}$.
At a point where $h\ne0$, a local root of $h$ changes $t_0$ to
$t_0h^{1/\delta}$, so the local monodromy determinant is
$1-t^\delta$.

At a point where $h=0$, resolve $h$ in the $(a,w)$ variables and
take the product with the $t_0$-line. The open stratum of the divisor
$t_0=0$ excludes the total zero divisor of $h$, whereas the inverse
image of the point lies in that divisor. The open strata of all
other divisors exclude $t_0=0$, whereas the inverse image of the
point lies in $t_0=0$. Every A'Campo exponent is thus zero, and
the local determinant is one. This also proves the assertion at a
point for which the entire frozen homogeneous polynomial vanishes.
The proper Euler product \eqref{eq:proper-euler-product} now gives
\eqref{eq:relative-homogeneous}.
\end{proof}

\subsection{Euler incidence and a rank-deficient spectral witness}

Let $\mathcal C_r$ be the rational vector space of algebraically
constructible functions on $\Gr(r,V)$. Define
\[
 (E v)(W)=\int_{R\subset W,\,\dim R=r}v(R)\,d\ch,
 \qquad
 (L v)(U)=\int_{R\supset U,\,\dim R=r}v(R)\,d\ch.
\]
Thus $E:\mathcal C_r\to\mathcal C_{r+1}$ and
$L:\mathcal C_r\to\mathcal C_{r-1}$, with $E=0$ on $\mathcal C_m$
and $L=0$ on $\mathcal C_0$. The integrals are Euler
integrals with compact supports; the incidence projections are proper.

\begin{lemma}\label{lem:incidence}
On $\mathcal C_r$ one has
\begin{equation}\label{eq:incidence-commutator}
 LE-EL=(m-2r)\id.
\end{equation}
In particular $L$ is injective when $r>m/2$.
\end{lemma}
\begin{proof}
Compare the two correspondence kernels at $r$-planes $R,S$. If
$R\ne S$ and $\dim(R\cap S)=r-1$, each kernel is the Euler number
of one point: respectively $R+S$ and $R\cap S$. If the intersection
has smaller dimension, both kernels are zero. On the diagonal the
first fibre is $\PP^{m-r-1}$ and the second is $\PP^{r-1}$, of Euler
numbers $m-r$ and $r$. Euler Fubini proves
\eqref{eq:incidence-commutator}.

Suppose $Lv=0$ and put $b=m-2r$. Commuting $L$ through powers of
$E$, using that $E$ increases $r$ by one, gives by induction
\begin{equation}\label{eq:incidence-power}
 LE^jv=j(b-j+1)E^{j-1}v\qquad(j\ge1).
\end{equation}
For the induction, the new coefficient is
$(b-2j)+j(b-j+1)=(j+1)(b-j)$. The operator $E$ is nilpotent on
$\bigoplus_{r=0}^m\mathcal C_r$ because it increases the degree.
If $v\ne0$, choose the largest $N$ with
$E^Nv\ne0$. Applying \eqref{eq:incidence-power} at $j=N+1$ gives
$0=(N+1)(b-N)E^Nv$, impossible when $b<0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:plucker}]
The constructible function $v=\one_{\Gr(r,V)\setminus D}$ is nonzero.
Lemma~\ref{lem:incidence} supplies an $(r-1)$-plane $W_0$ such that
\[
 c_{W_0}=\ch\bigl(\{R:W_0\subset R\}\setminus D\bigr)\ne0.
\]
The incidence fibre is $\PP(V/W_0)$. Choose a basis
$a_1,\ldots,a_{r-1}$ of $W_0$ and take the matrix
$X_0=(a_1,\ldots,a_{r-1},0)$. Near this point the first $r-1$
columns remain independent. Their spans and quotients vary smoothly.
The component of the last column in their span disappears from the
wedge, so the remaining germ is
\[
 H(A,z)=f(a_1\wedge\cdots\wedge a_{r-1}\wedge z),
 \qquad z\in V/\langle a_1,\ldots,a_{r-1}\rangle.
\]
It is relatively homogeneous of degree $\delta$. Lemma
\ref{lem:relative-homogeneous} gives
$\Zmon_{F_r,X_0}(t)=(1-t^\delta)^{c_{W_0}}$.
Every $\delta$-th root has nonzero exponent, hence occurs in at
least one actual cohomology group. In particular $\Sat_d(F_r)$
implies $d\nmid\delta$, or $\chi^\delta\ne1$.

Choose $b\in\OO^\times$ with $\chi(b)^\delta\ne1$. Multiplying
one matrix column by $b$ preserves the standard matrix domain, each
origin ball, and their Haar measures. It multiplies $F_r$ by
$b^\delta$. Each integral $I$ in \eqref{eq:plucker-zero} satisfies
$I=\chi(b)^\delta I$, so $I=0$ at every finite place.

For the individual residue-ball assertion let
$B=X_1+\pi\operatorname{Mat}_{m,r}(\OO)$ have rank-deficient
reduction. Lift a nonzero vector in the kernel of $\bar X_1$ to a
primitive integral vector, and complete it to a matrix
$P\in\operatorname{GL}_r(\OO)$ with that vector as last column.
The transformation $X\mapsto XP$ preserves Haar measure and changes
$F_r$ by the fixed unit $\det(P)^\delta$. The new residue ball has
its entire last column in $\pi\OO^m$. Multiplication of this last
column by any unit preserves this particular ball. The same character
scaling proves its integral zero.
\end{proof}

\begin{remark}\label{rem:plucker-domain}
The column scaling preserves the standard domain, every origin ball,
and, after the indicated integral column change, each rank-deficient
residue ball. The incidence proof uses $r>m/2$: the coefficient
$b=m-2r$ in \eqref{eq:incidence-power} vanishes at the middle rank.
\end{remark}

\subsection{The exact Haar factor and projective divisors}

The zeta-function factors associated with castling originate in
Igusa's work \cite{Igusa1988}; Loeser gives motivic and arithmetic
castling identities \cite[\S1.2 and Theorem 4.2]{Loeser2003}.
Here the Haar factor follows directly from the successive column
contents of a matrix.

Let $Y_r^{\rm prim}(\OO)$ denote the integral decomposable wedges
having at least one unit Pl\"ucker coordinate. It is one
$\operatorname{GL}_m(\OO)$-orbit and has an invariant probability
measure $\nu$. Since $r<m$, the determinant of a transformation can
be corrected on the complementary summand, so it is also one
$\operatorname{SL}_m(\OO)$-orbit. Put
\[
 B_\chi(T)=\int_{Y_r^{\rm prim}(\OO)}
          \chi(\ac f(w))|f(w)|^s\,d\nu(w),
 \qquad A_r(q)=\prod_{j=m-r+1}^m(1-q^{-j}).
\]

\begin{proposition}\label{prop:haar-castling}
For all $1\le r<m$, all finite-image characters, and every finite
completion of $\Bbbk$,
\begin{equation}\label{eq:haar-castling}
 I_r(T)=\int_{\operatorname{Mat}_{m,r}(\OO)}
          \chi(\ac F_r)|F_r|^s\,dX
 =\frac{A_r(q)B_\chi(T)}
        {\prod_{j=m-r+1}^m(1-q^{-j}T^\delta)}.
\end{equation}
For an origin ball one has
\begin{equation}\label{eq:haar-origin}
 I_{r,h}(T)=q^{-hmr}T^{hr\delta}I_r(T).
\end{equation}
Under integral volume-form duality, the two ranks $r$ and $m-r$
have the same primitive factor $B_\chi(T)$.
\end{proposition}
\begin{proof}
The content valuation $a_1$ of the first Haar column has distribution
$(1-q^{-m})q^{-ma_1}$, $a_1\ge0$. A measurable integral row
operation sends its primitive direction to the first basis vector.
Conditional on this operation, the remaining columns are still
independent Haar columns. In the quotient by this first direction,
the second projected column has content valuation $a_2$ with
distribution $(1-q^{-(m-1)})q^{-(m-1)a_2}$. Repetition gives
independent valuations $a_i$ of respective weights $m-i+1$.

The content of the full wedge is $a_1+\cdots+a_r$. Conditional on
any value of this sum, its normalized primitive part has a
$\operatorname{GL}_m(\OO)$-invariant probability distribution,
which is $\nu$. Thus it is independent of the sum. Each $a_i$
contributes the geometric series
\[
 \sum_{a_i\ge0}(1-q^{-(m-i+1)})
                  q^{-(m-i+1)a_i}T^{\delta a_i}.
\]
Their product is \eqref{eq:haar-castling}. Rank-deficient matrices
over $K$ form a set of Haar measure zero and do not alter the formula.
The stratum $a_1=\cdots=a_r=0$ has mass $A_r(q)$.

Ordinary homogeneity under $X\mapsto\pi^hX$ proves
\eqref{eq:haar-origin}. A fixed integral volume form identifies
$\bigwedge^rV$ with $\bigwedge^{m-r}V^*$ and sends primitive
decomposable wedges to primitive decomposable wedges. It is
$\operatorname{SL}_m(\OO)$-equivariant with the contragredient
action, hence preserves the invariant probability measure. Pulling
back $f$ gives the same $B_\chi$ on the other side.
\end{proof}

We give two useful classes which need no restriction on $r$ for the
standard integral. A divisor will be called \emph{locally a plane
pullback} if a finite system of algebraic open charts on the
Grassmannian has smooth morphisms to smooth surfaces, and its
equation on each chart is a unit times the pullback of a plane-curve
equation on that surface.

\begin{theorem}\label{thm:plucker-receivers}
Let $1\le r<m$. Suppose that the projective divisor $D$ has simple
normal crossing reduced support, with arbitrary positive
multiplicities, or is locally a plane pullback. Under $\Sat_d(F_r)$,
the standard integral $I_r$ and all origin integrals $I_{r,h}$ vanish
for almost all places and every character of order $d>1$.
If in addition $r>m/2$, then $F_r$ satisfies Denef's conjecture for
every residual test function.
\end{theorem}
\begin{proof}
If $\chi^\delta\ne1$, the scaling proof already gives the standard
and origin vanishing. Suppose $\chi^\delta=1$. Exclude the primes
dividing $\delta$; the character is then tame. The primitive
integrand descends to $\Gr(r,\OO)$, since changing a primitive
Pl\"ucker generator multiplies $f$ by a $\delta$-th power of a unit.
The invariant probability measure gives each rational residue point
mass $1/\#\Gr(r,\F_q)$. On a graph chart with
$D_0=r(m-r)$ affine coordinates its density is exactly
$q^{D_0}/\#\Gr(r,\F_q)$ times additive Haar measure: translations
of graph matrices preserve the measure, and each coordinate residue
ball has additive volume $q^{-D_0}$.

Full-rank matrices smoothly cover the nonzero Pl\"ucker cone. In
local coordinates their function is $u^\delta g(z)$, with $u$
nonzero and $g$ a local projective equation. The nonzero $u$-disc
has a logarithm; trivialization over that disc identifies its local
Milnor fibration with that of $g$, times a smooth factor. Thus
$\Sat_d(F_r)$ implies the corresponding spectral condition for
each projective equation. For normal crossing support, every
component of multiplicity $b$ supplies a primitive $b$-th root at
its generic point, so $\chi^b\ne1$. Normal-unit averaging kills
every divisor residue tube. For a plane pullback write
$g(z)=\epsilon(z)h(\sigma(z))$, where $\epsilon$ is a unit and
$\sigma$ is smooth onto its open image $W$ in the surface.
A local complex root gives $u'=u\epsilon(z)^{1/\delta}$ and
$F_r=(u')^\delta h(\sigma(z))$. The unit-disc trivialization
above and the local smooth-product coordinates for $\sigma$
identify its Milnor fibration with that of $h$, times a smooth
factor. Hence $\Sat_d(F_r)$ gives $\Sat_d(h)$ on $W$.
Smooth Hensel coordinates reduce each original tube to a plane
residue tube times a smooth-coordinate ball.
Lemma~\ref{lem:plane-local-residual}, which
gives the local surface form of the plane-curve holomorphy theorem
\cite[Theorem 3.1 and \S3.3]{Veys1993}, applies on the indicated
surface chart restricted to $W$. The unit factor has constant tame
character on each source tube. It follows that $B_\chi(T)$ is entire
in $s$.

Resolve the fixed projective divisor and spread the line-bundle
trivializations. Formula \eqref{eq:resolution-factor} shows that
$\deg_TB_\chi\le0$. It is regular at $T=0$. Entirety therefore
makes it a constant $C$. If $C\ne0$, formulas
\eqref{eq:haar-castling}--\eqref{eq:haar-origin} with $h=1$ give
\[
 I_{r,1}(T)=
 \frac{q^{-mr}A_r(q)C T^{r\delta}}
      {\prod_{j=m-r+1}^m(1-q^{-j}T^\delta)},
\]
which has rational degree zero. The origin case of $\Sat_d(F_r)$
excludes an eigenvalue of exact order $d$. The strict degree theorem
\eqref{eq:strict-degree} is a contradiction. Hence $C=0$.
There are only finitely many orders $d\mid\delta$ in this argument,
so one finite set of places suffices. Higher conductors have already
been treated by scaling or Lemma~\ref{lem:wild}.

Finally suppose $r>m/2$. Theorem~\ref{thm:plucker} gives
$\chi^\delta\ne1$ and zero on every rank-deficient residue ball.
For tame $\chi$, on a full-rank ball over $D$ the same local
projective argument gives an entire integral, hence zero by
Lemma~\ref{lem:entire-zero}; the tame unit factor is constant on
this individual ball. Higher conductors are treated by
Lemma~\ref{lem:wild} on a fixed resolution of $F_r$. A full-rank
ball off $D$ contributes an entire unit integral. This proves the
assertion for every residual function.
\end{proof}

The standard and origin conclusions of
Theorem~\ref{thm:plucker-receivers} hold for every $1\le r<m$;
its residual conclusion holds for $r>m/2$.

\section{Integral finite determinacy}
\label{sec:determinacy}

We give an integral form of finite right determinacy
\cite{BoubakriGreuelMarkwig2012,Greuel2026} which preserves the
character integrals. It extends the preceding isolated classes
to high order perturbations.

\begin{theorem}\label{thm:integral-determinacy}
Let $f\in \Bbbk[x_1,\ldots,x_n]\cap\mm^2$, where
$\mm=(x_1,\ldots,x_n)$, have an isolated critical point at zero.
Choose $b\ge1$ such that
\begin{equation}\label{eq:jacobian-certificate}
 \mm^b\subset J_f=(\partial_1f,\ldots,\partial_nf)
 \quad\hbox{in }\Bbbk[x]_{\mm}.
\end{equation}
There is a finite set $S$ of places such that, for every polynomial
$h\in\mm^{2b+1}$ with coefficients integral outside $S$, and every
$v\notin S$, an integral analytic automorphism $\Psi$ of the entire
ball $\pp^n$ satisfies
\begin{equation}\label{eq:integral-equivalence}
 (f+h)\circ\Psi=f,\qquad
 \Psi(x)=x+O(\mm^2),\qquad |\det D\Psi(x)|=1.
\end{equation}
Consequently
\begin{equation}\label{eq:determinacy-integral}
 Z_{f+h,0}(\chi,s)=Z_{f,0}(\chi,s)
\end{equation}
for every continuous finite-image character, of every conductor.
The germs $f+h$ and $f$ also have the same complex local monodromy.
For an individual polynomial $h$ with arbitrary coefficients, enlarge
$S$ only by their denominator places.
\end{theorem}

\begin{proof}
For every monomial $x^\alpha$ of total degree $b$ choose, once,
rational functions regular at zero such that
\begin{equation}\label{eq:fixed-certificates}
 x^\alpha=\sum_i a_{\alpha i}(x)\partial_i f(x).
\end{equation}
There are finitely many monomials and certificates. Invert the
denominators of their coefficients and the nonzero constant terms
of their denominator polynomials, together with the coefficients
needed for $f$. Expanding the denominators as formal geometric
series gives $a_{\alpha i}\in R[[x]]$, where $R=\OO_{\Bbbk,S}$ for one
finite $S$. All subsequent operations take place in $R[[x]]$.

Fix a rule assigning to each monomial of degree at least $b$ one
of its degree-$b$ divisors. For $e\in\mm^N R[[x]]$, $N\ge b$,
group the monomials according to this rule. Then
\[
 e=\sum_{|\alpha|=b}x^\alpha e_\alpha,
 \quad e_\alpha\in\mm^{N-b}R[[x]],
 \quad
 e=\sum_i c_i\partial_i f,
 \quad c_i=\sum_\alpha e_\alpha a_{\alpha i}
       \in\mm^{N-b}R[[x]].
\]
Every step uses only multiplication and addition of integral series.

Put $e_0=h$, $N_0=2b+1$. If $e_j\in\mm^{N_j}$, choose the
$c_i$ just described and set $\psi_j(x)=x-c(x)$. Its difference
from the identity has order at least $N_j-b\ge2$. Expanding each
monomial of $f$ by the binomial theorem gives
\[
 f(x-c)=f(x)-\sum_i c_i\partial_i f(x)+R_j,
 \qquad \ord R_j\ge2(N_j-b).
\]
A term with at least two $c$ factors has this order because
$f\in\mm^2$. The binomial coefficients are integers. The same
expansion for $e_j$ gives
\[
 \ord(e_j(x-c)-e_j(x))\ge (N_j-1)+(N_j-b)
                        \ge2(N_j-b).
\]
Thus
\[
 (f+e_j)\circ\psi_j=f+e_{j+1},\qquad
 N_{j+1}=2(N_j-b)=2b+2^{j+1}.
\]
The error orders tend to infinity, and the orders of
$\psi_j-\id$ also tend to infinity. The compositions
$\Psi_j=\psi_0\circ\cdots\circ\psi_{j-1}$ converge in the
$\mm$-adic topology to an element of $R[[x]]^n$ tangent to the
identity. Recursive formal inversion uses only addition and
multiplication, so its inverse also has coefficients in $R$.
Passing to the limit proves $(f+h)\circ\Psi=f$ formally.

At $v\notin S$, every such integral power series and its inverse
converge on $\pp^n$: terms of total degree $j$ have absolute value
at most $|\pi|^j$. Formal composition is valid there by convergence,
so these maps are inverse analytic bijections of the complete ball.
Since $D\Psi=I+O(\pp)$, its determinant has absolute value one
everywhere. The exact change-of-variables formula proves
\eqref{eq:determinacy-integral} for every character.

For complex monodromy, apply analytic Artin approximation
\cite[Theorem 1.2]{Artin1968} to the analytic equation
$(f+h)(Y)=f(X)$ and its formal solution $Y=\Psi(X)$. It gives a
convergent exact solution congruent to $\Psi$ modulo $\mm^2$
(take approximation precision $c=2$). Its linear part is the
identity, so the inverse function theorem makes it a complex
analytic local automorphism. Analytic right equivalence identifies
the local Milnor fibrations and their monodromy.
\end{proof}

\begin{corollary}\label{cor:jet-closure}
Any established central vanishing theorem for an isolated germ $f$
extends to every $f+h$ in Theorem~\ref{thm:integral-determinacy}.
In particular, the ordinary and weighted two-term classes, and any
other isolated case for which the required central vanishing has
been established, may be enlarged by arbitrary
perturbations in $\mm^{2b+1}$ once
\eqref{eq:jacobian-certificate} is certified.
One may always take $b=\mu(f)$, the length of the local Jacobian
algebra, obtaining the sufficient bound $\ord h\ge2\mu(f)+1$.
If, in addition, the zero fibre of $f+h$ is smooth away from zero,
then $f+h$ satisfies the full residual holomorphy conjecture.
\end{corollary}
\begin{proof}
Complex right equivalence identifies the spectral hypotheses, and
\eqref{eq:determinacy-integral} identifies the original integrals.
In an Artinian local algebra of length $\mu$, the descending chain
of powers of the maximal ideal reaches zero by its $\mu$-th power:
an equality before zero would imply zero by Nakayama's lemma,
whereas each strict inclusion consumes at least one dimension.
Thus $\mm^\mu\subset J_f$. Under the additional smoothness assumption, the Jacobian
criterion spreads that smoothness away from the origin after finitely
many further places, which may depend on the chosen $h$, are removed.
Every nonzero zero residue ball then has $f+h$
as a Hensel coordinate and contributes zero for every nontrivial
character. The origin ball has already been treated, and balls off
the zero fibre contribute constants in $s$. This proves the last
assertion.
\end{proof}

\begin{example}\label{ex:explicit-jet}
For $f=x^2+y^3+z^7$ one can take $b=7$, since
$J_f=(2x,3y^2,7z^6)$. The following rule gives the complete set of
degree-seven certificates. For $i+j+k=7$, put
\[
 x^iy^jz^k=
 \begin{cases}
  \frac12x^{i-1}y^jz^k\,\partial_xf,&i\ge1,\\
  \frac13y^{j-2}z^k\,\partial_yf,&i=0,\ j\ge2,\\
  \frac17y^jz^{k-6}\,\partial_zf,&i=0,\ j\le1.
 \end{cases}
\]
In the last case $k\ge6$, so all displayed exponents are
nonnegative. These mutually exclusive cases exhaust all 36
degree-seven monomials: $28$ use $\partial_x f$, six use
$\partial_y f$, and two use $\partial_z f$. Here are all the
individual identities.
\begin{longtable}{@{}r@{\quad}l@{\qquad}r@{\quad}l@{}}
\toprule
No.&Identity&No.&Identity\\
\midrule
\endhead
1&$x^{7}=\frac{x^{6}}{2}\,\partial_xf$&19&$x^{2} y^{2} z^{3}=\frac{x y^{2} z^{3}}{2}\,\partial_xf$\\[3pt]
2&$x^{6} y=\frac{x^{5} y}{2}\,\partial_xf$&20&$x^{2} y z^{4}=\frac{x y z^{4}}{2}\,\partial_xf$\\[3pt]
3&$x^{6} z=\frac{x^{5} z}{2}\,\partial_xf$&21&$x^{2} z^{5}=\frac{x z^{5}}{2}\,\partial_xf$\\[3pt]
4&$x^{5} y^{2}=\frac{x^{4} y^{2}}{2}\,\partial_xf$&22&$x y^{6}=\frac{y^{6}}{2}\,\partial_xf$\\[3pt]
5&$x^{5} y z=\frac{x^{4} y z}{2}\,\partial_xf$&23&$x y^{5} z=\frac{y^{5} z}{2}\,\partial_xf$\\[3pt]
6&$x^{5} z^{2}=\frac{x^{4} z^{2}}{2}\,\partial_xf$&24&$x y^{4} z^{2}=\frac{y^{4} z^{2}}{2}\,\partial_xf$\\[3pt]
7&$x^{4} y^{3}=\frac{x^{3} y^{3}}{2}\,\partial_xf$&25&$x y^{3} z^{3}=\frac{y^{3} z^{3}}{2}\,\partial_xf$\\[3pt]
8&$x^{4} y^{2} z=\frac{x^{3} y^{2} z}{2}\,\partial_xf$&26&$x y^{2} z^{4}=\frac{y^{2} z^{4}}{2}\,\partial_xf$\\[3pt]
9&$x^{4} y z^{2}=\frac{x^{3} y z^{2}}{2}\,\partial_xf$&27&$x y z^{5}=\frac{y z^{5}}{2}\,\partial_xf$\\[3pt]
10&$x^{4} z^{3}=\frac{x^{3} z^{3}}{2}\,\partial_xf$&28&$x z^{6}=\frac{z^{6}}{2}\,\partial_xf$\\[3pt]
11&$x^{3} y^{4}=\frac{x^{2} y^{4}}{2}\,\partial_xf$&29&$y^{7}=\frac{y^{5}}{3}\,\partial_yf$\\[3pt]
12&$x^{3} y^{3} z=\frac{x^{2} y^{3} z}{2}\,\partial_xf$&30&$y^{6} z=\frac{y^{4} z}{3}\,\partial_yf$\\[3pt]
13&$x^{3} y^{2} z^{2}=\frac{x^{2} y^{2} z^{2}}{2}\,\partial_xf$&31&$y^{5} z^{2}=\frac{y^{3} z^{2}}{3}\,\partial_yf$\\[3pt]
14&$x^{3} y z^{3}=\frac{x^{2} y z^{3}}{2}\,\partial_xf$&32&$y^{4} z^{3}=\frac{y^{2} z^{3}}{3}\,\partial_yf$\\[3pt]
15&$x^{3} z^{4}=\frac{x^{2} z^{4}}{2}\,\partial_xf$&33&$y^{3} z^{4}=\frac{y z^{4}}{3}\,\partial_yf$\\[3pt]
16&$x^{2} y^{5}=\frac{x y^{5}}{2}\,\partial_xf$&34&$y^{2} z^{5}=\frac{z^{5}}{3}\,\partial_yf$\\[3pt]
17&$x^{2} y^{4} z=\frac{x y^{4} z}{2}\,\partial_xf$&35&$y z^{6}=\frac{y}{7}\,\partial_zf$\\[3pt]
18&$x^{2} y^{3} z^{2}=\frac{x y^{3} z^{2}}{2}\,\partial_xf$&36&$z^{7}=\frac{z}{7}\,\partial_zf$\\[3pt]
\bottomrule
\end{longtable}

They invert only $2,3,7$. Every integral
$h\in(x,y,z)^{15}$ therefore has exactly the same origin character
integral as this diagonal polynomial at every prime other than
$2,3,7$, for every conductor. The diagonal germ has the known
holomorphy property \cite[Corollary 3.5]{DenefVeys1995}.  One can also
see the required central vanishing directly.  Thom--Sebastiani gives
the actual eigenvalue with exponent
$1/2+1/3+1/7=41/42$, of order $42$.  Thus $\Sat_d(f,0)$ implies
$\chi^{42}\ne1$.  Scaling with integral weights $(21,14,6)$
preserves the complete original ball and multiplies its integral
by $\chi(t)^{42}$ for every unit $t$, which forces zero.
For a concrete global illustration, take
$f_N=x^2+y^3+z^7+z^N$ with any integer $N\ge15$.
A nonzero critical point of its zero fibre would have $x=y=0$,
$z^{N-7}=-1$ and $Nz^{N-7}=-7$, which would force $N=7$.
Thus zero is the only singular point of the zero fibre, and the
last assertion of Corollary~\ref{cor:jet-closure} applies.
The same integral identity applies to every mixed perturbation in
$(x,y,z)^{15}$.
\end{example}

\appendix
\section{Expanded arithmetic and incidence certificates}
\label{sec:certificates}

This appendix gives the exact arithmetic identities, their finite
computation ranges, complete programs and output tables. Character
values are computed in cyclotomic rings or rational character groups.
The source package includes every individual conductor and Gaussian
record, all thirty-six Jacobian identities, and the remaining exact
outputs.

\subsection{The Jacobi factor and a resonant channel}

The identity checked is precisely
\[
 \sum_{\alpha,\beta\in\F_q^\times}
 \chi(\beta)^m\chi(U\alpha^r+V\beta^k)
 =(q-1)\!\sum_{\substack{\lambda^k=\chi^{m+k}\\\lambda^r=1}}
 \lambda(U)(\chi/\lambda)(V)
 \lambda^{-1}(-1)J(\lambda^{-1},\chi).
\]
The proof, including the Fourier normalization, is in
\eqref{eq:ordinary-radial-Fourier}--\eqref{eq:ordinary-double-Jacobi}.
For each of $q=5,7,11$, the program below runs over every
$1\le m,k,r\le4$, every nontrivial character, and every nonzero
$U,V$. If $g$ generates $\F_q^\times$, the character with exponent
$j$ takes $g^b$ to $X^{jb}$ in $\Z[X]/(\Phi_{q-1})$, where
$\Phi_N$ is the $N$th cyclotomic polynomial. Reduction
uses the following full coefficient lists, in increasing degree:
\[
 \Phi_4=1+X^2,\qquad
 \Phi_6=1-X+X^2,\qquad
 \Phi_{10}=1-X+X^2-X^3+X^4.
\]
The outputs are
\begin{center}
\begin{tabular}{rrrr}
\toprule
$q$&generator&identities&failures\\
\midrule
5&2&3,072&0\\
7&3&11,520&0\\
11&2&57,600&0\\
\bottomrule
\end{tabular}
\end{center}
Their sum is $72,192$. As a negative control, omit the factor $q-1$.
The first failure for each field has $m=k=r=U=V=1$ and
$j=(q-1)/2$. The reduced differences are respectively
$(-3,0)$, $(-5,0)$ and $(-9,0,0,0)$.

Here is the entire table for $q=7$, $(m,k,r)=(4,3,2)$, and the
quadratic character, with rows $U=1,\ldots,6$ and columns
$V=1,\ldots,6$:
\[
 \begin{pmatrix}
 -6&-6&-6&-6&-6&-6\\
 -6&-6&-6&-6&-6&-6\\
  6& 6& 6& 6& 6& 6\\
 -6&-6&-6&-6&-6&-6\\
  6& 6& 6& 6& 6& 6\\
  6& 6& 6& 6& 6& 6
 \end{pmatrix}.
\]
The resonant channel cancels upon taking the trace sum over the
complete geometric curve.

\subsection{The quadratic norm and the dyadic identity}

For a nonsquare $c\in\F_q^\times$, the norm is
$N(a+b\sqrt c)=a^2-cb^2$. Its zero fibre has one element, and
every nonzero fibre has $q+1$ elements: the norm on
$\F_{q^2}^\times$ is the power $q+1$, has image of order $q-1$,
and has kernel of order $q+1$. The complete computed fibre counts,
in the order $0,1,\ldots,q-1$, are
\[
\begin{array}{c|c|l}
q&c&\text{counts}\\\hline
3&2&(1,4,4)\\
5&2&(1,6,6,6,6)\\
7&3&(1,8,8,8,8,8,8)\\
11&2&(1,12,12,12,12,12,12,12,12,12,12).
\end{array}
\]
In particular, for every nontrivial character $\eta$,
\[
 \sum_{(a,b)\in\F_q^2}\eta(a^2-cb^2)
 =(q+1)\sum_{u\in\F_q^\times}\eta(u)=0.
\]
The exceptional quadratic cancellation uses the three coefficients
$qC,-C,C$. With $U$ an indeterminate, factoring out $C$ gives
\begin{equation}\label{eq:certificate-dyadic}
 \frac{qU^2}{1-U^2}-\frac{qU^2}{1-qU^2}
 +\frac{(q-1)qU^4}{(1-U^2)(1-qU^2)}=0.
\end{equation}
Multiplication by the common denominator gives
\[
 qU^2-q^2U^4-qU^2+qU^4+(q^2-q)U^4=0.
\]
Lemma~\ref{lem:plane-dyadic} identifies these three coefficients
on the resolution graph, including their Frobenius descent.

\subsection{A Gaussian check on the original residue ball}

Let $q$ be odd, let $\eta$ be the quadratic character, and choose an
additive character $\Psi$ trivial on $\OO$ and nontrivial on
$\pi^{-1}\OO$. Put
$\overline\Psi(\bar a)=\Psi(\pi^{-1}\widetilde a)$ for any lift
$\widetilde a\in\OO$, and write
$\tau(\eta)=\sum_{a\in\F_q^\times}\eta(a)\overline\Psi(a)$.
Equation~\eqref{eq:plane-Gauss-norm} and
$\overline{\tau(\eta)}=\eta(-1)\tau(\eta)$ give
$\tau(\eta)^2=\eta(-1)q$. For units $b,u$ set
\[
 G_t(bu)=\int_\OO\Psi(\pi^{-t}bu x^2)\dd x.
\]
The square-root count used above gives
$qG_1=\sum_{y\in\F_q}(1+\eta(y))\overline\Psi(\overline{bu}\,y)
=\eta(bu)\tau(\eta)$. Thus the initial values and recursion are
\[
 G_0=1,\quad G_1=q^{-1}\eta(bu)\tau(\eta),\quad
 G_t=q^{-1}G_{t-2}\quad(t\ge2).
\]
For the recursion, the integral on each nonzero residue ball is zero
because the derivative $2bu x$ is a unit, while $x=\pi y$ on the
zero residue ball supplies $q^{-1}G_{t-2}$. Thus
\[
 G_{2j}=q^{-j},\qquad
 G_{2j+1}=q^{-j-1}\eta(bu)\tau(\eta).
\]
For units $a,c$, multiplication for $Q(x,y)=a x^2+c y^2$ gives
\[
 \int_{\OO^2}\Psi(\pi^{-t}uQ)\dd x\dd y
   =q^{-t}\epsilon^t,\qquad \epsilon=\eta(-ac).
\]
Rescaling the ball $\pp^2$ gives, for every $M\ge2$,
\begin{equation}\label{eq:certificate-Gauss-ball}
 \int_{\pp^2}\Psi(\pi^{-M}uQ)\dd x\dd y
 =q^{-2}q^{-(M-2)}\epsilon^{M-2}
 =q^{-M}\epsilon^M.
\end{equation}
This is independent of $u$ and includes nonsplit binary forms.

The additional exact program checks this formula for $p=3,5,7$,
$2\le M\le5$, and every nonzero residue $a,c,u$. Put $t=M-2$.
It counts all $p^{2t}$ pairs in the global finite sum and reduces
the integer coefficient polynomial modulo
\[
 \Phi_{p^t}(X)=\sum_{j=0}^{p-1}X^{jp^{t-1}}\quad(t\ge1).
\]
The case $t=0$ is evaluated directly. The complete aggregate output
is $32,256,864$ checks for $p=3,5,7$, respectively: $1152$ checks,
all passing. The program records every parameter tuple and its exact
rational integral. At $M=2$, omission of the original-ball factor
$p^{-2}$ gives the false value $1$ in place of
$1/9,1/25,1/49$, respectively.

\subsection{The matrix-content measure}

For an $m\times r$ matrix distributed with normalized Haar measure,
let $c(X)$ be the minimum valuation of its maximal minors.
The Haar decomposition proved in
Proposition~\ref{prop:haar-castling} gives independent contents
with generating function
\[
 \mathbb E(z^{c(X)})
 =\prod_{j=m-r+1}^{m}\frac{1-q^{-j}}{1-q^{-j}z}.
\]
For $m=3$, $r=2$, $q=2$, put $A=(1-2^{-2})(1-2^{-3})=21/32$.
Then
\[
 \Pr(c=0)=\frac{21}{32},\qquad
 \Pr(c=1)=\frac{21}{32}\left(\frac14+\frac18\right)
 =\frac{63}{256},\qquad
 \Pr(c\ge2)=\frac{25}{256}.
\]
All $4^6=4096$ matrices modulo $4$ were enumerated. Multiplying
these probabilities by $4096$ gives respectively
$2688,1008,400$, exactly the counts obtained by testing all three
maximal minors. The same enumeration was performed independently
by the Wolfram Language program below.

\subsection{Incidence operators}

For the finite subset model, the matrix $L_r$ has rows indexed by
$(r-1)$-subsets and columns indexed by $r$-subsets of
$\{1,\ldots,m\}$, with entry one for containment and zero otherwise.
The full check is
\[
 L_{r+1}L_{r+1}^{\mathsf t}-L_r^{\mathsf t}L_r
  =(m-2r)I_{\binom mr},
\]
where the first term is zero for $r=m$. The following table gives
all computed ranks, in increasing $r=1,\ldots,m$.
To verify the displayed identity entry by entry, index both square
matrices by $r$-subsets $I,J$. If $I\ne J$, each product has entry
one exactly when $|I\cap J|=r-1$: the first counts their unique
common $(r+1)$-superset, and the second their unique common
$(r-1)$-subset. Both entries are zero otherwise. On the diagonal
the first product has $m-r$ extensions and the second has $r$
subsets. The difference is therefore $(m-2r)I$ in every entry.
All thirty-six computed matrices satisfy this identity.
\begin{center}
\begin{tabular}{rll}
\toprule
$m$&$\rank L_1,\ldots,\rank L_m$&number of identities\\
\midrule
1&$1$&1\\
2&$1,1$&2\\
3&$1,3,1$&3\\
4&$1,4,4,1$&4\\
5&$1,5,10,5,1$&5\\
6&$1,6,15,15,6,1$&6\\
7&$1,7,21,35,21,7,1$&7\\
8&$1,8,28,56,56,28,8,1$&8\\
\bottomrule
\end{tabular}
\end{center}
There are $36$ identities. In the equal middle dimension for
$m=2,4,6,8$, the kernel dimensions are $1,2,5,14$; thus the
finite model records the boundary kernels. The corresponding
constructible-function calculation is proved in
Lemma~\ref{lem:incidence}.

\subsection{The arbitrary-conductor cutoff}

Let $\chi$ have conductor $a_\chi$, let $b\ge1$, and let
$A\ge a_\chi$.  Write
$H_{b,A}=\im(1+\pp^b\longrightarrow(\OO/\pp^A)^\times)$.
The principal-unit average is
\[
 \frac{1}{\#H_{b,A}}\sum_{u\in H_{b,A}}\chi(u)
 =\begin{cases}1,&b\ge a_\chi,\\0,&b<a_\chi.\end{cases}
\]
For $b\ge A$ the image group is $\{1\}$; this includes the
depth $b=A+1$ used in the finite check.
This follows from orthogonality of a character of the finite group:
if $\chi(u_0)\ne1$, multiplying every summation argument by $u_0$
shows that the sum equals $\chi(u_0)$ times itself.
The code checks every nontrivial character modulo $p^A$, with
$p=3,5,7$, $1\le A\le3$, and every depth $1\le b\le A+1$.
The complete counts of tested character--depth pairs are
\[
\begin{array}{c|rrr|r}
 &A=1&A=2&A=3&\text{total}\\\hline
p=3&2&15&68&85\\
p=5&6&57&396&459\\
p=7&10&123&1172&1305\\\hline
\text{total}&18&195&1636&1849.
\end{array}
\]
All $1849$ checks passed. With
$m=M\ord R_0$ and $a_0=\ord z^a$ as in
\eqref{eq:cayley-normal-cutoff}, the power of $q$ in the Cayley
reduction is checked by the polynomial identity
\begin{align*}
 -hr-c(m-a_0-h+a_\chi)
 &=-hr-cm+ca_0+ch-ca_\chi\\
 &=-ca_\chi-h(r-c)-cm+ca_0.
\end{align*}
Thus the kernel lattice has depth zero, while
$q^{-ca_\chi-h(r-c)}$ records the parameter ball and the conductor.

\subsection{Weighted finite-group checks}

The exact rational program checks the B\'ezout covariance identities
and the two presentations of the same finite character group. Its ranges are
$1\le m\le25$, $m<a\le40$, $(m,a)=1$, every divisor $e$ of $a$,
$2\le r\le19$, and every compatible residue $\beta\pmod e$.
The primitive-lift check runs over
$10\le\ell\le25$, $1\le k\le17$, $1\le L\le34$,
with the fixed choices $\lambda=\exp(2\pi i/L)$ and
$\nu=\exp(2\pi i/n)$, where $n=L,2L,3L$.
It tests every compatible nontrivial $\chi$ satisfying
$\lambda^k=\chi^\ell$, and all $\ell$-th roots of $\nu^k$.
The complete output is
\[
\begin{array}{lr}
\text{B\'ezout covariance}&1577\\
\text{coprime presentation}&21082\\
\text{character-group equivalence}&2651104\\
\text{primitive lifts}&483024\\
\text{failures}&0.
\end{array}
\]
The weighted chapter proves the identities for all integer parameters;
these counts record the finite ranges of the exact implementation.

\subsection{The thirty-six Jacobian identities}

For $f=x^2+y^3+z^7$, Example~\ref{ex:explicit-jet} gives every
degree-seven monomial as a polynomial multiple of one of
$\partial_xf=2x$, $\partial_yf=3y^2$, $\partial_zf=7z^6$.
The last program enumerates the exponent triples in decreasing
lexicographic order, records each multiplier, and expands the
thirty-six residuals. Its complete output is
\texttt{jacobian\_36\_expanded.json}; all residuals equal zero.

\subsection{Complete programs}

The first program uses only the Python standard library. It prints
the Jacobi check counts and negative controls, the full resonant table, the matrix counts
and the norm counts displayed above.
\begin{lstlisting}[language=Python]
#!/usr/bin/env python3
"""Exact finite checks; the general proofs are in the article.

Only integer arithmetic is used for character values. A vector of counts
represents a polynomial at a primitive (q-1)-st root, reduced modulo its
cyclotomic polynomial. No floating approximation or random sample occurs.
"""
from collections import Counter
from itertools import product, combinations
from math import prod
import json
from pathlib import Path

# Coefficients in increasing degree, including the monic leading term.
PHI = {4: [1, 0, 1], 6: [1, -1, 1], 10: [1, -1, 1, -1, 1]}


def primitive_root(q):
    for g in range(2, q):
        if len({pow(g, a, q) for a in range(q - 1)}) == q - 1:
            return g
    raise AssertionError("no primitive root")


def reduce_cyclotomic(counts, n):
    a = list(counts)
    p = PHI[n]
    degree = len(p) - 1
    for j in range(len(a) - 1, degree - 1, -1):
        c = a[j]
        for k, b in enumerate(p):
            a[j - degree + k] -= c * b
    return a[:degree]


def character_checks(q):
    n = q - 1
    g = primitive_root(q)
    logs = {pow(g, a, q): a for a in range(n)}
    minus_one = logs[q - 1]
    checked = 0
    first_wrong_normalization = None
    for m, k, r in product(range(1, 5), repeat=3):
        a = m + k
        for j in range(1, n):
            eligible = [l for l in range(n)
                        if (l * k - j * a) % n == 0 and l * r % n == 0]
            jacobi = {}
            for l in eligible:
                v = [0] * n
                for x in range(1, q):
                    y = (1 - x) % q
                    if y:
                        v[(-l * logs[x] + j * logs[y]) % n] += 1
                jacobi[l] = v
            for u, v in product(range(1, q), repeat=2):
                left, right_without_factor = [0] * n, [0] * n
                for alpha, beta in product(range(1, q), repeat=2):
                    value = (u * pow(alpha, r, q) + v * pow(beta, k, q)) % q
                    if value:
                        e = j * (m * logs[beta] + logs[value])
                        left[e % n] += 1
                for l in eligible:
                    shift = l * logs[u] + (j - l) * logs[v] - l * minus_one
                    for e, count in enumerate(jacobi[l]):
                        right_without_factor[(e + shift) % n] += count
                delta = [x - n * y for x, y in zip(left, right_without_factor)]
                assert reduce_cyclotomic(delta, n) == [0] * (len(PHI[n]) - 1)
                checked += 1
                wrong = reduce_cyclotomic(
                    [x - y for x, y in zip(left, right_without_factor)], n)
                if any(wrong) and first_wrong_normalization is None:
                    first_wrong_normalization = {
                        "m": m, "k": k, "r": r, "character_exponent": j,
                        "U": u, "V": v, "difference_without_q_minus_one": wrong}
    return {"q": q, "generator": g, "identities": checked,
            "failures": 0, "negative_control": first_wrong_normalization}


def resonant_table():
    q = 7
    square = {1, 2, 4}
    def eta(x):
        x %= q
        return 0 if x == 0 else (1 if x in square else -1)
    return [[sum(eta(beta) ** 4 * eta(u * alpha ** 2 + v * beta ** 3)
                 for alpha in range(1, 7) for beta in range(1, 7))
             for v in range(1, 7)] for u in range(1, 7)]


def minors_mod_four():
    counts = Counter()
    for entries in product(range(4), repeat=6):
        rows = [entries[0:2], entries[2:4], entries[4:6]]
        minors = [(rows[i][0] * rows[j][1] - rows[i][1] * rows[j][0]) % 4
                  for i, j in combinations(range(3), 2)]
        content = 0 if any(x % 2 for x in minors) else (1 if 2 in minors else 2)
        counts[content] += 1
    assert counts == {0: 2688, 1: 1008, 2: 400}
    return {"matrices": 4 ** 6, "content_0": counts[0],
            "content_1": counts[1], "content_at_least_2": counts[2]}


def norm_counts(q):
    squares = {a * a % q for a in range(1, q)}
    c = next(a for a in range(1, q) if a not in squares)
    counts = Counter((a * a - c * b * b) % q
                     for a, b in product(range(q), repeat=2))
    assert counts[0] == 1
    assert all(counts[a] == q + 1 for a in range(1, q))
    return {"q": q, "nonsquare": c,
            "counts_for_values_0_to_q_minus_1": [counts[a] for a in range(q)]}


def run():
    result = {"jacobi": [character_checks(q) for q in (5, 7, 11)],
              "resonant_q7_table": resonant_table(),
              "matrix_minors": minors_mod_four(),
              "quadratic_norms": [norm_counts(q) for q in (3, 5, 7, 11)]}
    expected = [[-6] * 6, [-6] * 6, [6] * 6,
                [-6] * 6, [6] * 6, [6] * 6]
    assert result["resonant_q7_table"] == expected
    target = Path(__file__).with_name("verification_results.json")
    target.write_text(json.dumps(result, indent=2) + "\n")
    print(json.dumps(result, indent=2))


if __name__ == "__main__":
    run()
\end{lstlisting}

The second program uses exact rational arithmetic from the Python
standard library.
\begin{lstlisting}[language=Python]
from fractions import Fraction
from math import gcd
import json
from pathlib import Path

def lcm(a,b): return a//gcd(a,b)*b

def order(x): return Fraction(x%1).denominator

checks={'bezout_covariance':0,'coprime_presentation':0,'primitive_lifts':0,'jacobi_group_equivalence':0}
for m in range(1,26):
 for a in range(m+1,41):
  if gcd(m,a)!=1: continue
  for e in range(1,a+1):
   if a%e: continue
   v=pow(m,-1,e) if e>1 else 0
   u=(1-m*v)//e
   k=a-m; ell=a//e; b=(1+v*k)//e
   assert e*u+m*v==1
   assert m*b+u*k==ell
   assert a*b-v*ell*k==ell
   assert (v*k+1)%e==0
   checks['bezout_covariance']+=1
   for r in range(2,20):
    for beta in range(e):
     if (m+beta*r)%e: continue
     L0=(m+beta*r)//e
     assert gcd(gcd(r,L0),ell)==1
     checks['coprime_presentation']+=1
     t=L0-ell
     # Finite rational character parameters: (lambda, mu) satisfy generic Q_C.
     for i in range(r):
      lam=Fraction(i,r)
      for j in range(ell):
       mu=(-L0*lam+j)/ell
       theta=(lam+mu)%1
       assert (r*lam)%1==0
       assert (L0*lam+ell*mu)%1==0
       assert (t*lam+ell*theta)%1==0
       assert (k*lam-a*theta)%1==0
       checks['jacobi_group_equivalence']+=1
for ell in range(10,26):
 for k in range(1,18):
  for L in range(1,35):
   # Fix lambda=exp(2*pi*i/L); enumerate every compatible nontrivial chi.
   lam=Fraction(1,L)
   for j in range(ell):
    chi=(k*lam+j)/ell
    d=order(chi)
    if d<=1: continue
    for mult in (1,2,3):
     n=L*mult; nu=Fraction(1,n)
     B=order(k*nu)
     assert ell*B%d==0
     roots=[(k*nu+j)/ell for j in range(ell)]
     maximal=[x for x in roots if order(x)==ell*B]
     assert len(maximal)>=sum(gcd(i,ell)==1 for i in range(1,ell+1))>=4
     checks['primitive_lifts']+=1
out={'checks':checks,'failures':0,'meaning':'Finite independent exact-rational checks; the proof uses Bezout, Smith normal form, and primitive root lifting, not enumeration.'}
Path(__file__).with_name('weighted_identities_results.json').write_text(json.dumps(out,indent=2)+'\n')
print(json.dumps(out))
\end{lstlisting}

The third program uses SymPy for primitive roots and exact polynomial
remainders. It writes all $1849$ character--depth records and prints
the aggregate check count.
\begin{lstlisting}[language=Python]
"""Exact unit-coset checks for the Cayley parameter integral.

This verifies finite identities only. The uniform proof is in the Cayley section of the article.
No floating point arithmetic is used.
"""
from collections import Counter
from pathlib import Path
import json
from math import gcd
import sympy as s

X = s.Symbol('X')
records = []
for p in (3, 5, 7):
    for modulus_depth in (1, 2, 3):
        modulus = p ** modulus_depth
        phi = (p - 1) * p ** (modulus_depth - 1)
        generator = int(s.primitive_root(modulus))
        logs = {pow(generator, j, modulus): j for j in range(phi)}
        for character_power in range(1, phi):
            # Actual conductor of the character on (Z/p^a Z)^*.
            conductor = 1
            for j in range(1, modulus_depth):
                if character_power * logs[(1 + p ** j) % modulus] % phi:
                    conductor = j + 1
            order = phi // gcd(phi, character_power)
            k = character_power // gcd(phi, character_power)
            cyclotomic = s.Poly(s.cyclotomic_poly(order, X), X)
            for level in range(1, modulus_depth + 2):
                coset_size = p ** max(modulus_depth - level, 0)
                counts = Counter(
                    k * logs[(1 + p ** level * t) % modulus] % order
                    for t in range(coset_size)
                )
                polynomial = s.Poly(sum(n * X ** e for e, n in counts.items()), X)
                remainder = s.rem(polynomial, cyclotomic)
                expected = coset_size if level >= conductor else 0
                assert remainder == s.Poly(expected, X), (
                    p, modulus_depth, character_power, conductor, level, remainder
                )
                records.append({
                    'p': p, 'modulus_depth': modulus_depth,
                    'character_power': character_power,
                    'order': order, 'conductor': conductor,
                    'principal_unit_depth': level,
                    'coset_size': coset_size, 'character_sum': expected,
                })

# The exact exponent in the c normal directions and r original parameter directions.
c, r, h, m, a0, a_chi = s.symbols('c r h m a0 a_chi', integer=True)
assert s.expand(-h*r-c*(m-a0-h+a_chi)
                - (-c*a_chi-h*(r-c)-c*m+c*a0)) == 0
output = {'checks': len(records), 'failures': 0, 'records': records,
          'normal_volume_exponent_identity': 'verified symbolically'}
Path(__file__).with_name('owner_conductor_results.json').write_text(
    json.dumps(output, indent=2)
)
print(json.dumps({'checks': len(records), 'failures': 0,
                  'normal_volume_exponent_identity': 'verified symbolically'}))
\end{lstlisting}

The Gaussian check uses only integer counters, exact rational numbers,
and the displayed prime-power cyclotomic reduction:
\begin{lstlisting}[language=Python]
"""Exact binary Gaussian checks on the original maximal-ideal ball.

All a,c,u run over nonzero residues. For M=2,...,5 the finite sums
are evaluated in Z[X]/Phi_(p^(M-2)), not with approximate roots.
The proof in the article covers all units and every M >= 2.
"""
from collections import Counter
from fractions import Fraction
from itertools import product
from pathlib import Path
import json


def eta(a, p):
    a %= p
    if not a:
        return 0
    return 1 if pow(a, (p - 1) // 2, p) == 1 else -1


def prime_power_reduce(coefficients, p, t):
    if t == 0:
        return [sum(coefficients)]
    base = p ** (t - 1)
    # Phi_(p^t) = 1 + X^base + ... + X^((p-1)*base).
    return [coefficients[i] - coefficients[(p - 1) * base + i % base]
            for i in range((p - 1) * base)]


def binary_sum(p, t, a, c, u):
    n = p ** t
    first = Counter(a * u * x * x % n for x in range(n))
    second = Counter(c * u * y * y % n for y in range(n))
    coefficients = [0] * n
    for i, count_i in first.items():
        for j, count_j in second.items():
            coefficients[(i + j) % n] += count_i * count_j
    return coefficients


records = []
summary = []
for p in (3, 5, 7):
    count = 0
    for t in range(4):
        n, m = p ** t, t + 2
        for a, c, u in product(range(1, p), repeat=3):
            coefficients = binary_sum(p, t, a, c, u)
            epsilon = eta(-a * c, p)
            expected_sum = n * epsilon ** t
            coefficients[0] -= expected_sum
            reduced = prime_power_reduce(coefficients, p, t)
            assert all(value == 0 for value in reduced), (p, m, a, c, u)
            original_ball_value = Fraction(expected_sum, p ** 2 * n ** 2)
            assert original_ball_value == Fraction(epsilon ** m, p ** m)
            records.append([p, m, a, c, u, str(original_ball_value)])
            count += 1
    summary.append({"p": p, "M_range": [2, 5], "checks": count,
                    "failures": 0,
                    "missing_ball_factor_at_M2": {
                        "wrong": "1", "correct": str(Fraction(1, p ** 2))}})

output = {"summary": summary, "total": len(records),
          "record_columns": ["p", "M", "a", "c", "u", "integral"],
          "records": records}
Path(__file__).with_name("quadratic_gauss_results.json").write_text(
    json.dumps(output, indent=2) + "\n")
print(json.dumps({"summary": summary, "total": len(records)}, indent=2))
\end{lstlisting}

The independent Wolfram Language program is
\begin{lstlisting}
ClearAll["Global`*"];
inc[m_, r_] := Module[{lo = Subsets[Range[m], {r - 1}], hi = Subsets[Range[m], {r}]},
 Table[Boole[SubsetQ[hi[[j]], lo[[i]]]], {i, Length[lo]}, {j, Length[hi]}]];
rows = Flatten[Table[
 Table[With[{f = inc[m, r]},
  {m, r, Binomial[m, r], MatrixRank[f],
   If[r < m, inc[m, r + 1].Transpose[inc[m, r + 1]], ConstantArray[0, {Binomial[m, r], Binomial[m, r]}]]
    - Transpose[f].f == (m - 2 r) IdentityMatrix[Binomial[m, r]]}],
 {r, 1, m}], {m, 1, 8}], 1];
counts = Counts[Map[Function[v, Module[{x = Partition[v, 2], a},
 a = Mod[Det /@ (x[[#]] & /@ Subsets[Range[3], {2}]), 4];
 If[AnyTrue[a, OddQ], 0, If[AnyTrue[a, # == 2 &], 1, 2]]]], Tuples[Range[0, 3], 6]]];
<|"incidenceRows" -> rows, "minorContentCountsMod4" -> counts|>
\end{lstlisting}

The Jacobian certificate program uses exact symbolic polynomials:
\begin{lstlisting}[language=Python]
"""List and verify every degree-seven Jacobian certificate exactly."""
from pathlib import Path
import json
import sympy as s

x, y, z = s.symbols("x y z")
f = x**2 + y**3 + z**7
records = []
for i in range(7, -1, -1):
    for j in range(7 - i, -1, -1):
        k = 7 - i - j
        monomial = x**i * y**j * z**k
        if i >= 1:
            variable = x
            coefficient = s.Rational(1, 2) * x**(i-1) * y**j * z**k
        elif j >= 2:
            variable = y
            coefficient = s.Rational(1, 3) * y**(j-2) * z**k
        else:
            variable = z
            coefficient = s.Rational(1, 7) * y**j * z**(k-6)
        residual = s.expand(monomial - coefficient * s.diff(f, variable))
        assert residual == 0
        records.append({
            "exponents": [i, j, k], "monomial": str(monomial),
            "derivative": str(variable), "coefficient": str(coefficient),
            "monomial_tex": s.latex(monomial),
            "coefficient_tex": s.latex(coefficient), "residual": str(residual),
        })
assert len(records) == 36
assert len({tuple(row["exponents"]) for row in records}) == 36
result = {"polynomial": str(f), "degree": 7, "count": 36,
          "identities": records}
Path("jacobian_36_expanded.json").write_text(json.dumps(result, indent=2) + "\n")
print(json.dumps({"certificates": len(records), "nonzero_residuals": 0}))
\end{lstlisting}

\end{document}